\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\DeclareMicrotypeSet[expansion]{romantext}{encoding=T1,family=lmr}
\UseMicrotypeSet[expansion]{romantext}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate
\fi
\hypersetup{pdftitle={Spatial chaos and four free functions at oscillatory vacuum singularities}}
\newtheorem{principal}{Theorem}
\renewcommand{\theprincipal}{\Alph{principal}}
\newenvironment{mainthm}[1][]{%
  \begin{principal}[#1]%
  \ifnum\value{subsection}>0
    \pdfbookmark[3]{Theorem \theprincipal. #1}{result.\theprincipal}%
  \else
    \pdfbookmark[2]{Theorem \theprincipal. #1}{result.\theprincipal}%
  \fi
}{\end{principal}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Law}{Law}
\newcommand{\g}{\mathbf g}
\newcommand{\xx}{\mathbf x}
\newcommand{\xend}{\boldsymbol{\xi}}
\newcommand{\aaP}{\mathbf a}
\newcommand{\vd}{v_{\mathrm d}}
\newcommand{\cV}{\mathcal V}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cK}{\mathcal K}
\newcommand{\cB}{\mathcal B}
\newcommand{\cW}{\mathcal W}
\newcommand{\lie}{\mathcal L}
\newcommand{\state}{\mathsf z}
\newcommand{\mbd}{\mathsf b}
\newcommand{\lbd}{\mathsf B}
\newcommand{\gauss}{\mu_{\mathrm G}}
\newcommand{\hg}{h_{\mathrm G}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\allowdisplaybreaks[2]
\hypersetup{bookmarksnumbered,bookmarksdepth=3}
\title[Spatial chaos at vacuum singularities]{Spatial chaos and four free functions\\
at oscillatory vacuum singularities}
\date{}
\begin{document}
\begin{abstract}
We construct smooth vacuum spacetimes with a Cauchy
three-torus and trivial conformal group. Normal observers
from an arbitrarily large volume fraction of the torus
see infinitely many curvature transitions in finite
proper time. Their BKL era lengths,
counted by crossings of a Weyl invariant, are the continued
fraction digits of a smooth field with nonvanishing gradient.
Almost everywhere the nearest observer in this
population with a different record of the first $n$ eras
is at distance $\exp(-n\pi^2/(6\log 2)+o(n))$. Recording
only whether each era has length one gives the same
exponent. On one level of the field, suitably placed
observers determine the whole field from these bits.

The era parameter is one of four functions of three
variables forming two canonical pairs for the gravitational
symplectic form. The unmarked conformal geometry determines
all four, even when each is nowhere analytic along any
analytic arc. The principal Weyl axes converge relative
to a gyroscope. With a suitable choice of surrounding
data, varying any one of the other three functions realizes
all nearby vacuum metric jets in these parallel frames.
This holds for any finite list of sufficiently late events
on a set of full retained volume, with the era field,
terminal labels and remaining proper times fixed. Additional
changes of the surrounding data allow repeated prescription
of smooth vacuum germs along the same observers.

At remaining proper time $\tau$ put $L=\log(\tau_*/\tau)$,
where $\tau_*$ is the common lifetime. A random planar lattice
describes the spatial Weyl profile at scale $1/L$. By then
a typical observer has completed about $(6\log 2/\pi^2)\log L$
eras. The number still shared by all retained ends inside
the particle horizon, divided by $L$, has a nondegenerate
limiting law. Curvature and its first derivative at the
observation event predict a growing part of this common
record.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{secnumdepth}{2}
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Oscillations and gravitational data}\label{s:intro}

Two freely falling observers approach a spacelike singularity.
Each sees a succession of Kasner epochs punctuated by short
intervals of large spatial curvature. How near must they
start to see the same sequence for a long time? If their
counts agree forever, how different can the gravitational
fields along their paths be?

These questions bring together two features of the picture
of Belinskii, Khalatnikov and Lifshitz (BKL)
\cite{BKL,BKL2}. A small change of position can eventually
change the entire subsequent sequence. At the same time,
in their formulation of a general solution with a physical
singularity, Belinskii and Khalatnikov \cite[p.~1174]{BK}
asked for four independent functions of three spatial
coordinates in vacuum. An infinite sequence of era lengths
specifies just one real number at each position.

We construct smooth solutions of $\Ric(\g)=0$ in $3+1$
dimensions in which this number varies in space as one
of four free fields. Its gradient singles out a direction
in which nearby observers lose agreement at a calculable
rate. On a level surface observers agree on every era
length. We show that the local geometry can still be
varied independently along their worldlines and compute
the number of degrees of freedom visible at each order
of differentiation.

\subsection{Reading an era from curvature}
In a Kasner metric $-\dd s^2+\sum_i s^{2p_i}(\dd x^i)^2$
the exponents have sum and sum of squares one. Away from
coincidences the increasing triple is
\[
                 \frac{(-u,1+u,u(1+u))}{1+u+u^2},\qquad u>1 .
\]
We call $u$ the angle, using it as a coordinate on this
arc of the Kasner circle. The next parameter in the BKL
rule is $u-1$ for $u>2$
and $1/(u-1)$ for $1<u<2$. The second case ends an era.
Thus an irrational initial value $[d_1;d_2,\ldots]$ gives
eras of $d_1,d_2,\ldots$ curvature transitions.

There is a way to count these transitions without choosing
spatial axes or fitting Kasner metrics. Let $\cW$ be the
electric plus $i$ times the magnetic Weyl matrix in an
orthonormal observer frame. Use the complex invariant
$\mathcal I$ and the speciality index $S$ \cite{BC,Bini},
\begin{equation}\label{e:readings}
        \mathcal I=\tr\cW^2,\qquad
        S=6(\tr\cW^3)^2/\mathcal I^3 .
\end{equation}
Following \cite{Tidal,Prescribed}, count a crossing by $S$
of the real interval $(-\infty,0)$ as a \emph{passage}
and of $(1,\infty)$ as an \emph{ending}. Reversing the
orientation conjugates the readings and preserves the counts.
Starting at $x$ on a spacelike Cauchy surface $\Sigma$,
follow its unit normal geodesic to the past. Let $d_1(x)$
count passages up to the first ending, $d_2(x)$ those
between the first two endings, and so on. For an infinite
record of positive counts put
\[
                    U(x)=[d_1(x);d_2(x),\ldots] .
\]
The identification of these measured counts with the BKL
rule will follow from the geometry of each transition.

\subsection{Variation across space}
Use a compact population $\cK\subset\Sigma$ with normalized
induced volume $\nu$. Call its points and their normals
\emph{retained}. Write
\[
  C_n(x)=\{y\in\cK:d_j(y)=d_j(x),\ 1\le j\le n\},
  \qquad r_n(x)=\dist_\Sigma(x,\cK\setminus C_n(x)).
\]
Here $\nu(C_n(x))$ measures how much of the population has
the same first $n$ eras as $x$. The distance $r_n$ measures
how far one must look for a different prefix. We use natural
logarithms and fixed units for lengths.

A finite sequence of regular crossings persists on an
open set. In the construction below $1<U<2$, so the first
count is always one. The retained population $\cK$ has
empty interior, since the field extending $U$ takes rational
values on every open set. Its volume measures how much
of the initial surface we can follow for infinitely many eras.

\begin{mainthm}[A spatially varying singularity]\label{t:existence}
For every $\epsilon>0$ there are smooth vacuum Cauchy data
on a three-torus $\Sigma$ with a compact population $\cK$
of volume fraction greater than $1-\epsilon$ such that
the following hold.
\begin{enumerate}
\item The retained normals have a common finite past lifetime
$\tau_*$. On each, $|\mathcal I|\to\infty$ and the record
is infinite with positive counts and transverse crossings.
The measured $U$ extends to a smooth submersion on a
neighbourhood of $\cK$. Almost everywhere,
\begin{equation}\label{e:rates}
 \lim_{n\to\infty}\frac{-\log\nu(C_n(x))}{n}
 =\lim_{n\to\infty}\frac{-\log r_n(x)}{n}
 =\hg,\qquad \hg=\frac{\pi^2}{6\log 2}.
\end{equation}
\item At each of these singular ends, specified by chronological
future, every causal curve from $\Sigma$ has the same record.
All causal geodesics there have finite affine length and
every transverse Jacobi volume tends to zero. No causal curve
there has an endpoint in a continuous extension in the sense
of Proposition~\ref{p:ends}.
\item Along every retained normal the principal Weyl axes
have finite total rotation relative to a parallel frame.
Along almost every one the smooth pointed limits in the
normalization and charts of Section~\ref{s:limits}
comprise all Kasner and vacuum Bianchi~II geometries, including
every finite phase of a Bianchi~II transition.
\item The maximal globally hyperbolic development has trivial
conformal group. There is no nonzero conformal Killing
germ at any event on the indicated past histories.
\end{enumerate}
The data can be chosen arbitrarily close in any prescribed
finite $C^k$ norm to a nonflat Kasner pair on a rectangular
torus.
\end{mainthm}

The prefix shared by every retained observer within
$10^{-k}$ of a typical one ends after
$(0.97027\ldots+o(1))k$ eras. The coefficient is
$\log(10)/\hg$. This exponential sensitivity to position
and the loss of statistical dependence beyond the common
record are the senses of spatial chaos studied here.

The surface fixes a common origin for the counts. The
normal observer at each end can also be recognized intrinsically
as the unique geodesic there of bounded Lorentz factor
relative to the principal Weyl observer. Denote remaining
proper time by $\tau$ and set
\[
                 L=\log(\tau_*/\tau),\qquad
                 L_n=L\ \text{at the }n\text{th ending}.
\]
At fixed $n$ the logarithm of the resolution fluctuates
on the scale $\sqrt n$. Measuring $L_n$ replaces this
uncertainty by a bounded factor in the width of the
corresponding interval of angles. Theorems~\ref{t:information}
and \ref{t:tests} describe when a ball sees a single prefix
and when it samples the Gauss law of future eras. Even an
observer who distinguishes only single-passage eras from
longer ones sees the same exponent for the distance to
disagreement (Theorem~\ref{t:finite-record}).

\subsection{Variation of the gravitational field}
Let $E_\rho$ be the real Hilbert space of quadruples of
power series in three variables with norm
\[
    \|\aaP\|_\rho^2=\sum_{j=1}^4\sum_{\beta\in\mathbb N^3}
                         |a_{j\beta}|^2\rho^{2|\beta|}.
\]
The functions are analytic on smaller polydiscs. To test
what these inputs vary, take the Taylor coefficients of
the metric through order $m$ at an observation event.
A vacuum $m$-jet, $m\ge2$, is such a Lorentzian jet with
Ricci tensor vanishing through order $m-2$. A pointed
change of coordinates keeps the event at the origin.

We measure the rank of the input variations after dividing
out such changes of coordinates. Allowing the event to
move can remove another four dimensions. For $m\ge3$
an infinitesimal conformal change compatible with vacuum
at the events in question can remove only one more, a
change of scale (Section~\ref{s:sampling}). We call the
rank after all these identifications the physical rank.

For comparing observers in different members we use their
limiting positions $\xend=(y,z,x)$ in a spatial chart near
the singularity. These are the \emph{terminal labels}. A
fixed label can correspond to a moving launch position
$\iota(\xend)\in\Sigma$.

\begin{mainthm}[Four physical functions]\label{t:freedom}
The data of Theorem~\ref{t:existence} can be taken in a
family on a single torus, depending smoothly in every finite
norm on $(P_1,Q_1,P_2,Q_2)$ in an open ball about zero in
some $E_\rho$. The lifetime $\tau_*$ can be kept fixed
throughout the family.
\begin{enumerate}
\item A conformal diffeomorphism between two maximal
developments implies equality of all four inputs. No nonzero
input variation is a Lie derivative plus an infinitesimal
conformal rescaling on the past tube of even one retained
observer.
\item For each $m$, at every sufficiently late event on any
retained normal, all nearby vacuum $m$-jets occur in nearby
members in pointed coordinates. The inputs and coordinates
have a smooth local choice. The input rank modulo pointed
coordinate changes is
\begin{equation}\label{e:rank-intro}
                 d_m^0=4\binom{m+1}3+6\binom m2-6 .
\end{equation}
The realization holds simultaneously on distinct normals
in the range of Theorem~\ref{t:jets}.
\item For almost every member in the laws of
Section~\ref{s:sampling}, at almost every retained point,
there is a $\gamma>0$ with the following property for all
large $L$. Within distance $e^{-L^\gamma}$ one can find
$\lfloor L^\gamma\rfloor$ retained observers including
the given one, all with the same infinite record. At common
remaining proper time $\tau_*e^{-L}$ their third jets are
pairwise inequivalent even up to positive constant scaling.
For $3\le m\le\lfloor L^\gamma\rfloor$, keeping their
records fixed costs at most one dimension per observer in
\eqref{e:rank-intro} at fixed coordinate times and at most
two at fixed remaining proper times. Allowing motion of the
points and infinitesimal conformal changes leaves the full
rank $d_m^0-5$ per observer in both cases. These bounds hold even with
the shape and spacing of the common level fixed through order $m$ in
the terminal labels, as in \eqref{e:level-shape}.
\end{enumerate}
\end{mainthm}

In terminal labels the angle is
\begin{equation}\label{e:angle-intro}
         U(\iota(\xend))=u_1^c(\xend)+x^5 Q_2(\xend),\qquad x>0 ,
\end{equation}
with a fixed smooth $u_1^c$. The functions $(P_i,Q_i)$ can
be chosen as two canonical pairs for the integrated
gravitational symplectic form on $\Sigma$
(Theorem~\ref{t:canonical}). The power series are a
convenient first choice. In Theorem~\ref{t:quasi} we
enlarge the space so that the four functions can have
Taylor series of radius zero along \emph{every} nonconstant
analytic curve in the input box, even for nontrivial linear
combinations with analytic coefficients. We find the exact
threshold in this scale for the symplectic integral over
the retained ends to detect every variation.

In part (2) of Theorem~\ref{t:freedom} one varies the solution at fixed observation
parameters as specified in Section~\ref{s:jets}. Retention
of a given label can change under variation. Part (3)
selects the events by proper time in the original member
and keeps their terminal labels fixed in the comparison.
With continued retention and the entire records fixed, the
attainable jets have density one in a smooth submanifold of
at least the stated rank through the original jets. Keeping
just finite prefixes at fixed coordinate times gives density
one in the full product of vacuum jet spaces. We also treat
observations synchronized at the crossings themselves
(Theorems~\ref{t:sampling} and \ref{t:fibre-jets},
Corollary~\ref{c:sync-jets}).

At third order there are $28$ pointed and $23$ physical
dimensions. Theorem~\ref{t:clusters} keeps the full physical
rank even within a single particle horizon. One can
distribute the observations among arbitrarily close
neighbours and choose their times independently, including
repeated readings on one worldline. The proof
uses a single higher jet and interpolation by plane
gravitational waves. The events may approach one another
at arbitrarily different rates. For observers sampled
on the levels of $U$, Theorem~\ref{t:unrelated} allows
a reading on each at any sufficiently late time, with
all labels and records fixed. Neither the distance between
the observers nor the ratio of their remaining lifetimes
enters the threshold.

The limiting Weyl axes give each observer a parallel
frame, unique up to signs and permutation. This brings
six further dimensions into view, for a total of $34$
at third order. Can all $34$ be prescribed anew each
time an observer makes a measurement? In
Theorem~\ref{t:exact} we choose how the data between
the retained regions depend on the four functions. At
\emph{every} member there is then a set of full retained
volume on which the following holds. Choose any finite
list of distinct sufficiently late events and any finite
orders. In exponential coordinates of the parallel frames
every nearby tuple of vacuum jets occurs. We can keep
the terminal labels, the remaining proper times and
\emph{the entire field} \eqref{e:angle-intro} fixed.
It suffices to add an entire function of one transverse
coordinate to any one of $P_1,Q_1,P_2$. The size of the
allowed changes can depend on the experiment.

How much of the record forces $Q_2$ to stay fixed?
It depends even on the shape of the set of observers.
For a typical member, start at a typical retained
label. On its level of $U$ take transverse offsets $(2^{-k},3^{-k})$
for a sufficiently sparse sequence of integers $k$.
The first $k^2$ counts at each label determine $Q_2$
everywhere. At $(2^{-k},4^{-k})$ the entire records
leave room to change it. In both experiments we compare
the same terminal labels, with no assumption that they
still lie on a common level in the second spacetime
(Theorem~\ref{t:thin-agreement}).

Taking a growing group of observers at each scale along
the first curve, it suffices to ask whether each era has
length one (Theorem~\ref{t:one-bit}). We can keep these
observers and all their counts in the experiment of
Theorem~\ref{t:exact}. Allowing all three remaining fields
to vary, we can prescribe their moments through any finite
order along with the local measurements.

Even without specifying counts, retaining the same
positive-volume set of labels along a continuous path
forces $Q_2$ to stay fixed. Each angle has to avoid every
rational number. Theorem~\ref{t:common-labels} shows
how to retain a common population of arbitrarily large
volume fraction while varying all four functions on a
product of Cantor sets.

There is a further issue of locality. In both function
spaces the values on any open set determine the function
everywhere. In Theorem~\ref{t:independent} we allow countably
many disjoint regions, each with its own two canonical pairs.
Together they account for a volume fraction greater than
$1-\epsilon$ at launch. Once the choice in a given region
is fixed, the metric near the singularity along each of its
retained histories is independent of all other choices.
In particular we can repeat the exact prescription in
all these regions at once, with a finite number of
readings in each and no bound on their total number
(Corollary~\ref{c:many-readings}).

\subsection{Relation to earlier work}
The billiard formulation \cite{DHN,DdB} separates curvature
transitions from changes of frame. The joint distribution of past and future
eras enters the stochastic description in
\cite{Sinai,DL}. For spatially homogeneous vacuum solutions,
see Ringstr\"om's attractor theorem \cite{Ring}, the
constructions of B\'eguin \cite{Beg} and Reiterer and
Trubowitz \cite{RT}, Brehm's particle horizon results
\cite{Brehm} and the study of era statistics in \cite{LiIX}.
Computations including \cite{BIW,Garfinkle} show the interplay
of local oscillations and spatial structure. Li \cite{LiG}
analyzes inhomogeneous bounces and the development of spikes
in Gowdy symmetry.

For nonoscillatory vacuum singularities Klinger
\cite{Klinger} prescribes asymptotic data in Iwasawa
variables without imposing symmetry. Fournodavlos and Luk
\cite{FL} construct Kasner-like solutions with three
physical functions. The ordering of the Kasner exponents
can be kept fixed in solving the asymptotic constraints.
Athanasiou and Fournodavlos \cite{AF} localize the problem
using a frame formulation. In the oscillatory regime the
data have to pass through infinitely many changes of
ordering. Already at the linear level Petersen
\cite[Remark~1.9]{Petersen} identifies the leading Kasner
instability with the linearization of a type II transition.
Stability in regular Cauchy data is a further question,
exemplified in a different regime by the subcritical theorem
of Fournodavlos, Rodnianski and Speck \cite{FRS}.

The preceding constructions \cite{Tidal,Prescribed} supply
the geometric measurements used here. In \cite{Prescribed}
a prescribed sequence can occur on an open set with three
independently specified spatial functions. One can also
assign different records to different observers with product
word frequencies along time. Such independence in time
leaves the spatial rate undetermined. In fact a smooth
assignment which separates every pair of retained points
and has typical denominator growth gives \emph{zero} spatial
rate (Proposition~\ref{p:dichotomy}). The nonzero rate
\eqref{e:rates} comes with two-dimensional sets of observers
whose counts agree forever.

\subsection{The argument}
The difficulty with a varying angle appears already in
the impulse at a single curvature transition. The incidence
speeds are summable. Their spatial derivatives fail to be
absolutely summable wherever the angle varies. We first
derive the spatial laws from a submersion and one estimate
of the clock. The construction that produces both begins
in Section~\ref{sec:reflection}.

An isolated transition is an exact canonical transformation
before the constraints are imposed. At a curvature reflection
it differentiates the incoming data twice. To follow many
reflections we bound a product of coefficients by the
momentum constraint. The reciprocal product occurs in the
response to the highest derivative of the incoming momentum.
Estimating this response gives a single smooth background
on which a ball of analytic inputs can vary. Over one
transition the distance travelled by light is much smaller
than the radius on which the next reflection is controlled.
This separation allows us to solve the constraints between
transitions and join exact developments on nested cubes.
An integral formula along the isolated transition gives
convergence of the sequence of finite histories.

A clock defined by the Weyl tensor lets us reverse the
reflections and identify the four functions without the
initial surface. Reversing instead a variation of the data
near the singularity tells us how to prescribe it using
these functions. This calculation leads to the rank
\eqref{e:rank-intro} and to the symplectic form in
Sections~\ref{sec:jets} and \ref{sec:form}.

For the exact observations we use the shape of the past
light cone. A portion of its front must reach a gap
between regions continued to the singularity. A wave
from this gap can change the curvature at the vertex
with arbitrarily little effect on the motion of the
observer. We arrange for high coefficients of each
of the three functions to excite these waves. To keep
the observers we have to satisfy infinitely many
inequalities even after imposing the exact readings.
For each inequality we find waves that vary the readings
while leaving that inequality unchanged. This bounds
the fraction of inputs lost to each test among those
giving precisely the requested readings.

To localize the construction in Section~\ref{sec:independent}, we
restore the two integrated momenta outside a region by
changing a single function in a thin strip. Five moments
of this function suffice.

\subsubsection{What can be predicted from a local measurement?}
At a common remaining proper time the scale on the
launching surface is $1/L$. In these units a random planar
lattice describes the spatial Weyl profile. Moving the
observation point along the gradient of $U$ shears the
lattice. Advancing the clock stretches one axis and
contracts the other. This gives both a limiting law and
a classification of the exceptional distributions sampled
by shrinking balls larger than this scale
(Theorems~\ref{t:common} and \ref{t:periodic}).

The same arithmetic can be used in reverse. Two spatial
measurements and one time derivative of $S$ recover the
elapsed counts even during a transition. Curvature and its
first derivative at one event predict a growing number of
complete eras, common to all causal continuations to
retained ends (Theorem~\ref{t:all-times}). How many eras
do these ends share? By the time an observer has counted
about $\log L/\hg$ eras, the number still shared is of
order $L$ in distribution. The physical lengths of a
comoving triad determine this number to leading order.
Its fluctuations on the scale $\sqrt L$ are described
by Brownian motion run on a clock determined by the
spatial Weyl profile. Theorems~\ref{t:horizon-motion} and
\ref{t:branching} give this joint law and the distribution
of era lengths from the first possible disagreement.

\subsubsection{Measurements on the sky}
Light rays reaching a single event give the same information
rate $\hg$ per era in angle (Theorem~\ref{t:sky}). On a ray with remaining affine
length $\lambda$, the dimensionless tidal force
$\lambda^2\|\mathcal R\|$ has limiting distribution supported
on $[0,1/4]$. Its almost sure upper limit is
$41^{5/2}/(1800\sqrt5)$, about $2.67$. We trace this excess
to a specific phase of a curvature transition
(Section~\ref{sec:sky}). Long eras give another example
of curvature concentrated in rare pulses. In
Section~\ref{sec:signal} we find the probability that two
observers see their largest peak of the speciality index in
the same era (Theorem~\ref{t:extremes}).

\subsubsection{Independent local experiments}
Finally we ask how to prescribe a whole smooth vacuum germ
repeatedly along the same worldline. Section~\ref{sec:germs}
gives coordinates for the germ in a physical frame. In
Theorems~\ref{t:patches} and \ref{t:smooth} we allow
additional changes of the surrounding data.
A light front from the prescribed region reaches a shell
while the observer stays near the centre. Control from
this shell permits independent prescriptions at infinitely
many observations. We can do this simultaneously for
observers with identical infinite records, dense on a set
of positive area on their level. The four functions of three
variables and six functions of two variables in the germ
account exactly for the two binomial terms in
\eqref{e:rank-intro} by \eqref{e:framed-count}.

\section{Spatial resolution of an era record}\label{sec:statistics}

Two clocks will be useful. We can fix the era number $n$
for every observer, or use the reading $L_n$ of each
observer's clock to choose the size of a neighbourhood.
Write
\begin{equation}\label{e:gauss}
  \gauss(\dd t)=\frac{\dd t}{(1+t)\log2}\quad(0<t<1),
  \qquad t_n=[0;d_{n+1},d_{n+2},\ldots] .
\end{equation}
The Gauss law on infinite strings is the digit law of $\gauss$.

\begin{mainthm}[Loss of agreement]\label{t:information}
In Theorem~\ref{t:existence} the information limit
$-\log\nu(C_n)/n\to\hg$ holds also in $L^1$.
Let $y$ be sampled by retained volume in the initial ball
$B(x,e^{-an})$.
\begin{enumerate}
\item For $a>\hg$, at almost every centre all retained neighbours
in this ball agree through era $n$ for all sufficiently large $n$.
For $0<a<\hg$, at almost every centre the agreement probability
tends to zero and the conditional law of the \emph{entire} string
beginning with $d_{n+1}(y)$ tends in total variation to the Gauss law.
\item There is a universal $\sigma>0$. For radius
$\exp(-n\hg-z\sigma\sqrt n)$ and $x$ sampled from any fixed
positive-volume subpopulation, the pair $(t_n(x),t_n(y))$
converges in law to a common Gauss variable with probability
$\Phi(z)$ and two independent Gauss variables with probability
$1-\Phi(z)$, where $\Phi$ is the standard normal distribution
function. The probability of agreement through $n$ tends to $\Phi(z)$.
\item Almost surely the cluster sets of $L_n\nu(C_n)$ and
$L_n r_n$ are respectively
$[D/2,D]$ and $[0,G_*/2]$ for finite positive $D,G_*$
depending on the observer. The joint law at this resolution
is given in Theorem~\ref{t:clock}.
\end{enumerate}
\end{mainthm}

Theorem~\ref{t:tests} will give the almost sure criteria
for radii prescribed in units of $1/L_n$, even when
only a sparse sequence of endings is observed.
At this scale the convergents of the centre and a single
random displacement predict the law of a neighbour's entire
future record up to a vanishing error in total variation.

\subsection{Intervals of angles}\label{s:statistics}

We consider an arbitrary compact population $\cK$ with positive
volume on a smooth Riemannian three-manifold. We assume positive
infinite records, with a fixed first digit for simplicity. All the
probability statements below use the volume on $\cK$. Write
\[
   Tt=\{1/t\},\quad t_1=U-d_1,\quad t_n=T^{n-1}t_1,\quad
   q_0=0,\quad q_1=1,\quad q_{n+1}=d_{n+1}q_n+q_{n-1}.
\]
If $p_j/q_j=[d_1;\ldots,d_j]$, with $p_0=1$, the interval $I_n$
of parameters sharing the first $n$ digits is swept out by
\begin{equation}\label{e:branch}
 t\longmapsto \frac{p_n+p_{n-1}t}{q_n+q_{n-1}t},\qquad
 0<t<1,\qquad w_n=|I_n|=\frac{1}{q_n^2(1+s_n)},\quad
 s_n=\frac{q_{n-1}}{q_n}.
\end{equation}
We omit rational endpoints throughout. The derivative in absolute
value is $(q_n+q_{n-1}t)^{-2}$ by the determinant identity. Thus
\begin{equation}\label{e:width}
  -\log w_n=\sum_{j=1}^{n-1}(-2\log t_j)+O(1).
\end{equation}

\subsection{Transport of a distribution of angles}\label{s:gauss}
The transfer operator of $T$ relative to $\gauss$ is
\[
 Pf(x)=\sum_{j\ge1}
    \frac{1+x}{(j+x)(1+j+x)} f(1/(j+x)).
\]
The weights telescope to one, proving invariance. The operator
contracts the Lipschitz seminorm by a uniform factor $\rho<1$.
Indeed the probability of a branch number at least $j$ is
$(1+x)/(j+x)$, increasing in $x$. Couple the branch numbers by
a common uniform quantile. The inverse values are oppositely
ordered to the arguments. Their expected absolute difference
is therefore the absolute difference of $P\id$ at those arguments.
Now
\[
 P\id(x)=(1+x)\sum_{j\ge1}(j+x)^{-2}-1 ,
\]
\[
 0\le-(P\id)'(x)=\sum_{j\ge1}\frac{2+x-j}{(j+x)^3}
       \le(1+x)^{-2}+x/8-1/125\le124/125 .
\]
For the first upper bound retain $j=1,2,4$ and for the second
use the chord of $(1+x)^{-2}$ on $[0,1]$. The contraction holds
also on complex functions. In particular a probability density
with Lipschitz constant $C$ relative to $\gauss$ is within
$C\rho^l$ of one uniformly after $l$ steps.

By approximation in $L^1$ this gives total variation
convergence for every absolutely continuous initial law,
hence also convergence of the entire future digit law. In
particular $T$ is mixing. One further consequence of the
coupling will be useful. The image under $P$ of a strictly
increasing function is strictly decreasing, and conversely.

\subsubsection{The regular and critical populations}
By \eqref{e:width} and the pointwise ergodic theorem,
\[
 \lim_{n\to\infty}\frac{-\log w_n}{n}
 =\int_0^1(-2\log t)\,\gauss(\dd t)=\hg
 \qquad\text{for Lebesgue almost every }U .
\]
The integral follows by expanding $(1+t)^{-1}$.

\begin{proposition}\label{p:dichotomy}
Write $J_n=-\log\nu(C_n)$. For any measurable assignment
of records, $\limsup J_n/(-\log w_n)\le1$ almost surely.
If $U$ extends smoothly, then
\[
            \frac{J_n}{-\log w_n}\longrightarrow
                 \one_{\{\dd U\ne0\}}\qquad \nu\text{-a.e.}
\]
On the regular part $J_n/n\to\hg$. An injective assignment on
$\cK$ with $-\log w_n=O_x(n)$ almost surely has zero rate if
it extends smoothly.
\end{proposition}

\begin{proof}
Summing the widths of the cylinders of positive mass gives
$\mathbb E\exp(J_n+\log w_n)\le1$. Hence almost surely
$J_n\le-\log w_n+2\log n$ eventually, which suffices by
Fibonacci growth.

In submersion coordinates the distribution of $U$ from the
regular part is absolutely continuous. Write $f$ for the
Lebesgue density of the absolutely continuous part of the full
distribution. At almost every regular observer the differentiation
theorem gives
\begin{equation}\label{e:mass}
        \nu(C_n(x))=w_n(x)(f(U(x))+o(1)),\qquad 0<f(U(x))<\infty .
\end{equation}
Centred intervals of twice the width suffice to bound the
differentiation errors, including the singular mass.

Let $E$ be the support of the volume restricted to the critical
part. A smooth function vanishing on $E$ has zero differential
at its density points, hence on $E$ by continuity. Iterating this
argument on the components of $\dd U$ shows that every positive
derivative vanishes there. The same density argument gives
independence of the extension almost everywhere on $\cK$.
For each integer $l>0$, cubes of side $c_l2^{-k/l}$ in finitely
many charts therefore cover $E$ with images lying in
$O_l(2^{3k/l})$ intervals of length $2^{-k}$. Group the cylinders
by $2^{-k-1}<w_n\le2^{-k}$. Only $O(k+1)$ orders occur by
Fibonacci growth, and each interval of the cover meets a bounded
number of these cylinders per order. The volume probability
tested by those meeting $U(E)$ and having mass below $2^{-\delta k}$
is at most $C_l(k+1)2^{(3/l-\delta)k}$. Choose $l>3/\delta$
and use Borel--Cantelli for a sequence $\delta\downarrow0$.
This proves the limit on the critical part. Injectivity excludes
regular points of positive volume by Fubini in submersion
coordinates.
\end{proof}

From now on assume that $U$ is a submersion near $\cK$. Its
distribution has bounded density by a finite cover. If
$D_0\ge1$ bounds this density, $J_n+\log w_n\ge-\log D_0$.
By the exponential moment bound and Jensen's inequality
the difference has $L^1$ norm at most $2\log D_0$. The variables $n^{-1}\log w_n$
are bounded in $L^2$ by \eqref{e:width}, invariance and the
square integrability of $\log t$. This proves the mean assertion
of Theorem~\ref{t:information}.

\subsubsection{Distance to a different record}
In units of $w_n$ the two distances from $U$ to the ends of
$I_n$, ordered by the tail values zero and one, are
\begin{equation}\label{e:ends}
    a_s(t)=\frac{(1+s)t}{1+st},\qquad
    1-a_s(t)=\frac{1-t}{1+st},
    \qquad (t,s)=(t_n,s_n).
\end{equation}
This follows by integrating the derivative in \eqref{e:branch}.
Write $g=|\nabla U(x)|$. At every density point of $\cK$,
\begin{equation}\label{e:dist}
  r_n=\frac{w_n}{g}\min(a_{s_n}(t_n),1-a_{s_n}(t_n))(1+o(1)).
\end{equation}
Indeed if $d$ is the smaller parameter distance, differentiability
gives the lower bound. In a ball of radius $(1+\delta)d/g$ a cap
of fixed positive relative volume projects beyond the nearer
endpoint for all large $n$, by differentiability in normal
coordinates. It meets $\cK$ by density. Let $\delta\downarrow0$.
The probability that either fraction in \eqref{e:ends} is less
than $e^{-\delta n}$ is at most $2D_0e^{-\delta n}$. This proves
the second limit in \eqref{e:rates}.

\subsection{Spatial resolution in units of remaining proper time}
\label{s:resolution}

For a neighbour $y$ sampled in $B(x,r)$ by retained volume let
$M(x,y)$ be the common prefix length and let $P_n(x,r)$ be the
conditional probability that $M\ge n$. The two records are
different with probability one. In this subsection we use one
estimate from the vacuum construction. With $L_n$ as in
Theorem~\ref{t:information}, we will prove in
Section~\ref{s:weyl} that for a positive finite $H_*(x)$
\begin{equation}\label{e:clock}
   L_n w_n=H_*(x)A(t_n,s_n)(1+o(1)),\qquad
   A(t,s)=\frac{(1+st)(1+t-st)}{(1+s)(1+t)} .
\end{equation}
In particular $\log L_n$ and $-\log w_n$ differ by $O_x(1)$.
Define
\begin{align*}
 B_0(t,s)&=A(t,s)a_s(t), & B_1(t,s)&=A(t,s)(1-a_s(t)),\\
 \Psi(v)&=(3b-b^3)/4, & b&=\min(v,1)\qquad(v\ge0).
\end{align*}

\begin{theorem}\label{t:clock}
Under \eqref{e:clock} the calibrations
\[
     D=\limsup_n L_n\nu(C_n),\qquad G_*=2\limsup_n L_n r_n
\]
are positive and finite almost surely. For $\lambda>0$ the joint
law of
\[
    \left(\frac{L_n\nu(C_n)}D,\ \frac{L_n r_n}{G_*},\
                       P_n(x,\lambda G_*/L_n)\right)
\]
converges weakly to the law of
\begin{equation}\label{e:calibrated}
 \left(A,\ \min(B_0,B_1),\
             \Psi(B_0/\lambda)+\Psi(B_1/\lambda)\right),
 \qquad \frac{\dd t\,\dd s}{(1+st)^2\log 2},\quad 0<t,s<1 .
\end{equation}
Here and below the convergence holds both for the empirical
law over eras on almost every normal and for the law at era $n$
in every fixed positive-volume subpopulation. Finitely many
values of $\lambda$ may be used together.
\end{theorem}

\begin{proof}
At a density point of $\cK$, as $r\to0$ the distribution of
$(U(y)-U(x))/(gr)$ tends in total variation to that of $Z$ with
density
\begin{equation}\label{e:parabolic}
                   p(z)=\tfrac34(1-z^2)_+ .
\end{equation}
Discarding the complement of $\cK$ costs $o(1)$ in relative mass.
In rescaled normal coordinates with first axis along the gradient,
the normalized difference converges in $C^1$ to projection onto
that axis. Change this first coordinate to the difference itself,
keeping the other two fixed. Off the unit sphere the joint
densities converge almost everywhere and are uniformly bounded
with bounded support. Integrate in the last two coordinates.
In particular for any sequence $r\to0$,
\begin{equation}\label{e:agreement}
  P_n(x,r)=\Psi\left(\frac{w_n a_{s_n}(t_n)}{gr}\right)+
           \Psi\left(\frac{w_n (1-a_{s_n}(t_n))}{gr}\right)+o(1).
\end{equation}

The square law in \eqref{e:calibrated} is invariant under
$(t,s)\mapsto (Tt,1/(d+s))$ with $d=\lfloor1/t\rfloor$.
This follows by the Jacobian on the strips where the inverse
uses $d=\lfloor1/s'\rfloor$ for the new second coordinate $s'$.
Its first marginal is $\gauss$. After $k$ updates with common
first coordinate the second coordinates differ by at most
$C2^{-k}$, by the inverse branch formula and Fibonacci growth.
For a continuous test on the closed square start the second
coordinate at zero $k$ steps before evaluation. The truncated
test depends only on the first coordinate at that earlier step.
It has the asserted limits by ergodicity and total variation
convergence in Section~\ref{s:statistics}. The error, also in
the stationary integral, tends uniformly to zero as $k\to\infty$.
Use a countable dense family of tests for the empirical law.
This gives both square limits and density of the orbit almost surely.

On the square,
\[
 A=\frac{1+s(1-s)t^2/(1+t)}{1+s}\in[1/2,1],\qquad
 B_0+B_1=A .
\]
Both extremes for $A$ occur on the closed square. The minimum
of the two $B_i$ ranges from zero to $1/2$, reaching the latter
at $(1/2,0)$. Thus \eqref{e:mass}, \eqref{e:dist} and
\eqref{e:clock} give the cluster sets in Theorem~\ref{t:information}
and the calibrations $D=f(U)H_*$ and $G_*=H_*/g$. Substitution in
\eqref{e:agreement} proves the theorem.
\end{proof}

\subsubsection{The complete future of a neighbour}
At radius $\lambda G_*/L_n$ even the joint conditional distribution
of $M-n$ and the infinite string beginning at era $n+1$ can be
computed from the square variables. We give a finite formula,
identifying the string with $t_n(y)$.

Choose $k\ge3$ with $2^{k-3}>64(1+\lambda)$. Starting from
$(v_0,b_0,W_0)=(t,s,1)$ set
\begin{equation}\label{e:ancestor}
 \begin{aligned}
    e_j&=\lfloor1/b_{j-1}\rfloor,& b_j&=T b_{j-1},\\
    v_j&=1/(e_j+v_{j-1}),&
    W_j&=W_{j-1}\frac{1+b_{j-1}}{b_{j-1}^2(1+b_j)}
                         \qquad (1\le j\le k).
 \end{aligned}
\end{equation}
These formulas apply to irrational coordinates and to $(t_n,s_n)$
for $n>k+3$. Write $m(v,v')$ for the number of common digits after
the leading zero. For $Z$ drawn from \eqref{e:parabolic} define
\begin{equation}\label{e:neighbor}
   V=a_{b_k}^{-1}\left(a_{b_k}(v_k)+
                \frac{\lambda Z}{A(t,s)W_k}\right),\qquad
   Q_\lambda(t,s)=\Law\big(m(v_k,V)-k,T^kV\big).
\end{equation}

\begin{proposition}\label{p:neighbor}
At almost every centre, locally uniformly in $\lambda>0$,
\[
  \left\|\Law(M-n,t_n(y)\mid x)-Q_\lambda(t_n,s_n)\right\|_{\tv}
              \longrightarrow0 .
\]
For each fixed $\lambda$ the conditional distributions themselves,
with the total variation metric, have limiting law obtained by
applying $Q_\lambda$ to the square in \eqref{e:calibrated}, in
both senses of Theorem~\ref{t:clock}.
\end{proposition}

\begin{proof}
With $i=n-k$, the outputs in \eqref{e:ancestor} are
$t_i,s_i,w_i/w_n$. Both ends of $I_i$ are at distance at least
$2^{k-3}w_n/16$ from $U(x)$. Indeed for $d=d_{i+1}, e=d_{i+2}$,
\[
 \min(t_i,1-t_i)\ge1/(4de),\qquad
 q_n/q_i\ge de F_{k-1},\qquad
 w_i/w_n\ge d^2e^2\,2^{k-3}/2 ,
\]
where $F_1=F_2=1$ are the first Fibonacci numbers. The first
inequality follows from $t_i=1/(d+t_{i+1})$, using
$t_{i+1}\ge1/(e+1)$ if $d=1$. Apply \eqref{e:ends}.
Thus all displacements of size at most $3\lambda w_n$ stay in
the parent. The same bounds follow for irrational pasts by
limits along the fixed branches. Formula \eqref{e:neighbor}
inverts the normalized displacement on this parent, up to
orientation, which is immaterial by symmetry. Increasing $k$
adds common digits which cancel in both entries.

By \eqref{e:clock} and the rescaled volume argument, the
displacement in units of $w_n$ has total variation distance
$o(1)$ from $\lambda Z/A(t_n,s_n)$. This uses $L^1$ continuity
of the density under relative dilations tending to one.
All estimates are uniform on compact intervals of $\lambda>0$.
Pushforward by the record map cannot increase the error. This
proves the first assertion.

For the second, the map $Q_\lambda$ is continuous in total
variation at irrational pairs, including along finite pasts.
Locally the $k$ inverse branches are fixed and the density of
$V$ varies continuously in $L^1$. With this density frozen,
$m(v_k,V)$ is eventually unchanged for almost every $V$ as
$v_k$ approaches its irrational limit. Only a finite prefix
must be checked off the diagonal and the rational endpoints.
The second entry $T^kV$ stays fixed in this comparison. The
laws have densities for counting measure times Lebesgue measure
and so belong to a separable $L^1$ space. Extend the prescription
arbitrarily by a fixed density on insufficient branches. Its
discontinuity set has square measure zero. The two square limits
now give the result.
\end{proof}

\subsection{The window for loss of agreement}\label{s:mixing}

We complete Theorem~\ref{t:information} and describe the joint
limit of the conditional probabilities. Put
\[
       D_n(x,r)=\|\Law(t_n(y)\mid x)-\gauss\|_{\tv}
\]
with total variation in $[0,1]$. Since the continued fraction
coding is invertible off a null set, this tests the whole string.

\subsubsection{A transfer estimate}
The central limit law for logarithms of convergent denominators
is classical, see \cite[p.~509]{Faivre}. We give the argument
needed for convergence jointly with the terminal fraction for
arbitrary absolutely continuous initial laws. Use the operator
of Section~\ref{s:gauss} and let $g_0(t)=-2\log t-\hg$.
The operators $P_z f=P(e^{zg_0}f)$
are analytic in the Lipschitz norm for $|\Re z|<1/2$. On compact
subsets the branches and their Lipschitz bounds for the $k$th
derivative in $z$ are majorized by
$C_k j^{-2+2\Re z}(1+\log j)^k$. At zero the eigenvalue one
is simple and the powers on the zero-integral space decay at
rate $\rho^l$. Consequently for $z$ small and $\rho<\rho'<1$,
\[
           P_z^l=\lambda(z)^l\Pi_z+O((\rho')^l)
\]
with analytic eigenvalue and rank-one projection. Indeed the
resolvent has a convergent perturbation series on a small circle
about one, on $|w|=\rho'$ and in the closed region outside
both discs up to a large enclosing circle. The projection from
the first circle stays rank one by norm continuity. The integral
with multiplier $w^l$ on the second gives the remainder.

Normalize the eigenfunction to have integral one. Its derivative
at zero is $b=\sum_{j\ge1}P^jg_0$, since $Pg_0$ is Lipschitz and
$\lambda'(0)=0$. A second differentiation gives
\begin{equation}\label{e:variance}
 \sigma^2=\lambda''(0)=\int(g_0^2+2g_0b)\,\dd\gauss
             =\int(g_0+b-b\circ T)^2\,\dd\gauss>0 .
\end{equation}
Here $P(g_0+b)=b$, and $g_0$ is unbounded while $b$ is bounded.
For an initial Lipschitz probability density $f$ integrate
$P_{iu/(\sigma\sqrt l)}^l f$ against a bounded terminal test.
The limit is $e^{-u^2/2}$ times its Gauss integral. Approximation
in $L^1$ gives the same for every density, since the weights
have modulus one. By \eqref{e:width} the pair
\begin{equation}\label{e:clt}
      Z_n=\frac{-\log w_n-n\hg}{\sigma\sqrt n},
                       \qquad t_n(x)
\end{equation}
thus converges to independent standard normal and Gauss variables.
We may replace $-\log w_n$ by $\log L_n$ by \eqref{e:clock}.

Later we will observe the fluctuation at a random era,
determined by a light cone. We give the path version here.
For $L>0$ interpolate linearly on $\mathbb R_+$ the values
\begin{equation}\label{e:Brownian}
 G_L(\hg j/L)=\frac{-\log w_{j+1}-\hg j}{\sigma\sqrt{L/\hg}},
                      \qquad j\ge0 .
\end{equation}

\begin{lemma}\label{l:Brownian}
Under Gauss probability $G_L$ converges in law locally
uniformly to standard Brownian motion. Also
\[
   \left\|\max_{j\le m}\left|\sum_{i=1}^j g_0(t_i)\right|\right\|_4
                                               \le C\sqrt m .
\]
\end{lemma}
\begin{proof}
For successive disjoint blocks apply the spectral formula
to the product of the respective twisted powers. The
projections tend to the same projection $\Pi_0$, giving
independent Gaussian increments with the indicated time
lengths as variances. Four derivatives at zero of
$\int P_z^l 1\,\dd\gauss$ give fourth moment $O(l^2)$
for a centred sum of length $l$, since $\lambda'(0)=0$
and the analytic remainder decays uniformly on a disc.
By \eqref{e:width} and interpolation the fourth moment of
$G_L(t)-G_L(s)$ is at most $C|t-s|^2$, using linearity
inside a single mesh interval. This gives tightness by the
continuity criterion. For the maximal bound round $m$ up
to a power of two and decompose prefixes into dyadic blocks,
at most one per size. At length $l$ the maximum absolute
block sum has fourth norm at most $C(ml)^{1/4}$. Summation
over the dyadic lengths proves the estimate.
\end{proof}

\subsection{The size of a ball sampling the next eras}\label{s:tests}

An observer can estimate the width $w_n$ from the clock
$L_n$ up to bounded factors by \eqref{e:clock}. We now ask
how much the ball has to grow relative to this width for
the next eras to follow the Gauss law. Loss of the common
prefix and sampling of the future have different thresholds.

\begin{theorem}[Series tests at era endings]\label{t:tests}
Fix any infinite set of era numbers $\mathcal N$ and
numbers $F_n\ge1$ tending to infinity along it. Take all
sums and limits below over $n\in\mathcal N$. Set
\begin{equation}\label{e:series-era}
   \mathfrak S_{-1}=\sum_n\frac1{F_n},\qquad
   \mathfrak S_k=\sum_n\frac{(1+\log F_n)^k}{\sqrt{F_n}}
                                      \quad(k\ge0).
\end{equation}
Let $\kappa$ be the first index of divergence, or $\infty$ if
all series converge. At almost every centre take radii
$r^-,r^+$ comparable respectively to $w_n/F_n$ and $w_n F_n$,
with constants allowed to depend on the centre. Equivalently
use $1/L_n$ in place of $w_n$.
\begin{enumerate}
\item For $\kappa\ge0$ all retained neighbours in the smaller
ball agree through $n$ eventually. For $\kappa=-1$,
$\liminf P_n(x,r^-)=1/2$ and $\limsup P_n(x,r^-)=1$.
\item In the larger ball $P_n(x,r^+)\to0$.
The conditional law of the entire future starting at
$d_{n+1}(y)$ converges in total variation to the Gauss
law if and only if
$\kappa=\infty$. In all cases $\liminf D_n(x,r^+)=0$.
\item Still in the larger ball, start the string $k$
eras earlier, at $d_{n-k+1}(y)$, for fixed $k\ge0$.
The conditional laws of these strings are tight in the
product of discrete digit spaces if and only if $k<\kappa$,
in which case they are relatively compact in total
variation. More precisely, put
\[
   E_k=\lim_{A\to\infty}\limsup_{n\to\infty}
            \Pr\{d_{n-k+1}(y)>A\mid x\}.
\]
Then
\begin{equation}\label{e:escape-era}
  \left(E_k,\ \limsup_{n\to\infty}P_{n-k-1}(x,r^+)\right)=
  \begin{cases}
    (0,0)             & k<\kappa,\\
    (1/2,1/2)         & k=\kappa,\\
    (1/2,1)           & k=\kappa+1,\\
    (1,1)             & k>\kappa+1 .
  \end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

Thus each power of the logarithm tests one more era. At
$F_n=n^2$ half the neighbours can be about to start
arbitrarily long eras. For $F_n=n^2(\log n)^A$ with $A>2$
the future laws are tight but still fail to converge.
For $F_n=n^{2+\delta}$ with any $\delta>0$ they converge
to the Gauss law.

\begin{proof}
Conditionally on any prefix, the next digit $d$ has
probability comparable to $d^{-2}$ under Lebesgue measure
by \eqref{e:branch}. Almost sure conclusions transfer to
the observer distribution by absolute continuity. In
particular events in disjoint successive digit blocks
occur infinitely often if their conditional probabilities
have deterministic lower bounds with divergent sum. Indeed
the chance of avoiding a run of such events is at most
the product of one minus the lower bounds.

For the smaller ball, the distances to the two endpoints
in units of $w_n$ are comparable to $t_n,1-t_n$. If
$\mathfrak S_{-1}$ converges, both distances in units of $r^-$ tend
to infinity by Borel--Cantelli and bounded density of
$t_n$ relative to the Gauss measure. In the divergent case
$d_{n+1}>J F_n$ infinitely often for each integer $J$.
One endpoint thus comes arbitrarily close in units of
$r^-$. The other is then arbitrarily far. With $d_{n+1}=2$
both stay far, also infinitely often. Apply \eqref{e:agreement},
which gives the lower bound $1/2-o(1)$ in all cases.
The same formula gives $P_n(x,r^+)\to0$ along sequences
with $r^+\to0$.

For radii bounded away from zero, even $P_{n-k-1}\to0$
and $D_{n-k}\to0$ for each fixed $k$. Indeed at a density
point the angle distributions from such balls form a
relatively compact set in $L^1$. The masses are bounded
below and the restricted measures vary continuously in
total variation up to the diameter, since distance spheres
have zero volume. Use the uniform decay of cylinder widths
and apply the convergence in Section~\ref{s:gauss} on
a finite net of densities. Thus for the remaining bounds
we need only treat $r^+\to0$.

\emph{Spreading over inverse branches.}
Write $h=g r$ and approximate the angle in a ball of radius
$r\to0$ by $U(x)+hZ$ in total variation as in
\eqref{e:parabolic}. We may first use a Lipschitz density
supported on $[-1,1]$ for $Z$, then approximate in $L^1$.
Call a cylinder wide if its width exceeds $3h$.
Suppose a wide cylinder of depth $l$ meets this interval
but misses its centre, with $l$ large. At its nearer endpoint
there is an opposite cylinder of depth $l-1$, $l$ or $l+1$.
At tail zero split the last digit or absorb a final one.
The denominator is unchanged, so the width is at least half
the original width. At tail one increase the last digit by
one. The width ratio is then $q_l/(q_l+2q_{l-1})\ge1/3$.
In both cases \eqref{e:branch} gives the opposite orientation
from the endpoint into the new cylinder. This cylinder
has width greater than $h$, so it contains the centre.

If $w_j(x)\le h$, no wide cylinder of depth $j+1$ can
therefore meet the interval. The widths $w$ of all meeting
cylinders of this depth sum to $O(h)$ by disjointness.
The first two derivatives of each inverse branch are $O(w)$.
Its contribution to the tail density relative to $\gauss$
has Lipschitz norm $O(w/h+w^2/h^2)$. Summation gives a
uniform Lipschitz bound at depth $j+1$ and hence, for $n>j$,
\begin{equation}\label{e:spread}
 \big\|\Law(t_n(U(x)+hZ))-\gauss\big\|_{\tv}
                            \le C\rho^{n-j-1}
\end{equation}
by Section~\ref{s:gauss}. Here $t_n$ denotes the tail map
on angles.

\emph{Widths and distances to endpoints.}
For fixed $b\ge1$ set $m=n-b$ and $D=\prod_{i=m+1}^n d_i$.
Then $D\le q_n/q_m\le2^b D$ and
\begin{equation}\label{e:product-tail}
 \Pr(D>v)\le C_b(1+\log v)^{b-1}/v \qquad (v\ge1).
\end{equation}
Group the digits in $[2^{l_i},2^{l_i+1})$. Each choice
with $\sum l_i=s$ has probability comparable to $2^{-s}$
with constants depending only on $b$, and there are
$O_b((1+s)^{b-1})$ choices. Sum from $s>\log_2 v-b$.
Replacing the first digit in $D$ by its square root
reduces the exponent $b-1$ by one if $b>1$, by conditioning
on this digit and summing $\sum_a a^{-3/2}$. For $b=1$
the new bound is $C/v^2$.

Write $h=g r^+$. We have $w_m/h\lesssim_x D^2/F_n$
and the distance from the centre to the endpoint at
tail zero is at most $2w_m/d_{m+1}$. Borel--Cantelli
therefore gives
\begin{align*}
   b-1<\kappa &\quad\Longrightarrow\quad w_m=o(h),\\
   b-2<\kappa &\quad\Longrightarrow\quad
                        |U-p_m/q_m|=o(h).
\end{align*}
By \eqref{e:agreement} these yield respectively zero
and at most $1/2$ for the upper limit of $P_m$.

For $k<\kappa$ use $b=k+1$ and $j=m$ in the spreading
estimate. The comparison laws at $j+1=n-k$ belong
to a compact set in total variation by the uniform
Lipschitz bound. The $o(1)$ error preserves relative
compactness, also for general projected densities by
$L^1$ approximation and total boundedness. Push forward
to the digit space and use a finite net at each accuracy
to obtain tightness. For $\kappa=\infty$, let $b\to\infty$
in \eqref{e:spread}. Even without summability there are
arbitrarily late blocks of $b$ ones ending in $\mathcal N$
for every $b$, by taking disjoint blocks. This proves
the assertion about the lower limit.

For $0\le k\le \kappa+1$ the endpoint at tail zero of the
central cylinder of depth $l=n-k$ is within $o(h)$
of the centre, directly for $k=0$. Cylinders of depth
$l$ which are not wide contribute only $O(1/A)$ to
the probability in $E_k$, by the branch density bound.
In a wide cylinder tails below $1/A$ lie within a
fraction $2/A$ of its end at zero. If this part meets
the ball, then for $A>4$ the cylinder either contains
the centre or faces it with that end. Since all branches
of this depth point the same way from zero, the part of
the ball so covered is on one side of the centre up to
$o(h)$. This proves $E_k\le1/2$ by symmetry.

\emph{The obstruction near a rational angle.}
Suppose first that $0\le \kappa<\infty$. Put $b=\kappa+1$.
For each fixed integer $J\ge1$ require $d_m=2$ and
put the next $b$ digits in the classes above with
\[
 l_i\ge (\log_2 F_n)/(4b),\qquad
 \sum l_i=\left\lceil\log_2(J\sqrt{F_n})\right\rceil .
\]
There are at least $c_b(\log F_n)^{b-1}$ choices for
large $n$. The conditional lower bounds have divergent
sum on the intersection of $\mathcal N$ with some residue
class modulo $b+1$, so the blocks can be taken disjoint. Take a
subsequence with $J\to\infty$ slowly enough that
$J^2 F_n^{-1/(4b)}\to0$. Then
\[
        a=h q_m^2\asymp_x J^{-2}\to0,\qquad
        t_m\le F_n^{-1/(4b)}=o(a) .
\]

In particular $r^+\to0$ on this subsequence.
The rational $p_m/q_m$ has expansions ending in $2$ and
in $1,1$, of lengths $m$ and $m+1$. The respective
branches start there with opposite derivatives of absolute
value $q_m^{-2}$. By \eqref{e:branch} the centre has distance
$o(h)$ to this endpoint. On the two sides of the endpoint
the comparison distribution has asymptotic masses $1/2$,
and the respective tails at depths $m,m+1$, divided by $a$,
have laws tending in total variation to that of $|Z|$.
Indeed in units of $h$ the two branches at tail $av$ are
$\pm v/(1+sav)$ about the rational, with the respective
$s$ in $[0,1]$. These maps converge in $C^1$ on compact sets.

One application of $T$ to $a|Z|$ gives Lebesgue measure
$\ell_0$ on $(0,1)$ up to $o(1)$ in total variation.
To see this, on the full branches meeting $(0,a)$ the
widths are $O(a^2)$ and the derivative distortion is
$1+O(a)$. For a Lipschitz density on the rescaled interval,
replacement by its branch averages costs $O(a)$ in $L^1$.
Allow the last partial branch at cost $O(a)$ and use
approximation for an arbitrary density. Thus at depth
$m+1=n-\kappa$ the tail laws along this subsequence converge
weakly on $[0,1]$ to $\tfrac12(\ell_0+\delta_0)$.
At depth $m$ the two sides concentrate at zero and one.
This gives $E_\kappa=E_{\kappa+1}=1/2$. On the first side the
common prefix has length $m$ with probability tending to
one, since $P_{m+1}\to0$. On the second it has length
$m-1$. In particular
\[
     \Law(n-M\mid x)\ \longrightarrow\
                 \tfrac12(\delta_{\kappa+1}+\delta_{\kappa+2})
\]
along the very same subsequence. This attains all the
upper limits of the agreement probabilities together.
For $k>\kappa+1$, replace $d_m=2$ by a prescribed block
from $n-k+1$ to $m$ with all digits greater than $A+2$. The lower
bounds still have divergent sum on a suitable residue
class. On the opposite branch only the last of these
digits decreases by one. This proves $E_k=1$.

For $\kappa=-1$ the construction with $b=1$ still gives
$E_0=1/2$. In addition $d_n/F_n$ is arbitrarily large,
even following any fixed block. In this case
$h q_{n-1}^2\lesssim_x F_n/d_n^2=o(1/d_n)$ along the
subsequence. Thus all retained neighbours share the prefix of
length $n-1$ and $d_n(y)$ tends uniformly to infinity.
Choosing the preceding block as above finishes
\eqref{e:escape-era}. Positive $E_k$ excludes tightness.

Finally, if $\kappa<\infty$, repeat the rational construction
with any $b\ge\max(2,\kappa+1)$. At least one application of
$T$ now occurs on each side by depth $n$. At this depth
we obtain a limit in total variation equal to
\[
            \tfrac12\big((T^{b-1})_*\ell_0+
                                  (T^{b-2})_*\ell_0\big).
\]
Its density relative to $\gauss$ is
$P^{b-2}(f+Pf)/2$ with $f(t)=(1+t)\log2$. The strict
Lipschitz contraction makes $f+Pf$ strictly increasing.
Every iterate is strictly monotone by the coupling in
Section~\ref{s:gauss}. Thus this law differs from $\gauss$,
proving necessity.
\end{proof}

\subsubsection{The transition window}
For any $\delta>0$, at almost every centre and along any
subsequence of radii $r\to0$,
\begin{align}
 r/w_n\le n^{-1-\delta}&\quad\Longrightarrow\quad
       P_n=1\ \text{eventually},\qquad D_n\to1,\label{e:small}\\
 r/w_n\ge n^{2+\delta}&\quad\Longrightarrow\quad
       P_n\to0,\qquad D_n\to0 .\label{e:large}
\end{align}
Indeed on the first side even the maximal difference of the
tails tends to zero by the derivative in \eqref{e:branch}.
On the second the proof of \eqref{e:spread} applies at every
larger radius tending to zero.

The almost sure width exponent gives the two assertions away
from the window. For $r=\exp(-n\hg-z\sigma\sqrt n)$ we have
$\log(r/w_n)=\sigma\sqrt n(Z_n-z)$. By \eqref{e:clt} the region
between the tests in \eqref{e:small} and \eqref{e:large} has
probability tending to zero. The two alternatives have limiting
probabilities $\Phi(z)$ and $1-\Phi(z)$, independently of the
limiting central tail. On the first the neighbour tails are
uniformly close to that of the centre, and on the second they
converge conditionally in total variation. Applying bounded
convergence with the respective indicators gives
\[
 (P_n,D_n,t_n(x),t_n(y))\ \Longrightarrow\
 \begin{cases}
  (1,1,T_0,T_0)&\text{with probability }\Phi(z),\\
  (0,0,T_0,T_1)&\text{with probability }1-\Phi(z),
 \end{cases}
\]
where $T_0,T_1$ are independent Gauss variables independent of
the alternative. The same argument works for any fixed number
of conditionally independent neighbours.

\subsection{How much must an observer record?}\label{s:finite-record}

Suppose that at each ending we keep just one bit, whether
the era contained a single passage. This reduces the amount
of information per era from about $2.37$ nats to between
$0.6738$ and $0.6752$ nats. The spatial resolution needed
to see a difference
remains the same.

\begin{theorem}[Finite observations]\label{t:finite-record}
Let $f$ be any nonconstant map from the positive integers
onto a finite alphabet. Use tildes for the quantities
$J_n,r_n,P_n$ computed with $f(d_j)$ in place of $d_j$.
There is a constant $0<h_f<\hg$ such that almost surely
\[
     \frac{\widetilde J_n}n\longrightarrow h_f,\qquad
     \frac{-\log\widetilde r_n}n\longrightarrow\hg .
\]
The first limit also holds in $L^1$. For the single bit above,
put $p=\log_2(4/3)$, $q=\log_2(10/9)$ and
$H(v)=-v\log v-(1-v)\log(1-v)$. Then
\[
 \int_0^1 H\left(\frac1{2+s}\right)\gauss(\dd s)
       \ \le\ h_f\ \le\ pH(q/p)+(1-p)H((p-q)/(1-p)).
\]
Parts (1) and (2) of Theorem~\ref{t:information} hold for
agreement of the new records, with the same full tails $t_n$.
In the smaller ball of Theorem~\ref{t:tests} the conclusions
for agreement are unchanged. In the larger ball
\begin{equation}\label{e:finite-test}
  \liminf_n\widetilde P_n=0,\qquad
  \widetilde P_n\to0\quad\Longleftrightarrow\quad\kappa=\infty .
\end{equation}
\end{theorem}

\begin{proof}
Start $t_1$ with the Gauss law, omitting the fixed first
digit. By \eqref{e:branch} after any word the density of
the tail relative to $\gauss$ is bounded above and below by
positive absolute constants. This remains true given only the
symbols, by averaging. Thus each next symbol has conditional
probability between two constants $0<c_f\le\theta_f<1$.
The negative logarithm of the probability of a concatenation
differs from the sum for its two parts by at most a constant $C$.
For fixed $b$ divide into successive blocks of length $b$.
By ergodicity of $T^b$ the upper and lower limits of the
information per era are both within $C/b$ of the entropy
per era of such a block. The incomplete block costs $O_f(b)$.
This proves convergence almost surely and in mean to a
positive constant $h_f$.

To see the strict loss, fix two digits $i,j$ with the same
symbol. Substituting $j$ for an occurrence of $i$ changes
the full word probability by a factor bounded below by
$c_{ij}>0$, by splitting on both sides of that digit.
Summing over the independent choices at all $N$ occurrences
gives a factor at least $(1+c_{ij})^N$. The frequency of $i$
is positive almost surely. For the binary bounds use the
entropy chain rule, conditioning each symbol on all preceding
digits or just on the last bit. In the invariant square
\eqref{e:calibrated} the entire past is encoded by $s$,
and the conditional probability of $d=1$ is $1/(2+s)$
by integration over $1/2<t<1$. The probabilities of one
and two successive unit digits are $p,q$, since the latter
interval is $(1/2,2/3)$. For the numerical bounds, changing
variables to $v=1/(2+s)$ in the lower integral gives
$\sum_{j\ge1}((2/3)^j-(1/3)^j)/(j^2\log2)$ by expanding
the logarithms.

The actual probabilities of symbol words are bounded by a
constant times their Gauss probabilities. The chance under the
actual law of a ratio below $e^{-v}$ is at most $e^{-v}$,
by summation. This transfers both information limits to the
retained volume.

At a density point,
$r_n\le\widetilde r_n\le 2w_{n-1}/g$ eventually. Indeed
two children of the parent interval $I_{n-1}$ with different
symbols each fill a fixed positive fraction of it. Both are
sampled in this ball by \eqref{e:parabolic}. This proves the
distance limit. On the smaller side of Theorem~\ref{t:tests}
it suffices to attain the lower limit $1/2$ when
$\kappa=-1$. Choose $i\ge2$ with $f(i)\ne f(i-1)$.
Require $d_n=i$ before $d_{n+1}>J F_n$ on disjoint blocks
with divergent sum. Half the ball in the limit $J\to\infty$
lies across the endpoint where the two expansions end
in $i$ and $i-1,1$.

On the larger side, whenever $w_{n-b}\le g r^+$ with $b$
fixed and $r^+\to0$, the tail at $n-b+1$ has a comparison
density bounded independently of $b$ by the proof of
\eqref{e:spread}. Hence
$\widetilde P_n\le C\theta_f^{b-1}+o(1)$ by testing just
the last $b-1$ symbols. For general projected densities one
can first approximate in $L^1$. Radii bounded below give zero
in the limit by the same compactness argument as before.
Use blocks of ones for the lower limit and
\eqref{e:product-tail} for convergence when $\kappa=\infty$.
This argument also applies throughout \eqref{e:large}.
Since \eqref{e:small} implies agreement of every symbol,
the Gaussian window is unchanged.

For the converse in \eqref{e:finite-test} take a fixed
$b\ge1$ with $\mathfrak S_{b-1}=\infty$. Use the dyadic
blocks in the rational construction with $J=1$, $m=n-b$.
Infinitely often $g r^+\asymp_x w_m$ and all the last $b$
digits tend to infinity. Consequently each of their symbols
has unbounded preimage. In $I_m$ choose a word of $b$ digits
with the same symbols, the first digit sufficiently large
that the whole subinterval lies within $g r^+/2$ of the
centre. This is possible since $t_m\to0$. Only a finite list
of words is needed at this centre. Each has width bounded
below by a positive multiple of $w_m$. The projected ball
therefore gives agreement probability bounded away from zero.
\end{proof}

\subsubsection{Separating surfaces}
Let $O_n$ be any open sets containing $\cK$ on which the
first $n$ symbols are locally constant. For instance take
the sets of starting points with regular transverse observations
up to the $n$th ending. For any open $V$ meeting $\cK$ in
positive volume and any fixed $m$, even a single bit as above
forces
\begin{equation}\label{e:area}
 \liminf_{n\to\infty}\frac1n
     \log\mathcal H^2(\partial O_n\cap V\cap O_m)\ \ge\ \hg .
\end{equation}
Indeed choose a closed coordinate box in $V\cap O_m$ with
last coordinate $U$. On almost every vertical segment,
almost every retained interior point is a one-dimensional
density point. Hence eventually both children used above
meet the retained set on this segment. A boundary point
must intervene within vertical distance $w_{n-1}$. For
$0<c<\hg$ the box can be chosen with a subset of positive
volume on which this distance is at most $e^{-cn}$ uniformly
for all large $n$. The integral over the base of the number
of boundary points per segment is thus at least $C e^{cn}$.

This integral is bounded by a constant times the Hausdorff
area in the box. Indeed first count a largest $\delta$-separated
subset of each compact fibre. The count is measurable by
compactness and bounded by the multiplicity of projections
of any ball cover of diameters less than $\delta$. Integrate,
take the infimum and let $\delta\downarrow0$. This proves
\eqref{e:area} on letting $c\uparrow\hg$.

For arbitrary measurable records the same argument gives
a lower bound $h/3$ if the information per era has lower
limit at least $h>0$ on a positive-volume subset of $V$.
For $0<c<h$ choose a compact subset of positive volume in
the box where all prefix classes have volume at most
$C e^{-cn}$ for all large $n$. For each such class $A$ in
this subset the areas of its three coordinate projections
sum to at least $3|A|^{2/3}$ in Euclidean coordinates.
Indeed the integral of the product of the three projection
indicators is at least $|A|$ and at most the product of their
$L^2$ norms by Cauchy--Schwarz first in one variable, then
in the other two. Sum over classes. The lower bound grows
at least as $e^{cn/3}$, while each coordinate segment meets
at most one more class than boundary points.

\section{The vacuum equations and a single reflection}\label{sec:reflection}

The first task is to make the variable $U$ of
Theorem~\ref{t:existence} part of the gravitational data.
We keep the curvature term responsible for a passage and
the two changes of frame in the same Hamiltonian variables.
This gives an exact formula through any one transition,
including its effect on the momentum constraint.

\subsection{The vacuum equations in a triangular coframe}
\label{s:equations}

We give the equations in density variables, following the
Hamiltonian description of cosmological billiards \cite{DHN}
and the spatial equations of \cite{Prescribed}. Time $t$ increases
towards the past. Use spatial coordinates $\xx=(y,z,x)$, zero shift
and a positive time-independent density $\alpha$ in these coordinates.
Write
\begin{align}
 \g&=-N^2\dd t^2+\gamma,\qquad
 \gamma=\sum_i e^{2\ell_i}(\sigma^i)^2,\qquad
     (\sigma^i)_{i=1}^3=C\,\dd\xx,\qquad
 C=\begin{pmatrix}1&q&f\\0&1&w\\0&0&1\end{pmatrix},\label{e:metric}\\
 V_\gamma&=\sqrt{\det\gamma}=e^{\ell_1+\ell_2+\ell_3},
 \qquad N=V_\gamma/\alpha,\qquad
 K=\frac1{2N}\gamma^{-1}\partial_t\gamma .\nonumber
\end{align}
The dual fields $B_i$ and the coefficient $\cB$ of spatial
curvature are given by
\begin{equation}\label{e:contact}
 \begin{gathered}
 B_1=\partial_y,\quad B_2=\partial_z-q\partial_y,\quad
 B_3=D-wB_2,\quad D=\partial_x-f\partial_y,\\
 \cB=Dq-B_2 f,\quad [B_2,B_3]=\cB\partial_y-(B_2 w)B_2,\quad
 \sigma^1\wedge\dd\sigma^1=-\cB\,\dd y\wedge\dd z\wedge\dd x .
 \end{gathered}
\end{equation}
On logarithmic scales put
\begin{equation}\label{e:roots}
 X=\ell_3-\ell_2,\quad Y=\ell_2-\ell_1,\quad Z=2\ell_1,\qquad
 G=I-\mathbf 1\mathbf 1^t,\qquad
 \langle a,b\rangle=a^tGb,\qquad \mathbf 1=(1,1,1)^t .
\end{equation}
Each root $r=X,Y,Z$ has square two in $G^{-1}=I-\mathbf 1\mathbf 1^t/2$.
We write $r^\sharp=G^{-1}r^t$ and $s_r=I-r^\sharp r$.

\subsubsection{Cauchy data and their generators}
Use the canonical density
\begin{equation}\label{e:theta}
 \Theta=2\langle\vd,\delta\ell\rangle+
        p_q\delta q+p_f\delta f+p_w\delta w,\qquad
 \vd=\alpha v,\qquad k_X=p_w,\quad k_Y=p_q+w p_f,\quad k_Z=\cB .
\end{equation}
Here $\delta$ denotes field variation. The position and momentum
variables together will be denoted by $\state=(\ell,C,\vd,p)$.
The mixed curvature density $\cV=V_\gamma K$ is specified by
\begin{equation}\label{e:mixed}
 C\cV C^{-1}=
 \begin{pmatrix}
 (\vd)_1&e^{2Y}k_Y/2&e^{2(X+Y)}p_f/2\\
 k_Y/2&(\vd)_2&e^{2X}k_X/2\\
 p_f/2&k_X/2&(\vd)_3
 \end{pmatrix}.
\end{equation}
In fact
$\tr((\cV-I\tr\cV)\gamma^{-1}\delta\gamma)=\Theta$
by varying the diagonal metric and the upper entries in
$\delta C\,C^{-1}$, which are
$\delta q,\delta f-w\delta q,\delta w$.
Thus $\Theta$ is the usual canonical density in metric variables.
The constraints are $\cH=0$, $\cM=0$, where
\begin{align}
 \cH&=\tr(\cV^2)-(\tr\cV)^2-V_\gamma^2\Scal_\gamma,\label{e:scalar}\\
 \cM_i&=\partial_j(\cV^j{}_i-\delta_i^j\tr\cV)-\tfrac12\Theta_i ,
          \qquad\Theta_i=\Theta(\partial_i\state).\label{e:momentum}
\end{align}
These expressions follow from Gauss and Codazzi, using the
polarization just computed for the connection term in the divergence.

With $N$ as in \eqref{e:metric} the spatial Ricci equations
$\Ric^{(4)}_{ij}=0$ are Hamilton's equations for $\int\cH/\alpha$
in coordinate volume. Indeed the Einstein--Hilbert Lagrangian
up to boundary terms is the sum of the kinetic and curvature
terms in \eqref{e:scalar}, both with positive signs, divided by
$\alpha$. The kinetic term is quadratic in the velocities.
Its momenta give \eqref{e:theta} and \eqref{e:mixed}, so the
Legendre transform reverses the sign of the curvature term.
Varying the metric at fixed $\alpha$ gives
$\delta N=N\tr(\gamma^{-1}\delta\gamma)/2$. Thus the equations
for the Einstein tensor are
$\mathfrak G_{ij}=\gamma_{ij}\mathfrak G_{tt}/N^2$,
equivalent by trace to the stated spatial equations.
For exact vacuum data an infinitesimal deformation of the
embedding by normal speed $n$ and tangent field $W$ has generator
\begin{equation}\label{e:generator}
      \int\big(\varphi\cH-2\cM(W)\big)\,\dd\xx,\qquad
                    \varphi=n/V_\gamma .
\end{equation}
The tests are held fixed in taking the Hamiltonian variation.
The derivative of a density multiplier would contribute a multiple
of a constraint. For the tangent field, integration by parts in
\eqref{e:momentum} gives the pairing of the metric momentum
with $\lie_W\gamma$, hence the cotangent action.

\subsubsection{Size of spatial terms}
The pointwise Hamiltonian density has the form
\begin{equation}\label{e:fullH}
 \cH=\langle\vd,\vd\rangle+
    \tfrac12\sum_{r=X,Y,Z} e^{2r}k_r^2+
    \tfrac12 e^{2(X+Y)}p_f^2+
    e^{2(Y+Z)}\mathcal R .
\end{equation}
The last coefficient is polynomial in $e^X,e^Y,C$ and in first
and second spatial derivatives of $(\ell,C)$, affine in the
second derivatives. The Hamiltonian variation of the last term
with scalar test $\varphi$ still contains $e^{2(Y+Z)}$, with
at most two spatial derivatives of the positions and the test.
For verification, put $e_a=e^{-\ell_a}B_a$,
$\omega^a=e^{\ell_a}\sigma^a$, $\varrho=e^{Y+Z}=e^{\ell_1+\ell_2}$,
$\mathcal D_a=V_\gamma e_a$, and
$c_{ab}^d=V_\gamma\omega^d([e_a,e_b])$. Then
\begin{equation}\label{e:directions}
   (\mathcal D_1,\mathcal D_2,\mathcal D_3)
      =\varrho(e^{X+Y}\partial_y,e^X B_2,B_3).
\end{equation}
The brackets with output index along the rows are
\begin{align*}
 c_{12}&=\varrho e^X(B_2\ell_1-q_y,-e^Y\partial_y\ell_2,0),\\
 c_{13}&=\varrho(B_3\ell_1-f_y+wq_y,-e^Y w_y,-e^{X+Y}\partial_y\ell_3),\\
 c_{23}&=(e^Z\cB,\varrho(B_3\ell_2-B_2 w),-\varrho e^X B_2\ell_3).
\end{align*}
For $t_a=\sum_b c_{ab}^b$, contraction of the connection
$2V_\gamma\langle\nabla_{e_a}e_b,e_d\rangle_\gamma
=c_{ab}^d-c_{bd}^a+c_{da}^b$ gives
\begin{align}
 V_\gamma^2\Scal_\gamma
   &=-\tfrac14\sum_{a,b,d}(c_{ab}^d)^2
     -\tfrac12\sum_{a,b,d}c_{ab}^d c_{ad}^b-\sum_a t_a^2
    +2\sum_a(\mathcal D_a t_a-t_a\mathcal D_a\log V_\gamma).
 \label{e:brackets}
\end{align}
Only the square of $c_{23}^1$ contributes without the common
factor $\varrho^2$. Its partners in the second sum are
$c_{21}^3=0$ and $c_{31}^2=\varrho e^Y w_y$.
Since $\Div\mathcal D_a=-t_a$ in coordinate volume, the derivative
of $t_a$ can be integrated by parts before variation, proving the
assertion on the generator.

In particular the position equations read
\begin{equation}\label{e:position}
  \alpha\partial_t(\ell,q,f,w)=
  (\vd,e^{2Y}k_Y,w e^{2Y}k_Y+e^{2(X+Y)}p_f,e^{2X}k_X).
\end{equation}
For the curvature term $e^{2Z}\cB^2/2$ with multiplier $\varphi$
the changes per unit time of $(\vd,p_q,p_f,p_w)$ are
\begin{equation}\label{e:impulse}
 \left(-\tfrac12 Z^\sharp\cB\,J_0,\ (D-2f_y)J_0,\
       -(B_2-2q_y)J_0,\ 0\right),\qquad J_0=\varphi e^{2Z}\cB ,
\end{equation}
by taking adjoints in
$\delta\cB=(D+f_y)\delta q-(B_2+q_y)\delta f$.

\subsection{Exact coordinates for a single transition}\label{s:pulses}

Define $\cV_0$ by dropping the three strictly upper entries
inside \eqref{e:mixed}. For $r=X,Y$ retain also the corresponding
upper entry $23,12$ respectively to define $\cV_r$.
Put $\cV_Z=\cV_0$. Use these matrices with the same $\Theta$
in \eqref{e:momentum} to define $\cM_0,\cM_r$, and let
\[
     \cH_0=\langle\vd,\vd\rangle,\qquad
     \cH_r=\cH_0+\tfrac12 e^{2r(\ell)} k_r^2 .
\]
We call the data for subscript zero free. For multiplier
$1/\alpha$ the free motion has constant $C,\vd,p$ and
$\ell=l+t v$. Under the free scalar constraint any displacement
of $l$ along $v$ leaves the free momentum constraint unchanged,
since $\langle v,\dd v\rangle=0$.

\subsubsection{The instantaneous transformation}
Let $b=r(\vd)>0$, $k=k_r\ne0$. The incoming position below
is evaluated at the time of interest. Set
\begin{equation}\label{e:pulse}
 \begin{gathered}
 \rho=\frac{k^2e^{2r(\ell)}}{4b^2},\qquad
 F=\frac{\rho}{1+\rho},\qquad J=\frac{2b}{k}F ,\\
 \ell'=\ell-\tfrac12r^\sharp\log(1+\rho),\qquad
 \vd'=\vd-\tfrac12r^\sharp kJ .
 \end{gathered}
\end{equation}
The remaining changes, with incoming coefficients on the right, are
\begin{equation}\label{e:changes}
 \begin{array}{c|l}
 X& \Delta w=J\\
 Y& (\Delta q,\Delta f,\Delta p_w)=(1,w,-p_f)J\\
 Z& (\Delta p_q,\Delta p_f)=((D-2f_y)J,-(B_2-2q_y)J).
 \end{array}
\end{equation}
Call the transformation $\Psi_r$. It leaves $k$ unchanged.
With $b'=r(\vd')$, the inverse is given by
\begin{equation}\label{e:inverse}
 \begin{aligned}
 b&=\big((b')^2+k^2e^{2r(\ell')}\big)^{1/2},\qquad J=(b-b')/k,\\
 r(\ell)&=
 \begin{cases}
 r(\ell')+\log(2b/(b+b')),& b'\ge0,\\
 -r(\ell')+\log(2b(b-b')/k^2),& b'<0 .
 \end{cases}
 \end{aligned}
\end{equation}
The two expressions agree where both are defined. Restore
$\ell$ along $r^\sharp$ and subtract the other increments.
At $Z$ both $q,f$ are unchanged. The direct and inverse maps are
differential substitutions of spatial order at most two.

\begin{proposition}\label{p:canonical}
Without imposing any constraint,
\[
  \cH_r\circ\Psi_r=\cH_0,\qquad
  \cM_r\circ\Psi_r=\cM_0 ,
\]
and
\begin{equation}\label{e:canonical}
 \Psi_r^*\Theta-\Theta=
 \begin{cases}
   0,&r=X,Y,\\
   -\delta(kJ)+\Div[J(D\,\delta q-B_2\,\delta f)],&r=Z .
 \end{cases}
\end{equation}
In the flux the vector fields are multiplied by the variations.
For the same tests $\varphi,W$ the Hamiltonian vector field
of \eqref{e:generator} with subscript $r$ is the image under
$\Psi_r$ of the one with subscript zero.
\end{proposition}

\begin{proof}
One has $b'=b(1-2F)$ and $k^2e^{2r(\ell')}=4b^2F(1-F)$,
which prove the scalar identity. Moreover
\begin{equation}\label{e:scalechange}
 2\langle\vd',\delta\ell'\rangle-2\langle\vd,\delta\ell\rangle
   =-kJ\,\delta r(\ell)-b'\delta\log(1+\rho)=-k\,\delta J .
\end{equation}
At a swap the change of the coframe part of $\Theta$ is $k\,\delta J$.
Conjugating the lower matrix $C\cV_0C^{-1}$ by
$I+Je_{i,i+1}$, where $e_{ij}$ is a matrix unit, gives the
updated matrix including its single upper entry. Thus
$\cV_r\circ\Psi_r=\cV_0$ and the momentum identity follows.
At $Z$ the coframe change is $-J\,\delta k$ plus the divergence
in \eqref{e:canonical}, by the variation of $\cB$.

To check momentum at $Z$ write $s=J/2$ and $\sigma=\sigma^1$.
The increment of the trace-subtracted mixed density is
$A\otimes\sigma$ with
\[
    A=-2sk\partial_y+(Ds-2f_y s)B_2-(B_2 s-2q_y s)D .
\]
Its divergence less half the coframe change in $\Theta_i$ equals
\[
             (\Div A)\sigma+\iota_A\dd\sigma=-k\,\dd s .
\]
On $B_2,D$ use $\dd\sigma(B_2,D)=-k$.
For that on $\partial_y$ use
$\Div A=-k s_y+q_y Ds-f_y B_2 s$, from $[B_2,D]=k\partial_y$
and $Dq_y-B_2 f_y=k_y$. The scale contribution in
\eqref{e:scalechange} cancels this one-form.

Integration and exterior differentiation of \eqref{e:canonical}
preserve the symplectic form for compact variations. The direct
and inverse linearizations preserve compact supports. Testing
the Hamiltonian pairing with these variations proves the
vector field identity, which is local.
\end{proof}

In particular \eqref{e:pulse} on the incoming affine solution
is the exact single-root solution. Its phase is
\begin{equation}\label{e:phase}
       z=r(l+tv)+\log|k/(2b)|,\qquad
       r(\vd')=-b\tanh z,\quad |k|e^{r(\ell')}=b\sech z .
\end{equation}
The two swaps are changes of axes in this description.
The $Z$ pulse is the curvature transition.

\subsubsection{Scattering and changes of spatial coordinates}
The outgoing affine asymptote is obtained by the reflection
\begin{equation}\label{e:scatter}
  (\vd)_+=s_r\vd,\qquad l_+=s_rl+r^\sharp\log|2b/k|,
         \qquad J_+=2b/k
\end{equation}
with \eqref{e:changes} evaluated at $J_+$. Its inverse uses
$b=-r((\vd)_+)$ and the same $k$. These substitutions preserve
both free constraints and conjugate their generators on arbitrary
data. Indeed \eqref{e:scalechange} becomes
$-2b\,\delta\log|2b/k|=-k\,\delta J_+$, and the proof above
applies with the upper entry now zero. In particular no restriction
on the incidence gradient is necessary. The rule for $l$ descends
to its class $[l]$ modulo $\vd$.

We will use covariance of these completed reflections, including
for changes of coordinates which are far from orthogonal.
Let $J_0$ be the Jacobian from new displacements to old, put
$m_0=|\det J_0|$, and factor
\begin{equation}\label{e:label}
 CJ_0=L_0\widetilde C,\quad
 \widetilde{\cV}_0=m_0J_0^{-1}\cV_0J_0,\quad
 \widetilde\alpha=m_0\alpha,\quad
 \widetilde l_i=l_i+\log|(L_0)_{ii}|.
\end{equation}
Here $L_0$ is lower triangular and $\widetilde C$ upper
unitriangular. Evaluation at corresponding points is understood.
The transformed momenta are read from the lower matrix.
In particular $\widetilde v=v$.

\begin{lemma}\label{l:covariance}
The free momentum is a covector density. The generator
$-2\int\cM_0(W)$ acts by the infinitesimal form of \eqref{e:label}.
The reflection rule \eqref{e:scatter} commutes with
\eqref{e:label} wherever the factorizations and reflections
are defined.
\end{lemma}
\begin{proof}
With $A=C\cV_0C^{-1}$ write
\[
    \tfrac12\Theta=\langle\vd,\delta l\rangle+
          \tr((A-I\tr A)\delta C\,C^{-1}) .
\]
In $\delta C\,C^{-1}=\delta L_0L_0^{-1}+
L_0\delta\widetilde C\,\widetilde C^{-1}L_0^{-1}$
the first term contributes just the diagonal shifts in
$\delta\widetilde l$. This proves covariance of $\Theta$.
Pairing with infinitesimal relabelling by $W$ adds to the
transport term in $\Theta/2$ the contraction
$\tr((\cV_0-I\tr\cV_0)\partial W)$. Integration by parts gives
$-\int\cM_0(W)$. Invariance of the canonical form proves the
generator assertion and covariance of momentum.

At a swap write $d=2b/k$, $L_{ij}=(L_0)_{ij}$. The transformed
lower entry gives
\[
          \widetilde d=\frac{d L_{i+1,i+1}}{L_{ii}+dL_{i+1,i}} .
\]
In the new lower factor
\[
             (I+d e_{i,i+1})L_0(I-\widetilde d e_{i,i+1})
\]
the two new diagonal entries are $L_{i+1,i+1}d/\widetilde d$
and $L_{ii}\widetilde d/d$.
This is precisely the transformation of the intercept in
\eqref{e:scatter}. The mixed density is unchanged.

At curvature, \eqref{e:contact} gives
$\widetilde k=(\det J_0)k/L_{11}^2$, so the logarithm in
\eqref{e:scatter} gains $2\log|L_{11}|$ as required. The coframe
is unchanged. To check the mixed density observe that its
increment has the form $bI+A\otimes\sigma$ with
$\sigma(A)=-2b$. These conditions are covariant. For given
positions and diagonal changes, preservation of momentum
determines $A$ uniquely. Indeed the difference $A_0$ of two
choices is tangent to $\ker\sigma$, and the difference of the
momentum equations on this plane gives
$\iota_{A_0}\dd\sigma|_{\ker\sigma}=0$ by the divergence
calculation above. Since $k\ne0$, this forces $A_0=0$.
\end{proof}

\subsection{Two canonical pairs on the incoming line}\label{s:profiles}

We choose the coframe first. With $q=x$ and $f=w=0$ the
curvature coefficient is one. Two components of momentum
can then be found by integration in $x$. This leaves the
density $\alpha$, the direction $u_1$ of the incoming velocity
and two components of the intercept free. One of the four
canonical variables will prescribe the era record itself.

Take $R=R_1\ge2$, eventually large, put $u=u_1$ and use
\begin{equation}\label{e:incoming}
 v=R^{-1}(u,-1-u,-u(1+u)),\qquad
 p_*=(0,-d,-2d),\quad d=R/(u^2+2),\qquad A=p_*-2d^2v .
\end{equation}
The vectors $v,A$ are null with $\langle A,v\rangle=-1$.
Since $v_u$ has square $2/R^2$ and
$\langle A,v_u\rangle=-2u/(u^2+2)$, a unit normal to their
plane and a representative of the intercept modulo $v$ are
\[
 \eta_\circ=\frac{R}{\sqrt2}
        \left(v_u-\frac{2u}{u^2+2}v\right),\qquad
 l=F_0 A+B_0\eta_\circ .
\]
The one-form entering the free momentum equation is
\begin{equation}\label{e:oneform}
 g=-\langle v,\dd l\rangle=\dd F_0+K_0\dd u,\qquad
 K_0=-\frac{2uF_0}{u^2+2}+\frac{\sqrt2 B_0}{R}.
\end{equation}
This follows by differentiating the pairings with $v$.

\subsubsection{Canonical variables and spatial labels}
The term in $F_0\,\dd u$ is absorbed by a single integrating
factor. Set
\[
  \widehat\alpha=(u^2+2)\alpha,\qquad
  \widehat F=\frac{F_0}{u^2+2},\qquad
  \widehat B=\sqrt2\alpha B_0 .
\]
Then, for spatial differentials and for variations with
the coframe fixed, respectively,
\begin{equation}\label{e:two}
 \alpha g=\widehat\alpha\,\dd\widehat F+
                   \frac{\widehat B}{R_1}\dd u,\qquad
 \Theta=-2\widehat\alpha\,\delta\widehat F-
                   \frac{2\widehat B}{R_1}\delta u .
\end{equation}
These variables also keep the size of $B_0$ uniform in $R_1$.

Use a small box about zero with closure inside the polydisc
of the analytic inputs. Observations use a closed smaller box
with $x$ bounded away from zero on the positive side. For
$1<u_*<2$ choose central profiles
\begin{equation}\label{e:profiles}
 \begin{gathered}
 \alpha^c=1+x a_c,\qquad F_0^c=1+x/2+f_c,\qquad B_0^c=B_c,\\
 u_1^c=u_*+x+x^3y+x^4z+x^5 b_c .
 \end{gathered}
\end{equation}
The four smooth additions $a_c,f_c,B_c,b_c$, chosen in
Section~\ref{s:selection}, are small in any preassigned finite
norm and extend holomorphically in $x$ with their transverse
derivatives. Take $\aaP=(P_1,Q_1,P_2,Q_2)$ in a small open
ball about zero in $E_\rho$. Prescribe
\begin{equation}\label{e:canonical-input}
 \begin{aligned}
 \widehat\alpha&=\widehat\alpha^c-x^5P_1/R_1,&
       \widehat F&=\widehat F^c+Q_1,\\
 \widehat B&=\widehat B^c-P_2,& u_1&=u_1^c+x^5 Q_2 .
 \end{aligned}
\end{equation}
Thus $Q_2$ specifies the initial angle independently of $R_1$.
By \eqref{e:two} the incoming two-form density is
\begin{equation}\label{e:incoming-form}
 \omega_{\rm in}=\delta\Theta=\frac{2x^5}{R_1}
       (\delta P_1\wedge\delta Q_1+\delta P_2\wedge\delta Q_2).
\end{equation}
The denominator $u^2+2$ and $\alpha$ stay separated from zero
even on a fixed complex $x$ disc. Shrinking the box and ball
gives $1<u_1<2$ and $|(u_1)_x-1|<1/4$ on the real box, so
$d_1=1$. The low powers of $x$ serve to identify spatial labels.
In particular the following functions have nonzero Wronskian in $x$,
\begin{equation}\label{e:wronskian}
           1,\quad x,\quad x^2,\quad
              (u_1)_y/(u_1)_x,\quad (u_1)_z/(u_1)_x .
\end{equation}
The last two start with $x^3,x^4$ at zero. Continuity gives
the uniform lower bound on a small box.

\subsubsection{Solving the incoming constraints}

\begin{lemma}\label{l:quadrature}
With $h_i=v_i-\sum_jv_j$ and $B_2=\partial_z-x\partial_y$, the
free momentum equations are equivalent to
\begin{equation}\label{e:quadrature}
 \begin{aligned}
 p_q&=2\big(\alpha g(\partial_x)+\partial_x(\alpha h_3)\big),\\
 \partial_xp_f&=-2\big(\alpha g(\partial_y)+\partial_y(\alpha h_1)\big)
                         -B_2 p_q,\\
 \partial_xp_w&=-2\big(\alpha g(B_2)+B_2(\alpha h_2)\big)-p_f .
 \end{aligned}
\end{equation}
They have a unique solution with prescribed traces of $p_f,p_w$
at $x=0$.
\end{lemma}
\begin{proof}
Evaluate \eqref{e:momentum} for $\cV_0$ on
$\partial_x,\partial_y,B_2$. Twice the strictly lower contribution
to the divergence gives respectively
$0,B_2 p_q+\partial_x p_f,\partial_xp_w+p_f$.
The diagonal gives the derivatives of $\alpha h_i$ in the
display, and the coframe contribution is $-p_q\dd x/2$.
The last two equations are successive quadratures.
\end{proof}

Use two fixed smooth traces near $(0,1)$. The resulting
momenta do not enter \eqref{e:two} since the coframe is fixed.
All formulas so far refer to
the original labels. Before beginning evolution we make one
smooth change of spatial coordinates close to the identity by
\eqref{e:label}. This change will also be fixed for the family.

\subsubsection{Variations with spatial support}
The quadratures appear to propagate a change on a small
cube along entire $x$ lines. In fact a change of just one
conjugate momentum in a thin strip restores \emph{all} the
incoming fields beyond the strip.

\begin{lemma}\label{l:strip}
Make any sufficiently small smooth change of the four
functions \eqref{e:canonical-input} supported in a closed
box $B$. Take any open interval $I$ strictly above its
$x$ interval, in the original coordinate box.
By a further change of $\widehat B$ supported in the
transverse projection of $B$ times $I$, the full free
data can be kept fixed above $I$. All four prescribed
fields are left unchanged on $B$.
\end{lemma}
\begin{proof}
For a change $b$ of $\widehat B$ alone let $\Delta$ denote
the resulting change of the momenta. By \eqref{e:two}
and \eqref{e:quadrature} the exact equations are linear
in $b$, with $c=1/R_1$,
\begin{equation}\label{e:moments}
 \begin{aligned}
  \partial_x\Delta p_f&=-2c\big(u_y b+(\partial_z-x\partial_y)(u_x b)\big),\\
  \partial_x(\Delta p_w+x\Delta p_f)&=
                -2c\big(u_z b+x(\partial_z-x\partial_y)(u_x b)\big).
 \end{aligned}
\end{equation}
On the strip let
\[
    v_*=(u_x,xu_x,x^2u_x,u_y,u_z)^t,\qquad
    M=\int_I \omega v_*v_*^t\,\dd x ,
\]
using a smooth nonnegative bump $\omega\not\equiv0$ supported
in $I$. The Wronskian \eqref{e:wronskian} gives $M>0$.
Write $a_1,a_2$ for the changes of $p_f,p_w+xp_f$ above
$B$ before the correction. They are independent of $x$
there. Take
\[
          b=\frac{\omega}{2c}v_*^t M^{-1}(0,0,0,a_1,a_2)^t .
\]
The first three zero moments remove all transverse
derivatives in the integrated equations. The last two
cancel both changes, and $p_q$ already agrees above $I$.
\end{proof}

We will use this lemma in Section~\ref{sec:independent} to
vary the oscillations independently in disjoint regions.

\subsubsection{The incidence gradient}
In era $j$ write $u_j=[d_j;d_{j+1},\ldots]$ and use the
denominators in \eqref{e:branch}. We will see below that for
$j\ge2$ the scale $R_j$ and the first curvature speed $a_j$
in that era satisfy
\[
   R_j=R_1(q_{j-1}u_j+q_{j-2})^2,\qquad a_j=2u_j/R_j .
\]
These speeds are summable by Fibonacci growth. Differentiation
on a fixed branch, however, gives
\[
  \partial_{u_1}a_j=\frac{2(-1)^{j-1}}{R_1}
        \frac{q_{j-2}-q_{j-1}u_j}{q_{j-1}u_j+q_{j-2}} .
\]
In every pair of successive eras at least one $u_j\ge3/2$,
since the successor of a smaller value exceeds two. At that
index $|\partial_{u_1}a_j|\ge2/(5R_1)$. Thus
$\sum_j|\dd a_j|=\infty$ wherever $\dd u_1\ne0$ and the record
is infinite. These derivatives enter \eqref{e:changes} even
when the remaining fields vary slowly.

\section{Control of infinitely many reflections}\label{sec:word}

Two different effects can invalidate an isolated transition.
Another wall may be too close at the time of incidence, or
the coefficient of the active wall may be too small.
The first question is answered by the geometry of the
reflected line. The second depends on the spatial derivatives
of all earlier reflections.

\subsection{Separation of the collisions}\label{s:geometry}

First leave out all logarithmic shifts and start with the line
$A+s v$ of \eqref{e:incoming}. Reflect in the three faces where
$X,Y,Z$ vanish, keeping all three nonpositive. The swaps sort
the entries in decreasing order. We describe the resulting line
in the original time scale $s$.

\subsubsection{Two continued fractions}
At a curvature hit retain the names of the axes temporarily, so
the last two entries need not be in position order. The point,
velocity and time have the form
\begin{equation}\label{e:unshifted}
 p_*=(0,-d,-e),\quad v=R^{-1}(u,-1-u,-u(1+u)),\quad
   u^2d+e=R,\quad s=de,\quad \xi=e/(ud).
\end{equation}
Here $R=R_j$ in era $j$, and after $k$ subtractions in this era,
$u=u_j-k,\ \xi=\xi_j+k$. The recursions are
\begin{equation}\label{e:eras}
 \begin{gathered}
 d_j=\lfloor u_j\rfloor,\quad u_{j+1}=1/(u_j-d_j),\qquad
 \xi_1=2/u_1,\qquad \xi_{j+1}=1/(d_j+\xi_j),\\
 R_{j+1}=R_j u_{j+1}^2,\qquad
 R_j=R_1(q_j+q_{j-1}t_j)^2,\qquad t_j=1/u_{j+1}.
 \end{gathered}
\end{equation}
Indeed at elapsed time $Rs'$ after the reflection at $Z$, the
positions before sorting are
\begin{equation}\label{e:three}
    -us',\qquad -d+(u-1)s',\qquad -e-u(u-1)s',
                  \qquad 0\le s'\le d/(u-1).
\end{equation}
At the right endpoint the two remaining depths are $ud/(u-1)$
and $e+ud$. The time there is $de+Rd/(u-1)$, their product.
For $u>2$ take these depths in the indicated order and replace
$u$ by $u-1$. For $u<2$ exchange them and replace $u$ by
$1/(u-1)$. Substitution gives \eqref{e:eras}, with the denominator
formula following by induction. We have $R_{j+2}\ge4R_j$.

\subsubsection{Deleting near coincidences}
On the original observation box, for any prescribed positive
volume loss we can require
\begin{equation}\label{e:arith}
 \begin{gathered}
 d_j\le C j^2,\qquad
 |u_j\xi_j-1|\ge c(1+j)^{-C_0},\qquad
 |(2u_j-1)\xi_j+u_j-2|\ge c(1+j)^{-C_0}
 \end{gathered}
\end{equation}
for all $j$ and irrational $u_1$. The constants work uniformly
for the family, with summable upper bounds on the losses.
In fact the image density in $u_1$ is uniformly bounded, so
we estimate in Lebesgue measure. On a prefix through $j-1$
the variable $1/u_j$ has conditional density at most four.
For $j\ge2$ the two recursions for $\xi_j$ and $q_{j-2}/q_{j-1}$
start at $j=2$ with values $\xi_2$ and zero. The determinant
bound gives
\begin{equation}\label{e:past}
       |\xi_j-q_{j-2}/q_{j-1}|\le1/q_{j-1}^2 .
\end{equation}
Divide the two expressions inside absolute values by $u_j$ and
replace $\xi_j$ by this ratio. The resulting affine functions
of $1/u_j$ have slopes of magnitude at least one. Thus the
conditional loss is at most
$C'(c(1+j)^{-C_0}+q_{j-1}^{-2})$. With $C_0>1$ discard a
sufficiently late tail first. At each earlier order the equalities
are nontrivial rational equations on each branch, since as
$u_j\to\infty$ for $j\ge2$ the value of $\xi_j$ has a positive
limit. For $j=1$ use $\xi_1=2/u_1$. This permits the choice of
$c$ for the remaining orders. The digit estimate follows from
the same conditional density bound. After a subtraction the
two separations persist up to polynomial losses, since
$\xi\ge1+\xi_j$ and $u>1$.

In the following estimates $P$ denotes a polynomial with positive
coefficients that may increase from line to line. The arguments
are $1+j$, or, more coarsely, $\lambda=1+\log R$ at scale $R=R_j$.
Bounds are uniform for large $R_1$.
\begin{lemma}\label{l:geometry}
At the hits in era $j$ and on the neighbouring flights the
following hold.
\begin{enumerate}
\item All $|v_i|,|v_i+v_l|,|v_i-v_l|$ for distinct axes are
between $1/(RP)$ and $P/R$. At any hit the other two roots
are at most $-R/P$.
\item The times are between $R^2/P$ and $R^2P$, separated by
at least $R^2/P$. The two smallest depths have sum at least
$R/P$. There are at most $C(1+j)^3$ hits through era $j$.
\item Between successive curvature hits the possible swap
words in chronological order are
$Y,XY,YX,XYX,YXY$.
\end{enumerate}
\end{lemma}
\begin{proof}
Both $u,\xi$ and their reciprocals are polynomially bounded,
as are $1/(u-1)$ and $1/|u-2|$ by the next two digits.
Hence $d=R/(u(u+\xi))$ and $e$ lie between $R/P$ and $RP$.
The velocity bounds follow from \eqref{e:unshifted} and
\eqref{e:three}. The separation at curvature follows from
\eqref{e:arith}. At the intersection of the first two lines
in \eqref{e:three} the separation from the third is
\[
              \frac{ud}{2u-1}|(2u-1)\xi+u-2| .
\]
At either other intersection the determinant of the three
affine functions gives the same numerator divided by the
corresponding slope difference. Intersections inside the flight
are at distance at least $R/P$ in $s'$ from its ends by the
end separations and the upper bound on slopes. Thus even the
first and second lines there have depth at least $R/P$.
This proves both root and time separation. The bound on sums
of depths follows also by linearity on the flight and the
endpoint bounds. Each pair crosses at most once. The top line
changes before the next curvature hit, giving precisely the
indicated possibilities and the count bound.
\end{proof}

\subsection{Products of curvature and frame coefficients}
\label{s:chains}

We now restore the full scattering rules. The coframe, velocities
and momenta evolve independently of the intercept. They are
rational functions of the initial jets, even though the intercept
changes by logarithms. It will be crucial to bound their absolute
values using only bounds for logarithmic derivatives and the
initial data.

Use $M=k_Y$, $P_w=k_X$, $H=k_Z$ in this subsection. At a reversal,
$YXY$ and $XYX$ give identical final data for $C,\cV_0$ where
both words are defined and the eigenvalues are distinct. Indeed
$\cV_0$ is unchanged and the spans of the first $i$ rows of $C$
are its left invariant spaces for the first $i$ diagonal
eigenvalues. The ordered list determines these spaces, hence
the upper unitriangular $C$ uniquely. This identity also holds
for derivatives. We can therefore use $XYX$ for every reversal
when estimating a sequence of curvature coefficients. We keep
the actual order for the intercept and for intermediate data.

Number successive curvature steps $Z_1,\ldots,Z_{l+1}$. Thus
between $Z_i$ and $Z_{i+1}$ there is just one $Y_i$ in our
chosen word. Let $H_i$ be the value of $H$ at $Z_i$ and $M_i$
that of $M$ at $Y_i$. The value $H_i$ persists until $Y_i$.
Use $b_i^Z,b_i^Y$ for the two density speeds $r(\vd)$.

\begin{lemma}\label{l:chain}
On each free piece with $g=-\langle v,\dd l\rangle$,
$h_i=v_i-\sum_jv_j$,
\begin{equation}\label{e:chain-upper}
 \frac{MH}2=
 B_3^i\partial_j\big[\alpha(C^{-1}\diag(h_1,h_2,h_3)C)^j{}_i\big]
                 +\alpha g(B_3)-\cM_0(B_3).
\end{equation}
For the moment regard the initial momentum jets as independent,
with ordinary derivatives as coordinates and $C,\alpha,v$ fixed.
Then $H_{l+1}$ uses them only through order $2l-1$, with
\begin{equation}\label{e:chain-lower}
 \frac{\partial H_{l+1}}{\partial(\partial_x^{2l-1}p_q)}
     =\prod_{i=1}^l\frac{-2b_i^Y}{M_i^2}
               \prod_{i=2}^l\frac{-2b_i^Z}{H_i^2}.
\end{equation}
\end{lemma}
\begin{proof}
Twice the strictly lower part in coordinate components is
\[
 (p_q B_2+p_f D)\otimes\sigma^1+p_w B_3\otimes(\dd z+w\dd x).
\]
It annihilates $B_3$, so its divergence contracted with
$B_3$ contains no momentum derivatives. The result is
$p_q(B_2 f-wB_2 q)+p_f(Df-wDq)+p_w B_3 w$. Subtracting the
coframe terms $p_q B_3 q+p_f B_3 f+p_w B_3 w$ leaves $-MH$, proving
\eqref{e:chain-upper}.

For \eqref{e:chain-lower} vary $p_q$ by
$(x-x_0)^{2l-1}/(2l-1)!$. Track only the lowest homogeneous
term, using factorial denominators. The first curvature step
does not change this variation. When only $p_q$ varies to the
current order, a preceding $X$ has no effect on the coefficient.
At $Y_i$ the coefficient in $q$ is multiplied from $p_q$ by
$-2b_i^Y/M_i^2$. The variations of $f,p_w$ may start at this
same order. A following $X$ leaves $q,f$ fixed. Passing to
$H=Dq-B_2 f$ drops the order by one with the same coefficient
since $Dx=1$ and $B_2 x=0$. Unless this is the last $H$, the next
$Z$ drops the order by one again in $p_q$, multiplying by
$-2b_{i+1}^Z/H_{i+1}^2$. The other changes are of higher
order since $B_2 x=\partial_y x=0$. This proves the formula.
The first $Z$ does not differentiate incoming momenta. Each
later one uses at most two derivatives and the last evaluation
of $H$ uses one, proving the order bound.
\end{proof}

Suppose a word of length at most $N$ and its alternatives as
above are defined. Take $B\ge N+2$ bounding at one label the
following quantities on all relevant prefixes.
\begin{enumerate}
\item The initial fields and their first derivatives, $1/\alpha$,
$1/|H_1|$, the successive velocities and their first derivatives,
and every $1/|b|$.
\item The coframes and their first derivatives, and the first
spatial logarithmic derivatives of every active coefficient.
\item For each completed block the absolute value of
\eqref{e:chain-lower} divided by $|H_{l+1}|$.
\end{enumerate}
All logarithms of signed quantities are taken on their absolute
values. Then the momenta and the reciprocals of all active
coefficients are bounded by $B^{C(N+1)}$. Indeed $g$ changes by
$(b/\alpha)\dd\log|2b/k|$ from \eqref{e:scatter}, and $\cM_0$
is fixed. Hence \eqref{e:chain-upper} gives $|M_iH_i|\le B^C$.
The magnitude of \eqref{e:chain-lower} equals
\[
 \frac{|H_1|^2\prod_{i=1}^l|2b_i^Y|\prod_{i=2}^l|2b_i^Z|}
                {\prod_{i=1}^l|M_iH_i|^2}.
\]
The third bound gives $|H_{l+1}|\ge B^{-C(l+1)}$. Swaps leave
$\cV_0$ unchanged. At curvature the mixed density change in
Proposition~\ref{p:canonical}, with $s=b/H$, is bounded by
$B^C/|H|$ using the logarithmic derivative bound. Sum these
changes, then conjugate by the coframe to bound all momenta.
Finally $2b/k$ at a swap is a difference of entries of two
bounded coframes, giving the remaining reciprocal bounds.

\subsubsection{The derivative within the free constraints}
We show that the third hypothesis can be tested on the independent
jets in \eqref{e:quadrature}, even after a change of labels.
In the changed coordinates use $s=\widetilde x-\widetilde x_0$
and $m=2l$. Vary $F_0$ through order $m$ by $s^m/m!$, keeping
$\alpha,u,B_0$, the coordinate map and the initial coframe fixed.
Prescribe through order $m-1$
\begin{equation}\label{e:highest}
  \delta\widetilde p_q=
    \frac{2\widetilde\alpha_0}{\widetilde H_1}
                         \frac{s^{m-1}}{(m-1)!},\qquad
  \delta\widetilde p_f=\delta\widetilde p_w=0 ,
\end{equation}
with prefactor evaluated at the point. This solves the linearized
constraint on $\widetilde B_3$ through order $m-1$ by
\eqref{e:chain-upper} and $\delta\widetilde g=\dd(\delta F_0)$
through that order. It solves the full constraint through order
$m-2$, since the only possible leading divergence differentiates
in $\widetilde B_2$ and $\widetilde B_2\widetilde x=0$.

Transform back by \eqref{e:label}. The last dual vector transforms
by a multiple, so both orders of vanishing persist. Take the
pure transverse jets of $\delta p_f,\delta p_w$ at the point as
independent variables. The first equation of \eqref{e:quadrature}
now determines $\delta p_q$ through order $m-1$ and the other
two determine the jets involving $x$ derivatives through that
order. Thus \eqref{e:highest} is recovered exactly. Only the
first derivative of the coordinate change enters the leading
terms, at a cost at most $\exp(C(m+1)^C)$ in this direction of
independent jets. The coefficient $2\widetilde\alpha_0/\widetilde H_1$
has bounded reciprocal. Hence logarithmic derivative bounds in
the independent variables give the third hypothesis. This use
of the constraint at its highest order will allow one uniform
choice of backgrounds.

\subsection{One choice of background for the whole family}
\label{s:selection}

We estimate rational functions of jets by slicing in the jet
variables. A small perturbation in the transverse coordinates
will make the estimates simultaneous for every analytic input.
The exponentially small volume loss will allow us to
prescribe observations exactly even with retention in
Section~\ref{s:choice}. All volume fractions here are in
the original box.

\begin{proposition}\label{p:selection}
For a sufficiently large dyadic $n_0$ and $R_1\ge2$ we can fix
the four additions in Section~\ref{s:profiles}, the two traces
and one spatial coordinate change, as small as desired about
their initial choices in any prescribed finite norm. For every
input in the ball and each dyadic $n\ge n_0$, outside a set of
relative volume at most $e^{-n^3}$, the following conclusions
hold for all words of length at most $n$ in Lemma~\ref{l:geometry}
including prefixes and alternative reversals.
\begin{enumerate}
\item Their coframes, momenta, velocities, intercepts, reciprocal
active coefficients and reciprocal incidence speeds are bounded by
$\exp(P(n+\log R_1))$. The bound holds on neighbourhoods in
space and parameter of radius $\exp(-P(n+\log R_1))$.
\item All mixed derivatives up to any prescribed polynomial
order in $n+\log R_1$ have bounds of the same form, with
a possibly larger polynomial. The logarithmic shifts themselves
are bounded by $P(n+\log R_1)$.
\end{enumerate}
The constants are uniform in $R_1$. The finite tests giving
these conclusions can be relaxed by a fixed factor in their
logarithmic thresholds, with the same conclusions.
\end{proposition}

\begin{proof}
We first specify the tests and prove their deterministic effect.
At an original label use the following vector $\zeta$ of
independent variables, with $K=2n+10$.
\begin{itemize}
\item Include the three coordinates, the derivatives of
$(\alpha,F_0,B_0,u_1)$ through order $K$ and the pure transverse
derivatives of $p_f,p_w$ through order $K-1$ at this label.
\item Include the nine entries of $J_0=(\partial\Phi)^{-1}$
where $\Phi$ maps original to new coordinates.
\end{itemize}
All words can first be evaluated in original labels and then
transformed at the point by Lemma~\ref{l:covariance}. Apart from
intercepts the fields so obtained are rational in $\zeta$.
Include the numerators, denominators, intermediate divisors and
elimination minors for the coframes, momenta, bracket coefficients,
active coefficients and velocities, in both labels. Include
the endpoint of each step and the directional derivative
$B_3 u_1$ on every free piece in the changed labels. The
latter will be used for the causal past of an event in
Section~\ref{s:horizon}. The number of polynomials and their
degrees are at most $\exp(C n^2)$. Indeed a differentiation of
a quotient of degree $d$ in independent jets costs degree at
most $2d+1$ on the next jet space. Each step takes a bounded
number of arithmetic operations and at most two differentiations.
The first momenta are recovered by \eqref{e:quadrature}, using
one higher profile order for $p_q$ and then differentiating the
primitives to recover derivatives with at least one $x$.
Their degrees are at most $\exp(C n)$ by the same quotient rule.
Substituting in the rational expressions computed in independent
momentum jets costs a common denominator for $O(n^3)$ entries.
These bounds and the final triangular elimination suffice.

Required divisors are nonzero as rational functions. For a test
of this fact alone set $\alpha=1,F_0=1+x/2,B_0=0$, take $u_1$
constant and use traces $(0,1)$ and $J_0=I$. Then
$k_X=k_Y=k_Z=1$ and $p_f=0$ persist, $q$ is $x$ plus a constant
and $f,w$ are constant. Incidence numerators before multiplication
by $\alpha/R_1$ are nonzero integral polynomials in $u_1$ of
degree at most two. Indeed the reflections are integral invertible
matrices and the components of $R_1v(u_1)$ span the quadratic
polynomials. In this algebraic test either sign of the speed
is allowed. For $B_3 u_1$ perturb the constant angle by
$\varepsilon x$ in this test. Its derivative along every
last vector is then exactly $\varepsilon$ since $B_3 x=1$.

Enlarge the list by all nonzero partial derivatives of its
polynomials, dropping identically zero entries throughout.
Write $A_n=n^{40}$. Require all listed values to be nonzero,
and require
\begin{equation}\label{e:logtest}
     |\partial_i p(\zeta)|\le e^{A_n}|p(\zeta)|
\end{equation}
for each polynomial in the enlarged list and each coordinate.
Also require absolute values at least $e^{-A_n}$ for the finite
list of incidence numerators. Iteration gives bounds
$e^{|\beta|A_n}|p(\zeta)|$ for all derivatives $\partial^\beta p$.
Consequently on the complex jet polydisc of radius $e^{-3A_n}$
each listed value varies by relative size at most
$\exp(\dim(\zeta)e^{-2A_n})-1$. The same estimate applies to
incidence numerators by including them in the list.

To see how these tests bound absolute values, vary $J_0$ by
right multiplication by $I+t e_{21}$. At any step,
\eqref{e:label} gives the new first entry
$\widetilde q/(1+t\widetilde q)$ in position $12$. Its logarithmic
derivative at zero is $-\widetilde q$. Similarly $e_{31}$ and
$e_{32}$ give $-\widetilde f,-\widetilde w$ from the respective
entries. Thus all changed coframes are bounded by $\exp(C A_n)$,
including zero entries. The chain rule gives the first spatial
derivative bounds using the initial smooth bounds below.
The variation \eqref{e:highest} supplies the last bound needed
after Lemma~\ref{l:chain}. Apply that lemma and its consequence
with $B=\exp(P(n+\log R_1))$ in the changed coordinates.
The additional factor $C(n+1)$ in the logarithm is harmless.
The relative estimates on the polydisc now give absolute bounds
there for the rational fields in these coordinates. The
intercepts use just constant reflection matrices of bounded
norm and logarithms with fixed local branches. Iteration thus
gives the claimed bounds for them as well. Cauchy estimates
in the independent jets and the chain rule give the derivative
assertion once the initial fields have the smooth bounds below.
No spatial analyticity in the transverse variables is required.

\subsubsection*{Independent perturbations on transverse squares}
At each dyadic $n\ge n_0$ put $h=e^{-n^3}$ and cover the
transverse box by a grid of spacing $h$. At each grid point
$(y_i,z_i)$ use a fixed Gevrey cutoff of order two in
$((y-y_i)/h,(z-z_i)/h)$ equal to one on the unit square in
maximum norm and supported on twice that square. Multiply it by
\begin{equation}\label{e:random}
    \delta e^{-n^9}\sum_{a+b+c\le K}\xi_{iabc}
                          (y-y_i)^a(z-z_i)^b x^c ,
\end{equation}
where all coefficients are independent uniform variables on
$[-1,1]$. Use independent copies for the four additions, the
two traces (omit $x$ and use degree $K-1$), and the three
components of $\Phi-\id$. For the latter degree one suffices.
Sum over points and scales. Only boundedly many cutoffs at
each scale meet any point. On a fixed slightly larger complex
$x$ disc with radius below one, the cost through order $l$ is
bounded per scale by
\[
             C^{l+1}(l!)^2 n^{C(l+1)}
                         \exp(-n^9+l n^3).
\]
Summation gives $\exp(C(l+1)^{3/2})$ by maximizing
$-n^9/2+l n^3$. The inverse coordinate map has bounds
of the same logarithmic polynomial type by implicit
differentiation. For later use we allow a fixed small
function of $y,z$ with derivatives of order $l$ bounded by
$\exp(C(l+1)^2)$ to be added to $b_c$ before making the
random perturbations. Take $\delta$
small and $n_0$ large. In particular the coordinate change is injective on the box.
The jets in $\zeta$, including one extra derivative, are bounded
by $\exp(Cn^3)$ by these estimates and \eqref{e:quadrature}.
The formulas for those jets use only bounded factors and powers
of $1/R_1$. This also proves the required higher derivative
bounds including the parameter by the analytic radius margin.

\subsubsection*{Volume of failures}
In a box $[-L,L]^m$ the ordinary Lebesgue volume on which a
nonzero polynomial of degree $d$ satisfies $|\partial_i p|>t|p|$
is at most
\[
                           (2L)^{m-1}2d^2/t .
\]
On a nontrivial line in direction $i$ its logarithmic derivative
is a sum of at most $d$ simple fractions with complex poles.
The inequality puts the coordinate within $d/t$ of the real
part of one pole. Slicing proves the bound and also that zeros
of a nonzero polynomial have measure zero. The logarithm of the
size of the enlarged list is $O(n^5)$, since each original
polynomial has at most $(d+1)^m$ derivatives and $m=O(n^3)$.
For the incidence test use intervals of radius $e^{-A_n/2}$
about real parts of roots, since the leading integer coefficient
has magnitude at least one. With $L=\exp(Cn^3)$ these estimates
bound the failed volume in the jet box by $\exp(-A_n/3)$.

Fix the analytic input and sample $M=\lceil A_n^4\rceil$ labels
independently in the original working box, independently of the
perturbations. Restrict to tuples with all transverse separations
greater than $10h$. On this restriction the joint law of the
$M$ jet vectors, without renormalization, has density at most
\begin{equation}\label{e:jointdensity}
                             \exp(C n^{12} M).
\end{equation}
In fact for each label select a plateau containing its transverse
position in its interior. The selected supports are disjoint
even along the vertical integration segments in \eqref{e:quadrature}.
Condition on the positions and on all coefficients except those
of the selected patches at this scale. Translation of the
polynomial basis to each position is triangular with unit
diagonal. Taking ordinary derivatives contributes factorials
which only decrease the inverse determinant. There are $O(n^3)$
coefficients per position with amplitude $\delta e^{-n^9}$.
The diagonal factors $x,x^5$ in \eqref{e:profiles} are bounded
away from zero. The pointwise change from $(\alpha,F_0,B_0,u)$
to $(\widehat\alpha,\widehat F,\widehat B,u)$ has Jacobian
$\sqrt2\alpha$. Thus translation in \eqref{e:canonical-input}
takes the central profiles to the varied profiles with
determinant $\alpha^c/\alpha$. On jets this block repeats
on the diagonal for every multi-index, costing at most
$\exp(C(K+1)^3)$ in the density. Conditional on the profiles
the trace contribution to the two transverse momentum jets
is triangular with diagonal one and lower entry $-x$. The nine linear coefficients of
$\Phi-\id$ give its first derivatives and matrix inversion has
bounded inverse Jacobian here. These estimates are uniform in
the other variables. Integrating over the positions adjoins the
label coordinates and proves \eqref{e:jointdensity}.

It follows that the probability of a separated tuple all of
whose tests fail is at most $\exp(-A_n M/4)$. If the failed
volume fraction for given perturbations exceeds $e^{-n^3}$, the
conditional probability of such a tuple is at least
$(e^{-n^3}/2)^M$. Indeed the exclusions at each draw remove at
most $CMh^2\ll e^{-n^3}$. Thus the probability that
the failed fraction exceeds $e^{-n^3}$ is at most
$\exp(-A_n M/5)$.

\subsubsection*{Uniformity}
In the supremum norm on a fixed intermediate complex polydisc
the analytic ball has a net of mesh $\exp(-10A_n)$ with at
most $\exp(C A_n^4)$ elements. Truncate at degree $C A_n$ by
the fixed radius ratio and quantize $O(A_n^3)$ real coefficients
to inverse exponential precision. Representatives may be chosen
in the ball. By the remaining analytic margin and the two
quadratures, replacing an input by its representative changes
the jet vector by at most $\exp(-8A_n)$. Likewise on a spatial
and parameter neighbourhood of radius $\exp(-6A_n)$ the change
is less than $\exp(-4A_n)$. The relative estimates following
\eqref{e:logtest} give all tests there with $2A_n$ in place
of $A_n$. One can leave any further fixed factor of slack.

The sum over dyadic $n\ge n_0$ of the failure probabilities
for all net elements is less than one, since $A_n M\ge A_n^5$.
Fix a realization working for every net. Use the relaxed
inequalities for the original inputs. These are measurable
finite tests with the required losses and neighbourhoods,
proving the proposition.
\end{proof}

We record a uniform version for localized changes. For a
cube of centre $b$ and half side $r\le1$ write
\begin{equation}\label{e:window}
  w_{b,r}(\xend)=e^{-1/r}\prod_{i=1}^3
                 \omega_0((\xi_i-b_i)/r),\qquad
  \omega_0(s)=
    \begin{cases}
       e^{-1/(1-s^2)},& |s|<1,\\
       0,&|s|\ge1 .
    \end{cases}
\end{equation}
Use original labels $\xend=(y,z,x)$ here.

\begin{corollary}\label{c:window}
One can use the same background in Proposition~\ref{p:selection}
also for every input $w_{b,r}\aaP$ in place of $\aaP$ in
\eqref{e:canonical-input}, with the same volume estimates.
\end{corollary}
\begin{proof}
The positions and radii range over a bounded set. Including
first derivatives in these four parameters, the derivatives
of $w_{b,r}$ of spatial order $k$ cost at most
$C^{k+1}((k+1)!)^3$ uniformly. Use the Gevrey order two
bound for $\omega_0$, obtained by Cauchy's estimate at a
radius proportional to the distance to the endpoints,
and maximize $r^{-k-1}e^{-1/r}$. These real bounds suffice
in the two quadratures and the initial jet estimates.
The density calculation holds for each fixed multiplier
since the translation in the hatted variables is still
fixed. A parameter mesh of $\exp(-10A_n)$ adds only
$O(A_n)$ to the logarithm of the net size, and its error
through the required $K+1$ orders is at most $\exp(-8A_n)$.
The same probability estimate therefore applies.
\end{proof}

\subsection{One transition per time interval}\label{s:slabs}

\subsubsection{Scales of the estimates}
We use the conclusions of Proposition~\ref{p:selection} at every
dyadic level and the arithmetic conditions \eqref{e:arith}.
Index the hits individually by $i$ from the first curvature
hit. Write
\[
   R=R_j,\quad \lambda=1+\log R,\qquad L_i^{\rm hit}=2+\log R_1+i
\]
for a hit in era $j$. The last two quantities bound each other
by fixed powers up to constants, since $j\le i\le C(1+j)^3$ and
\[
  \log R_1+cj-C\le\log R_j\le\log R_1+Cj\log(2+j).
\]
Bounds for one hit will also hold with the scale of either
neighbour, by \eqref{e:eras} and \eqref{e:arith}.
For clarity we use three notations for upper bounds,
\begin{equation}\label{e:sizes}
       \mbd=\exp(P(\lambda)),\qquad
       \eta=\exp(-R/P(\lambda)),\qquad
       \lbd=\exp(RP(\lambda)).
\end{equation}
Each occurrence allows a different fixed polynomial $P$.
We call the first bounds moderate and the second small.
Products of polynomially many moderate bounds are moderate.
Multiplication by a moderate bound preserves smallness, with
a fixed enlargement of the polynomial in the denominator if
$R_1$ is large enough. We always choose the polynomial orders
of differentiation before taking $R_1$ large. The notation
$1/\mbd$ for a lower bound means $\exp(-P(\lambda))$.

Applying the finite tests up to the first dyadic level beyond
the hit and a bounded number of its neighbours gives the bounds
$\mbd$ on the free data and all derivatives through any
prescribed polynomial order in $\lambda$. The same holds
for the reciprocals of the active coefficients. The bounds
persist in label and parameter balls of radii $1/\mbd$.
The unshifted itinerary through these hits is constant there.
Indeed its times are computed by the finite affine formulas
with nonvanishing denominators, and the branch margins for the
digits follow from \eqref{e:ends} and the next two digit bounds.
The hit separations persist by Lemma~\ref{l:geometry}. We may
decrease these radii to keep the scale at each preceding hit
within a factor two. All radii for this purpose require only
the first derivatives of the finite formulas and the test margins.

\subsubsection{The finite choice of cuts}
Transport the basis $A,\eta_\circ,v$ by the unshifted reflections
and decompose the actual intercept as
\[
                  l=F A+B_*\eta_\circ+c_*v .
\]
At the first piece the coordinate change adds bounded diagonal
logarithms, so $F=F_0+O(1/R_1)$, $B_*=O(1)$ and $c_*=O(R_1)$.
At a hit of speed $a=r(v)>0$ and unshifted time $s$,
$r(A)=-sa$ and $2sa^2+r(\eta_\circ)^2=2$.
The changes of the three coefficients have magnitudes
$a,|r(\eta_\circ)|,sa$ times $|\log|2b/k||$, respectively.
The logarithm is bounded by $P(\lambda)$. It follows that $F$
has a positive limit $F_\infty$ uniformly close to $F_0$ and
\begin{equation}\label{e:affine}
  |F-F_\infty|\le P/R,\qquad
  |B_*|\le P,\qquad |c_*|\le RP,\qquad |A|\le RP,\qquad
  |\eta_\circ|\le P .
\end{equation}
For the tail use $R_{j+2}\ge4R_j$ and
$\log R_{j+h}\le\log R_j+Ch\log(2+j+h)$. The basis bounds
follow from $A=p_*-sv$ at a hit and
$\eta_\circ=\pm(GA)\times(Gv)/\sqrt2$, by the Gram determinant.
Thus on the affine extensions to the neighbouring
hits, if $p(s)=A+sv$ on this piece,
\begin{equation}\label{e:actual-line}
               l+t v=F_\infty p(t/F_\infty)+O(P).
\end{equation}

Put a cut in each gap between hits, at the midpoint of the
unshifted times multiplied by the \emph{finite} coefficient $F$
on that gap. Evaluate this prescription at a central label,
using one time for its whole spatial neighbourhood. By
\eqref{e:affine} replacing $F_\infty$ by $F$ costs at most $RP$
in time, within the margin $R^2/P$ allowed by Lemma~\ref{l:geometry}.
Before the first hit take the first cut $t_0$ earlier than the
scaled hit by a sufficiently small fixed fraction of $R_1^2$,
so all roots are negative of order $R_1$ there. We will take
$t_0$ common to a smaller parameter ball. All other times
depend smoothly on the parameters with moderate derivatives
where the finite tests apply. In particular no derivatives
of $F_\infty$ are needed.

On the interval between two cuts use the exact single-root
solution $\state^p$ of \eqref{e:pulse}--\eqref{e:changes}.
At both cuts every root on the corresponding free piece has
depth at least $R/P$. The active root on the incoming affine
extension has opposite signs at the two cuts with magnitudes
at least $R/P$. Every inactive root on the broken line stays
below $-R/P$ by linearity on each half. All statements persist
on balls of radii $1/\mbd$ in labels and parameters, with a
change of $P$. Formula \eqref{e:phase} gives the following
estimates throughout the interval.
\begin{align}
  |v^p|+|k|e^{r(\ell^p)}&\le P/R,\qquad
              |\ell^p|\le RP,\label{e:active}\\
  e^{r'(\ell^p)}&\le\eta\quad(r'\ne r),\qquad
              e^{\ell^p_1+\ell^p_2}\le\eta .\label{e:inactive}
\end{align}
Indeed $\tfrac12\log(1+e^{2z})=\max(z,0)+O(1)$, so the
positions differ by at most $P$ from the scaled broken line.
Use also the sum of depths in Lemma~\ref{l:geometry}.
All triangular fields and all three root exponentials are
moderate with their derivatives. At either cut the difference
from the corresponding affine data is small in the same orders.

Here and below one can verify the derivative estimates by
complexifying just the finite jet arguments. On balls of
inverse moderate radius the phase has imaginary part smaller
than $1/4$ using the chosen branch of the logarithm. Thus the
formulas are holomorphic with moderate bounds there, including
when extracting the small exponential tails. In \eqref{e:inverse}
choose the expression with stable denominator according to the
real sign at the centre. The speed and active coefficient have
moderate reciprocals. This gives the same holomorphic bounds
for the inverse on the entire slab. Composition with the
smooth input jets and differentiation to polynomial orders
cost moderate factors. In particular the maps between the
instantaneous fields and the incoming constants, including
the free displacement $t v$ or its subtraction, have spatial
order at most two with these estimates.

By \eqref{e:fullH}, \eqref{e:momentum} and \eqref{e:inactive}
the difference of the full and single-root constraints, and
their Hamiltonian vector fields for tests with moderate derivatives,
have small coefficients on these balls, also after variations.
Spatial differentiation and integration by parts preserve the
inactive factors. On a cut the same assertions hold relative
to the free system. We will use both the smallness of the
pointwise constraints and that of the evolution errors.

\section{Evolution and constraints through a transition}\label{sec:slab}

We pass from the reflection formulas to the vacuum equations
on one time interval. We need an evolution estimate inside
the interval and a means of joining two nearby solutions
of the constraints at its boundary. A finite test for the
adjoint equations will provide the local freedom needed
for this joining.

\subsection{Smooth evolution across a transition}\label{s:transfer}

The exact single transition removes the leading growth in
the evolution. We will use it twice, to obtain a vacuum
solution close to the model and to show that the influence
of a change made many transitions later tends to zero.
The direction of evolution can be either one. We allow the
endpoint times $T_0,T_1$ to depend on the input, with the mixed
bounds of Section~\ref{s:slabs}. Use $\sigma\in[0,1]$ with
$t=T_0+(T_1-T_0)\sigma$. Spatial derivatives at fixed $\sigma$
are taken at fixed physical time. Mixed norms include parameter
derivatives in the operator norm of the Hilbert space of inputs.
All estimates are local on parameter balls.

\begin{theorem}\label{t:transfer}
There are fixed polynomials $P_0,P_1$ as follows. Let $m\ge16$
be bounded by a fixed polynomial in $\lambda$. Work on a cube
of side at most one and inverse side at most $\mbd$, and a
parameter ball of inverse radius at most $\mbd$, where the
single-root estimates hold. Suppose the smooth initial data
satisfy the vacuum constraints and differ from the pulse at
the starting cut by $\delta\le\eta$ in mixed $C^{m+\lceil P_1\rceil}$.
Then the smooth vacuum solution exists across the slab, with
\begin{equation}\label{e:transfer}
       \sup_{0\le\sigma\le1}\|\state-\state^p\|_{C^m}
                    \le\mbd\delta+\exp(-R/P_0(\lambda))
\end{equation}
on the half parameter ball and on cubes receding from each
face with speed at most $\exp(-R/P_0(\lambda))$ in $\sigma$.
The same speed bounds propagation of changes of data.
For two such solutions on the same slab with the same density
$\alpha$ we have the difference estimate
\begin{equation}\label{e:transfer-diff}
 \sup_\sigma\|\state-\widetilde\state\|_{C^m}
       \le \mbd\|(\state-\widetilde\state)|_{\sigma=0}
                            \|_{C^{m+\lceil P_1\rceil}} .
\end{equation}
The polynomials $P_0,P_1$ are independent of the polynomial
bounds for $m$ and the inverse sizes. We may increase the
lower threshold for $R_1$ after those bounds are fixed.
\end{theorem}

The large bound from a symmetric system has exponential
rate independent of the derivative order. In the integral
formula along the single transition, the small terms cost
only two derivatives. One interpolation between the two
bounds will suffice. The absence of an additive error in
\eqref{e:transfer-diff} will give convergence of the full
sequence of finite constructions.

\subsubsection{A frame system on vacuum solutions}
Take a spatial orthonormal frame $e_a$ initially equal to the
normalized triangular frame, propagated by Fermi transport along
the normals, with dual $\omega^a$. In this subsection define
\[
 \begin{gathered}
 k_{ab}=N\gamma(Ke_a,e_b),\qquad v_*=\tr k,\qquad D_a=N e_a,\\
 c_{abc}=N\omega^c([e_a,e_b]),\qquad
 A_a=D_a\log N,\qquad s_b=A_b+\sum_c c_{cbc}.
 \end{gathered}
\]
Thus the brackets here use the lapse instead of $V_\gamma$.
With $W=(k,c,s)$ the equations have the form
\begin{equation}\label{e:fermi}
 \begin{aligned}
  \partial_t D_a&=(v_*\delta_{ab}-k_{ab})D_b,\\
  \partial_t k_{ab}&=-D_c c_{c(ab)}+D_{(a}s_{b)}+Q_{ab}(W),\\
  \partial_t c_{abc}&=-D_a k_{bc}+D_b k_{ac}+Q_{abc}(W),\\
  \partial_t s_b&=D_c k_{bc}+Q_b(W),
 \end{aligned}
\end{equation}
where $Q$ are fixed quadratic polynomials and parentheses
denote averaging. Indeed $\partial_t e_a=-k_{ab}e_b$ in
coordinate components and $\partial_t N=Nv_*$. The spatial
equations give
$\partial_t k=-N^2\Ric_\gamma+N\nabla_\gamma^2 N$
in the Fermi frame. The scaled connection coefficients are
$(c_{abc}-c_{bca}+c_{cab})/2$, with symmetric part $c_{c(ab)}$
in the first two slots and contraction $\sum_c c_{cbc}$ in
the first and third. Taking the connection derivatives in
the Ricci tensor gives the displayed principal terms after
adding the Hessian. Differentiating the spatial brackets gives
the third equation. Finally
$\partial_t A_a=(v_*\delta_{ab}-k_{ab})A_b+D_a v_*$,
so the principal term for $s_b$ is $2D_bv_*-D_c k_{bc}$.
The momentum equation replaces $D_b v_*$ by $D_c k_{bc}$ up
to quadratic terms. All derivatives of the lapse in the
remainders enter via $A$.

The principal matrices are symmetric for
$|W|^2=|k|^2+|c|^2/2+|s|^2$ by the symmetries of $k,c$.
For a covector with frame symbol $\xi$ the off-diagonal block
from $k$ to $(c,s)$ has squared norm on $k$ equal to
\[
     \tfrac12\sum_{abc}(\xi_a k_{bc}-\xi_b k_{ac})^2+
                          |k\xi|^2=|\xi|^2|k|^2 .
\]
The nonzero characteristic speeds are the two light speeds.

We use the smooth local vacuum Cauchy theorem and local uniqueness
\cite{Cauchy}. The time coordinate is obtained by solving
$\Box_\g t=0$ with the indicated normal derivative and transporting
the labels normally. The wave equation gives
$\partial_t(V_\gamma/N)=0$. Thus \eqref{e:fermi} is used as an
a priori system. Its difference energy gives the domain of
dependence on regions where the same initial frame is used.
For continuation on a finite interval, bounds in all spatial
orders on smaller closed boxes with $\gamma^{\pm1},N^{\pm1}$
bounded give limits in every order by the equations. The
constraints pass to the limit and the local theorem restarts
the solution. Equivalently one can use closed cones with
lateral speeds strictly exceeding the characteristic bound,
using the local theorem on compact sections and the difference
estimate on overlaps.

For smooth parameter data, solutions on a finite such domain
depend smoothly on the parameter in every finite lower norm.
For detail, the difference of \eqref{e:fermi} has the same
symmetric principal matrices and coefficients using at most
one derivative of the two solutions. On short intervals the
energy inequality gives the difference bound. The first
derivative solves the linearized symmetric system. Subtracting
this linear solution from the difference leaves a source
quadratic in the difference and its first derivatives. Apply
the difference bound first one order higher. The new error
is quadratic in the parameter increment, also in the Fr\'echet
norm. Induction on the differentiated equations proves the
assertion, using also the frame equations and triangular
elimination. This argument uses ordinary finite-order local
bounds, with no uniformity in the slab yet.

\subsubsection{Low norms}
Restrict the parameter to an affine line of unit speed through
a point of the half ball, on a closed interval of inverse
moderate length in the full ball. Include this line as a fourth
spatial variable. The equations in $\sigma$ have multiplier
$T_1-T_0$ and zero principal matrix in the extra direction,
so there is no boundary flux there. Bootstrap
\begin{equation}\label{e:bootstrap}
                \|\state-\state^p\|_{C^{10}}\le e^{-\sqrt R}
\end{equation}
in the four variables. Under this assumption, with fixed
polynomial $P_b$ determined by the low pulse bounds,
\begin{equation}\label{e:low}
 \begin{gathered}
     \|W\|_\infty\le P_b/R,\qquad \|W\|_{C^4}\le\mbd,\qquad
                     \|D\|_{C^4}\le \exp(-R/P_b),\\
     \|(\gamma^{\pm1},N^{\pm1},e,\omega)\|_{C^4}\le\exp(RP_b).
 \end{gathered}
\end{equation}
To check this first use the triangular orthonormal frame.
The diagonal of $k$ is $v$, and twice the upper entries are
$e^Y k_Y/\alpha,e^{X+Y}p_f/\alpha,e^X k_X/\alpha$.
By \eqref{e:directions} and the bracket rows there, all
scaled spatial terms have a small prefactor except
$c_{231}=e^Z k_Z/\alpha$ and its antisymmetric mate.
The active entries satisfy \eqref{e:active}. Sensitivity to
the bootstrap error costs only moderate factors. The rotation
into the Fermi frame solves a skew matrix equation with
coefficients the antisymmetric part, up to sign, of the
time derivative of the triangular orthonormal coframe times
its inverse. Its strictly upper entries before antisymmetrizing
are precisely the three entries just listed by \eqref{e:position}.
Derivatives of the rotation through order five are moderate
by induction, using the orthogonal propagator and the interval
length at most $R^2P_b$. Extra bracket terms differentiating
the rotation have a factor $D$. The individual exponentials
$e^{\pm\ell_i}$ cost at most $\exp(RP_b)$. This proves
\eqref{e:low}, including derivatives of the time multiplier
when computing the rotation in $\sigma$.

\subsubsection{A high estimate with fixed exponential rate}
Let $M$ be any upper derivative order bounded by a fixed
polynomial in $\lambda$. We prove
\begin{equation}\label{e:rough}
             \sup_\sigma\|\state\|_{H^M}\le\exp(RP_g)
\end{equation}
for a fixed polynomial $P_g$ independent of this choice and
the inverse sizes, assuming moderate starting $C^{M+1}$ norm.
Here $H^j$ is taken on the receding box times the parameter
interval.

We give some details of the constants in the product estimates.
For products of at most $M+O(1)$ factors with total derivative
order at most $j\le M$, the $L^2$ norm is bounded by a moderate
multiple of the sum of products with one factor in $H^j$ and
the others in $H^3$. On the unit box extend across a face by
a combination of $M+1$ reflections with normal dilations
$1,\ldots,M+1$ matching derivatives through $M$ by polynomial
interpolation at the negative integers. The coefficients cost
at most $\exp(C(M+1)^C)$ by the Vandermonde formula. Cut off
in a collar of width $1/(2M+2)$ with a rescaled Gevrey cutoff
and repeat in each coordinate. In Fourier variables assign
all derivative powers to the largest frequency and bound the
other transforms in $L^1$ by $H^3$. Rescaling costs only moderate
factors. We may apply this estimate after placing a derivative
on each of some factors. Composition with a holomorphic
function of moderately bounded jets on balls of inverse
moderate radius costs moderate factors when the low norms of
the arguments are moderate, by the chain rule and Cauchy
estimates. The undifferentiated coefficient is put in $L^\infty$.
These estimates also give Sobolev embedding with moderate
constants.

Let $w_j,d_j$ be the $L^2$ norms of the arrays of order $j$
derivatives of $W,D$, with the symmetric energy above for $W$.
With upper derivatives in $\sigma$, and a moderate $B_*$ which
may depend on $M$, we have
\begin{equation}\label{e:energy}
 \begin{aligned}
 w_j'&\le(C RP_b^2+B_*e^{-R/P_b})w_j+B_*d_j
                         +B_*\sum_{l<j}(w_l+d_l),\\
 d_j'&\le C RP_b^2 d_j+B_*e^{-R/P_b}w_j
                         +B_*\sum_{l<j}(w_l+d_l).
 \end{aligned}
\end{equation}
The lateral speed can be chosen with nonpositive boundary
term by \eqref{e:low}. In a quadratic expression all derivatives
on one field cost at most $C\|W\|_\infty$ before multiplication
by the interval length, with $C$ independent of $j$.
Split derivatives leave at least one on each field, so the
product estimate on first derivatives uses at most order $j-1$
of the original variables and the low bounds. For the commutator
with $D\partial$, applying that estimate to $\partial D,\partial W$
with $j-1$ further derivatives costs at most a moderate multiple
of
\[
            \|D\|_{H^j}\|W\|_{H^4}+\|D\|_{H^4}\|W\|_{H^j}.
\]
The coefficient of the highest $W$ norm has the small factor
from \eqref{e:low}, as does the divergence of the principal
matrices. A derivative on the time multiplier leaves lower
orders or gives this same small factor on the top derivative
of $W$. The first equation of \eqref{e:fermi} gives the
second inequality directly. At order zero use the pointwise
bounds.

Choose a moderate $B\ge2$ large compared with
$(1+M)R^2(1+B_*)$ and sum with weights $B^{-4j}$ on
$w_j+B^2d_j$. The growth rate is at most $CR(P_b+1)^2$,
since $B^2B_*e^{-R/P_b}$ is small and lower-order terms lose
at least four powers of $B$. The initial norms are moderate
using one extra derivative in the bracket and lapse gradient.
Gronwall and removal of the weights give \eqref{e:rough} for
$W,D$. With $R$ fixed, the same inequalities propagate every
fixed higher order on the bootstrap interval, with constants
now allowed to depend on that order.

The matrix $D$ of frame rows already determines the metric.
In fact $G_0=D^tD=N^2\gamma^{-1}$ and
\[
     N^2=\alpha|\det D|,\qquad
     \cV=\alpha D^t k D^{-t}.
\]
The trailing principal minor of $G_0$ of size $i$ is
$h_i=N^{2i}\exp(-2\sum_{a=4-i}^3\ell_a)$ by triangularity.
Thus the logarithms give the lengths. The entries $-w,qw-f$
are $(G_0)_{23},(G_0)_{13}$ divided by $h_1$, and
\[
      -q=\big((G_0)_{12}(G_0)_{33}-
                    (G_0)_{13}(G_0)_{23}\big)/h_2 .
\]
Each denominator has reciprocal at most $\exp(RP_b)$.
To keep this cost independent of order, subdivide into boxes
of inverse moderate sizes on which each $h_i/h_i(x_0)$ lies
in $[1/2,2]$ about its value at the centre $x_0$. This uses
only the moderate first derivatives of $\log h_i$ from
\eqref{e:bootstrap}. Do the same for $|\det D|$.
Divide numerators and denominators by the same central value.
The normalized low norms are moderate by the bootstrap,
including for $\cV$ by \eqref{e:mixed}. For the high norms
this division costs at most one further $\exp(RP_b)$.
The composition estimate now gives \eqref{e:rough}, using
\eqref{e:mixed} to read the momenta. Only a fixed number
of large exponential bounds have been multiplied.

We will also use the following consequence once each solution
is known to be close to the same pulse through $C^{M+2}$.
For a difference denoted by $\Delta$,
\begin{equation}\label{e:rough-diff}
  \sup_\sigma\|\Delta\state\|_{H^M}
              \le e^{RP_g}\|\Delta\state(0)\|_{C^{M+1}}
\end{equation}
with the same independence of order, increasing $P_g$ once.
Indeed the derivation of \eqref{e:low} gives moderate bounds
on the two $W$ and small bounds on the two $D$ through
$M+1$ by the orthogonal rotation equation. In the difference
of \eqref{e:fermi} the new principal coefficient term is
$\Delta D\,\partial\widetilde W$. At order $j$ it contributes
at most $B_*\sum_{l\le j}d_l$ with $d_l$ now the difference
norms. All other differentiated coefficients cost lower
orders, except for first derivatives of $D$ multiplying the
top derivative of $\Delta W$, with small factor. Thus
\eqref{e:energy} holds for the differences as well. At the
starting cut the frame is triangular, so conversion to $W,D$
costs one derivative and moderate factors. To convert back,
use the same normalized minors for both fields, whose ratios
are near one. The product and quotient differences cost at
most a fixed number of large factors since all normalized
denominators have moderate derivatives. This proves
\eqref{e:rough-diff}.

\subsubsection{An integral formula with two derivatives of loss}
Let $U_{\sigma,\theta}$ advance arbitrary instantaneous data
from $\theta$ to $\sigma$ by the single-root equations.
Apply \eqref{e:inverse}, translate the free position by
$(t(\sigma)-t(\theta))v$ and apply \eqref{e:pulse}.
The resulting substitution is moderate on inverse moderate
jet balls, uniformly in both times, by Section~\ref{s:slabs}.
Write $\partial_t\state=\mathcal A_r(\state)+\mathcal R_r(\state)$
for the full evolution with single-root part $\mathcal A_r$.
Differentiate $U_{\sigma,\theta}(\state(\theta))$ in $\theta$.
The single-root term cancels, giving
\begin{equation}\label{e:inverse-evol}
 \state(\sigma)=U_{\sigma,0}(\state(0))+
  (T_1-T_0)\int_0^\sigma
       D U_{\sigma,\theta}(\state(\theta))
                         [\mathcal R_r(\state(\theta))]\,\dd\theta .
\end{equation}
The differential includes spatial derivatives. The identity
holds on each receding box since only jets at the same
spatial point enter it.

Use one more derivative on the positions, writing
\[
  \|\state\|_j=\|(\ell,C)\|_{H^{j+1}}+\|(\vd,p)\|_{H^j}.
\]
We check the order of the integrand. In $\mathcal R_r$ the
position rates are algebraic, and the momentum rates use
at most two derivatives of positions and no derivatives of
momenta. All have small coefficients. At a swap $U_{\sigma,\theta}$
is pointwise. At curvature it fixes $C$, changes $(\ell,\vd)$
by functions of $(\ell,\vd,k_Z)$ and adds \eqref{e:changes}
to the momenta with the difference of the two impulses.
The latter also depends only on $(\ell,\vd,k_Z)$ and the fixed
lapse density. Thus the position part of the integrand uses
at most two derivatives of positions and one of momenta.
In the momentum part one more derivative of each is possible
from $D,B_2$ in \eqref{e:changes}. In particular no derivative
of a momentum increment is fed back into the impulse.

Let $E_j$ be the supremum so far in $\|\cdot\|_j$ of the
difference from the pulse. From \eqref{e:inverse-evol} for
$10\le j\le M-3$ we get
\begin{equation}\label{e:trade}
       E_j\le\mbd\delta+e^{-R/P_s}(1+E_{j+2})
\end{equation}
if the initial difference through $C^{j+2}$ is at most $\delta$.
Indeed the initial substitution uses at most two derivatives,
only one in positions. Along the segment to the initial
pulse its coefficients are moderate. In the integrand each
term contains an inactive factor bounded by $e^{-R/P_r}$
on the complex jet balls for fixed $P_r$. The low norms of
the arguments are moderate by \eqref{e:bootstrap}. Apply the
product and composition estimates, bounding each top norm
by the moderate reference norm plus $E_{j+2}$. All moderate
factors including the interval length fit in $P_s=2P_r$
after a fixed enlargement of $P_r$.

Take $j=m+3$ and $M=j+1+l$ with
$l=\lceil 4(1+P_g)P_s\rceil+3$. Interpolation on the boxes
gives
\[
 E_{j+2}\le\mbd E_j^{1-2/l}E_{j+l}^{2/l}
            \le\mbd E_j^{1-2/l} e^{2RP_g/l}
\]
by \eqref{e:rough}. For the first inequality use the extension
above and H\"older in Fourier variables. Thus the last term
of \eqref{e:trade} is at most $e^{-R/(3P_s)}(1+E_j)$.
Absorb and use Sobolev embedding in the four variables.
This proves \eqref{e:transfer} on the line with initial order
$M+1$. The bound improves \eqref{e:bootstrap} by a factor
two for large $R_1$, on the full line interval up to its
endpoints. Continuation proves existence.

Finally apply this estimate first with output order $M+2$
to both solutions, increasing the polynomial of required input
orders. For their difference, replace $\delta$ by the initial
$C^{M+1}$ difference and $E_j$ by the solution difference.
The additive one in \eqref{e:trade} drops out. Indeed on
the segment between the two jets all coefficients now have
moderate derivatives through the required orders, with the
same small factor in the integrand. Integrate the differential
on that segment. Interpolation with \eqref{e:rough-diff}
bounds the last term by $e^{-R/(3P_s)}(E_j+\delta)$, proving
\eqref{e:transfer-diff}. Polarization of the line estimates
for a symmetric $k$-linear map costs at most $k^k/k!$,
a moderate factor. This proves both assertions in the mixed
norms with fixed polynomials $P_0,P_1$. Interior derivatives
at fixed $t$ follow from the equations and the time change,
allowing two spatial orders per additional time derivative.

\subsection{Recovering spatial labels and excluding Killing data}
\label{s:flags}

The small difference of the full and free constraints at a cut
does not immediately give an inverse for the linearized equations.
The full scalar constraint has two more derivatives. We will use
two inverses with different bounds. The first, for the free
system, costs only moderate factors. The second will cost
$\lbd$ and will be applied only after reducing the residual.

\subsubsection{An inverse on the free data}
Write $J^l$ for the jet of spatial order $l$ at a label, with
the maximum norm on ordinary derivatives. We use the density
action on the mixed field $\cV_0$.

\begin{lemma}\label{l:flag}
On any free piece there is a linear differential operator
$D_*$ such that for all spatial vector fields $W$,
\begin{equation}\label{e:flag}
                  W=D_*(\lie_W\cV_0).
\end{equation}
Its order $d$ is at most twice the number of preceding curvature
hits plus a constant. The linearization of
$(\cH_0,-2\cM_0)$ in triangular variables has a differential
right inverse $P_*$ of order at most $d+1$. Both operators have
moderate coefficients with derivatives through any prescribed
polynomial order.
\end{lemma}
\begin{proof}
The ordered diagonal entries of $A=C\cV_0C^{-1}$ are distinct
with moderate reciprocal gaps. For a variation use the vanishing
of the strict upper part of
\[
             C\,\delta\cV_0\,C^{-1}+[E,A],\qquad
                        E=\delta C\,C^{-1}.
\]
This determines the entries of $E$ in the order $13,12,23$
by the gaps, then all diagonal and lower variations. Reverse
the complete preceding word by \eqref{e:scatter} and
\eqref{e:changes}, with speeds from the reflected density
velocities and the same active coefficients. Each inverse
uses at most two derivatives at curvature and none at swaps.
By Lemma~\ref{l:covariance} this recovers the spatial action on
the original coframe and velocity densities without knowing
$\alpha$ separately. Undo the initial coordinate change as well.
The operators can be linearized separately along the known
word. Composing polynomially many such operators uses products
of polynomial length and distributes a polynomial number of
derivatives. Even the number of summands is moderate. The
coefficient bounds follow from Proposition~\ref{p:selection}
applied to the prefixes with the order allowance at the last hit.

On the first piece $u_1=-v_1/(v_1+v_2)$, so we know $Wu_1$.
For $W=a\partial_y+b\partial_z+c\partial_x$ the strict upper
entries of its coframe action in $E$ at $C=I+x e_{12}$ are
\begin{equation}\label{e:gauge}
        E_{12}=c+a_z+xb_z-xa_y-x^2 b_y,\qquad
        E_{13}=a_x+xb_x,\qquad E_{23}=b_x .
\end{equation}
Thus $a_x,b_x$ are known. Form
\[
 \frac{Wu_1}{(u_1)_x}-E_{12}
    =\frac{(u_1)_y}{(u_1)_x}a+\frac{(u_1)_z}{(u_1)_x}b
                   -a_z+x(a_y-b_z)+x^2 b_y .
\]
Take zero through four derivatives in $x$. Terms involving an
$x$ derivative of $a,b$ are known, including its transverse
derivatives. The remaining system for $a,b,-a_z,a_y-b_z,b_y$
is invertible by \eqref{e:wronskian}. Recover $c$ from $Wu_1$.

Under the constant canonical symplectic identification the
formal adjoint of the free constraint differential applied
to $(\varphi,W)$ gives the infinitesimal spatial action plus
$\delta\ell=\varphi\vd$. The latter has zero action on $\cV_0$.
Apply \eqref{e:flag} to recover $W$, subtract its action on
$\ell$, then divide by a nonzero velocity component to recover
$\varphi$. This gives a differential left inverse of the formal
adjoint. Taking its adjoint proves the last assertion, including
preservation of support.
\end{proof}

\subsection{A finite test on approximate Cauchy data}\label{s:finite}
We use ordinary metric variables for the second inverse. Put
\[
 \Pi=V_\gamma(K-I\tr K)\gamma^{-1},\qquad
 \mathcal F_{\rm ADM}=(\cH/V_\gamma,-2\cM),\qquad
 \mathcal L=D_{(\gamma,\Pi)}\mathcal F_{\rm ADM}.
\]
In these variables $\cM_i=\partial_j(\Pi\gamma)^j{}_i-
\Pi^{jk}\partial_i\gamma_{jk}/2$. The adjoint is taken in
coordinate volume. Its kernel on exact data is the space of
Killing initial data \cite{KID}. We need a finite, quantitative
test even on approximate data.

\begin{proposition}\label{p:kid}
Let $r=d+16$ in Lemma~\ref{l:flag}. Suppose the triangular
data on a cut agree with the free data to accuracy $\eta$
through order $4r+40$. For a scalar $n$ and a field $W$ put
$\mathcal N=|J^{r+2}n|+|J^{r+1}W|$. Then
\begin{equation}\label{e:kid}
 \mathcal N\le\lbd\left(|J^r\mathcal L^*(n,W)|
                  +\mathcal N |J^{4r+30}\mathcal F_{\rm ADM}|\right).
\end{equation}
For residual smaller than $1/(2\lbd)$ there is an exact
differential right inverse of $\mathcal L$ of order at most $r$.
Its coefficients and their derivatives through polynomial
orders are bounded by a possibly larger $\lbd$, given the same
triangular bounds through the additional orders.
\end{proposition}

\begin{proof}
Normalize $\mathcal N=1$ and write $\delta$ for the parenthesis
in \eqref{e:kid}, assumed at most one. We keep factors of size
$\lbd$ away from errors of size $\eta$ in the estimate on
tangential derivatives.

\subsubsection*{Formal spacetime jets}
Use time origin at the cut. Determine formal time derivatives
by $\Ric^{(4)}_{ij}=0$ for spatial indices in the gauge
\eqref{e:metric}. The other Ricci components with spacetime
jets through $r+3$ have bounds $\lbd\delta$. Their initial
values are linear combinations of the constraints. With
spatial Ricci zero the Einstein tensor in a normal frame has
$\mathfrak G_{00}=\Ric^{(4)}_{00}/2$,
$\mathfrak G_{0i}=\Ric^{(4)}_{0i}$,
$\mathfrak G_{ij}=\delta_{ij}\Ric^{(4)}_{00}/2$.
The contracted Bianchi equations thus determine time derivatives
of the remaining components from themselves and first spatial
derivatives. Iterate these first-order identities.

For precision, in triangular variables eliminating one time
derivative uses at most two spatial derivatives and a bounded
number of new factors, counting the root exponentials and
$\alpha^{-1}$ as fields. Use the time rules on monomials first,
then distribute spatial derivatives. At total order $l$ this
costs products of $O((l+1)^2)$ factors and at most
$\exp(C(l+1)^C)$ summands. In particular all triangular jets
needed here agree up to $\eta$ with free evolution, since
every omitted term at the cut has an inactive exponential.
Ordinary metric and inverse jets can cost $\lbd$ by individual
lengths. The linear Bianchi recursions multiply polynomially
many such factors, still costing $\lbd$. The orders used are
covered by the hypotheses.

Denote the covariant second form by $K^\flat=\gamma K$.
The symplectic image of the adjoint in these variables gives,
through $r$ spatial derivatives,
\begin{equation}\label{e:kid-equations}
 \begin{aligned}
 2nK^\flat+\lie_W\gamma&=O(\lbd\delta),\\
 \nabla^2 n+n\big(-\Ric_\gamma-(\tr K)K^\flat
                         +2\gamma K^2\big)+\lie_W K^\flat
                   &=O(\lbd\delta).
 \end{aligned}
\end{equation}
For the shift this follows by integration by parts. For the
lapse use the spatial equations with densitized lapse fixed.
Subtracting the variation of lapse in the Hamiltonian contributes
only a multiple of the residual, since that variation is
$n\tr(\gamma^{-1}\delta\gamma)/2$. Conversions between the
two sets of variables and their differentials cost $\lbd$.

Extend the vector field $X=\sigma\partial_t+W$, initially
$\sigma=n/N$, by
\[
       \partial_t\sigma=-\sigma\partial_t\log N-W\log N,\qquad
       \partial_t W=N^2\gamma^{-1}\dd\sigma .
\]
Then $h=\lie_X\g$ has zero time components, and the initial
$h_{ij},(2N)^{-1}\partial_t h_{ij}$ are the left sides of
\eqref{e:kid-equations}. In the latter equality use
$\partial_t(N\sigma)=-WN$ and
$\partial_t W=N\nabla n-n\nabla N$ initially.
By naturality the linearized spatial spacetime Ricci operator
on $h$ is $O(\lbd\delta)$ from the Ricci estimate. With
$h_{t\mu}=0$ it determines $\partial_t^2 h_{ij}$ with coefficient
$1/(2N^2)$. Other terms have at most two spatial derivatives
or one time and at most one further derivative. Induction gives
\begin{equation}\label{e:killing}
                    |J^r_{t,\xx}\lie_X\g|\le\lbd\delta .
\end{equation}
All jets of $X$ used here are bounded by $\lbd$ by their
first-order recursions.

\subsubsection*{A spacelike curvature level}
Use $I=R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}$ in the formal
spacetime. At the cut, through spacetime order $r-2$,
\begin{equation}\label{e:kretschmann}
 N^4 I=4\left(\sum_i v_i^2(v_i-\textstyle\sum_j v_j)^2+
                      \sum_{i<j}v_i^2v_j^2\right)+O(\eta)
\end{equation}
with free evolution on the right. Indeed in the triangular
orthonormal frame the scaled brackets and scaled derivatives
$Ne_i$ of the logarithms and velocities are small, and $NK$ is
diagonal up to small errors. Use Gauss and Codazzi for the
spatial and one-normal terms of $N^2\operatorname{Riem}$, then
$\Ric^{(4)}_{ij}=0$ for the two-normal terms. The leading
sectional entries are $v_i v_j$ and $v_i(\sum v_j-v_i)$ up
to curvature sign. This computation avoids individual inverse
lengths on the errors.

The leading polynomial is positive with moderate reciprocal,
and $\partial_t\log I=-4\sum_i v_i+O(\eta)$ has moderate
reciprocal. The level through the point has a formal graph
$t=\phi(\xx)$ with moderate derivatives, spacelike by smallness
of $a=N^2\gamma^{-1}$. In high-order implicit differentiation
each internal vertex of the chain rule consumes an explicit
derivative or has at least two children after moving the linear
implicit term to the left. Thus the number of factors is
$O(l+1)$ in order $l$.

We record the graph formulas for later use. Put $p=\dd\phi$,
$q_*=1-p^tap$, $V=NK$. For the unit normal
$(\partial_t+ap)/(N\sqrt{q_*})$ the metric and covariant
second form, with ambient fields evaluated on the graph, are
\begin{equation}\label{e:graph}
\begin{aligned}
 \bar\gamma&=\gamma-N^2p p^t,\qquad
 N^2\bar\gamma^{-1}=a+ap p^ta/q_* ,\\
 \frac{\sqrt{q_*}}{N}\bar K^\flat_{ij}
   &=\frac{(\gamma V)_{ij}}{N^2}+\phi_{ij}
        +p_i\partial_j\log N+p_j\partial_i\log N
        +p_i p_j\partial_t\log N-\Gamma^k_{ij}p_k\\
   &\hspace{4mm} -p_i V^k{}_j p_k-p_j V^k{}_i p_k
        -p_i p_j a^{kl}\partial_l\log N\,p_k .
\end{aligned}
\end{equation}
These follow by differentiating the graph tangent fields.
Since $\sqrt{\det\bar\gamma}=\alpha N\sqrt{q_*}$,
the mixed density on the level satisfies
\begin{equation}\label{e:level}
              \bar{\cV}=\sqrt{\det\bar\gamma}\,
                   \bar\gamma^{-1}\bar K^\flat=\cV_0+O(\eta)
\end{equation}
in label coordinates through order $d+3$. To check the only
potentially large connection term, write
\begin{equation}\label{e:wedge}
 2a^{il}\Gamma^k_{lj}=
       N^2\gamma^{il}\gamma^{kh}
       (\partial_l\gamma_{hj}-\partial_h\gamma_{lj})
                                     -N^2\partial_j\gamma^{ik}.
\end{equation}
The inverse metrics in the first term enter by their second
exterior power, bounded by $\mbd e^{-2\ell_2-2\ell_3}$.
The metric derivative costs $\mbd e^{2\ell_1}$, so the product
with $N^2$ costs $\mbd e^{4\ell_1}$, small on a cut. Expand
the exterior power in the triangular frame before differentiating.
The last term is small by differentiating $a$. The ambient
upper entries in \eqref{e:mixed} are small and the free lower
matrix is independent of time, proving \eqref{e:level}.

By \eqref{e:killing} and naturality, $X\log I=O(\lbd\delta)$
through order $r-2$. Decompose $X$ into the field tangent to
the graph with label components $W_L$ and a multiple of
$\partial_t$. That multiple is $(X\log I)/\partial_t\log I$,
of size $\lbd\delta$ with its jets. Thus
\begin{equation}\label{e:level-killing}
    \lie_{W_L}\bar\gamma=O(\lbd\delta),\qquad
    \lie_{W_L}\bar{\cV}=O(\lbd\delta)
\end{equation}
through order $d+2$. Indeed varying the ambient metric by
\eqref{e:killing} on the fixed graph is equivalent to moving
the graph by the infinitesimal diffeomorphism. The transverse
remainder costs $\lbd\delta$ by \eqref{e:graph}, which uses
one metric and two graph derivatives.

\subsubsection*{Control of label derivatives}
The level density has simple eigenvalues near those of
$\cV_0$. Choose right eigenvectors $E_i$ so that $CE$ has
diagonal one, using the ambient coframe on the graph.
Then $CE$ is unit lower triangular up to small errors.
Indeed triangular solution gives this basis for the free
matrix with moderate inverse. Perturb by \eqref{e:level}
using the rank-one spectral projectors on circles of inverse
moderate radius. This gives moderate bounds for $E,E^{-1}$
and their derivatives. The eigenvectors are orthogonal for
$\bar\gamma$. Their lengths $\chi_i$ satisfy
\begin{equation}\label{e:lengths}
                 \chi_i^2/e^{2\ell_i}=1+O(\eta)
\end{equation}
through order $d+2$. Multiply
$\bar\gamma E=E^{-t}\diag(\chi_i^2)$ by $C^{-t}$ and compare
diagonal entries. On the left the error from $e^{2\ell_i}$
is at most $N^2\mbd$, and the multiplier on the right is the
diagonal entry of $(CE)^{-1}$, equal to one up to a small
error. This proves \eqref{e:lengths} and moderate bounds on
all logarithmic derivatives of the lengths in question.

An infinitesimal symmetry as in \eqref{e:level-killing} preserves
the normalized eigenvectors $E_i/\chi_i$ to accuracy $\lbd\delta$.
One may differentiate the eigenvector equations using the gaps
for the two transverse components and the unit length condition
for the parallel component. The density factor scales all
eigenvalues equally. Multiplying these commutator equations by
$\chi_i$ gives
\[
          \partial_{E_i}W_L=\partial_{W_L}E_i-
                       (W_L\log\chi_i)E_i+O(\lbd\delta)
\]
through order $d+1$. The coefficients of $W_L$ are now moderate.
Inverting $E$ and differentiating successively gives
\[
     |J^{d+1}W_L|\le\mbd |W_L|+\lbd\delta,\qquad
     |J^d\lie_{W_L}\cV_0|\le\eta |W_L|+\lbd\delta
\]
by \eqref{e:level} and \eqref{e:level-killing}. Apply
\eqref{e:flag} and absorb the small term to obtain
$|W_L|\le\lbd\delta$ and the same bound for its first derivatives.

We now have $X$ and its three graph derivatives to this accuracy,
including the transverse component from the curvature identity.
The normal-tangential and normal-normal equations in
\eqref{e:killing} determine the remaining derivative. Returning
to the original cut costs at most $\lbd$. Finally the first
equation of \eqref{e:kid-equations} determines $\nabla^2 W$
from derivatives of the symmetric gradient and a curvature
term linear in $W$, by adding two cyclic permutations and
subtracting the third. The second determines $\nabla^2 n$
from first jets. Induct to order $r+1$ for $W$, then $r+2$
for $n$. This proves \eqref{e:kid}.

For residual below the stated threshold, the matrix $A$ sending
$(J^{r+2}n,J^{r+1}W)$ to $J^r\mathcal L^*(n,W)$ has least
singular value at least $1/(2\lbd)$. The rows of
$(A^tA)^{-1}A^t$ for the undifferentiated variables give a
differential left inverse. Take its formal adjoint. Derivatives
of the matrix inverse cost products of polynomially many
$\lbd$ factors, which proves the remaining bounds.
\end{proof}

\subsection{Solving the constraints on a cut}\label{s:constraints}

Here we combine the two differential inverses with a divergence
operator gaining derivatives. The supports will be important.
For related constructions of vacuum data and supported solution
operators see \cite{CD,CIP,CM,MOT}.

\begin{proposition}\label{p:splice}
On a cut let $\state_f$ be the prescribed free data. Work on
a cube of inverse moderate side in the neighbourhood of the
estimates. For any prescribed polynomial order $m\ge16$ the
following operations are possible, smoothly in the parameters,
with bounds in mixed norms.
\begin{enumerate}
\item There are exact smooth vacuum data on the half cube at
distance at most $\eta$ from $\state_f$ through order $m$.
\item Suppose two smooth exact data sets have distance at most
$\epsilon_R\le\exp(-R/P_e)$ from $\state_f$ through a sufficiently
large polynomial order $M$. There are exact data agreeing with
the first near the outer faces and the second on a prescribed
inner concentric cube, at distance at most
$\mbd\epsilon_R+\eta$ from $\state_f$ through order $m$.
The inverse collar width and inverse inner side may be any
moderate sizes.
\item The second operation can be switched on by a smooth
scalar $0\le\theta\le1$ with moderate derivatives, returning
the first data at zero and the full splice at one. Intermediate
data are exact and still agree with the first near the outside.
\end{enumerate}
The polynomial in the final small error is independent of $m$
and the inverse sizes. In splicing it may depend on $P_e$.
The input order $M$ may depend on all these choices.
\end{proposition}

\begin{proof}
Use first $\mathcal F=(\cH,-2\cM)$ in triangular variables.
On the jet neighbourhood of the cut, $\mathcal F-\mathcal F_0$
has small coefficients with the required derivatives, where
$\mathcal F_0=(\cH_0,-2\cM_0)$. This follows from the pointwise
formula \eqref{e:brackets} and the upper entries of
\eqref{e:mixed}. Start at $\state^{(0)}=\state_f$ in the
first case. In the second use scalar cutoff interpolation of
the triangular data with a fixed fraction of the collar left
on either side. Products of rescaled Gevrey cutoffs have
moderate derivatives in all prescribed orders. Thus both the
initial residual and the distance from $\state_f$ are small,
allowing two derivatives for taking the residual. In the second
case the residual is supported strictly inside the collar.

\subsubsection*{Differential corrections}
With $P_*$ from Lemma~\ref{l:flag}, of order $d_0$, iterate
\[
        e_i=\mathcal F(\state^{(i)}),\qquad
        \state^{(i+1)}=\state^{(i)}-P_*e_i .
\]
Agreement outside the initial residual support persists. With
successively decreasing orders we have
\begin{equation}\label{e:residual}
     \|e_{i+1}\|_{C^l}\le e^{-R/P_a}\|e_i\|_{C^{l+d_0+2}} .
\end{equation}
Indeed subtract $D\mathcal F_0(\state_f)P_*e_i=e_i$ and integrate
the differential difference on the correction segment. If
the initial errors are bounded by $e^{-R/Q}$ with $Q$ also
covering the inactive factors, keep the distance to $\state_f$
at most $e^{-R/(2Q)}$. Each correction costs $\mbd\|e_i\|$
with loss $d_0$. The segment stays within $2e^{-R/(2Q)}$,
so the differential difference has small coefficients and
$P_a=4Q$ suffices for large $R_1$. Sum the corrections to verify
the assumed distance. For parameter derivatives apply the
product rule after subtracting the identity, so the small
difference persists. Hence for any prescribed polynomials
$Q_t,l_t$ one obtains smooth approximate data $\widehat\state$
with residual at most $e^{-RQ_t}$ in $C^{l_t}$ while keeping
the triangular error small. This takes only polynomially
many iterations and input orders. We may ask for this accuracy
also on $\mathcal F_{\rm ADM}$ by allowing for division by
$V_\gamma$, which costs $\lbd$.

\subsubsection*{A supported inverse modulo a gain of one order}
Use $(\gamma,\Pi)$ and $\mathcal L$ of
Proposition~\ref{p:kid} at $\widehat\state$.
The working support is a closed cube strictly inside the domain
in the first case. In the second it is the closed region
between two concentric cubes inside the collar, containing
the residual support in its interior. Use full-space Sobolev
norms with these supports and set
\[
   \mathcal Y_s=H^s\oplus H^s,\qquad
   \mathcal X_s=H^{s+2}\oplus H^{s+1}
\]
with the respective source and unknown multiplicities.
We construct
\begin{equation}\label{e:parametrix}
   E:\mathcal Y_s\to\mathcal X_s,\qquad
   \mathcal LE=I-\mathcal K_1,\qquad
   \mathcal K_1:\mathcal Y_s\to\mathcal Y_{s+1}
\end{equation}
preserving the working support, with bounds $\lbd$ through
polynomial orders.

For a smooth unit-integral bump $\rho$ use the segment formula
\begin{equation}\label{e:divergence}
 \int B_\rho f\cdot w
   =\int f(y)\rho(z)\int_0^1
         (z-y)\cdot w(ty+(1-t)z)\,\dd t\,\dd y\,\dd z .
\end{equation}
Its divergence is $f-\rho\int f$. For a cube take any inner
bump. For concentric cubes of half sides $a<c$ centred at zero,
partition inputs smoothly into eight sign choices, selecting
the actual sign whenever $|y_i|\ge a/2$ in coordinate $i$.
Place each bump with the selected signs and all coordinate
magnitudes strictly between $a$ and $c$. Some coordinate of
$y$ has magnitude at least $a$ and retains this lower bound
along the whole segment. Thus the resulting operator with
components $B_i$ preserves support and has divergence the
identity modulo finite rank terms with smooth outputs.

For completeness, $B_\rho:H^s\to H^{s+1}$ on bounded supports.
Its Fourier integrals are sums of
$\int_0^1\widehat F(t\xi)\widehat G((1-t)\xi)\,\dd t$,
where $F$ is the input or a coordinate times the input and
$G$ comes from the bump in the same way. Below $1/2$ use the
input $L^1$ norm and rapid decay of the bump. Above $1/2$ use
Cauchy--Schwarz with weight
$(1+|\xi|)(1+(1-t)|\xi|)^{-2}$. Its integral in $t$ is uniformly
bounded, also after $\xi=\zeta/t$. Thus after putting the
weight inside the integral, squaring and changing variables
in the integral of the weighted square, one gains the extra
derivative in $L^2$. The factor for the remaining $s$ powers
is at most $2^s$. Constants are moderate for polynomial orders
using Gevrey bumps of inverse moderate widths. Translation
conjugation of \eqref{e:divergence} simply translates the bump.
It is smooth in operator norm with this gain. We use compact
input cutoffs equal to one near the support when extending
to full spaces.

For a scalar $f$, the symmetric array
$S_{ij}=(B_iB_j+B_jB_i)f/2$ has
$\partial_i\partial_j S_{ij}=f$ modulo smooth finite rank terms.
For a vector $g$ use
\[
  T_{ikj}=(B_iB_k+B_kB_i)g_j/2,\qquad
  D_{ij}=\partial_k(T_{ikj}+T_{jki}-T_{ijk}).
\]
Then $D$ is symmetric and $\partial_iD_{ij}=g_j$ modulo such
terms by cancellation of the last two. The second-order part
of the scalar equation in the metric variation $h$ is
$A^{ij,kl}\partial_i\partial_j h_{kl}$ with
\[
        A^{ij,kl}=V_\gamma
          (\gamma^{ij}\gamma^{kl}-\gamma^{i(k}\gamma^{l)j}).
\]
This is invertible as a matrix on symmetric arrays by trace
decomposition. Use $h=A^{-1}S$. Derivatives hitting the
coefficient leave at most one on $S$. The principal momentum
term in the variation $\pi$ of $\Pi$ is
$-2\gamma_{jk}\partial_i\pi^{ik}$, so take $\pi=D$ with vector
input $-\gamma^{-1}g/2$ for the covector source $g$. All other
terms have at most one derivative of $h$ and none of $\pi$.
This proves \eqref{e:parametrix}. Extend $\mathcal K_1$ to
full spaces by this explicit smoothing remainder including
the finite rank terms, with compact coefficient cutoffs.
The identity is needed only on the working support.

\subsubsection*{Exact correction}
Take the residual small enough for the differential right
inverse $P$ of order $r$ in Proposition~\ref{p:kid}. Then
\begin{equation}\label{e:right}
   \mathcal R=E\sum_{i=0}^{r+1}\mathcal K_1^i+
                           P\mathcal K_1^{r+2}
\end{equation}
is an exact right inverse from $\mathcal Y_s$ to $\mathcal X_s$
by telescoping. Each factor has bounds $\lbd$ in the required
orders and there are polynomially many factors. Extend the
coefficients of $P$ with cutoffs on a neighbourhood where
the same bounds hold. For the collar this is possible on
both sides since the data are exact outside the interpolation
and still satisfy the cut estimates. Translation conjugation
of the full-space operators is smooth.

Set $s=m+4$, let $e$ be the residual of $\mathcal F_{\rm ADM}$
and let $\mathcal Q(U)$ be its nonlinear remainder beyond
$\mathcal L$ for corrections $U=(h,\pi)$. For splicing take
$\chi=1$ on the working support with compact support where
the coefficients are defined. For the first case take $\chi$
supported inside the working cube and equal to one near the
concentric half cube. Solve
\begin{equation}\label{e:solve}
                 U=-\mathcal R\big(\chi(e+\mathcal Q(U))\big).
\end{equation}
Iterates from zero have the prescribed support. In the second
case the nonlinearities vanish off that support, so the full
constraints hold everywhere. In the first case they hold
wherever $\chi=1$. On the full spaces with cutoffs we have
\[
 \|\chi(\mathcal Q(U)-\mathcal Q(V))\|_{\mathcal Y_s}
     \le\lbd(\|U\|_{\mathcal X_s}+\|V\|_{\mathcal X_s})
                                      \|U-V\|_{\mathcal X_s}
\]
in a ball of radius $1/\lbd$, decreasing the radius as needed.
This follows from the orders of the equations, the Sobolev
product rule and the lower bound on the least metric eigenvalue.
Inverse matrices and the volume density cost $\lbd$ by the
chain rule with $O(s+1)$ factors per term. Thus \eqref{e:solve}
is a contraction for small enough $e$, with solution bounded
by $\lbd\|\chi e\|_{\mathcal Y_s}$.

The implicit function theorem applied to the translation
conjugate of \eqref{e:solve} shows that the translated solution
depends smoothly on translation in $\mathcal X_s$, by uniqueness
in the full-space ball. This gives smoothness through the
support boundary. The same argument applies jointly to the
parameters. For the quantitative mixed bounds take up to
$m$ parameter derivatives retaining the full Sobolev order.
The inverse of the linearized fixed point equation has norm
at most two by contraction. Each term after implicit
differentiation contains a derivative of the residual, possibly
of order zero. In order $j$ it uses $O(j+1)$ multilinear and
operator factors with bounds $\lbd$, and there are at most
$\exp(C(j+1)^C)$ terms. Conversion to triangular variables and
embedding through order $m$ cost another $\lbd$.

In choosing orders, first fix $m$ and the cut bounds. The order
$r$ and threshold in \eqref{e:kid} are fixed. Equations
\eqref{e:parametrix}--\eqref{e:solve} require background bounds
through only a further polynomial order since $\mathcal K_1$
is used at most $r+2$ times in \eqref{e:right}. These large
bounds need just a small triangular error in those orders.
Choose $l_t$ above these orders and $Q_t$ large enough for
the threshold, contraction and all logarithmic costs divided
by $R$, leaving an extra factor $e^{-R}$. Now use
\eqref{e:residual} to this accuracy. This determines the
polynomial input order.

Finally, for the scalar interpolation let $E_0$ be the outer
data and $S$ the exact splice, leaving a spare outer strip.
Apply the same two corrections starting at
$E_0+\theta(S-E_0)$ in triangular variables. The residual has
support in an interior cube. Use a slightly larger closed
interior cube as working support, with $\chi$ one on it. At
$\theta=0,1$ the starting residual vanishes, so every correction
vanishes. This costs one further polynomial in the input
orders and proves the proposition.
\end{proof}

\section{A vacuum solution with infinitely many transitions}\label{sec:limit}

We first obtain a solution on shrinking spatial regions
in the coordinates used for the equations. We then find
a surface whose normal geodesics stay in these regions and
reach the singularity in a common proper time.

\subsection{A smooth family with an infinite past}\label{s:assembly}

We assemble the local solutions. A later change of data will
travel through earlier interfaces by vacuum evolution on regions
of exact agreement. Each interpolation of constraint data can
then be made once, independently of how many later transitions
are included.

\begin{theorem}\label{t:local}
For an arbitrarily small prescribed volume loss there is a
common initial cube and a smooth family of vacuum developments
there on an open ball of analytic inputs. The initial time
$t_0$ is fixed. For each input, a compact set of terminal labels
of relative coordinate volume greater than one minus that
loss has vertical lines extending to $t=\infty$, with open
neighbourhoods at every finite stage. On the slab of hit $i$,
the triangular fields differ from the corresponding pulse by
$\eta$ through mixed order $m_i$. The $m_i$ can majorize any
fixed polynomial in $L_i^{\rm hit}$ chosen before the construction.
The estimates hold on tubes of radii $1/\mbd$ and in a parameter
neighbourhood for each finite part. The starting data and every
finite active region depend smoothly in all finite norms on
the inputs. For fixed grid and matching data the finite
constructions converge without passage to a subsequence.
\end{theorem}

\begin{proof}
Use a finite sequence of increasing analytic radii, all larger
than the radius needed for the estimates on the profiles.
Inclusions from larger radii into smaller ones are compact
by Taylor truncation. Call the first three $\rho_0<\rho_1<\rho_2$.
Make the estimates in $E_{\rho_0}$ with room around a smaller
ball in $E_{\rho_1}$. The gap between these radii allows
smooth cutoffs for tests on the parameters.

\subsubsection*{Spatial margins}
For brevity put $L_i'=L_i^{\rm hit}$. Take a nested dyadic grid
in the changed labels with side and face margin
\begin{equation}\label{e:grid}
       h_i=2^{-\lceil(L_i')^p\rceil},\qquad
       \beta_i h_i,\qquad \beta_i=\beta/(1+i)^2 .
\end{equation}
Take $p$ sufficiently large for the finite neighbourhoods in
Section~\ref{s:slabs}. At each level exclude points within the
face margin of the grid planes. The total loss in the working
box is at most $C\sum_i\beta_i$ by counting planes. Choose
$\beta$ small. Use the arithmetic and finite rational tests with
strict margins, also allowing a further fixed relaxation of
each test. Their total losses can be made arbitrarily small,
uniformly in the inputs, by Sections~\ref{s:geometry} and
\ref{s:selection}. We may use compact finite conditions with
room in the relaxed ones. In particular one can require the
bounds on absolute ratios of derivatives as closed inequalities,
including for every nonzero derivative polynomial. A zero
value would then force every derivative up to the degree to
vanish, which is impossible. Finite digit conditions with a
fixed number of extra digits give closed subintervals inside
the required branches by \eqref{e:ends}. Equivalently one can
use measurable strict tests and take compact subsets at the end.

Choose a first grid cube, called the root, in the interior
where the central input has arbitrarily large retained fraction.
This follows by averaging, with boundary cubes discarded.
After this choice the tail of the volume bounds is uniformly
small even relative to this cube, by taking a sufficiently
late finite truncation. For a compact part of the central
successes the finitely many earlier tests persist with relaxed
margins for all inputs in a smaller open ball. The grid exclusions
are fixed. For each input remove its own remaining tail of
failures. This gives the asserted large fraction in the same
root. The same argument will be used for finitely many smaller
sets of fixed positive volume after they have been chosen.
Input-ball smallness in this argument does not enter any
lower bound on the neighbourhoods for the differential estimates.

\subsubsection*{Where each cube is used}
For a cube $D$ at level $i$ inside the root let $G_D$ be the
set of parameters in the smaller $E_{\rho_1}$ ball with a good
terminal label in $D$, including the grid margins. Use all
good labels here. Omit empty cubes. For a child $D'$ of $D$,
$G_{D'}\subset G_D$ and every point of the child is at distance
at least $\beta_i h_i-h_{i+1}$ from the parent faces. This is
greater than $7\beta_i h_i/8$ for large $R_1$. Set
\[
      s_i=\exp(-(L_i')^q),\qquad
      d_D(\aaP)=\inf_{\aaP'\in G_D}\|\aaP-\aaP'\|_{\rho_0}
\]
for sufficiently large fixed $q$, with $16s_{i+1}<s_i/10$.
On $d_D<16s_i$ the finite word through the next hit and the
estimates hold on the double cube with relaxed bounds. Indeed
compare with the witnessing good label and parameter using
the radii of Section~\ref{s:slabs}. The word is uniquely
determined at the spatial centre, so the finite prescriptions
agree on overlaps. Use the exit cut
\begin{equation}\label{e:cuts}
       T_D= F_D(s^{\rm hit}_i+s^{\rm hit}_{i+1})/2
\end{equation}
where $F_D$ is the finite coefficient on this gap and the
unshifted hit times are evaluated at the spatial centre.
Use the parent exit as entry and the common earlier cut $t_0$
at the root. The latter is possible by restricting the ball
about the central input, since the first gap has a margin
of order $R_1^2$. By \eqref{e:actual-line} and the finite
neighbourhood bounds both endpoints are valid on the cube,
with moderate parameter derivatives. The same free data
occur on each side of every common cut. We take $p,q$ large
enough that the scale at each preceding hit is within a factor
two of that at a witnessing label and parameter throughout
these neighbourhoods.

There is a smooth scalar $\theta_D$ on $E_{\rho_0}$ equal to
one for $d_D\le s_i$ and zero for $d_D\ge2s_i$, with moderate
derivatives. Indeed cover $G_D$ by a net of mesh $s_i/10$
in the weaker norm with centres in $G_D$. At most
$\exp(C(1+|\log s_i|)^4)$ centres suffice by Taylor truncation
and quantization in the two radii. Sum nonnegative smooth
bumps of the squared distances from these centres divided
by $s_i^2$, equal to one up to $(6/5)^2$ and zero above
$(3/2)^2$. Apply a smooth scalar function with values in
$[0,1]$ equal to zero near zero and one from one onwards.
Fixed Gevrey cutoffs give the claimed derivative bounds.
Thus no regularity of $G_D$ is needed. Enlarged child parameter
sets are strictly inside the parent plateau.

\subsubsection*{Preparation of the cuts}
Choose polynomially growing integers $m_i$ in $L_i'$ satisfying
the requested lower bound, $m_i\ge16$ and $m_i\ge4r_i+40$
for the orders in Proposition~\ref{p:kid} on the adjacent cuts.
Take
\[
             m_{i+1}\ge m_i+\lceil P_1(\lambda)\rceil+2
\]
for every possible scale at level $i$, with $P_1$ from
Theorem~\ref{t:transfer}. A polynomial of sufficiently large
degree and prefactor, at least quadratic, suffices. All orders
in the following finite preparations are then polynomial in
$L_i'$. We use $\mbd_i,\eta_i$ for the bounds \eqref{e:sizes}
at this level. The total retreat needed for the transfers is
much less than $\beta_i h_i/100$.

Prepare smooth vacuum data $D_{\rm in}$ at entry on each
cube by the first assertion of Proposition~\ref{p:splice},
using its double cube. Evolve forward in $t$ through the
slab to give $D_{\rm out}$. Use $d_D<16s_i$ for the entry
and $d_D<12s_i$ for the forward estimates, applying the line
argument of Theorem~\ref{t:transfer} on balls of radius at
most $s_i$ with room to spare. The differences from the
prescribed free data at the cuts are $\eta_i$ through the
orders required below, by the endpoint estimates.

For each child $D'$ splice $D_{\rm out}$ to $D'_{\rm in}$
in the collar between distances $\beta_{i+1}h_{i+1}/8$
and $\beta_{i+1}h_{i+1}/2$ from the child faces. Leave room
for the scalar interpolation in Proposition~\ref{p:splice}
with $\theta_{D'}$. Thus on the parameter plateau there is
exact agreement with $D'_{\rm in}$ on the child trimmed by
the latter distance. Make the operations on $d_{D'}<8s_{i+1}$
and extend changes by zero. Different child supports are
disjoint. Write $\widehat D_{\rm out}$ for the modified exit.
Its error through order $m_{i+1}$ is $\eta_i$.

There is no iteration of the input order requirement of
Proposition~\ref{p:splice} to infinite depth. Only the two
separately prepared data sets at a single interface are spliced.
For each $D_{\rm in}$ take the larger of its incoming splice
requirement and its outgoing requirement plus one transfer
loss. The polynomials in the starting small errors of these
data are independent of those orders. This fixes the orders
before taking $R_1$ large, with all constants uniform in the
choice of backgrounds in Proposition~\ref{p:selection}.

\subsubsection*{Propagation of later changes}
Stop at level $k$. Write $T_D^k$ for the modified entry, taking
$T_D^k=D_{\rm in}$ at the last level. At each earlier level
prescribe at exit, in triangular variables,
\begin{equation}\label{e:backward}
        \widehat D_{\rm out}+
           \sum_{D'\ {\rm child}}\big(T_{D'}^k-D'_{\rm in}\big)
\end{equation}
and evolve backwards. Extend the differences by zero in both
space and parameter. To justify this by induction, the exit
differs from $D_{\rm out}$ only in child cubes. By the face
margins and finite propagation, the resulting entry change is
supported at distance greater than $\beta_i h_i/2$ from the
faces of $D$. In the outer part use the original forward
solution on the common region of agreement to extend the
entry smoothly. The change also vanishes for $d_D>2s_{i+1}$,
since all children are then absent. Hence the backward operation
can be made on $d_D<8s_i$ and estimated on $d_D<4s_i$, with
the change zero near this latter boundary. On the support of
each summand in \eqref{e:backward} the preceding splice was
complete in space and parameter. Thus the sum simply replaces
$D'_{\rm in}$ by exact vacuum data there, and is exact elsewhere
as well. The slabs match smoothly on common cores by uniqueness
in the same gauge.

Let $e_D$ bound the mixed $C^{m_i}$ error from the pulse on
the slab, including the entry, on the cube trimmed by
$\beta_i h_i/16$ with the entry extension just described.
Taking maxima on disjoint supports gives
\begin{equation}\label{e:recurrence}
                 e_D\le \eta_i+\mbd_i\max_{D'} e_{D'} .
\end{equation}
The terminal estimate uses just the first term. In this
inequality one takes suprema along the parameter intervals
of the transfer estimate. A nonzero child change at a parameter
is estimated there using its own next intervals. Along a chain
of nonzero terms the successive parameter changes thus have
sizes at most $s_i,s_{i+1},\ldots$. By their geometric sum,
a witnessing parameter and good label in the last cube lie
within $8s_i$ and the double spatial cube at every visited
level. This includes a last additive error. Consequently all
scales on the chain compare with those on a single actual
history, with fixed factors independent of path length.

To verify the smallness required at each application of
Theorem~\ref{t:transfer}, expand \eqref{e:recurrence} as maxima
of sums over paths. The contribution of level $l\ge i$ is at most
\[
           \exp\!\left(P(L_l')-R_{j(l)}/P(L_l')\right)
\]
including all preceding moderate factors. If $h=j(l)-j(i)$,
then $R_{j(l)}\ge4^{\lfloor h/2\rfloor}R_{j(i)}$,
$L_l'\le C(L_i'+h)^3$ and there are at most
$C(1+j(i)+h)^2$ hits at that era. Reserve half the exponential
growth in $h$ to dominate any fixed power of $1+h$ and sum
the remaining tail. The result is bounded by
$\exp(-R_{j(i)}/P'(L_i'))$ uniformly in $k$. The same envelope
bounds the initial error before each backward transfer. The
amplification and additive error bounds in its proof were
fixed using only the bootstrap threshold $e^{-\sqrt R}$.
Thus the envelope can be chosen before increasing $R_1$,
which closes the induction.

\subsubsection*{Convergence from the far end}
Compare truncations at $k$ and $k'>k$. At level $k$ their
entry difference is bounded by $\eta_k$ in order $m_k$.
At every earlier exit the prepared term in \eqref{e:backward}
cancels. The mixed $C^{m_i}$ difference $a_D$ on the slab
therefore satisfies
\[
                 a_D\le\mbd_i\max_{D'}a_{D'}
\]
by \eqref{e:transfer-diff}, with the entry difference used
at the last level. There is no summation over children since
the supports are disjoint. Exactly the path bound used for
\eqref{e:recurrence} now contains only the last contribution.
It is at most
\begin{equation}\label{e:remote}
       \max_{\rm paths}\exp\!\left(P(L_k')-
                      R_{j(k)}/P(L_k')\right)
                   \longrightarrow0 ,
\end{equation}
uniformly in $k'>k$, since $j(k)\ge c k^{1/3}$. This argument
also allows arbitrary changes at the final entries obeying
the same support, constraint and smallness bounds.

For any higher fixed order $s$ choose a fixed level $l$
with $m_l>s+10l+20$. We already have convergence there in
that order $m_l$. Across the finite chain back to the root
the ordinary difference estimates in Section~\ref{s:transfer}
cost fewer than ten orders per interface. Indeed $C^{r+1}$
data give $H^r$ frame bounds on parameter lines, the difference
energy uses one further derivative of the reference solution,
and embedding in four variables costs three derivatives.
At these fixed scales arbitrary finite constants suffice.
The low bounds are uniform by \eqref{e:recurrence}, and all
prepared data and splices on this finite tree have locally
bounded derivatives of every order. Shorten the parameter
intervals about the parameter in question if needed. The
varying terms in \eqref{e:backward} are interior replacements
without differentiated cutoffs. Polarization gives local
convergence in the multilinear operator norms, and integration
on parameter segments identifies the derivatives. Time
derivatives follow from the equations. The smooth vacuum
limit satisfies the matching identities and the same bounds.

\subsubsection*{The region of development}
Use at entry the open cube trimmed by $5\beta_i h_i/8$.
Shrink it during the slab at constant speed strictly above
the light speed bound with additional trim below
$\beta_i h_i/16$. Continue across the exit only through the
open child entries on full plateaux. Every retained label
stays at distance at least $\beta_i h_i/4$ from the lateral
faces, with the smaller neighbouring margin at a cut. Each
finite history persists for a parameter neighbourhood.
Time tends uniformly to infinity with the level. A causal
curve moving to smaller $t$ cannot reach a lateral face and
enters the preceding cube at a cut. On each finite stretch
bounded speeds give extension to the initial slice unless the
curve has already crossed it. Include a short regular development
on the other side of that slice with faces receding away from
it. This gives a connected globally hyperbolic region with the
initial open cube as Cauchy surface. Taking compact subsets
of good labels as above proves the theorem.
\end{proof}

\subsection{Derivative estimates at increasing orders}\label{s:orders}

We record a stronger regularity estimate for use in varying
the physical data. The derivative orders may grow as a small
power of the scale $R$, even when the incidence direction
varies. It matters here that the order lost in passing through
a slab is \emph{additive} and that an interface is prepared
only once.

\begin{proposition}\label{p:orders}
For some $\theta>0$ the estimate of Theorem~\ref{t:local}
can be imposed through mixed order $\lfloor R^\theta\rfloor$
on every slab. In particular the error is at most
$\exp(-R/P(\lambda))$ with $\lambda=1+\log R$. The free and
pulse fields, including all previous free pieces on the word,
have derivatives through order $m\le R^\theta$ bounded by
$\exp(P(\lambda+m))$. This latter estimate includes reciprocal
active coefficients and the coefficients of the linearized
direct and inverse substitutions.
\end{proposition}

\begin{proof}
First keep the requested order $m$ as a separate variable.
In the preceding estimates distinguish three bounds
\[
 B_m=\exp(P(\lambda+m)),\qquad
 \eta=\exp(-R/P(\lambda)),\qquad
 H_m=\exp(RP(\lambda+m)).
\]
Different occurrences can use different fixed polynomials.
We verify that only a finite list of such polynomials is needed
before summing over paths. We can then take $\theta$ small
enough that all products of the first kind used at a single
level, including the extra orders needed there, are at most
$\exp(R^{1/3})$. They are absorbed into $\eta$ by at most
doubling its polynomial denominator.

\emph{Prescribed coefficients.}
The tests in Section~\ref{s:selection} involve the length of
the word, bounded by $C\lambda^3$, independently of $m$.
The variables of those tests have derivatives through $m$
bounded by $B_m$ from \eqref{e:random}, the two quadratures
and the fixed analytic margin. Cauchy's inequalities on
the finite jet discs following \eqref{e:logtest} cost at
most $m!\exp(P(\lambda)(m+1))$ through this order.
Composition uses products of length $O(m+1)$ and at most
$\exp(P(\lambda+m))$ terms by repeated differentiation.
This gives $B_m$ for the fields, the cuts and the pulse
substitutions. Shrinking the fixed jet discs by a moderate
factor to take one linearization has the same cost. Small
inactive factors retain a denominator depending only on
$\lambda$. In spatial and parameter cutoffs the derivative
cost at order $m$ is bounded by the same $B_m$, by the
Gevrey bounds and the logarithms of the mesh sizes and
covering numbers.

\emph{A single evolution.}
The extension and product estimates of Section~\ref{s:transfer}
cost $B_M$ at order $M$. In \eqref{e:energy} weighting the
orders through $M$ costs at most $B^{4M+2}$ with $B$ itself
of type $B_M$. The large factor in Gronwall still uses only
the fixed low norms. Thus \eqref{e:rough} and
\eqref{e:rough-diff} cost $\exp(RP_g(\lambda))$, with $P_g$
independent of $M$, once the indicated $B_M$ factors are
absorbed. The small coefficient of \eqref{e:trade} likewise
retains a denominator depending only on $\lambda$.
Consequently the two transfer estimates cost $B_m$ in
amplification and only $P_1(\lambda)$ additional orders.

\emph{Matching at a cut.}
The order $r$ of the differential inverse in
Proposition~\ref{p:kid} depends only on the word. The free
inverse through $m$ has cost $B_m$, since one differentiates
a product of at most polynomially many factors in $\lambda$.
For the full inverse one differentiates matrices of dimension
polynomial in $r$ with inverse norm at order zero bounded by
$\exp(RP(\lambda))$. At most $m+1$ inverse factors occur in
a differentiated inverse. This gives $H_m$, also for the
ordinary metric conversions. The parametrix \eqref{e:right}
uses $r+2$ steps and the divergence bound through order $s$
uses bump derivatives through $s+O(1)$. Thus the contraction
and its implicit differentiations in \eqref{e:solve} require
at most $H_m$ in amplification and a residual of reciprocal
size through an order polynomial in $\lambda+m$. Here each
term after $m$ implicit differentiations contains $O(m+1)$
factors of the estimates for the map and its linear inverse.
To attain this accuracy from \eqref{e:residual} requires only
$P(\lambda+m)$ iterations, since each gains $R/P_a(\lambda)$
in the negative logarithm of the error. Each loses just
$d_0+2$ orders. This gives a polynomial in $\lambda+m$ for
the whole preparation, also after the second correction with
the scalar cutoff. The distance from the free data is still
of size $\eta$. In particular the factors $H_m$ are paid
for by the reduced residual, never by the error from the pulse.

\emph{Choice of orders along a history.}
At a hit of era $j$ add to the former polynomial allowance
$m_i$ the integer
\[
               \left\lceil(R_1 q_j^2)^{2\theta}\right\rceil .
\]
The digit $d_j$, including the full length of the current
era, is locally fixed on the parameter sets used for a cube.
Indeed at a witnessing label its branch has the margin
given by the next two digits and \eqref{e:ends}. The finite
branch formulas retain it on the double cube and the enlarged
parameter neighbourhood by the choices in \eqref{e:grid}
and \eqref{e:cuts}. We may increase the fixed mesh exponents
for this purpose. Thus the allowance can be chosen separately
on the open pieces with each word. On overlaps the word agrees,
and the changes are zero near the outer parameter boundaries.
The added integer is nondecreasing along a chain, and
\[
             R_1q_j^2\le R_j\le4R_1q_j^2,\qquad
             q_{j+1}\le (1+C(j+1)^2)q_j .
\]
It covers the desired order and increases at most by a
polynomial factor in $\lambda$ across one interface. All
additional orders in the preparations above are therefore
bounded by a fixed polynomial in $\lambda+R^{2\theta}$.
This is a finite composition, since a prepared cut does not
use another splice as input. Take $\theta$ small as described
at the start of the proof.

Finally, on a path ending at level $k$, the entire product
of amplification factors is bounded by
$\exp(P(1+\log R_{j(k)}+R_{j(k)}^{2\theta}))$ since the path
length is at most $C(1+\log R_{j(k)})^3$. Include this one
polynomial in the choice of $\theta$. The product is absorbed
by the last small error. The sums in \eqref{e:recurrence}
and the convergence in \eqref{e:remote} follow with the same
bounds as before. The limit retains the stated higher orders
on each fixed slab.
\end{proof}

\subsection{Normal geodesics and a common initial surface}\label{s:normals}

The vertical lines used so far can be accelerated. We construct
a spacelike surface whose geodesic normals approach the indicated
labels. The location of this surface must depend smoothly on
the inputs even when the retained labels change.

Write $T=\sqrt t$. Throughout this subsection one can use $T$ in
place of $R$ in \eqref{e:sizes} by the estimates of hit times.
The estimates with derivatives hold through any required fixed
low order from the start and in every fixed order at sufficiently
late times. Put
\[
              \ell_N=\log N,\qquad h=-\partial_t\ell_N,\qquad a=N^2\gamma^{-1}.
\]
On the vacuum tubes,
\begin{equation}\label{e:terminal}
    \frac{1}{TP}\le h\le\frac{P}{T},\qquad
    \frac{T}{P}\le-\ell_N\le TP,\qquad
    \|a\|_{C^l}\le\eta,\qquad
    \|(\ell_N,h)\|_{C^l}\le\mbd .
\end{equation}
Indeed $h=-\sum v_i$ in the exact data. Its principal value
is constant at a swap and interpolates monotonically between
positive endpoint values at curvature. The bounds for $\ell_N$
use the depths, and $a$ is the sum of squares of scaled frame
vectors in \eqref{e:directions} divided by $\alpha^2$.

\subsubsection{Extending the coefficients}
For the ordinary differential equations only, extend these
estimates to all labels and all parameters on a smaller ball.
The same construction extends any small coordinate velocity
field on the tubes, in particular the one in \eqref{e:weyl-flow}
below. In the notation of Theorem~\ref{t:local} use a parameter
cutoff supported where $d_D<s_i$ and one where $d_D\le s_i/4$,
constructed by the same net argument. Multiply by a spatial
cutoff supported at distance greater than $3\beta_i h_i/4$
from the faces and one beyond $7\beta_i h_i/8$. Denote the
product by $\kappa_D$, using the constant parameter cutoff
one on the root. Each child support is strictly inside the
parent plateau. During the slab of $D$ use weight
\[
   w_D=(1-\psi(\sigma))\kappa_D+
                \psi(\sigma)\sum_{D'\ {\rm child}}\kappa_{D'},
       \qquad \sigma=(t-T_{\rm in})/(T_{\rm out}-T_{\rm in}),
\]
where $\psi$ increases smoothly from zero on the first third
to one on the last third. Interpolate from exterior values
$(1/\sqrt t,e^{-\sqrt t}I,0)$ to the true $(h,a,\text{velocity})$
with this weight. Siblings are spatially disjoint. Ancestor
and descendant weights have ordered time intervals wherever
their supports overlap. At a cut the limiting weights on both
sides agree and are constant in time nearby. The metric jets
match there on the child support because the parameter lies
inside the full splice plateau. Thus the result is smooth
also across moving time boundaries. Only finitely many levels
occur in a bounded time interval.

At $t_0$ interpolate $\ell_N$ with $-\sqrt{t_0}$ using $\kappa_D$
of the root and thereafter integrate $-h$. This preserves
\eqref{e:terminal} with enlarged polynomials and gives $a>0$.
For fixed derivatives of $\ell_N$ use integration of the moderate
bounds and the finite-order estimates on earlier finite levels
locally in the parameters.
Along a retained label these extensions agree with the vacuum
fields on a tube of radius $\exp(-P(1+\log T))$ by the margins
at each slab and its neighbours. The radius may decrease
monotonically, so integration of $-h$ indeed gives the original
$\ell_N$ there.

\subsubsection{Characteristics from the singular end}
For a timelike geodesic towards increasing $t$, the Legendre
transform of minus the proper time integrand is
$\mathcal H_g=(N^2+a^{ij}\pi_i\pi_j)^{1/2}$.
With $p=\pi/N$, $w=(1+a(p,p))^{1/2}$ and $c=\dd_{\xx}\ell_N$
the equations become
\begin{equation}\label{e:chars}
        \dot\xx=v_g=\frac{ap}{w},\qquad
        \dot p=(h-c(v_g))p-
                \frac{c+\frac12(\dd_{\xx}a)(p,p)}{w}.
\end{equation}
Prescribe $\xx(S)=\xend,\ p(S)=0$ at finite $S$. Uniformly for
$t_0\le t\le S$,
\begin{equation}\label{e:terminal-bounds}
                |p(t,\xend)|\le\mbd,\qquad |\xx(t,\xend)-\xend|\le\eta .
\end{equation}
Indeed the integral
\[
 \int_t^\infty
 \exp\!\left(-\int_t^s
     \frac{\dd u}{2\sqrt u\,P(1+\log\sqrt u)}\right)
                         (\|c(s)\|_\infty+1)\,\dd s
\]
is moderate at $t$, by splitting at $2t$. Beyond $2t$ the
exponential decays at least as fast as
$\exp(-\sqrt s/P'(1+\log\sqrt s))$. Bootstrap a moderate
bound for $p$ larger than twice this integral. Then $|c(v_g)|$
is below $h/2$ and $|(\dd_{\xx}a)(p,p)|<1$. Backward integration
improves the bound. Integration of the first equation gives
the displacement estimate.

The first variations $(A,B)=(\delta\xx,\delta p)$ in $\xend$
satisfy
\[
 \dot A=O(\eta)A+O(\eta)B,\qquad
 \dot B=(hI+O(\eta))B+O(\mbd)A .
\]
With terminal matrices $(I,0)$, the damping integral bounds
$B(s)$ by a moderate factor at $s$ times $\sup_{[t,S]}|A|$.
Then $A-I$ is bounded by $\eta(t)\sup_{[t,S]}|A|$ on this
interval. For a parameter derivative the extra sources are
small and moderate respectively with zero terminal data.
At every higher mixed order the additional sources have
the same bounds by induction. Apply the argument first at
sufficiently late times and continue over the earlier fixed
interval by ordinary estimates. The equations give the
corresponding time derivatives. In particular $\xend\mapsto\xx(t,\xend)$
is a diffeomorphism close to the identity in $C^1$.

For convergence compare two terminal times $S'\ge S$.
The differences $(A,B)$ satisfy the same system of bounds,
keeping $h$ on the first trajectory. At $S$ they have
sizes $\eta(S),\mbd(S)$ respectively. Put
$b(t)=1/(2\sqrt t\,P(1+\log\sqrt t))$ for the lower damping
rate above. For $t\le r\le S$,
\[
       |B(r)|\le \mbd(r)\sup_{[t,S]}|A|+
                              \mbd(S)e^{-\int_r^S b}.
\]
Insert this in the position equation. The second term
integrated against $\eta(r)$ costs at most $\eta(S)$,
using the damping below $S/2$ and the small coefficient
above $S/2$. Thus
\[
       \sup_{[t,S]}|A|\le\eta(t)\sup_{[t,S]}|A|+\eta(S).
\]
Absorption gives convergence uniformly on finite intervals.
The identical comparison with any solution of limiting label
$\xend$ and moderate $p$ proves uniqueness, since its displacement
at $S$ is small by the velocity equation. For this comparison
one can start at sufficiently late $t$ and then use ordinary
uniqueness down to $t_0$.

The convergence is smooth, including in parameter operator
norms. Indeed on finite intervals the mixed bounds above
hold locally in every fixed order. Uniform convergence and
a uniform bound two orders higher give convergence of the
next derivative by taking difference quotients in arbitrary
unit directions. Iterate on smaller balls. Each retained
trajectory stays inside the true vacuum tubes since its
displacement is much smaller than the tube radii.

\subsubsection{Remaining proper time}
Define $\tau(t,\xx)$ by integrating $N/w$ along the family to
infinity from $(t,\xx)$. The finite terminal integrals converge
smoothly on compact sets, since the tails with any fixed
derivatives are bounded by $N$ times moderate factors. At
finite terminal time the action variation has zero terminal
contribution by $\pi(S)=0$. Passing to the limit gives
\begin{equation}\label{e:HJ}
    \dd_{\xx}\tau=\pi,\qquad \partial_t\tau=-\mathcal H_g,\qquad
                       \g^{-1}(\dd\tau,\dd\tau)=-1 .
\end{equation}
Here the extended equations use the metric determined by $N,a$.
The gradient is the unit tangent towards increasing $t$.
Since $\dd\log N/\dd t=-h+c(v_g)$ along the trajectories,
integration over an initial interval of length $T/P$ and over
the entire tail gives
\begin{equation}\label{e:time}
             T/P\le\tau/N\le TP,\qquad
                       \log\tau=\ell_N+O(\log t) .
\end{equation}
For the upper bound use $[t,2t]$ with lower damping rate
$1/(TP)$, then the same tail estimate as before. Derivatives
of $\log\tau$ of fixed positive order are moderate by the
equations and these estimates, also for parameter derivatives
by the differentiated integral and damping. In particular
$-(\log\tau)_t$ lies between $1/(TP)$ and $P/T$.

On the root trimmed by $7\beta_1 h_1/8$, the oscillation of
$\ell_N(t_0,\cdot)$ is at most one. Its free gradient on this first
piece costs at most a fixed power of $R_1$ and the error is
small. Thus the oscillation of $\log\tau$ there is $O(\log R_1)$.
With $\xx_c$ the root centre take, at zero input,
\begin{equation}\label{e:mark}
             \tau_*=e^{-(1+\log R_1)^2}\tau(t_0,\xx_c).
\end{equation}
Keep this number fixed throughout a smaller parameter ball
where $\log\tau(t_0,\xx_c)$ varies by less than one.
The level $\tau=\tau_*$ occurs strictly between $t_0$ and
$t_0+R_1P(1+\log R_1)$, well inside the first gap. Its graph
$t=g(\xx)$ has moderate derivatives by the implicit function
theorem and varies smoothly with the parameters. It is spacelike
in the true vacuum region throughout this trimmed root by
smallness of the light speeds. On retained trajectories it
is the true level with geodesic normal \eqref{e:HJ}. The
map of terminal labels to starting positions differs from
the identity by $O(\eta)$ with its first derivatives and
is injective by uniqueness of the extended geodesic flow.
A compact subset therefore has a neighbourhood on which
the map is a diffeomorphism. At those points the physical
speed relative to the original slicing is small since
$a(p,p)$ is small.

\section{Curvature and recovery of the data}\label{sec:recovery}

We extract two quantities from the Weyl tensor. The speciality
index identifies the transitions. The contraction of the
principal observer gives a clock on which to reverse them.
The reversal will be used both for infinitesimal variations
and for comparison of two spacetimes.

\subsection{Weyl readings and an intrinsic time}\label{s:weyl}

We verify the crossings in \eqref{e:readings} and compute
their times. The self-dual representation of the Weyl tensor
makes these scalars independent of the observer up to conjugation.
We use the triangular orthonormal frame and put $W=N^2\cW$.
The calculation of the model crossings follows
\cite{Tidal,Prescribed}. Here the errors include derivatives
of a spatially varying incidence angle.

\subsubsection{One passage and the criterion for an ending}
In this frame let $k$ denote the symmetric matrix of $NK$
and $c$ the scaled bracket $N\omega^1([e_2,e_3])$.
By Section~\ref{s:transfer}, $k$ is within $\eta$ of the pulse
matrix with diagonal $v^p$ and upper entries from
\eqref{e:mixed} after orthonormalization and division by $\alpha$.
The only bracket to this accuracy, up to antisymmetry, is
$c=e^{2\ell_1}k_Z/\alpha$. Derivatives along $N e_i$ of
the moderate fields in the curvature calculation are small,
even for the differentiated curvature impulse. Gauss gives
the electric part of $W$ as
\[
               (\tr k)k-k^2+\tfrac12 c^2\diag(1,-1,-1)+O(\eta).
\]
The magnetic part is the algebraic curl from the same bracket
up to $O(\eta)$ by Codazzi. These comparisons hold in the
available derivatives with a fixed margin and two spatial
orders per time derivative. Along the geodesics we may also
evaluate the model at the terminal label with error $\eta$
through one time derivative, by \eqref{e:terminal-bounds}
and the velocity estimate.

At a swap $c$ is small. The two varying entries on the diagonal
of $k$ have constant sum in the model and difference of
magnitude $a|\tanh z|$, with off-diagonal entry of magnitude
$a\sech z/2$, where $a=r(v)$ is the incoming speed. Thus the
eigenvalues are the free velocities. The electric eigenvalues
$v_i(\sum_jv_j-v_i)$ are nonzero and pairwise distinct, with
differences $(v_i-v_j)v_l$ for the remaining index $l$.
Their magnitudes and separations after multiplying by $R^2$
are bounded below by $1/P$. The model $S$ is the constant
Kasner value in $(0,1)$ with both margins at least $1/P$,
by the determinant and discriminant of the trace-free cubic.
There are no crossings here.

At curvature put $a=2u/R$ using the current $u$ in
\eqref{e:unshifted}. Up to interchange of the last two axes
the model is
\begin{equation}\label{e:tau-shape}
  k=\tfrac12\diag(-p,p-A,p-B),\quad
  p=a\tanh z,\quad c=\pm a\sech z,\quad A=au,\quad B=a/u .
\end{equation}
If the entries of $k$ are $b_i$, the magnetic part is
$c\diag(b_2+b_3-2b_1,b_1-b_3,b_1-b_2)/2$ up to orientation.
This follows by inserting the three distinct indices in the
Koszul formula. With $p^2+c^2=AB$, substitution gives eigenvalues
\[
      W_1=-W_2-W_3,\qquad W_2=\zeta(\zeta-B)/4,\qquad
                 W_3=\zeta(\zeta-A)/4,\qquad \zeta=p-ic .
\]
Since $\zeta/a=(e^z-i)/(e^z+i)$ for $c>0$, we have up to
conjugation
\begin{equation}\label{e:mu}
  s=z-\log\frac{u+1}{u-1},\qquad
  \mu=\frac{W_3}{W_2}=-u(\tanh s+i\sech s),\qquad
  S_0=\frac{27\mu^2(1+\mu)^2}{4(1+\mu+\mu^2)^3}.
\end{equation}
For $X_0=|\mu|^2=u^2$, $Y_0=|1+\mu|^2=1+u^2-2u\tanh s$
and $D_0=|1+\mu+\mu^2|^2$, expansion gives
\begin{align*}
 2D_0&=(X_0-Y_0)^2+(X_0-1)^2+(Y_0-1)^2,\\
 4D_0^3\Im S_0
    &=27\Im\mu\,(X_0-Y_0)(X_0-1)(Y_0-1)(X_0Y_0+X_0+Y_0).
\end{align*}
These identities in $\mu$ also hold for the ratio of any
two eigenvalues of the exact trace-free matrix. They give
a useful interpretation of both cuts. If $\mu$ is real,
then $0<S<1$ for distinct nonzero eigenvalues. Otherwise
$S$ is real exactly at a tie between two moduli. When
two moduli are one in relative units and the third is $r$,
\[
                         S=\frac{27r^2}{4(r^2-1)^3}.
\]
Indeed the equal pair can be written $e^{\pm i\theta}$
after common complex rescaling, with third eigenvalue
$-2\cos\theta$. Thus a tie of the two larger moduli gives
a passage, and a tie of the two smaller gives an ending
when transverse. All ratios can be found locally from
$S$ alone. Normalize the quadratic trace to one. The three
eigenvalues are the roots of
\begin{equation}\label{e:weyl-cubic}
              z^3-\tfrac12 z-\tfrac13\sqrt{S/6}=0 ,
\end{equation}
where changing the square root negates all roots.

In the model the moduli in units of $|W_2|$ are
$1,u,\sqrt{Y_0}$, with $Y_0$ strictly decreasing from
$(u+1)^2$ to $(u-1)^2$. The two possible ties give
\begin{equation}\label{e:events}
 \begin{array}{c|c|c|c}
             &\tanh s&S_0&\\ \hline
 \text{passage}&1/(2u)&-27u^4/(4(u^2-1)^3)&u>1\\
 \text{ending}&u/2&27u^2/(4(u^2-1)^3)&1<u<2 .
 \end{array}
\end{equation}

To see that this count persists, put
$D=2+u+(u-1)^{-1}+|u-2|^{-1}\le P$. In model units
$|W_2|/a^2\ge(1-1/u)/4$, $2D_0\ge(u^2-1)^2$ and
$\tr W^2=2W_2^2(1+\mu+\mu^2)$. The eigenvalue gaps
in units of $|W_2|$ are $|\mu-1|,|2+\mu|,|1+2\mu|$,
all at least $1/D$. Thus the two squared ratios of moduli
in the perturbed problem are $u^2,Y_0$ up to $\eta$,
including a phase derivative. The eigenvalues are simple
and take smooth local branches by the gap bounds. A time
derivative costs the factor $1/a$ on conversion to phase.

Outside $|s|\le C\log D$ the model has inverse power
margins from ties for large fixed $C$. Inside,
$-Y_0'=2u\sech^2 s$ and $|\Im\mu|$ have inverse power
lower bounds. Each indicated tie therefore persists
uniquely, with phase error $\eta$, in the same order.
The factorization of $\Im S$ makes the crossings transverse
with inverse power bounds on the phase derivatives. The
phases at the cuts have opposite signs and magnitude at
least $R/P$, and the initial graph is in the incoming tail.

Each curvature hit thus gives one passage, followed by an
ending precisely when the update changes era. The entire
record of a normal with terminal label $\xend$ is the continued
fraction of $u_1(\xend)$ in the original labels. Its parameter
is a smooth submersion on a neighbourhood after transport
to the mark by Section~\ref{s:normals}. The lower bounds for
the quadratic trace and $N\to0$ give $|\mathcal I|\to\infty$
along the whole normal. Its finite proper length terminates
at a curvature singularity.

\subsubsection{The time of an ending}
At the last curvature hit of era $n$ the model has
$u=1+t_n$, $\xi_{\rm past}=\xi_n+d_n-1$ in \eqref{e:unshifted}.
The phase in \eqref{e:events} puts the ending within $RP$ in
time of the unshifted collision time multiplied by $F_\infty$,
by \eqref{e:actual-line} and the speed bounds. Thus
\eqref{e:time} gives
\begin{equation}\label{e:ending}
       \log(1/\tau_n)=F_\infty(d+e)+O(P)
        =F_\infty R_n\frac{1/u+\xi_{\rm past}}{u+\xi_{\rm past}}
                                             +O(P).
\end{equation}
By \eqref{e:past},
$\xi_{\rm past}=1/s_n-1+O(q_{n-1}^{-2})$ for $n\ge2$.
The ratio in \eqref{e:ending} is bounded below and Lipschitz
in $\xi_{\rm past}\ge0$ for $1\le u\le2$. Substitute this
expression and $R_n=R_1 q_n^2(1+s_nt_n)^2$. The result is
\eqref{e:clock} with $H_*=F_\infty R_1$, since the initial
logarithmic time contributes a fixed additive constant. This
calculation is invariant under constant rescaling of the two
proper times in $L_n$.

\subsubsection{Principal observers}
For comparison without a prescribed initial surface we use
the unit principal observer $u_{\rm W}$, for which the electric
and magnetic parts commute \cite{WCN}. We verify its uniqueness
up to sign and the derivative bounds in our region. All three
model Weyl eigenvalues and their gaps after multiplication by
$R^2$ have inverse polynomial lower bounds. For curvature use
$|\mu|=u$ and the factors $1+\mu,\mu-1,\mu+2,2\mu+1$
in the formulas above. At a swap use the Kasner comparison.
The model is diagonalizable by a real rotation. Thus the exact
tensor is of Petrov type I and the curvature operator on
two-forms is invertible throughout the slab charts.

For detail, the rank-one projectors $P_i$ of $W$ differ by
$O(\eta)$ from the real orthogonal projectors of the model,
with derivatives, by resolvent integration on circles of
inverse moderate radius. A complex orthogonal diagonalization
$O$ exists because the distinct eigenlines are orthogonal
for the complex bilinear form and none can be null. Take
determinant one. Two such choices differ by a real signed
permutation. Writing $P_i=o_i^t o_i$ for row $o_i$ of $O$ gives
\[
                   O^*O=\sum_i P_i^*P_i/\|P_i\|_{\rm F}=I+O(\eta).
\]
Its positive square root is complex orthogonal since transposition
takes $O^*O$ to its inverse. In the self-dual representation,
rotations and boosts give the real and imaginary skew generators
at the identity. The positive factor thus determines the
observer, the remaining rotation leaving it fixed. This proves
uniqueness of the principal line and agreement with the slice
normal to accuracy $\eta$ in orthonormal components with the
required derivatives.

Choose the sign for which $k_{\rm W}=-\Div_\g u_{\rm W}>0$,
and put
\begin{equation}\label{e:H}
          H=\log k_{\rm W},\qquad
          n_{\rm W}=-\frac{\nabla H}{\sqrt{-\g(\nabla H,\nabla H)}} .
\end{equation}
In fact the sign is towards the past and the gradient is
timelike. The scaled connection bounds give
\begin{equation}\label{e:Hder}
        Nk_{\rm W}=-\tr k+O(\eta),\qquad
        H_t=\frac{\tr(k^2)}{-\tr k}+O(\eta).
\end{equation}
For the second formula the trace is constant to this accuracy
at a swap. At curvature its derivative is $c^2/2+O(\eta)$
and $\tr(k^2)=(\tr k)^2-c^2/2+O(\eta)$ by the scalar constraint.
Use $N_t/N=\tr k$. Thus $H_t$ is between $1/(RP)$ and $P/R$,
and $Ne_iH$ is small. The $H$ levels are spacelike graphs with
moderate jets. Their normal curves satisfy
\begin{equation}\label{e:weyl-flow}
                  \frac{\dd\xx}{\dd t}=
                          -N^2\gamma^{-1}\dd_{\xx}H/H_t .
\end{equation}
This field and its derivatives are small. Extend as in
Section~\ref{s:normals} and integrate back from a terminal
label at infinity. Integrability of the speed and its first
derivative gives existence and uniqueness. Differentiating
gives the same small displacement estimates in every fixed
order, also for the inverse. The estimates in $H$ follow
by implicit differentiation. The retained curves stay in
the actual tubes and have precisely the same records as
the geodesics of the same terminal labels, since the crossing
argument requires only small displacement and velocity.
We will use these curves to compare developments.

Finally, a conformal identification between connected vacuum
regions meeting these charts is a homothety. If the pulled-back
metric is $f^{-2}\g$, the trace-free conformal Ricci formula
gives $\nabla^2 f=(\Box f/4)\g$ \cite{Brinkmann}. Divergence
in vacuum gives constant $\Box f$, and commuting derivatives
gives $\operatorname{Riem}(\cdot,\cdot,\cdot,\nabla f)=0$.
Thus $\dd f=0$ in the chart and hence on the connected region
by the Hessian equation. The same calculation for a linearized
vacuum conformal variation gives a constant infinitesimal
scaling.

\subsection{All local limits on typical histories}\label{s:limits}

At a centre $(t_c,\xx_c)$ set $\omega=-\tr k_c>0$,
$\mu=\omega/N_c$, and rescale the metric by $\mu^2$.
By \eqref{e:Hder} the intrinsic scale $k_{\rm W}$ gives the
same limits. Use $\sigma=\omega(t-t_c)$ and the spatial charts
specified below. The normalization has contraction one at
the centre.

\begin{proposition}\label{p:limits}
Along a retained history any sequence of centres tending to
the singularity has a subsequence converging smoothly on compact
boxes, up to spatial coordinate changes, to one of the following
metrics.
\begin{enumerate}
\item The Kasner metrics
\begin{equation}\label{e:kasnerlimit}
    -e^{-2\sigma}\dd\sigma^2+
            \sum_i e^{-2p_i\sigma}(\dd z^i)^2,\qquad
                       \sum p_i=\sum p_i^2=1 .
\end{equation}
\item For $1\le u_*'<\infty$ and $z_*\in\mathbb R$ put
\[
    D_*=u_*'+1/u_*',\quad
    a_*=\frac{2}{D_*-\tanh z_*},\quad c_*=a_*\sech z_*,
    \qquad C_*=\frac{\cosh(z_*+a_*\sigma)}{\cosh z_*}.
\]
The vacuum type II limits are
\begin{equation}\label{e:IIlimit}
 \begin{aligned}
 &-e^{-a_*D_*\sigma} C_*\,\dd\sigma^2+
               C_*^{-1}(\dd z^1+c_* z^3\dd z^2)^2\\
 &\hspace{15mm}+C_*
        \big(e^{-a_*u_*'\sigma}(\dd z^2)^2+
                e^{-a_*\sigma/u_*'}(\dd z^3)^2\big).
 \end{aligned}
\end{equation}
\end{enumerate}
For almost every retained observer the limits comprise this
whole list.
\end{proposition}

\begin{proof}
The initial matrices $k_c/\omega$ and brackets $c_c/\omega$
are bounded by $\tr(k^2)+c^2/2=(\tr k)^2+O(\eta)$.
Take convergent subsequences and orient the limiting bracket
nonnegatively. On the centre slice flow successively along
$\mu^{-1}e_1,\mu^{-1}e_2,\mu^{-1}e_3$ of the triangular frame
for parameters $z^1,z^2,z^3$ starting at the centre. These are
charts on every fixed box at sufficiently late times. The
first field is tangent to the first coordinate lines with
positive speed, the second tangent to $x=$ constant with
positive second speed, and the third has positive $x$ speed.
The successive flows can therefore be reversed uniquely.
Their label components are small with derivatives, using
\eqref{e:directions} on an inverse moderate neighbourhood
where $N/N_c$ is bounded. The flow displacements and all
positive derivatives into label coordinates are small. Keep
these labels fixed in time. On compact $\sigma$ intervals
the time range is $O(RP)$, much less than the gap separation
$R^2/P$. Even across a cut we remain within the neighbouring
tubes by their inverse moderate margins.

Write $\Omega=\diag(e^{\ell_i})C$ for the orthonormal coframe.
In the new spatial coordinates the initial $\mu\Omega$ tends to
\[
               (\dd z^1+c_*z^3\dd z^2,\dd z^2,\dd z^3)
\]
where $c_*$ is the bracket limit. Indeed components $w^k$
of a vector carried by the $j$th flow in its moving frame
satisfy $\dot w^k=-c_{ji}^k w^i$ for the brackets of the scaled
fields. These converge smoothly on the flow boxes to the
constants $c_{23}^1=c_*$ and zero otherwise up to antisymmetry.
Label derivatives of the original scaled coefficients are
moderate and each positive derivative of the flow into labels
is small. The same reasoning gives spatially constant initial
limits of $k/\omega,c/\omega$ and $N/N_c\to1$.

Let $\mathcal T(k)$ be upper triangular with diagonal that
of $k$ and strict upper entries twice those of $k$.
Then $\partial_t\Omega=\mathcal T(k)\Omega$ exactly. In this
rotating frame the spatial equations and the bracket calculation
of Section~\ref{s:weyl} give
\[
  \partial_t k=[\mathcal T(k),k]-\tfrac12 c^2\diag(1,-1,-1)+O(\eta),
                  \qquad \partial_t c=2k_{11}c+O(\eta).
\]
For the first formula rotate the Fermi equation, using
$\mathcal T(k)-k$ for the frame rotation and the small scaled
lapse Hessian. For the second use the constant coframe of the
curvature model or the small bracket throughout a swap.
The errors after rescaling tend smoothly to zero in every
fixed order. Thus for $A=k/\omega,\ C_b=c/\omega$ the limiting
equations, with prime denoting $\partial_\sigma$, are
\[
 \begin{aligned}
  A'&=[\mathcal T(A),A]-\tfrac12 C_b^2\diag(1,-1,-1),&
  C_b'&=2A_{11}C_b,\\
  (\mu\Omega)'&=\mathcal T(A)\mu\Omega,&
  (\log(N/N_c))'&=\tr A .
 \end{aligned}
\]
Once the limiting solutions are seen to exist on the entire
line, ordinary differential equation dependence on compact
intervals gives convergence, first at order zero on a bounded
neighbourhood of the limit, then by differentiation.

If $c_*=0$ the bracket remains zero. Rotating by the orthogonal
solution $O'=(\mathcal T(A)-A)O$, $O(0)=I$, makes $O^t A O$
constant and $O^t\mu\Omega$ evolves by this constant matrix.
Its trace is $-1$ and squared norm one. This gives
\eqref{e:kasnerlimit}. If $c_*>0$ we are on curvature pulses,
and by \eqref{e:tau-shape}
\[
              c_*= \lim\frac{2\sech z}{u+1/u-\tanh z}
\]
after the sign choice. Both $u$ and $z$ remain bounded.
Their subsequential limits $u_*',z_*$ give diagonal initial
$A$ as in \eqref{e:tau-shape} with $a=a_*$. The solution
remains diagonal, with $p=a_*\tanh(z_*+a_*\sigma)$ and
$C_b=a_*\sech(z_*+a_*\sigma)$. Integration gives
\eqref{e:IIlimit}. Both solutions exist on all bounded intervals.

The list gives all local vacuum models of Bianchi types I
and II at contraction one. For type II choose an invariant
orthonormal frame with $[E_2,E_3]=c_* E_1$ the sole bracket.
By the Koszul formula the momentum constraint is
$\sum_i\langle A E_i,[E_j,E_i]\rangle=0$, so $A_{12}=A_{13}=0$.
Rotate the base to diagonalize. With diagonal
$(-p,p-A_2,p-A_3)/2$ the numbers $A_2\ge A_3$ are positive
because $\tr A=-1$ and $\tr A^2=1-c_*^2/2<1$.
The scalar equation gives $p^2+c_*^2=A_2 A_3$, so these data
are included with $u_*'=\sqrt{A_2/A_3}$.
For type I diagonalize directly.

Finally on almost every history every digit cylinder recurs
by absolute continuity of $u_1$ and ergodicity. Thus the era
parameters accumulate on $[1,\infty]$. Take any finite phase
on the corresponding first curvature pulses and points in the
preceding gaps for the Kasner limits, including the flat
Kasner limit as $u\to\infty$. The tubes and phase estimates
ensure that the indicated normals reach all these phases.
\end{proof}

\subsubsection{The axes in a parallel frame}

The limiting metrics allow arbitrary changes of spatial
coordinates. An observer carrying a gyroscope can ask a
finer question. Do the repeated changes of the expanding
direction keep turning the principal axes of curvature?

\begin{proposition}\label{p:axes}
On every retained normal take a parallel orthonormal tetrad
with the observer velocity as time vector. Follow the
three spectral projectors of the complex Weyl matrix
continuously, without reordering them by eigenvalue size.
They have finite total variation and converge to real
orthogonal line projectors. The remaining variation at
time $t$ is at most $\exp(-\sqrt t/P(1+\log\sqrt t))$.
The three limiting lines determine a parallel tetrad
up to a constant signed permutation of the spatial axes.
Locally this choice admits a smooth extension in the
terminal labels and parameters at every finite time.
\end{proposition}

\begin{proof}
Boost the triangular frame to the normal velocity without
rotation. In the boosted frame let $O$ have as columns
the spatial components of a parallel triad. With a dot
denoting differentiation in $t$ along the normal,
\[
      \dot O=A O,\qquad A^t=-A,\qquad
                    A=\mathcal T(k)-k+O(\eta).
\]
Indeed the vertical term follows from $\partial_t\Omega$
above. The spatial term is a small physical velocity times
the moderate connection scaled by $N$, by
\eqref{e:directions}--\eqref{e:brackets}. The boost differs
from identity by $O(\eta)$ including its time derivative,
by \eqref{e:chars} and \eqref{e:terminal-bounds}.

For each Weyl projector $P_i$ in this frame we have
\begin{equation}\label{e:axes}
              \Im P_i=O(\eta),\qquad
                       \dot P_i-[A,P_i]=O(\eta).
\end{equation}
At a curvature transition the model axes are constant
and $A$ is small. During a swap put
$s=\operatorname{sgn}(k_r)e^z$ with $z$ from \eqref{e:phase}
at the terminal label. Then $\dot s=a s$ with $a=r(\vd)/\alpha$
on the incoming line. The variable block of the model $k$
is a scalar matrix plus $aP$, where
\[
 P=\frac1{1+s^2}\begin{pmatrix} s^2&s\\s&1\end{pmatrix},
 \qquad
 A_0=\frac{as}{1+s^2}\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Its Weyl projectors in this plane are $P,I-P$ and its
angular velocity is $A_0$. Directly $\dot P=[A_0,P]$.
The quarter turn of the triangular axes thus cancels
exactly. The resolvent estimates of Section~\ref{s:weyl}
transfer this identity to \eqref{e:axes}.
All these small errors remain small under any fixed number
of label and parameter derivatives at sufficiently late times.
Indeed the boost, connection and projectors use only
moderate operations on the pulse estimates. Derivatives
of the orthogonal transport cost moderate factors by
integrating the differentiated equation with orthogonal
propagator.

Now integrate the derivative of $O^t P_i O$ to infinity.
Small bounds have small tails by splitting at $2t$ as in
Section~\ref{s:normals}. The limits are real symmetric
rank-one projectors summing to identity and with pairwise
products zero. To compare the principal observer's axes
to the gyroscope, boost from that observer to the normal
without rotation. The resulting real projectors are smooth
functions of the complex ones by the polar decomposition
in Section~\ref{s:weyl}. They have the same limits and
tail bound since this operation fixes real orthogonal
triples.

For the extension one can avoid tracking the numbering
of the eigenvalues. On real symmetric matrices $B$ put
\[
       D_t(B)=\Re\sum_i \tr(\Pi_i B)\Pi_i,\qquad
                              \Pi_i=O^t P_i O .
\]
Start $O$ at a fixed regular time in the first slab. Extend
$A$ and the expression for $\dot D_t$ by the weights of
Section~\ref{s:normals}, with zero exterior values. More
explicitly, at the current position use the true metric
and the momentum variable in \eqref{e:chars} to evaluate
the angular connection and \eqref{e:axes} by the geodesic
equation. Multiply the skew connection by the weight
before solving for $O$. In $\dot D_t$ use
$O^t(\dot P_i-[A,P_i])O$ with the original connection
and multiply the whole sum by the weight. These expressions
agree across cuts on the supports and the latter retains
the small bounds. They give the true derivatives on
retained normals. Hence $D_t$ at the starting time plus
the integral of this extended derivative gives a smooth
extension of $D_\infty$. For a suitable fixed $B$ its
value has three simple eigenvalues, since at the given
normal $D_\infty$ takes the diagonal part in the limiting
axes. The eigenvectors then give the required local
smooth choice.
\end{proof}

\subsection{Infinitesimal rigidity through the transitions}
\label{s:rigidity}

We now recover the free data infinitesimally at an arbitrary
phase. This step also rules out local symmetries everywhere
in the observed regions. A small physical tilt can produce a
leading term in the mixed curvature density on a graph.
We compute that term before reversing the motion.

\begin{theorem}\label{t:rigidity}
There is no nonzero conformal Killing germ at any event of the
slabs in Theorem~\ref{t:local}. For each retained history and
each fixed finite-dimensional subspace of input variations,
every nonzero direction in that subspace is detected modulo
Lie derivatives and infinitesimal conformal rescalings on
each sufficiently late spacetime germ along the history.
This applies also on curves with displacement $\eta$ from
the terminal label.
\end{theorem}

\begin{proof}
Suppose on a germ that
\begin{equation}\label{e:infinitesimal}
              h_{\dot{\aaP}}+2c_0\g=\lie_X\g ,
\end{equation}
where $h_{\dot{\aaP}}$ is the parameter variation in a common
finite chart. The conformal factor $c_0$ is constant by the
linearized Ricci formula in Section~\ref{s:weyl}. Write
$u_0=\|\dot{\aaP}\|+|c_0|$ and let $\delta$ include both the
input and constant scaling variations. Constant rescaling by
$e^{2s c_0}$ adds $s c_0\mathbf1$ to the logarithmic lengths
and multiplies $\alpha,\vd,p$ by $e^{2s c_0}$. The velocities
$v$ are unchanged. These rules commute with the pulses and
reflections, since at curvature $k_Z$ is unchanged and the
shift of $Z(\ell)$ is $2s c_0$.

Hold the value of $H$ in \eqref{e:H} fixed and compare its
level graphs $t=\phi$ by their spatial labels. Write
$\bar{\cV}$ for the induced mixed density and $Y$ for the
spatial components of $X$ on the graph. By naturality
\begin{equation}\label{e:level-lie}
       \delta\bar\gamma=\lie_Y\bar\gamma,\qquad
       \delta\bar{\cV}=\lie_Y\bar{\cV}.
\end{equation}
Indeed the change of graph height is $-(XH)/H_t$,
cancelling the transverse component of $X$. The same identity
holds for natural tensors differentiated by transport along
the normal flow between levels. The estimates below are in the
available polynomial orders with a fixed margin, including
one variation with $u_0\le1$ by homogeneity. All implicit
graph derivatives and their variations are moderate by
\eqref{e:Hder}. At an interface use the smooth matching and
the one-sided formulas, which compare with the same free data
in the gap.

\subsubsection*{The mixed density on a level}
Let $\bar\state$ be the triangular variables extracted from
$\bar\gamma,\bar{\cV}$. In the ambient coframe the graph metric
has the form
\[
    \diag(e^\ell)(I-rr^t)\diag(e^\ell),\qquad
        r_i=N e^{-\ell_i}(\dd\phi\, C^{-1})_i .
\]
The components of $r$ are small. In the upper triangular square
root the strict upper entries of the factor for $I-rr^t$
acquire multipliers $e^{\ell_j-\ell_i}$ for $i<j$, which are
moderate. Hence $\bar\ell=\ell+O(\eta)$ and
$\bar C=C+O(\eta)$, with ambient fields evaluated on the graph.

On a swap, \eqref{e:graph}--\eqref{e:wedge} give
$\bar{\cV}=\cV+O(\eta)$, since $e^{4\ell_1}$ is small.
At curvature, the connection term in \eqref{e:wedge} gives
instead
\begin{equation}\label{e:graph-impulse}
 \bar{\cV}=\cV+
   \frac{e^{4\ell_1}\cB}{2\alpha}
             \big((D\phi)B_2-(B_2\phi)D\big)\otimes\sigma^1+O(\eta).
\end{equation}
Indeed the only pair of inverse lengths that matters in the
antisymmetric product is $e^{-2\ell_2-2\ell_3}$ with vectors
$B_2,B_3$. In the differentiated metric keep
$e^{2\ell_1}(\sigma^1)^2$. The restriction of
$\partial_l\gamma_{hj}-\partial_h\gamma_{lj}$ to $(B_2,B_3)$
is $e^{2\ell_1}\dd\sigma^1(B_2,B_3)\sigma^1_j$ to this order.
Use $\dd\sigma^1(B_2,B_3)=-\cB$ and $B_2\wedge B_3=B_2\wedge D$.
Every omitted product has an extra squared length ratio or
a small scaled frame factor. Expand before differentiating,
as in \eqref{e:wedge}.

The curvature model has $\partial_t J=e^{4\ell_1}\cB/\alpha$
by \eqref{e:pulse}. The two changes in $p_q,p_f$ enter $\cV$
by half their increments times $B_2\otimes\sigma^1,D\otimes\sigma^1$.
Thus \eqref{e:graph-impulse} supplies exactly the derivative
of $J$ due to substitution of the graph time. At all three roots
we have proved the single formula
\begin{equation}\label{e:graph-pulse}
              \bar\state=\Psi_r(l+\phi v,C,\vd,p)+O(\eta)
\end{equation}
using incoming data on the right, with every spatial derivative
taken \emph{after} substitution of $\phi$. The lower entries
of \eqref{e:mixed} suffice to read the momenta. The errors
after variation are $O(\eta)u_0$.

\subsubsection*{A frame for estimating the coordinate variation}
No prior bound on $X$ is available. We show that
\begin{equation}\label{e:Ybound}
                 |J^lY|\le\mbd(u_0+|Y|)
\end{equation}
at the point, for the required polynomial orders.
At curvature let $\mathcal D_H$ differentiate by pulling
nearby levels back along the flow of their normals with $H$
as parameter. In label coordinates this is
$\partial_H+\lie_{v_H}$ with $v_H$ small by \eqref{e:weyl-flow}.
Use
\[
               \mathcal U=\bar{\cV}+\lambda_0\mathcal D_H\bar{\cV},
                  \qquad \lambda_0\in\{0,1,2,3\}.
\]
It is self-adjoint in mixed indices for $\bar\gamma$, since
$\mathcal D_H\bar\gamma$ is a scalar multiple of $\bar K^\flat$
and commutes in mixed form with $\bar{\cV}$. It satisfies
\eqref{e:level-lie} for the same $Y$. In the ambient $C$
frame it is lower triangular up to small errors by
\eqref{e:graph-impulse}, since $\partial_t C=O(\eta)$ and
$\partial_H\phi=1/H_t$. Its diagonal is, to that accuracy,
\[
            \alpha\left(v_i^p-
                    \lambda_0\frac{(Z^\sharp)_i c^2}{2H_t}\right),
               \qquad c=e^{2\ell_1}k_Z/\alpha .
\]
The last two velocities stay separated by at least $1/(RP)$.
For either pair involving the first, the gap or its $H$
derivative has moderate reciprocal. Indeed if $c^2$ is below
a sufficiently small $1/(R^2P)$, the velocity is within
$O(c^2/a)$ of the nearer endpoint of \eqref{e:tau-shape}
and the endpoint gaps apply. Otherwise use the slope in
$\lambda_0$. For each affine difference at most one integer
in the list can give magnitude below one tenth of the maximum
of absolute intercept and slope. Choose a successful integer
and keep it fixed locally. We obtain simple separated eigenvalues.

The argument for \eqref{e:lengths} now gives right eigenvectors
$E_i$ with $CE$ unit lower triangular up to small errors.
The matrix, its inverse and the logarithms of the lengths
$\chi_i$ in $\bar\gamma$ have moderate jets including variations.
During a swap take instead $\mathcal U=\bar{\cV}$, which
agrees with the common free density to small errors by
Proposition~\ref{p:canonical}. We check the length assertion
during the entire swap. Use the incoming free piece for $z\le0$
and the outgoing one otherwise, keeping the choice fixed
in differentiating. With eigenvalues ordered accordingly,
the first-row flag of $\mathcal U$ has an upper unitriangular
representative $\widehat C$ within $\eta$ of the chosen free
coframe by the separated gaps. Normalize $E$ so $\widehat C E$
is unit lower triangular. For the incoming choice, writing
$d=2b/k_r$ and $\rho=e^{2z}$, to small errors
\[
   CE=(I+d\rho e_{ij}/(1+\rho))L_0,\qquad
                 j=i+1,\qquad (L_0)_{ji}=-1/d
\]
for unit lower triangular $L_0$ by the lower eigenvector
equation. For the outgoing choice replace $d,\rho$ by
$-d,1/\rho$. In either case denote the chosen phase variable
by $\rho_0\le1$. The diagonal entries of $CE$ at $i,j$
are $1/(1+\rho_0),1$ and those of its inverse are
$1,1/(1+\rho_0)$ up to small errors. The diagonal comparison
in \eqref{e:lengths} therefore gives
\[
     \chi_i^2/e^{2\ell_i}=(1+\rho_0)^{-1}+O(\eta),\qquad
     \chi_j^2/e^{2\ell_j}=1+\rho_0+O(\eta).
\]
The remaining ratio is one to the same accuracy. This proves
the required moderate bounds also at swaps.

The normalized eigenvectors $E_i/\chi_i$ vary by Lie derivative
by \eqref{e:level-lie}, with signs chosen locally. Multiplying
by $\chi_i$ gives
\[
       \partial_{E_i}Y=\partial_Y E_i-(Y\log\chi_i)E_i
                              -\delta E_i+(\delta\log\chi_i)E_i .
\]
Invert $E$ and differentiate this first-order system successively
to obtain \eqref{e:Ybound}.

\subsubsection*{Reversing the variation}
The variation of $\bar\state$ in \eqref{e:level-lie} is precisely
the full shift generator $-2\int\cM(Y)$. By \eqref{e:Ybound},
\eqref{e:graph-pulse} and the inactive factors, it differs from
the single-root generator on the model by
$O(\eta)(u_0+|Y|)$ in the required jets. Apply the inverse
linearization of $\Psi_r$ and Proposition~\ref{p:canonical}.
Thus on the incoming data we obtain
\begin{equation}\label{e:inf-free}
    \delta(C,\cV_0,[l])=
      \mathcal A_Y(C,\cV_0,[l])+O(\eta)(u_0+|Y|),
\end{equation}
where $\mathcal A_Y$ denotes infinitesimal \eqref{e:label}.
Here $[l]$ removes $\phi v$. One may take the representative
$l-\vd\sum l_i/\sum(\vd)_i$ since the denominator has moderate
reciprocal. This use of the canonical identity handles the
upper entry at a swap as well as the derivative of the impulse
at curvature.

Apply \eqref{e:flag} to the density component. It gives
$|Y|\le\mbd u_0+\eta|Y|$, hence $|J^lY|\le\mbd u_0$
by absorption and \eqref{e:Ybound}. For $u_0=0$ the field
and its tangential derivatives vanish on the graph, including
the transverse component determined by $XH=0$. The normal
derivative follows from the Killing equation. The Killing
field vanishes on the germ by its second derivative identity
along geodesics.

In general the error in \eqref{e:inf-free} is now $O(\eta)u_0$.
Reverse the preceding word using Lemma~\ref{l:covariance}.
Each inverse linearization uses at most two derivatives with
moderate coefficients, as in Lemma~\ref{l:flag}. After a
polynomial number of steps and undoing the fixed initial
change of coordinates, \eqref{e:inf-free} holds on the original
first piece to accuracy $\eta u_0$, through an order tending
to infinity. Take the allowances $m_i$ from Theorem~\ref{t:local}
large enough to include all these losses and at least a fixed
margin at the first hit.

For a conformal Killing field with nonzero scaling, take
$\dot{\aaP}=0$ and normalize $|c_0|=1$. The first coframe
and velocity ratio have zero variation. The Wronskian argument
of \eqref{e:gauge} and one prolongation force the transformed
$Y$ and its first derivatives to be small. Yet the density
velocity varies by $2c_0\vd$, impossible since its size has
moderate reciprocal. This proves the local assertion.

For the assertion on a fixed finite-dimensional space,
suppose \eqref{e:infinitesimal} holds at successively later
events with $u_0=1$. Pass to a subsequence of directions and
constants converging with this normalization. The original
labels tend to the terminal label. The jets of the transformed
$Y$ converge in each fixed order as well, by the initial
fixed-order inverse \eqref{e:flag} and the vanishing errors
in \eqref{e:inf-free}. Denote the limiting formal field by
$A\partial_y+B\partial_z+C_0\partial_x$. The first coframe
and velocity ratio give
\begin{equation}\label{e:formal}
 \begin{gathered}
     A_x=B_x=0,\qquad C_0=-A_z+x(A_y-B_z)+x^2 B_y,\\
     x^5\dot Q_2=A(u_1)_y+B(u_1)_z+C_0(u_1)_x .
 \end{gathered}
\end{equation}
For each transverse Taylor coefficient this identity continues
analytically in $x$ to zero. Degrees zero through two force
$C_0=0$ since $(u_1)_x=1+O(x^2)$. Degrees three and four
give $A=B=0$. Thus $\dot Q_2$ has zero jet, and the density
identity gives $\dot\alpha+2c_0\alpha=0$. At zero $\alpha=1$
for all inputs, giving $c_0=0$. Hence $\dot{\widehat\alpha}$
and $\dot P_1$ have zero jets. The intercept class now fixes
$F_0=-\langle v,l\rangle$ and $B_0=\langle\eta_\circ,l\rangle$,
so $\dot Q_1,\dot P_2$ have zero jets too by
\eqref{e:canonical-input}. The four input
directions are jointly analytic. They vanish, contradicting
the normalization. This proves the theorem.
\end{proof}

\subsection{Reading the four functions without the initial surface}
\label{s:recovery}

Call a history of $n_{\rm W}$ distinguished if it is obtained
from a retained terminal label as in Section~\ref{s:weyl}.
The following comparison needs a neighbourhood of just one
matched history all the way to its singular end.

\begin{theorem}\label{t:recovery}
Suppose a conformal identification matches two distinguished
histories from before their first passages, matching those
passages and following the histories to their singular ends.
Use a common $R_1$, the same fixed additions, traces and
coordinate change, and the unrescaled metrics in the local
construction. Then the homothety factor is one, the terminal
labels agree, and the four analytic inputs coincide.
\end{theorem}
\begin{proof}
Write the pulled-back target metric as $c_0^2\g$ by the Hessian
argument above. Scale the target by $c_0^{-2}$ to compare by
an isometry. This subtracts $\log c_0$ from each log length,
multiplies $\alpha,\vd,p$ by $c_0^{-2}$, and leaves ordinary
velocities unchanged. The reflection formulas still hold,
including the logarithmic shift at curvature. The limiting
$F_\infty$ is unchanged since the shift is paired with
velocities tending to zero.

The two records give the same $u_1$ at the terminal labels.
Thus the unshifted lines and the order of their axes agree.
At an ending, \eqref{e:Hder} and \eqref{e:ending} give
$H=F_\infty(d+e)+O(P)$ with $d+e$ comparable to $R$.
Hence $F_\infty$ agrees at the two labels. Use the same
sequence of $H$ levels in late gaps. For example take the
midpoint $s$ between the first curvature hit in an era and
the next swap, and use $H=F_\infty(-\sum_i p_i(s))$ there
for the unshifted positions. On either history the actual
time differs from $F_\infty s$ by at most $RP$ by
\eqref{e:actual-line} and \eqref{e:Hder}. This is within
the gap margins. All root depths are at least $R/P$ and
the ordered free velocities have separated ratios to their
sum. If the level crosses a cut the two adjacent pulses are
small corrections to the same free data.

\subsubsection*{The induced maps on late levels}
In label coordinates let $\phi_H$ be the induced map with
Jacobian $J_H$. Its point and all fixed jets have limits
along the two histories as $H\to\infty$, with limiting
Jacobian invertible. Indeed it intertwines the flows of
\eqref{e:weyl-flow} between levels starting from any one
earlier level. Both flow maps converge in all fixed derivatives
along the histories and their Jacobians have bounded inverses,
by the integrable derivative bounds and the implicit level
graphs. To see this in the $H$ parameter, the label velocity
is small with derivatives and $H$ is between $R/P$ and $RP$
at late times, with $\log H$ comparable to $1+\log R$.
The bounds thus remain integrable in $H$. A neighbourhood
of each finite segment suffices to differentiate the
intertwining at the history.

We also need orders growing with the number of preceding
reflections. On either graph take the ordered first-row
flag $\widehat C$ of $\bar{\cV}$, and normalize its right
eigenvectors $E$ by requiring $\widehat C E$ unit lower
triangular. On these gaps
\begin{equation}\label{e:gap-flag}
  \bar{\cV}=\cV_0+O(\eta),\qquad
  \widehat C=C+O(\eta),\qquad
  \log\chi_i=l_i+t v_i+O(\eta)
\end{equation}
for their lengths in $\bar\gamma$. These statements follow
from \eqref{e:level} and \eqref{e:lengths} with the separated
free flag. For the flag itself one may project the ordered
left eigenvectors of the free matrix onto the perturbed lines,
then eliminate in the same order. In the $C$ frame the starting
matrix of rows is unit lower triangular, so all leading pivots
remain near one. The estimates hold in polynomial orders as
in Section~\ref{s:finite}.

A prime denotes target quantities composed with $\phi_H$.
The ratios of eigenvalues to their sum fix the correspondence
of the three ordered eigenspaces, including those for a
density. Therefore
\begin{equation}\label{e:phi}
                J_H E_i=\pm(\chi_i/\chi_i')E_i'.
\end{equation}
At the point the length ratios and reciprocals are moderate
by the first jet bound and its inverse, since both $E,E^{-1}$
are moderate. This first-order system bounds derivatives of
$\phi_H$ through all needed polynomial orders by moderate
constants. Indeed write $\partial\phi_H=F(\xx,\phi_H)$.
Derivatives of $F$ at the pair of points are moderate by
differentiating the exponential of the log length difference
and using its value bound. Each total differentiation adds
at most one factor involving derivatives of $F$, with at most
$\exp(C(l+1)^C)$ summands at order $l$.

The comparison of lengths in \eqref{e:phi} also supplies the
diagonal shifts in \eqref{e:label} directly. The matrix
$\widehat L=\widehat C'J_H\widehat C^{-1}$ is lower triangular,
since the flags correspond. Both $\widehat C E$ and
$\widehat C' E'$ are unit lower triangular. Thus
$|\widehat L_{ii}|=\chi_i/\chi_i'$. The matrix and its inverse
are moderate with the required jets. Replacing $\widehat C'$
by $C'$ in the elimination costs only $\eta$, since the pivots
have moderate reciprocals. Hence with $C'J_H=L_0\widetilde C$
we have
\begin{align}
 \cV_0&=|\det J_H|J_H^{-1}\cV_0' J_H+O(\eta),&
             \widetilde C&=C+O(\eta),\nonumber\\
 l_i+t v_i&=l_i'+t' v_i'+\log|(L_0)_{ii}|+O(\eta).
 \label{e:gap-comparison}
\end{align}
The density identity follows by exact pullback of $\bar{\cV}$.
It identifies the velocity density lines to small errors.
Passing to $[l]$ removes the two time displacements since the
times and their derivatives are moderate.

\subsubsection*{Return to the initial labels}
Apply the inverse word to $(C,\cV_0,[l])$ on the two sides
of \eqref{e:gap-comparison}. The active logarithm in each
reflection is $\log|2r(\vd)/k_r|$, so no separately chosen
density is needed. In the required jets a single inverse
substitution is Lipschitz with moderate constant on a ball
of inverse moderate radius about the source jet, spending
at most two derivatives. This follows by the product rule,
the active reciprocal estimates for all prefixes and the
formula for the intercept representative. A polynomial
number of steps keeps the errors small and inside the
required balls. For clarity, at a reverse curvature hit
the flag stays fixed. At a reverse swap the transformed active
lower entry is nonzero by closeness to the source. By the
swap calculation of Lemma~\ref{l:covariance} this is precisely
the condition on the nonzero pivot for the next elimination.
Consequently \eqref{e:label} holds at each preceding piece
without an a priori assumption on earlier minors of the
induced maps. Undo the common initial coordinate change.
Taking limits in each fixed order gives formal equality
of the initial free fields under the limiting relabelling jet.

Write the original target labels as $(y',z',x')$. Equality
of the initial flags fixes the last dual line and the first
covector line. Thus formally
\begin{equation}\label{e:moebius}
   y'=y'(y,z),\qquad z'=z'(y,z),\qquad
   x'=\frac{x\,\partial_y y'-\partial_z y'}
                  {\partial_z z'-x\,\partial_y z'} .
\end{equation}
Equality of $u_1$ also determines $x'$ by the analytic inverse
in $x'$ on the target vertical line. We have chosen the
observation box sufficiently small inside the larger box with
$|(u_1)_x-1|<1/4$ throughout. Thus this inverse continues to
$x=0$ and sends zero to zero. The argument holds with any
finite number of formal transverse derivatives by implicit
differentiation. In the cross-multiplied identity
\eqref{e:moebius} the denominator at zero is a unit since
the transverse Jacobian is invertible and the numerator at
zero vanishes. The coefficients of degrees zero, one and two
of $x'$ are $0,1,0$ by \eqref{e:profiles}. A fractional linear
map with these coefficients is the identity, also over the
truncated transverse Taylor ring. Degrees three and four in
the $u_1$ identity now give $y'=y,z'=z$. Hence the labels
agree and the relabelling jet is the identity.

The velocity density relation is $\alpha=c_0^{-2}\alpha'$
with the original unscaled target profile here. Continue to
$x=0$ to get $c_0=1$. The intercept class fixes $F_0,B_0$
by the two pairings used after \eqref{e:formal}. Form the
three hatted quantities in \eqref{e:two} and use
\eqref{e:canonical-input} at the common label with $x>0$.
The common central profiles cancel.
The differences of the four inputs are analytic in
all three variables and have zero jets at the matched label.
They therefore vanish identically.
\end{proof}

\section{Compact Cauchy data and the singular ends}\label{sec:compact}

To realize the histories in a compact universe we choose
a regular region on which a long light path still fits
inside the domain of the local solution. Its geometry
is close to Kasner after a constant change of units.
An intrinsic choice of a compact surface will then allow
comparison of two maximal developments.

\subsection{One compact universe and comparison without a mark}
\label{s:compact}

We put both families of observers on a large part of one regular
Cauchy torus. Two different size estimates enter the argument.
In the original labels the whole region is very small. After
normalization at a point of the initial graph it contains a
box large enough for the entire remaining causal travel of
an observer.

\subsubsection{A regular spatial chart}
Take the initial volume loss in Theorem~\ref{t:local} to be
$\delta$ much smaller than $\epsilon$, using the stricter
successes at the central input. We may take the initial face
trim smaller than $\delta h_1$. On the trimmed root let $t=g(\xx)$
be the graph of \eqref{e:mark}. Both the geodesic and intrinsic
position maps on this graph differ from the identity by
$O(\eta)$ in $C^1$ at scale $R_1$. The images of the retained
labels thus each occupy a fraction $1-O(\delta)$ of the root
in coordinate volume.

For a centre $\xx_0$ at distance at least $2\delta h_1$ from
the faces put
\[
    \mu=\frac{-\sum_i v_i(\xx_0)}{N_g(\xx_0)},\qquad
    \g_{\rm reg}=\mu^2\g ,
\]
where the subscript $g$ means evaluation on the graph and $v$
is the initial free velocity. Let $\xx=Y(z;\xx_0)$ be given
by successive flows of $\mu^{-1}(e_i)_g$ in the three label
directions as in Section~\ref{s:limits}. These are vector
fields on the label box. Every fixed bounded box of $z$
is allowed for sufficiently large $R_1$. With
$\Omega=\diag(e^{\ell_i})C$ we have
\begin{equation}\label{e:reg-chart}
   Y-\xx_0=O(\eta),\qquad
   \partial_{\xx_0}Y=I+O(\eta),\qquad
   \mu\Omega_g\,\partial_zY=I+O(\eta)
\end{equation}
through any required fixed order. Indeed $\mu^{-1}e_i$ are
small in labels on an inverse moderate neighbourhood where
$N_g/N_g(\xx_0)$ is bounded. Centre dependence through
$\log\mu$ costs moderate factors. For the last assertion,
the brackets in their own frame are small by the initial
gap depths. The extra terms from the graph have a small factor
$\mu^{-1}e_i(g)$ times the coefficients of $\partial_t e_j$
in the frame. Transporting derivatives in this moving basis
as in Section~\ref{s:limits} proves \eqref{e:reg-chart}.

In these coordinates the rescaled induced data are close in
the same fixed orders to
\begin{equation}\label{e:regular-pair}
        \gamma_{\rm K}=I,\qquad K_{\rm K}=-\diag(p_i),\qquad
                       p_i=v_i(\xx_0)/\textstyle\sum_j v_j(\xx_0).
\end{equation}
In fact the correction to the metric is the negative square
of $\mu N_g\,\dd_z g$ and is small. The graph normal differs
from the ambient one by small orthonormal components, as do
the second forms after multiplication by $N_g$ in that frame.
For the latter assertion differentiate the normalized sum of
the ambient normal and the spatial components $Ne_i(g)$.
Scaled tangent derivatives use $Ne_i+Ne_i(g)\partial_t$ and
the scaled connection coefficients are moderate. The additional
terms are small. Finally $N_g(Y)/N_g(\xx_0)=1+O(\eta)$ and
the exponents vary by $O(\eta)$ on the chart. The triples
in \eqref{e:regular-pair} range over a compact set with distinct
exponents and maximum strictly below one.

\subsubsection{A fixed causal margin}
Keep $z$ constant along vertical lines. In this chart, on the
past side of the graph wherever the nested solution exists,
there is a common speed bound $|\dd z/\dd t|\le h_0(t)$ with
\begin{equation}\label{e:speed}
                       \int_{t_0}^\infty h_0(t)\,\dd t\le C_0 .
\end{equation}
The constant can be fixed before choosing the chart size and
the volume tolerance. In fact we have a useful estimate on
every vertical segment, with $F=N\Omega^{-1}$ and $s\ge t$,
\begin{equation}\label{e:cone-integral}
 \|F(t)^{-1}F(s)\|\le
      \exp\left(-\int_t^s\frac{\dd a}{\sqrt a\,P(1+\log\sqrt a)}\right).
\end{equation}
Indeed $\partial_t F=F((\tr k)I-\mathcal T(k))$ and
\[
         (\tr k)I-k\le-I/(\sqrt t\,P(1+\log\sqrt t)).
\]
At a swap the eigenvalues of the model block are the free
velocities by Proposition~\ref{p:canonical}. At curvature the
diagonal interpolates between the two free triples. All
pair sums are negative with the required bound by
Lemma~\ref{l:geometry}, and the remaining entries and errors
are small. Apply this inequality to the squared length of
any linear combination of rows. The right side of
\eqref{e:cone-integral} has integral at most
$\sqrt t\,P(1+\log\sqrt t)$ in $s$ by splitting at $2t$.

Every point of the nested solution has a vertical segment
back to the graph by nesting. By \eqref{e:reg-chart} the
speed is at most $2\|\mu\Omega_g F\|$. This bound starts
at $2\mu N_g\le C/R_1$ and decays at relative rate at least
$c/R_1$ over a first interval of length $c'R_1^2$ by the
initial gap and \eqref{e:regular-pair}. The oscillation of
$g$ is smaller than one by \eqref{e:reg-chart}. Thus we may
use a common exponential majorant starting at the earliest
graph time with a fixed small enlargement. The remaining
integral tends to zero by \eqref{e:cone-integral} applied
after this interval, proving \eqref{e:speed}.

\subsubsection{Selecting the box and preserving its past}
Take large fixed rectangular periods in $z$ and nested boxes
inside the fundamental rectangle. Allow a margin greater
than $6C_0+10$ between the central box and the boundary of
the prescribed data box, and a further fixed collar for
extension. The periods can be chosen so the relative volume
lost is arbitrarily small.

At the central input there is a common centre $\xx_0$ for
which each of the two populations has fraction $1-O(\delta)$
in the central box. Indeed at each fixed $z$ the map from
the cube of centres to $Y(z;\xx_0)$ has derivative within
$\eta$ of the identity. It is injective by convexity with
Jacobian bounded below. The fraction of bad centres is at
most $C\delta$ for the union of the two exceptional sets in
the root. Integrate in $z$ and average over centres. By
\eqref{e:regular-pair} the same estimates hold in induced
volume up to $o(1)$.

The same centre works on a smaller open parameter ball.
Keep compact subsets of the two strict successes whose
images lie strictly inside the central box and satisfy the
volume requirements with room. On a neighbourhood of each
compact set the auxiliary position map to chart coordinates
is a diffeomorphism onto its image, by injectivity and the
nonsingular derivative. This persists for nearby inputs.
The Jacobians and volume densities vary continuously there
with a finite upper bound $J$, possibly very large. Choose
a truncation of the good label conditions so late that the
uniform tail loss times $J$ is smaller than the remaining
allowance in the chart. Then restrict the ball to preserve
the relaxed finite conditions on these compact sets. Grid
margins do not depend on the input. Remove the remaining
failures for each input separately. Their images have the
required small volume. On the remaining labels the auxiliary
position maps agree with the true ones. This order of choices
allows for the exponentially small label volume of the chart.
We can use Borel populations in parameter and label together
by the countable finite tests and the continuous position
maps, and compact subsets for each individual member.

Apply Proposition~\ref{p:extension} of the Appendix to the
regular data \eqref{e:regular-pair}, keeping the prescribed
box. Take its fixed perturbation amplitude small after the
periods and the accuracy in the desired finite norms are fixed.
Then take $R_1$ sufficiently large for the local estimates
and the required closeness to the background. All choices
are uniform in the compact range of exponents. We obtain
smooth data on one torus with the geodesic population of
volume fraction greater than $1-\epsilon$ and both populations
of fraction greater than $9/10$ by reducing the initial losses.
Smooth dependence in the parameters follows from the same
proposition and the smooth graph and flow constructions.

In the slightly trimmed prescribed box let $d(z)$ be distance
to the complement. Keep the open past region of the nested
solution satisfying
\begin{equation}\label{e:protected}
               t>g(\xx),\qquad d(z)>2\int_{t_0}^t h_0(v)\,\dd v .
\end{equation}
A future causal curve cannot leave through this side by
\eqref{e:speed}, or through a receding face towards smaller
$t$. It reaches the regular graph. Retained trajectories
starting in the central box stay in \eqref{e:protected}
throughout their past, since their total travel is at most
$C_0$ and they already stay inside the nested region. The
strict margin includes the charts of Section~\ref{s:limits}
on every fixed rescaled box at sufficiently late times.

By local Cauchy uniqueness a short development of the extended
torus agrees with a collar of the graph near the trimmed box.
Take product coordinates on this collar agreeing there with
$(t-g(\xx),z)$. One can extend the transverse coordinate field
by a cutoff to a timelike field on the collar and use its flow
from the torus, shortening the collar to keep spacelike slices.
This identifies \eqref{e:protected} and the collar on their
overlap as an open spacetime in common product coordinates.
The torus is Cauchy by the future-curve property just proved.
The maximal development theorem \cite{CBG,Sbierski} embeds
this region in the maximal globally hyperbolic development.
The retained curves have no further regular endpoint by
curvature divergence.

The regular scaling $\mu$ used for insertion depends on the
input. Multiply the whole extended metric afterwards by the
constant $(\mu_c/\mu)^2$ for that member, where $\mu_c$ is
the value at the central input. Thus on all prescribed regions
the final metric is the original local metric times the
\emph{same} constant $\mu_c^2$. Restrict the input ball again
to retain the desired closeness in fixed norms. Fractions and
proper time ratios are unchanged. On any prescribed finite
history, nearby inputs still have the same region of comparison
by the strict causal margins and the finite plateaux. Varying
the insertion chart there adds just a Lie derivative upon
identifying the metrics. Theorem~\ref{t:rigidity} therefore
applies also to variations of the compact family.

\subsubsection{An intrinsically recognizable compact surface}
Use the regular normalization temporarily and write $V_0$ for
the coordinate volume of the fixed rectangular torus. Let
$k_\Sigma=-\tr K_\Sigma$ be future expansion. For small fixed
$a>0$ there is a strip of compact Cauchy surfaces of constant
mean curvature with
$1+a\le k_\Sigma\le1+2a$ just to the past of the insertion
surface. On the Kasner background use proper time $s$ with
insertion at one and $k_\Sigma=1/s$. The graph operator for
future displacement linearizes to $\Delta-s^{-2}$, invertible
on the torus. Smooth Cauchy dependence on a fixed regular
strip and the implicit function theorem give the assertion
uniformly over the compact exponent range. Such graphs are
Cauchy also in the maximal development. Indeed a sufficiently
short compact product collar of the initial Cauchy torus
is crossed from one side to the other by each inextendible
causal curve, and the graphs are spacelike with time difference
strictly monotone there.

Choose a surface by
\begin{equation}\label{e:CMC}
          k_\Sigma^3\Vol(\Sigma)=V_0(1+3a/2)^2 .
\end{equation}
In Kasner the left side is $V_0 k_\Sigma^2$, so the endpoints
straddle the required value. These surfaces are nowhere
umbilic. On the short strip the Weyl gaps, signs in
\eqref{e:Hder} and strict separation from the cuts persist.
Transport by $n_{\rm W}$ from insertion to the chosen surface
has volume distortion as close to one as desired for small
$a$ and sufficiently close data. Thus distinguished intrinsic
histories with their first passages still ahead occupy a
fraction greater than $1/2$ on this surface.

We give the uniqueness argument needed for comparison.
A conformal diffeomorphism of maximal developments is a
homothety by Section~\ref{s:weyl}. The image of the chosen
surface and the chosen target surface have nonzero constant
expansions and equal values of $|k_\Sigma|^3\Vol$, invariant
under rescaling. If they differ, there is positive maximum
proper time separation in at least one direction, by viewing
them over a timelike flow. For a maximizing future geodesic
of length $l>0$ from the first to the second, sum the three
second variations with parallel spatial fields multiplied
by $f$. Orthogonality at both ends and zero Ricci give
\[
       0\ge -3\int_0^l(f')^2\,\dd t+
                              k_2 f(l)^2-k_1 f(0)^2 .
\]
Taking constants and then small linear perturbations in case
of equality gives $k_1>k_2$. Reverse separation is impossible
and contact is excluded by the Laplacian comparison at a
minimum of the graph difference. Thus the surfaces are
strictly ordered.

Opposite signs would give a maximal Cauchy torus between
them by the mean curvature barrier theorem
\cite[Theorem~6.1]{Gerhardt}, \cite[Theorem~3]{Galloway}.
The constraint gives nonnegative scalar curvature there,
hence flatness by \cite{SY} and
then zero second form. Cauchy uniqueness would give a flat
development. Thus both expansions are positive in the
target orientation. With $k_1>k_2>0$ the linear test from
one to $k_1/k_2$ gives $l\le3(1/k_2-1/k_1)$.
Every point of the second surface is reached by a maximizing
normal from the first. Before its first focal point the cube
root of the normal volume Jacobian at fixed normal time is
concave by Raychaudhuri, with initial value one, slope $k_1/3$
and strictly negative second derivative initially by
nonumbilicity. There is no focal point before the end of
a maximizing segment. Thus at intersection the volume
Jacobian is strictly below $(k_1/k_2)^3$, also at a focal
endpoint by continuity. Restricting to the graph of the
intersection time only decreases this Jacobian by the Gauss
lemma. The area formula on the maximizing subset gives
$k_2^3\Vol_2<k_1^3\Vol_1$, contrary to \eqref{e:CMC}.
The surfaces must coincide.

The homothety therefore matches two subsets each of fraction
greater than $1/2$ on the same normalized surface. On the
positive-volume intersection the intrinsic histories agree
to the singular end by uniqueness of the flow. Neither
could continue regularly past the other's end because of
curvature divergence. Undo the regular normalizations and
apply Theorem~\ref{t:recovery}. All four inputs agree.
For a self-map the scale is one and the matched histories
have identical limiting labels. Uniqueness at infinity and
preservation of $H$ fix these histories pointwise. Their
union on a regular strip has positive spacetime volume,
so the isometry has identity first jet at a density point.
Geodesic continuation on the connected development proves
it is the identity.

This proves the first part of Theorem~\ref{t:freedom} and
Theorem~\ref{t:existence} except for the assertions on all
causal approaches, proved in Sections~\ref{s:ends} and
\ref{s:strength}. The spatial results of
Section~\ref{sec:statistics} apply with the
induced volume on the compact population since the parameter
is still a submersion and \eqref{e:clock} holds there. This
completes Theorem~\ref{t:information}.

\subsection{Causal curves at the same singular end}\label{s:ends}

Two past inextendible causal curves will be said to have the
same end if they have the same chronological future. We use
curves continued to the launching surface when counting the
whole record.

\begin{proposition}\label{p:ends}
Different points of $\cK$ give different ends. Every causal
curve at such an end has the same record as the normal there,
with $|\mathcal I|\to\infty$. The normal is the unique unit
timelike geodesic there of bounded Lorentz factor relative to
$u_{\rm W}$ near the end. It is also the unique path up to
parametrization realizing length $\tau_*$ from $\Sigma$ to this
end. No causal curve at this end can accumulate there in a
$C^1$ isometric embedding into a spacetime of the same dimension
with continuous Lorentzian metric.
\end{proposition}

\subsubsection{Confinement}
Fix the terminal label $\xend$. On its inverse moderate tubes the
three columns $F_i=Ne_i$ of the coordinate light cone in density
labels are small with first derivatives by \eqref{e:directions}.
Take a positive majorant $h_c$ of causal speed with room, of
the same small size, and write
\[
                     l_c(t)=\int_t^\infty h_c(r)\,\dd r\le\eta .
\]
All future paths from the normal to $\Sigma$ stay in the
constructed region with
\begin{equation}\label{e:confined}
                         |\xx(t)-\xend|\le l_c(t).
\end{equation}
Indeed integrate first on the normal and then on the path
towards decreasing $t$. This keeps a strict margin inside the
tubes. In the insertion chart the total displacement is bounded
by \eqref{e:speed} with the fixed spare margin. The same holds
starting on the history of $n_{\rm W}$ of label $\xend$. It fits
in the chart since the change to this history from the regular
part of the normal costs at most $2C_0$ via the limit. On every
finite strip the future paths thus stay in compact subsets of
the chart region including the launching graph.

These conclusions extend to the closure of the chronological
future on the past side of $\Sigma$. In fact points with
$t\to\infty$ cannot accumulate in the smooth spacetime by the
uniform divergence of $|\mathcal I|$ in the tubes. On bounded
strips use the compactness with strict margins. The same proof
works if additional closed regions are removed at late cuts as
in Section~\ref{s:strips}. For this it suffices that the cone
bounds hold also for a smooth auxiliary filling in the tubes,
and the terminal label in each cut chart be separated from
the deleted region by more than twice the subsequent total
travel. Then the concatenation from the limiting label along
the normal and on the future path avoids each deletion with
a strict margin. For limits at a cut from smaller times one
uses the points of crossing of that cut and continuity over
time intervals tending to zero.

Two curves in the region tending to the same label have equal
chronological futures. Starting at time $r$ on the second, use
towards decreasing time the controls of the first in
$\dot\xx=\sum a_i F_i$, $\sum a_i^2\le1$. The same confinement
gives existence to any fixed sufficiently late $t_1$. The
discrepancy at $t_1$ is at most
\[
            2l_c(r)\exp\left(\int_{t_1}^r C\eta(t)\,\dd t\right)
\]
by the derivative bounds. For any event strictly to the future
of the first curve choose $t_1$ with the event strictly to the
future of the point there, and let $r\to\infty$. Openness
and concatenation give one inclusion and interchange gives
the other. Conversely a causal curve lies in the closure of
its own chronological future. A past inextendible curve at
the given end therefore satisfies \eqref{e:confined}, with
$t\to\infty$ by the finite-strip margins and spatial speed
bound. This proves the distinction of the ends.

The crossing proof of Section~\ref{s:weyl} works throughout
\eqref{e:confined}. The error from changing position in the
model at $\xend$ is small by the moderate derivatives, and the
additional spatial term in the time derivative on a causal
curve is small almost everywhere. The reciprocal phase speed
is moderate. Thus the crossings are the same, with the slope
inequalities on their windows understood almost everywhere
for locally Lipschitz curves.

\subsubsection{Two characterizations of the observer}
Throughout these future paths the auxiliary time $\tau$ obeys
\eqref{e:HJ} in the true metric. The time separation from a
point of such a path to the launching surface is $\tau_*-\tau$.
Indeed the unit gradient gives this upper bound and its
integral curve realizes it by the same confinement. Since
$\tau\to0$ at the end, a strict loss on any subinterval
excludes length $\tau_*$. The gradient curves are indexed
injectively by terminal labels, proving uniqueness.

For a unit timelike geodesic running to this end use its
spatial momentum $\pi$ in the density labels. Differentiating
$\cH_g=(N^2+\sum_i\pi(F_i)^2)^{1/2}$ gives
\[
                       |\dot\pi|\le N\mbd+\eta|\pi|.
\]
Thus $\pi$ has a finite limit. Bounded Lorentz factor relative
to $u_{\rm W}$ implies the same relative to the slice normal.
In the middle of late gaps all three coframe lengths are small
and $C$ is moderate. Hence $\pi\to0$ there and its limit is
zero. Integrating from infinity gives moderate $\pi/N$.
Indeed $-(\log N)'$ along the curve is between $1/(TP)$
and $P/T$ by the speed bound. Thus the integral of $N\mbd$
from $t$ to infinity costs $N(t)$ times a moderate bound by
splitting at $2t$ as in Section~\ref{s:normals}. Absorb the
small multiple of $\sup_{r\ge t}|\pi(r)|$. Terminal uniqueness
for \eqref{e:chars} identifies the normal. Its Lorentz factor
tends to one.

\subsubsection{No continuous endpoint}
We include the local distance argument of \cite{Prescribed}
to specify precisely what is needed when changing the solution.
On every curve at the end we have a sequence of smooth
rescalings as in Section~\ref{s:limits} converging to a Kasner
metric with distinct exponents. In fact there are infinitely
many gaps with incident $3/2\le u\le3$. Use penultimate
curvature hits of eras of length at least two, or the first
of two consecutive one-hit eras. Take centres well inside
the preceding gaps. The displacement \eqref{e:confined}
preserves the estimates and all fixed rescaled boxes fit.
In the presence of further deletions it suffices to retain a
sequence of these boxes, as arranged in Section~\ref{s:strips}.

Here is a fact about any such Kasner limit that we will also
use for geodesic deviation. No nonconstant causal geodesic has
vanishing transverse tidal form on an interval. For a timelike
one vanishing would give zero electric tensor, contradicting
$\mathcal I>0$. For a null direction with spatial unit vector
$n$ the screen form is proportional to the trace-free restriction
of $D=\diag(p_i(1-p_i))$ to $n^\perp$. This follows from the
zero magnetic tensor and the vacuum identity
$C_{ijkl}=-\varepsilon_{ijm}\varepsilon_{kln}E_{mn}$ for
electric tensor $E$. The entries of $D$ are distinct, with
differences $(p_i-p_j)p_k$. Order them as $a<b<c$. A scalar
restriction must be $bI$ by interlacing. The plane contains the
middle axis, since otherwise its projection to the extreme
axes is onto and $D-bI$ cannot vanish on it. Thus $n_b=0$
and $n_a^2/n_c^2=(b-a)/(c-b)$. This cannot persist since the
direction components are proportional to conserved spatial
momenta times distinct powers of Kasner proper time.

Suppose images of points tending to the end converge to the
origin of a chart with continuous metric, Minkowskian there.
This is a boundary point by curvature divergence in the source.
Take the vertical axis timelike with time sense agreeing on
a subsequence. Avoid the image of the compact confined set on
a fixed regular base slice. Every future causal path in this
chart from those images stays in the source. Indeed until the
base it stays in compact sets on the bounded strips by the
confinement argument, and the image is open. Thus the short
positive vertical axis lifts, since each point is reachable
from sufficiently late images by straight timelike paths. Its
lift tends to the same end as it runs to zero by compactness
on finite strips and \eqref{e:confined}.

Take centres $b_j$ on the axis with the stated Kasner limit,
and points $a_j$ farther towards the end on the axis at fixed
small positive rescaled time $\sigma$ from $b_j$. The diamonds
of these tips lie in uniformly small convex normal neighbourhoods
in the rescaled charts. Indeed coordinate speeds in $\sigma$
are bounded on a fixed box and the normal neighbourhoods can be
chosen uniformly by smooth convergence. Time separations inside
the local diamonds agree with those in the extension chart
up to the change of units. A connection in that chart lifts
by confinement. Conversely every causal connection in the
normal neighbourhood deforms with fixed endpoints to the
vertical lift through causal connections, by replacing
successive initial segments by geodesics to deform both to
the unique geodesic. Staying in the chart is open and closed
in this homotopy since the chart cone bound confines all
connections there to a smaller compact box
\cite[Lemma~2.12, arXiv numbering]{Hol}. Concatenate to the
tips for internal pairs.

Divide extension coordinates relative to one tip by the
vertical separation, tending to zero. The diamonds stay
bounded and the metrics in these units converge uniformly
to Minkowski. For convergent pairs of internal points the
distances in these units tend to their flat values by upper
comparison with a wider constant metric and the straight-line
lower bound for timelike limit pairs. In particular tip
distance tends to one.

In the rescaled source let $\alpha_j:[0,1]\to M$ be the
affine geodesic from $b_j$ to $a_j$ of length $D_j$. On taking
a subsequence it converges smoothly to a nonconstant causal
geodesic $\alpha$, possibly null. Use
$F_j(x,y)=-|\exp_x^{-1}y|^2_{\g_j}$ with the signed metric
square, smooth even at null separation. For $0<r<u<1$ and
a unit spacelike $e\perp\dot\alpha(u)$ take converging such
$e_j$ at $\alpha_j(u)$, correcting orthogonality along a fixed
timelike vector if necessary. With $B_j=\exp_{\alpha_j(u)}
(\delta D_j e_j)$, first variation and Taylor expansion give
\[
 \frac{F_j(\alpha_j(r),B_j)}{D_j^2}
   =(u-r)^2+\frac{\delta^2}2
     \nabla_2^2 F_j\big|_{(\alpha_j(r),\alpha_j(u))}(e_j,e_j)
        +O(|\delta|^3D_j).
\]
The expansion holds also at the tips. For fixed $r-h,r,r+h$
strictly between zero and $u$ and small $|\delta|$, $B_j$ is
inside the diamond and timelike related to the three points.
By distance comparison the second difference of the left side
tends to $2h^2$. Indeed in any convergent limit of the extension
coordinates the three collinear points have flat distances
$h,h,2h$ in tip units. Equality in the reverse triangle
inequality makes the middle point the midpoint.

Letting $\delta\to0$ now shows that the limiting Hessian on
the right is affine in $r$. Yet for $k=\dot\alpha(u)$ it is
\[
              -2+\tfrac23(u-r)^2
                  \langle R(e,k)k,e\rangle+O((u-r)^3).
\]
Indeed it equals $-2(u-r)\langle J'(u),e\rangle$ where
$J(r)=0,J(u)=e$ for the Jacobi field on $\alpha$. Expansion
of $J''+R(J,\dot\alpha)\dot\alpha=0$ in a parallel frame
gives $J'(u)=e/(u-r)-(u-r)R(e,k)k/3+O((u-r)^2)$, also for
null $k$. Thus the tidal form vanishes all along the limit,
contradicting the Kasner calculation. This proves
Proposition~\ref{p:ends}.

\subsection{Collapse of every infinitesimal volume}\label{s:strength}

One can test the strength of these singularities without
any typicality assumption on the history or direction.
Use a causal geodesic at an end in Proposition~\ref{p:ends},
with tangent $k$ towards the past. Use mass $m=1$ or $0$,
so $\g(k,k)=-m^2$. Write $\lambda$ for remaining affine length
and $\lambda_*$ for its value at launch. Use the rest space
of a timelike $k$ or the screen $k^\perp/\mathbb R k$ of a
null $k$. Their respective dimensions are $d=3,2$. Denote
the tidal operator $R(\cdot,k)k$ there by $\mathcal R$ and
the energies measured by the slice normal and the principal
observer by $E$ and $E_{\rm W}$.

\begin{theorem}\label{t:strength}
All these geodesics have finite affine length. At the end
\begin{equation}\label{e:energy-clock}
 \tfrac12-o(1)\le\lambda k_{\rm W} E_{\rm W}\le\tfrac{13}{8}+o(1),
 \qquad 0<c\le\limsup\lambda^2\|\mathcal R\|\le C .
\end{equation}
Put $Q=k_{\rm W}E$, $s=\int_{\rm launch}^t Nk_{\rm W}\,\dd t$.
For the evolution $\Psi$ of transverse Jacobi states
$(J,\nabla_kJ/Q)$ from launch, in orthonormal frames,
\begin{equation}\label{e:jacobi}
                  \|\wedge^d\Psi\|\le C\exp(-s/P(1+\log s))
\end{equation}
at late times, uniformly even for unbounded launch energies.
In particular every transverse Jacobi volume tends to zero.
\end{theorem}

This implies the strong curvature condition of Tipler
\cite{Tipler,AS}. The estimate allows twisting families
and arbitrarily many caustics.

\begin{proof}
Put $h=-\tr(NK)$, $P_s=NK/(-h)$ in the orthonormal slice
frame. Then $\tr P_s=1$ and $1/3\le\tr P_s^2\le1+o(1)$.
For the spatial velocity $v$ relative to the slice normal,
\[
   \frac{\dd\log E}{\dd t}=hP_s(v,v)-Nv(\log N),\qquad
   \frac{\dd\log k_{\rm W}}{\dd t}=h\tr P_s^2+O(\eta).
\]
Differentiate the contraction with the unit normal, whose
acceleration is the spatial gradient of $\log N$, and use
\eqref{e:Hder}. The acceleration term is small in these units.
For a unit spatial vector $w$ put $b=P_s(w,w)$. Then
\[
             \tr P_s^2+b\ge b^2+(1-b)^2/2+b
                              =1/2+3b^2/2 .
\]
Interpolation with $v=0$ gives a lower bound $1/3$ on the
unit ball. The upper bound is $2+o(1)$. Thus $Q\to\infty$
since $\int h\,\dd t=\infty$. Dividing $-\dd(1/Q)/\dd t$
by the positive affine speed $N/E$ gives
$\tr P_s^2+P_s(v,v)+o(1)$. Integration proves finiteness
and gives $\tfrac12-o(1)\le\lambda Q\le3+o(1)$.
Also $E_{\rm W}/E=1+o(1)$. We have $\dd s/\dd\lambda=-Q$, so
$s$ and $\log(\lambda_*/\lambda)$ are comparable at late times.

The slice-frame curvature is $O(k_{\rm W}^2)$ by the scalar
constraint bounding $c^2$ by $C h^2$ in Section~\ref{s:weyl}.
The tidal components are $O(Q^2)$ even at large boost. The
transverse spatial vectors require no boost and the wedge
of the longitudinal axis with the unit timelike tangent is
unchanged. For light use the spatial plane normal to the
direction. For the lower limsup take the distinct Kasner
subsequence of Section~\ref{s:ends}. At centres indexed by $i$
use metric multiples $k_{{\rm W},i}^2$ and affine parameter
$(\lambda_i-\lambda)Q_i$. Then the slice energy is one at
the centre, and a subsequence converges smoothly to a
nonconstant causal geodesic on a common short interval with
$\lambda/\lambda_i$ bounded above and below. In a null limit
take two perpendicular spatial axes and transport in parallel,
also for a sequence of timelike geodesics. The corresponding
tidal block in rescaled units converges to the screen block.
In a timelike limit take a full converging rest frame. The
Kasner calculation of Section~\ref{s:ends} proves the lower
bound by compactness in $3/2\le u\le3$ and in the normalized
initial directions.

\subsubsection*{The sharp upper bound for the affine clock}
We compute how much affine time can remain in units of
$1/Q$. The preceding bounds give
\begin{equation}\label{e:tail-energy}
         \lambda Q(s)=\int_0^\infty\frac{Q(s)}{Q(s+r)}\,\dd r,
        \qquad \frac{Q(s)}{Q(s+r)}\le e^{-r/4}
\end{equation}
for all sufficiently late $s$. Thus every subsequential
limit can be computed in one of the models of
Proposition~\ref{p:limits}. Normalize the initial energy
to one and take a convergent subsequence of the initial
three-velocities in the closed unit ball. In the rescaled
metric, affine lengths in this normalization are measured
in units $1/Q$ up to a factor tending to one.

Only convergence of the frame equations \emph{along the
curve} is needed here. Denote the matrix of $NK$ by
$k_{\rm sl}$. In the rescaling of Section~\ref{s:limits}
the extra spatial transport terms in the equations for
$k_{\rm sl}/\omega,c/\omega,N/N_c$ are small by
\eqref{e:confined} and the scaled derivative bounds.
The normalized connection is determined up to $o(1)$
by $k_{\rm sl}/\omega,c/\omega$, since the spatial lapse
gradient is small. The geodesic equation in this frame
therefore converges on every fixed interval of the
rescaled time, by ordinary differential equation dependence.
In both models $s$ increases without bound as $\sigma$
increases, by integrating $-\tr(k_{\rm sl}/\omega)$ in the limit.
The tail in \eqref{e:tail-energy} is uniform. This argument
also works when the limiting Kasner metric is flat.

In the Kasner limit, with spatial velocity components
$v_i$ and $v_0^2=1-\sum_i v_i^2$ initially, the integral is
\begin{equation}\label{e:axis-integral}
       \int_0^\infty
       \frac{e^{-r}\,\dd r}{\sqrt{v_0^2+\sum_i v_i^2 e^{2p_i r}}}
                        \le \frac32
\end{equation}
by conservation of spatial momenta and $p_i\ge-1/3$.
For type II write $u=u_*'$, $D=u+1/u$, $y=\tanh z_*$,
$r=a_*\sigma$ and $C(r)=\cosh r+y\sinh r$. Let $E(r)$
be the limiting energy and $b_i(r)$ the spatial components
of the tangent in the orthonormal frame of \eqref{e:IIlimit}.
With $z=z_*+r$ and primes denoting $\dd/\dd r$,
\[
 (b_1^2)'=\tanh z\, b_1^2,\qquad
 (b_2^2+b_3^2)'=(u-\tanh z)b_2^2+(1/u-\tanh z)b_3^2 .
\]
The first identity uses the conserved momentum of the
central translation $\partial_{z^1}$. The second follows
by subtracting it from the energy equation. Consequently
\[
 E^2\ge v_0^2+v_1^2 C+(v_2^2+v_3^2)e^{r/u}/C .
\]
The remaining affine length is
$\tfrac12(D-y)\int_0^\infty e^{-Dr/2}\sqrt{C(r)}\,E(r)^{-1}\,\dd r$.
By convexity of $x^{-1/2}$ it is bounded by the largest of the three
values for pure components in this lower bound.
The central direction gives $1-y/D\le3/2$.

For the comoving observer the value is
\begin{equation}\label{e:normal-clock}
      \mathfrak b_0(D,y)=\frac{D-y}{2}\int_0^\infty
                   e^{-Dr/2}\sqrt{\cosh r+y\sinh r}\,\dd r .
\end{equation}
Use Jensen's inequality with exponential density of rate
$(D-1)/2$ on the remaining square root
$\sqrt{(1+y+(1-y)e^{-2r})/2}$. This gives
\[
 \mathfrak b_0^2\le \frac{(D-y)^2(D+1+2y)}{(D-1)^2(D+3)}
        \le\frac{(D+1/3)^3}{(D-1)^2(D+3)}
        \le \frac{343}{135}<\left(\frac{13}{8}\right)^2 .
\]
Maximize in $y$ at $-1/3$ and then in $D\ge2$ at two.

For a null direction along the second or third axis
use respectively $\nu=u$ or $1/u$. It stays axial by
the geodesic equations with zero central momentum.
The value for the third axis is the last bound needed
in the convexity argument. Both values are
\begin{equation}\label{e:horizontal}
 \begin{aligned}
   \mathfrak b_\nu(D,y)&=\frac{D-y}{2}\int_0^\infty
                        e^{-(D+\nu)r/2} C(r)\,\dd r
      =\frac{(D-y)(D+\nu+2y)}{(D+\nu)^2-4},\\
  \frac{13}{8}-\mathfrak b_\nu(D,y)
    &=\frac{(x^2-3)^2/(2x^2)+2(y-x/4)^2}{x^2+4/x^2},
                    \qquad x=1/\nu .
 \end{aligned}
\end{equation}
This proves the upper bound. Its attainment along single
rays will follow in Section~\ref{s:optical-extrema}.

\subsubsection*{Long intervals with nearly constant direction}
In parallel orthonormal coordinates, with dot now denoting
an $s$ derivative, the system is
\begin{equation}\label{e:transverse}
                    \dot J=V,\qquad
              \dot V=-\mathcal R J/Q^2-(\dot Q/Q)V .
\end{equation}
The coefficients are uniformly bounded. In a moving frame
subtract its skew connection on the two diagonal blocks.
On a slab write $l=1+\log R$. The region where absolute
pulse phase is at most $l^2$ has $s$ length at most $P(l)$
by the phase speeds and the bounds on $h$. On each of the
remaining intervals the connection in units of $k_{\rm W}$
and curvature in units of $k_{\rm W}^2$ agree with those of
the free Kasner metric to $O(l^{-A})$ for every fixed $A$.
Use the exponents $p_j$ in the current axis order at the
terminal label. This follows from the hyperbolic function tails
of $NK$ and the bracket, the frame rotation of
Section~\ref{s:limits} and \eqref{e:confined}. The errors
also have integrals $O(l^{-A})$ since the phase tails cost
at most $P(l)e^{-l^2}$ and $s$ length is at most $\exp(Cl)$.

Adjoin $v_0=m/E$, $p_0=0$, so the four $v_\alpha$ form a
Euclidean unit vector. Up to the same errors,
\[
     \dot v_\alpha=(p_\alpha-b)v_\alpha,\qquad
      b=\sum_\alpha p_\alpha v_\alpha^2,\qquad
     \dot b=2\sum_\alpha (p_\alpha-b)^2v_\alpha^2 .
\]
Indeed the spatial components before division by $E$ acquire
individual logarithmic rates $p_j$ in the Kasner comparison.
The variance thus has bounded integral. It equals
$\sum_{\alpha<\beta}(p_\alpha-p_\beta)^2v_\alpha^2 v_\beta^2$.
The gaps are at least $1/P(l)$ by Lemma~\ref{l:geometry}.
Outside $\delta$-balls about the signed axes the variance is
therefore at least $\delta^2/P(l)$, where $\delta=l^{-M}$
with $M$ large and fixed.

Mark grid intervals of length $c_1\delta$ that meet the
complement of the $2\delta$-balls, and any last partial cell.
For small fixed $c_1$ the full marked cells lie outside the
$\delta$-balls by the derivative bound. Hence their number
and total length are polynomial in $l$. Join adjacent unmarked
cells. On each resulting piece the direction stays within
$2\delta$ of one signed axis.

\subsubsection*{The constant Jacobi systems}
On an unmarked piece \eqref{e:transverse} has coefficients
within $O(\delta)$ of one of the following constant systems.

Near the time axis use the small boost of the slice frame to
the unit tangent. Its spatial rotation per unit $s$ is
$O(\delta)$ by the velocity equation and the small spatial
rotation of the Kasner comparison. The limiting damping is
one and the tidal entries are $p_j(1-p_j)$.

Near spatial axis $i$ write $w$ for the spatial unit direction.
Use the other two axes projected orthogonally to $w$ and
orthonormalized. The rotation is $O(\delta)$ since
$\dot w=O(\delta)$ in the frame. For a massive particle
add $E(w+|v|n)$ with $n$ the slice normal and $v$ here the
three-velocity. To pair this axis with the derivative of
a transverse vector one can subtract $|v|k$, leaving $w/E$,
since $k$ is parallel. This gives $O(\delta)$ also at unbounded
boost. The longitudinal tidal row after scaling is $O(\delta)$
by the wedge calculation. The limiting damping is $1+p_i$.
The screen entries are $p_i(p_j-p_k)$ and its negative for the
remaining indices $j,k$, by the electric tensor calculation
above.

The eigenvalues of each generator are the negatives of the
following numbers. Near the time axis they are $p_j,1-p_j$
on each axis. Near spatial axis $i$ they are $p_j,1+p_i-p_j$
on each transverse axis, and $0,1+p_i$ on the longitudinal
axis when present. Indeed $p_j(1+p_i-p_j)=p_i(p_j-p_k)$.

The sum of the $d$ smallest numbers in each list is at least
$1/P(l)$. For the time axis order $p_1<p_2<p_3$. The sum is
$2(1-p_3)$ if $p_2\le1/2$ and $1+2p_1$ otherwise. For a
spatial axis put $a=1+p_i$, $c=p_i(p_j-p_k)$. The sum is
\[
             a-\tfrac12\big(\sqrt{a^2-4c}+\sqrt{a^2+4c}\big)
                                     \ge c_0 c^2
\]
for an absolute $c_0>0$, by strict concavity with second
derivative bounded away from zero over this bounded range.
Use again the velocity and gap bounds of Lemma~\ref{l:geometry}.

\subsubsection*{Products}
On the $d$th exterior power the induced constant generator
has eigenvalues with real parts at most $-1/P(l)$ by these
sums. Unitary triangularization and successive integration
with uniformly bounded matrix entries give semigroup bound
$C(1+r)^C\exp(-r/P(l))$ at time $r\ge0$. Bound this by
$P_1(l)\exp(-r/P_1(l))$ with a polynomial independent of $M$.
The induced perturbation has norm $O(\delta)$. Duhamel and
Gronwall with $C\delta P_1(l)^2<1/2$, fixing $M$ sufficiently
large, give $P_1(l)\exp(-r/(2P_1(l)))$ on each unmarked
piece. On all other pieces use the uniform exponential bound
in parallel frames. Orthogonal frame changes cost one.
The number of pieces, their exceptional total length and
the number of slabs up to the current time are polynomial in
$1+\log T$, $T=\sqrt t$, also when stopping inside a piece.
The product thus has log norm bounded by
$P(1+\log T)-s/P(1+\log T)$. Use $T/P\le s\le TP$ at late
times from the lapse bounds to get \eqref{e:jacobi}.
\end{proof}

\begin{corollary}\label{c:normal-clock}
On almost every retained normal the cluster set of
$\tau k_{\rm W}$ is $[1,B_*]$, where
\[
        B_*=\max_{-1\le y\le1}\mathfrak b_0(2,y),\qquad
                   \frac32<B_*<\frac85 .
\]
\end{corollary}
\begin{proof}
The Lorentz factor tends to one. All limits are thus one
or \eqref{e:normal-clock}, and the whole list occurs by
Proposition~\ref{p:limits}. In the latter integral put
$t=(D-y)r/2$. Its integrand becomes $e^{-t}$ times
$\sqrt{e^{-yr}(\cosh r+y\sinh r)}$. The factor under
the root starts at one and is nondecreasing in $r$,
so the maximum in $D$ is at two. The upper bound follows
from the Jensen estimate. At $D=2,y=0$ use the chord
$\sqrt{(1+x)/2}\ge 1/\sqrt2+(1-1/\sqrt2)x$ at $x=e^{-2r}$
to obtain $(4\sqrt2+2)/5>3/2$. Continuity gives the interval.
\end{proof}

\section{Local degrees of freedom along an era record}\label{sec:jets}

The recovery argument used an infinite history. We now
turn to the information available at a finite event.
We first vary all nearby vacuum jets. We then ask how
much freedom is left if the observer has to remain among
the oscillating population, even with the same infinite
record.

\subsection{Simultaneous variation of vacuum jets}\label{s:jets}

Consider an event on a retained normal. Use either its fixed
local coordinates $(t,\xx)$ or the time and terminal label
$(t,\xend)$ of the normal. In the latter convention take the
smooth extension of $\xx(t,\xend)$ in Section~\ref{s:normals}
when varying the inputs. On retained histories it is the actual
geodesic position. The extension takes values in the vacuum
chart for small variations at any fixed finite stage by
\eqref{e:protected}. In either convention the origin of the
chart used to read the jet is fixed at the specified event.
For the proof we remove the common scale $\mu_c^2$ in
Section~\ref{s:compact}, which acts by a diffeomorphism on
vacuum jets.

\begin{theorem}\label{t:jets}
Choose one event on each of $J$ distinct retained normals,
at any phases of the transitions. Denote the smallest and largest
of their $L=\log(\tau_*/\tau)$ by $L_-,L_+$, and let $d$ be
the minimum of one and all pairwise distances at launch.
There is a constant $\kappa>0$ such that for sufficiently
large $L_-$ and $m\ge2$ the following condition suffices,
\begin{equation}\label{e:jet-range}
    J+m+|\log d|+\log(2+L_+)\le L_-^\kappa .
\end{equation}
For any nearby tuple of vacuum $m$-jets
there is a nearby member realizing the tuple simultaneously
in pointed charts at the fixed observation parameters above.
The inputs and charts can be chosen smoothly in the prescribed
jets. Finitely many monomial directions in the inputs suffice.
\end{theorem}

The threshold is uniform on the smaller ball in
Section~\ref{s:compact}. The size of the neighbourhood of
realization can depend on the tuple. The clock $L$ selects
the events in the given solution. In varying the data we
use the event conventions above. Distinct orders are allowed
with $m$ the largest. In particular for any fixed $D\ge1$
one may use indices between $I$ and $I^D$ and take the
number, orders and $|\log d|$ all as large as $I^D$ once
$I$ is sufficiently large.

\subsubsection{The two jet manifolds}
Write
\[
   N_j=\binom{j+3}{3},\qquad N_j^{(4)}=\binom{j+4}{4},\qquad
   D_m=6N_m+6N_{m-1}-4N_{m-2}.
\]
A Cauchy jet consists of a spatial metric through order $m$ and
covariant second form through $m-1$ satisfying the constraints
through $m-2$. These jets form a smooth manifold of dimension
$D_m$. Indeed at a point with spatially orthonormal coordinates
the scalar curvature has nonzero coefficient of
$\partial_1^2\gamma_{22}$. The momentum symbol in the second
form in direction 1 is invertible on the components $22,12,13$,
by $\partial_j K^\flat_{ji}-\partial_i\sum_j K^\flat_{jj}$.
At each successive derivative order $l$ solve for the selected
metric derivatives of order $l+2$ and second form derivatives
of order $l+1$. Use increasing number of 1 derivatives within
each array. The other terms of the same order in the selected
variables use fewer 1 derivatives, and the scalar equation uses
only order $l$ of the second form. Thus all the equations are
independent. The triangular variables $(\ell,C)$ through $m$
and $(\vd,p)$ through $m-1$ are equivalent smooth coordinates
in the ambient space.

The manifold $V_m$ of spacetime vacuum jets of Section~\ref{s:intro}
has dimension
\begin{equation}\label{e:Vdim}
                        \dim V_m=4N_m^{(4)}+D_m .
\end{equation}
Use coordinates with spacelike slices and prescribe the four time
components of the metric freely through order $m$. The Cauchy
jet gives the initial spatial components and their first time
derivatives by the lapse and shift formulas. In the spatial Ricci
equations the coefficient of the second time derivatives of
spatial components is $-\g^{00}/2$ times the identity. This gives
all remaining jets in increasing time order. The other equations
follow to the indicated order by the contracted Bianchi identities
and the constraints, by the same recursion as in
Section~\ref{s:finite}. A fixed linear change gives such a chart
at any Lorentz jet.

We first prove surjectivity on the Cauchy manifold by varying
the four inputs and local spacelike embeddings with fixed origins.
Write $M_*$ for the left side of \eqref{e:jet-range}. On each
slab $R/P(\lambda)\le L\le RP(\lambda)$ by
\eqref{e:time} and \eqref{e:actual-line}. Thus $\lambda$ and
the hit index $i$ are bounded by a fixed polynomial in $M_*$.
In this proof moderate means $\exp(P(M_*))$. The small errors
$\eta$ are bounded by $\exp(-L_-/P(M_*))$. All jet operations
below use polynomially many derivatives and factors, with
fixed polynomials independent of $\kappa$. By taking $\kappa$
small we have the required orders in Proposition~\ref{p:orders}
and the small errors absorb all moderate factors, uniformly
over the tuple. The assertion about hit indices follows since
$R\ge c\exp(c'i^{1/3})$ and $\log R\le C(1+i)^2$.
At a common interface use
either slab. The one-sided comparison of jets including an input
derivative at fixed time holds by smooth matching.

\subsection{Independent jets with two traces fixed}\label{s:interpolation}

Two transverse functions were held fixed when solving
\eqref{e:quadrature} at $x=0$. Interior momentum jets would
appear to have two restrictions already at order zero. We show
how to vary them independently, with a quantitative bound that
also works when several observers lie on the same integration line.

\begin{lemma}\label{l:interpolation}
Take $J$ points in the original observation box at mutual
distances at least $d$, $0<d\le1$. Prescribe the $M$-jets of
the four input variations at these points, $M\ge1$. In addition
prescribe independently the pure $y,z$ derivatives of
$\delta p_f,\delta p_w$ through order $M-1$ there. There is a
linear realization by polynomial variations of the inputs of
$E_{\rho_2}$ norm at most
\begin{equation}\label{e:interpolation}
                 \exp(P(M+J+|\log d|+\log R_1))
\end{equation}
times the largest prescribed derivative. Here $P$ is a fixed
polynomial. The two traces at zero are unchanged.
\end{lemma}

\begin{proof}
In this proof moderate refers to \eqref{e:interpolation}.
For the first four jets use the polynomials
\[
       P_j(\xx)=\prod_{l\ne j}\left(
            \frac{(\xx-\xx_l)\cdot(\xx_j-\xx_l)}
                 {|\xx_j-\xx_l|^2}\right)^{M+1}.
\]
For each component multiply $P_j$ by the order $M$ Taylor
truncation at $\xx_j$ of the desired local polynomial divided
by $P_j$, and sum over $j$. The division costs a moderate
factor by using the first $M+1$ powers of $1-P_j$. Polynomial
degrees and logarithms of coefficient bounds are polynomially
bounded in the argument of $P$, which suffices also for the
weighted norm. The induced transverse momentum jets have
moderate bounds by \eqref{e:quadrature} and the derivative
bounds of Section~\ref{s:selection}.

To correct just these last jets set $u=u_1$, $c=1/R_1$
and vary only the momentum conjugate to the era parameter.
Writing $b=-\delta P_2$, we use \eqref{e:moments}.
Include in $b$ the factor $W_0(x)=\prod_{j=1}^J(x-x_j)^{2(M+1)}$.
This preserves all the input jets.

\subsubsection*{A group of endpoints on one line}
At one transverse position take $l$ endpoints among the given
$x_j$, say $0<s_1<\cdots<s_l$, with separations at least $d/2$.
Write $b_\beta=\partial_{y,z}^\beta b$ on this line. For a
multi-index $\beta$ of length $r<M$, the part of the desired
pair involving transverse order $r+1$ of $b$ is
\begin{equation}\label{e:integrals}
       2c\int_0^{s_j}\binom{-1}{s_j-t}\,u_x(t)
               \big(b_{\beta+e_z}(t)-t b_{\beta+e_y}(t)\big)\,\dd t .
\end{equation}
Start with $b_{(0,0)}=0$. In increasing $r$ set $b_{(r+1,0)}=0$
and take $\beta=(r,0),(r-1,1),\ldots,(0,r)$ in this order.
There is just one new function $b_{\beta+e_z}$ each time.
Take it to be $W_0$ times a polynomial of degree at most $2l-1$.
This gives a square triangular system with the same $2l$ by
$2l$ matrix in every diagonal block.

By row operations we may take weights $1,t$ on the successive
intervals $(s_{j-1},s_j)$, $s_0=0$, against $\omega=cu_xW_0$.
Indeed replace $s_j-t$ by $t$ and difference successive integrals.
The determinant on monomials in increasing degree is
\[
   \int \prod_{a<b}(t_b-t_a)\,
        \prod_{j=1}^l(t_{2j}-t_{2j-1})
        \prod_{a=1}^{2l}\omega(t_a)\,\dd t_a ,
   \qquad s_{j-1}<t_{2j-1}<t_{2j}<s_j .
\]
Expand in the rows and order the two variables in each interval.
Their interchange changes the sign of the Vandermonde determinant
and transfers the weight to the other variable, giving the formula.
The integrand is nonnegative. In each interval take two ordered
subintervals with lengths, distances from one another, from the
ends and from every $x_i$ at least $c_0d/(J+1)$. This is possible
by subdividing a largest gap, since the first endpoint stays
away from zero. Restrict the integral to their product. The
reciprocals of its volume, all the factors in the Vandermonde
and all $\omega$ are moderate, using $u_x>3/4$.
The determinant has moderate reciprocal. Minors and triangular
solution then give a moderate bound for the inverse of the
whole system, since its dimension is polynomial and all entries
are moderate by \eqref{e:moments}.

\subsubsection*{Arbitrary projections}
Use the transverse Taylor polynomial of degree $M$ above as
the trial space also when moving the endpoints transversely,
with the Taylor centre kept fixed. Each matrix entry is Lipschitz
in their new positions with moderate constant by one additional
derivative in \eqref{e:moments}. All the bounds just proved hold
uniformly for all choices of line and of group with the indicated
$x$ separations. Thus there is a single $\delta>0$ with moderate
reciprocal such that displacements at most $J\delta$ preserve
invertibility with at most twice the inverse bound. Take
$J\delta<d/4$.

Join projections closer than $\delta$ and take connected components.
Within a component the transverse diameter is at most $J\delta$
and the $x$ separations are at least $d/2$. Use any projection in
it as centre and solve this perturbed system. To combine the
answers choose a linear coordinate of unit gradient in the transverse
plane separating scalar projections in distinct components by at
least $c_1\delta/(J+1)^2$. This follows by excluding the short
arcs for the pairs on the unit circle.

For each component interpolate values one on its scalar nodes
and zero on the other nodes, with all positive derivatives through
$M$ zero at every node. The scalar polynomial has moderate coefficients
even if some nodes in one component are arbitrarily close. Sort
the nodes, merge exact duplicates and repeat each $M+1$ times in
Newton interpolation. A divided difference of positive order on
a block with constant prescribed value is zero. Otherwise the
extreme nodes differ by at least the intercomponent gap. The
recursion thus costs at most twice its reciprocal per order.
Multiply the component solutions by their respective scalar
polynomials and sum. These multipliers are independent of $x$,
so \eqref{e:moments} gives exactly the requested pairs. The
degree and norm bounds follow as for the first four jets.
\end{proof}

\subsection{The jets of the single-root constraints}
At one event use the active root $r$ and the model
$\state_r=\Psi_r(\state_f)$, with $\state_f$ the incoming
free data evaluated at the coordinate time of the event.
In unrestricted triangular variations let $S_r$ be the space
specified by
\begin{equation}\label{e:principal-jets}
       J^{m-1}(D\cH_r\,w)=0,\qquad
       J^{m-2}(D\cM_r\,w)=0
\end{equation}
at $\state_r$, where $J^l$ denotes the spatial jet through
order $l$. The scalar involves at most first derivatives of
positions and no derivatives of momenta. Hence
\begin{equation}\label{e:Sdim}
              \dim S_r\ge D_m-(N_{m-1}-N_{m-2}).
\end{equation}

Every unit vector in $S_r$ extends linearly through any required
higher polynomial order of \eqref{e:principal-jets} at moderate
cost. To see this put $h_3=(\vd)_3-\sum_j(\vd)_j$, now including
the density. It is positive with moderate reciprocal, since the
velocities interpolate between the two free endpoints in
\eqref{e:pulse} and every pair sum is negative there with the
required bound. Use $h_3,(\vd)_1,(\vd)_3$ as the velocity variables.
The scalar coefficient of $\delta(\vd)_3$ with the other two
fixed is $2h_3$. The momentum symbol in direction $\dd x$ in
the momentum variables is
\begin{equation}\label{e:symbol-row}
                      (\delta p_f/2,\delta p_w/2,\delta h_3)C ,
\end{equation}
since the last row of $C^{-1}$ is $(0,0,1)$ and no activated
upper entry enters this row of \eqref{e:mixed}.

For $l=m,m+1,\ldots$ set to zero the new position variations
of order $l+1$, the variations of $(\vd)_1,p_q$ of order $l$
and the pure transverse variations of $p_f,p_w,h_3$ of order $l$.
Use the scalar to find the remaining pure transverse derivatives.
Solve the momentum equations differentiated $l-1$ times by
\eqref{e:symbol-row} in increasing number of $x$ derivatives
of the unknowns, using the scalar after each step. The other
directions in the symbol involve fewer $x$ derivatives. This
preserves the starting jet. Polynomially many substitutions with
moderate coefficients and inverse pivots give the claimed bound.

\subsubsection{Reversing a prescribed variation}
Take a tuple of $w\in S_r$ of maximum norm one. We claim that
with fixed origins its components can be realized linearly to
errors $\eta$ in the actual Cauchy jets. Prolong at hit $i$ to
order $m+4i+50$. Apply the inverse linearization of $\Psi_r$,
reverse all earlier completed reflections and undo the fixed
initial change of labels. The result satisfies the free linearized
constraints by Proposition~\ref{p:canonical} and
Lemma~\ref{l:covariance}. We have more than $m+2i+20$ orders
left, since each step uses at most two extra derivatives. The
coefficients of these substitutions and the resulting jets are
moderate by Sections~\ref{s:selection} and \ref{s:slabs} and
\eqref{e:inverse}. Here we use positions at the same fixed
time throughout. The law \eqref{e:scatter} applies to $l+tv$
since the velocity is reflected.

At the initial piece match the coframe variation by a free
spatial action with test $Y=A_1\partial_y+A_2\partial_z+A_3\partial_x$.
Writing $E=\delta C\,C^{-1}$, the required equations are
\begin{equation}\label{e:shift}
 \begin{aligned}
  (A_2)_x&=E_{23},& (A_1)_x&=E_{13}-xE_{23},\\
  A_3&=E_{12}-(A_1)_z-x(A_2)_z+x(A_1)_y+x^2(A_2)_y .
 \end{aligned}
\end{equation}
They follow directly from \eqref{e:label}. The pure transverse
jets of $A_1,A_2$ are free. Choose both values zero and adjust
$(A_1)_z$ to make $A_3$ vanish at the point. Subtract this action.
The initial coframe is now fixed.

The remaining velocity density determines $\delta u_1,\delta\alpha$
by differentiating
\[
           u_1=-\frac{(\vd)_1}{(\vd)_1+(\vd)_2},\qquad
           \alpha=-R_1((\vd)_1+(\vd)_2).
\]
These determine the whole velocity variation by nullness.
The log lengths modulo the velocity determine $\delta F_0,\delta B_0$
by the pairings in \eqref{e:incoming}--\eqref{e:oneform}.
For example, the length at this time is
$F_0 A+B_0\eta_\circ+tv$ before variation. Subtract the variation
of that expression using the recovered functions. The remaining
difference is $\varphi\vd$ for a scalar test $\varphi$, a free
normal variation preserving the linearized constraints.
Form the hatted quantities of \eqref{e:two} and solve
\eqref{e:canonical-input} for the four input jets. The only
divisions needed beyond the fixed profile bounds are by
$x^5$ at points away from zero, so the cost is moderate.

To make $\varphi$ vanish at the point as well, add the
homogeneous solution of \eqref{e:shift}
\[
       (A_1,A_2,A_3)=a(y-y_0,z-z_0,0).
\]
At the point the velocity density changes by $(\Div Y)\vd$,
leaving $u_1$ and $v$ unchanged. The logarithmic lengths
change by $(a,a,0)$ by the diagonal of $C\partial Y C^{-1}$.
The normal coefficient is read by $-\langle A,\cdot\rangle/\alpha$,
which annihilates $A$ and $\eta_\circ$. Subtracting the action
therefore changes $\varphi$ by $a\langle A,(1,1,0)\rangle/\alpha$.
This pairing is nonzero since $A$ is null and $(1,1,0)$
timelike for $G$. Its reciprocal is moderate by compactness
of the possible $A/R_1$. All these choices can be linear.

\subsubsection{Sending the variation forward}
Take $M=m+2i+12$. Prescribe the four input jets through $M$
and also the remaining pure transverse momentum jets of
$p_f,p_w$ through $M-1$. The event labels have inverse moderate
separation in the original box. Indeed the terminal-to-initial
position map has bounded derivative near the retained compact
sets in Section~\ref{s:compact}, uniformly after restricting the
parameter ball. It is Lipschitz there by a finite cover and the
bounded diameter. Event positions differ from terminal labels
by $\eta$ and undoing the fixed tilt preserves the lower bound
up to a constant. Thus Lemma~\ref{l:interpolation} applies
simultaneously with moderate cost. One may use the highest $M$
and extend unspecified jets by zero. The quadratures then
give all momentum jets through $M-1$, since $p_q$ is fixed
algebraically by the positions and velocities and the other
two equations give the derivatives involving $x$. Here a
residual $\varphi\vd$ has no effect on the free momentum
constraint. We have thereby matched the first variation by
one polynomial input variation and the two free actions.

The actions pass through the fixed change of labels with the
vector and inverse density transformations of the tests. Both
tests still vanish at the event. Now apply the completed laws
and $\Psi_r$ forward. By Proposition~\ref{p:canonical} and
the identities for \eqref{e:scatter}, $w$ has been matched by
the pulse variation and the Hamiltonian variation for
$\cH_r,\cM_r$ with these very tests. The forward substitutions
have enough derivatives since they cost at most two per step.

The actual variation with the same input differs from the model
one by $\eta$ by Theorem~\ref{t:local} with one parameter
derivative, even after multiplication by the moderate input norm.
Move the hypersurface with speed $V_\gamma\varphi$ and shift $Y$.
Its action \eqref{e:generator} on the actual solution differs in
triangular jets from that of the model by $\eta$. Indeed all
the terms omitted in \eqref{e:fullH} and \eqref{e:momentum}
and their variations with moderate tests carry small inactive
factors by Section~\ref{s:slabs}, and the retained terms have
moderate derivatives. This proves the claim with $(t,\xx)$ fixed.
For fixed $(t,\xend)$ the event moves in the slice under the
input variation by $\eta$ by \eqref{e:terminal-bounds} with a
parameter derivative. Include that displacement as a constant
tangent field locally. The same generator estimate shows this
changes the result only by $\eta$.

\subsubsection{The last scalar derivatives}
We supply the $N_{m-1}-N_{m-2}$ dimensions in \eqref{e:Sdim}
using a different normalization of the normal speed. This step
works directly with the actual data. Let the speed $n$ have
zero derivatives through order $m$, including its value, and set
\begin{equation}\label{e:last}
                    \partial^{m+1} n=\frac{e^{2\ell_3}}{2V_\gamma}T_0
\end{equation}
for a symmetric tensor $T_0$ of order $m+1$ at the point.
There is no metric variation through order $m$. The covariant
second form varies only in order $m-1$, by the top derivative
of the Hessian of $n$ by the normal variation formula. Thus for
$|\beta|=m-1$, in the actual coframe,
\[
    \partial^\beta\delta(\vd)_a
      =\tfrac12 e^{2(\ell_3-\ell_a)} T_0(B_a,B_a,\partial^\beta).
\]
The last slots in this expression are the coordinate vectors in
$\beta$. Similarly $k_Y,p_f,p_w$ vary in that order by
$e^{2(\ell_3-\ell_a)}T_0(B_a,B_l,\partial^\beta)$ for
$(a,l)=(2,1),(3,1),(3,2)$ by \eqref{e:mixed}.
The triangular variations are moderate for unit $T_0$ since
the factors $e^{\ell_3-\ell_a}$ are moderate throughout a pulse
by \eqref{e:active}--\eqref{e:inactive} and the active
reciprocal bounds. No bound
on the prefactor of \eqref{e:last} is required.

Apply the \emph{model} scalar linearization to these variations
of the actual data. In derivative $\beta$ the coefficient of
$T_0(\partial_x,\partial_x,\partial^\beta)$ is exactly the model
$h_3$. All other terms have fewer $x$ slots, since $B_1x=B_2x=0$,
$B_3x=1$ and each swap momentum uses at least one of $B_1,B_2$.
The curvature coefficient uses only positions. Set entries of
$T_0$ with fewer than two $x$ slots to zero. Solve successively
in increasing number of $x$ slots by division by $h_3$.
This realizes any array of top scalar derivatives with moderate
cost in the triangular variations.

Write $P$ for the model top scalar map on the tuple, $A'$ for
the approximation constructed on the product of the $S_r$,
and $B'$ for the last realization. In maximum norms,
\[
      \|A'w-w\|\le\eta\|w\|,\quad Pw=0,\quad PB'=I,\quad
                       \|P\|+\|B'\|\le\mbd .
\]
If $A'w+B'u=0$, then $\|u\|\le\mbd\eta\|w\|$, forcing both
to vanish. By \eqref{e:Sdim} the image dimension is at least
$J D_m$. All variations satisfy the actual linearized constraints,
so this proves surjectivity.

\subsubsection{Nonlinear realization}
The proof used only polynomial input directions and finite
embedding jets. Realize the latter with cutoffs in disjoint
neighbourhoods of the events in the preserved charts, with
the values supplied by the chosen event convention. Small
variations remain spacelike. Restrict the differential to
a finite-dimensional complement of its kernel and apply the
inverse function theorem on the product of Cauchy jet manifolds.

For a nearby tuple of spacetime vacuum jets take Gaussian
coordinates from the same spacelike coordinate planes at
the origins. The coordinate jets through order $m+1$ depend
smoothly on the metric jets by differentiating the normal
geodesic equation and the initial normal. The Cauchy jets
satisfy the constraints by Gauss and Codazzi. Realize them
as above and take Gaussian coordinates from the realizing
embeddings. The spacetime jets agree by the time recursion
for \eqref{e:Vdim}. Undo the pointed coordinate changes.
This proves Theorem~\ref{t:jets}.

\subsubsection{Separating the record from the local geometry}
The angle is one of the free fields. We can fix its value
at each observer together with the shape and spacing of
its levels to high order. In the original terminal
labels, write a level of $u_1$ as a graph
\[
   x=\chi(y,z;r),\qquad u_1(y,z,\chi(y,z;r))=r,\qquad
   \partial_r\chi=1/(u_1)_x .
\]
Here $(u_1)_x$ on the right is evaluated on the graph.
Use $J_\parallel^m$ for Taylor jets in $y,z$ there.
The descriptions of shape and spacing refer to these
fixed labels.

\begin{proposition}\label{p:transverse-rank}
In Theorem~\ref{t:jets} use fixed $(t_i,\xend_i)$ and impose
\begin{equation}\label{e:incidence}
                     u_1(\xend_i)=r_i,\qquad 1\le i\le J
\end{equation}
at their original values. One may also fix
\begin{equation}\label{e:level-shape}
        J_\parallel^m\big(\chi,\partial_r\chi\big)
                         \quad\text{at each observer}.
\end{equation}
The differential of jet evaluation in the remaining inputs
and pointed charts, together with one derivative at each
event along the original spatial $x$ direction, still spans
$T(V_m^J)$. In fact one has joint surjectivity onto metric
jets and independent variations of all the entries of
\eqref{e:level-shape} at fixed $r_i$, counting the graph
value once.
\end{proposition}
\begin{proof}
At a fixed $r_i$ use the original graph $\Gamma_i$.
Matching \eqref{e:level-shape} is equivalent to fixing
\begin{equation}\label{e:level-jet}
              J_\parallel^m(u_1|_{\Gamma_i},(u_1)_x|_{\Gamma_i}).
\end{equation}
These are affine constraints on $Q_2$. Indeed one can
invert the first relation for the graph jet and the
second for the spacing. At the differential level the
changes between the two arrays are triangular with
invertible diagonal blocks since $(u_1)_x>3/4$.

In reversing a variation of $S_r$, add a homogeneous
solution of \eqref{e:shift} with $A_1,A_2$ functions only of
$y,z$ vanishing at the point. Its action on the angle is
$Y u_1$, with
\begin{equation}\label{e:two-traces}
  \frac{Y u_1}{(u_1)_x}=
    \frac{(u_1)_y A_1+(u_1)_z A_2}{(u_1)_x}
        -(A_1)_z-x(A_2)_z+x(A_1)_y+x^2(A_2)_y .
\end{equation}
Take this expression and its $x$ derivative before restricting
to the graph. They are equivalent to the two changes in
\eqref{e:level-jet} since $(u_1)_x$ is nonzero. The coefficient of the two $z$ derivatives is
\[
                  \begin{pmatrix}-1&-x\\0&-1\end{pmatrix}.
\]
Thus we can assign both tangential jets in
\eqref{e:level-jet} independently. Choose pure $y$ derivatives
freely and solve in increasing number of $z$ derivatives,
through order $m+1$ in the two functions. All costs are
moderate, including implicit differentiation of the graphs.
The value of $A_3$ is allowed here by the extra spatial
displacement. The common dilation in the preceding proof
changes neither the two prescribed values nor this
displacement. Use it to make $\varphi$ vanish after the
first-order choice and before solving at higher orders.
Those orders do not affect the diagonal of $C\partial Y C^{-1}$
at the point, so $\varphi$ still vanishes.

For this calculation translate the original graph jet from
the terminal label to the event position. The translation
has size $\eta$. Consequently polynomial interpolation as
in Theorem~\ref{t:jets} gives the target arrays at the
terminal labels to errors $\eta$, by the moderate bounds
one order higher. Together with the Cauchy jets the
linear maps in that proof now approximate the identity on
the product of the $S_r$ and the spaces of the two arrays.
The last scalar derivatives \eqref{e:last} affect only
the metric data. The same dimension argument gives exact
joint surjectivity, also for the spacetime jets by the
Gaussian construction.
\end{proof}

\subsection{Physical rank within the oscillating population}
\label{s:sampling}

We address two questions about the preceding theorem. How much
of the realization remains after allowing arbitrary changes of
observation point and infinitesimal rescaling? How large is the
set of attainable jets when the observers must still see infinitely
many eras in the varied member?

\subsubsection{The physical quotient}
Let $G_{m+1}$ be the group of coordinate jets through order
$m+1$ fixing the origin. Its dimension is $4(N_{m+1}^{(4)}-1)$.
At each event of Theorem~\ref{t:jets} the infinitesimal action
is injective. Indeed a stabilizing vector jet must have Lorentz
derivative preserving a simple Weyl matrix, hence zero derivative
by the self-dual representation. The second derivative of a
Killing field is curvature times the field, by permuting the
differentiated Killing equations. This identity holds through
order $m-1$ for a jet stabilizing the metric through $m$. It
gives successively all the higher derivatives. Thus the rank
of the input differential modulo pointed coordinates is
\begin{equation}\label{e:point-rank}
 d_m^0=\dim V_m-\dim G_{m+1}
      =D_m-4N_{m+1}+4
      =4\binom{m+1}3+6\binom m2-6 .
\end{equation}
The last expression has a geometric interpretation. With
an orthonormal tetrad fixed, four functions in three variables
and six on a two-dimensional sheet supply just these jets
through order $m-2$. Forgetting the tetrad removes six
dimensions. We construct the functions on open sets in
Theorem~\ref{t:germs}.

Allow now arbitrary vector fields $X$ and functions $c$ in the
quotient by $J^m(\lie_X\g+2c\g)$, and denote the resulting rank
by $d_m$. For $m\ge3$, a conformal variation tangent to $V_m$
has zero Hessian of $c$ through order $m-2$ by the linearized
Ricci formula. Commuting derivatives and using the invertible
curvature operator gives $\dd c=0$ at the point, so all derivatives
of positive order through $m$ vanish. There are at most five
further dimensions to remove, four for the point and one for
the scale. We have proved
\begin{equation}\label{e:rank}
                 d_m^0-5\le d_m\le d_m^0=4N_m+O(m^2).
\end{equation}
For simultaneous observations the ranks add by the surjectivity
on the product. We will also see when the lower bound is exact.

\subsubsection{Sampling}
On a small open ball of inputs take independent real coefficients
in the normalized monomial basis with densities supported on
$[-c_j,c_j]$ about their central values, $c_j>0$ and
$\sum c_j^2$ sufficiently small. The series range over a compact
subset of the ball. For example one can use uniform densities.
One can also mix countably many such laws to meet every open
subset of the parameter ball. All probability statements about
members below refer to these laws on the four functions.

\begin{theorem}[Variation with retention]\label{t:sampling}
For almost every member there is a full-measure subset of
its retained population with the following property.
Take \emph{any} finite list of distinct normals in that subset
and any events and orders in the range of Theorem~\ref{t:jets}.
In arbitrarily close members require the same terminal labels
to be retained and keep any prescribed finite prefix of each
original record. At the fixed $(t,\xend)$ the attainable tuples
have density one at the original tuple in $V_m^J$, even with
the chart derivatives confined to any neighbourhood of their
original values.

Moreover sample events on retained
normals by initial volume and positive smooth time densities.
One may instead prescribe fixed $(t,\xend)$ for any or all of the
observations. Impose retention and the stated restrictions on
the observations, considering any restrictions of positive
probability. Sample pointed chart derivatives with densities
in open sets of $G_{m+1}$. The resulting law on $V_m^J$ is
absolutely continuous in smooth volume. Any preassigned invariant null
condition is avoided almost surely independently of the chart
sampling.
\end{theorem}

\begin{proof}
We can take jointly Borel retained populations with compact label
sections. In Section~\ref{s:compact} start with compact sets of
central successes and use closed relaxed versions of the finite
tests within the margins for activation in
Section~\ref{s:assembly}. The allowed infinite angles form a compact
set by the finite bounds on each digit and continuity of the
continued fraction on this product. Every finite branch test is
continuous there. Nonvanishing in the logarithmic derivative
tests persists for the closed inequalities by the derivative
argument in Section~\ref{s:assembly}. The grids and insertion
margins can likewise use closed conditions. The uniform volume
conclusions hold with these choices.

Fix one terminal label $\xend$ and freeze all but the first
$l$ coefficients of an input. By Lebesgue differentiation
almost every choice of these $l$ coefficients retaining $\xend$
is a density point of the set retaining it. This holds for
the conditional sampling law as it has a density. Integrate
over the frozen coefficients and $\xend$ and intersect over the
integers $l$. By Fubini, for almost every member, almost every
one of its retained labels has this property for every $l$.
The launch map preserves null sets in both directions.
Finite intersections of sets of density one at the same
point still have density one there. Thus \emph{all} finite
lists of these labels work simultaneously. Finite prefixes
persist in a neighbourhood by continuity of the incoming
angles at irrational values.

Use $(t,\xend)$ in the smooth extended charts of
Theorem~\ref{t:jets}. Initial volume or proper time sampling
has a density in the corresponding variables. The restrictions
and normalizations multiply the law by measurable densities.
At each eligible tuple evaluation into $V_m^J$ is a submersion
with the events held fixed, using only the first $l$ input
coefficients for some finite $l$ and the chart derivatives.
This holds at any invertible chart jet by the coordinate action.
The rank condition is open for the finite evaluation, including
where retention subsequently fails. A smooth submersion
sends a density point to a density point of the image.
Indeed in product coordinates, the missing part of a small
target ball times a kernel ball of the same radius is missing
from the source. One can first exhaust the source set up to
a null set by compact sets to obtain a measurable subset of
the image. Apply this observation to the first $l$ coefficients
and the open set of chart derivatives. This proves the first
assertion, with no exceptional set of times since only
retention was used in choosing the labels.

Cover the indicated domain by countably many such charts and
ranks, by separability. Freeze the coefficients after $l$, also
fixing any event parameters. In the remaining variables the
preimage of a null set under a submersion is null in Lebesgue
measure by local submersion coordinates and Fubini. Before
restriction the law has a density in these variables. Integrate
over the others to obtain absolute continuity. Invariant null conditions
can be tested in any chart.
\end{proof}

The sampling law measures the size of sets of finite observations
in this family. No probability on general Cauchy data enters.

\subsubsection{Local identification by curvature derivatives}
In a principal orthonormal tetrad as in Section~\ref{s:weyl},
let
\begin{equation}\label{e:distinguish}
       b=|\mathcal I|^{1/4},\qquad
       \mathcal F=(\cW/b^2,\nabla\cW/b^3).
\end{equation}
The second entry consists of the components of the covariant
derivative of the Weyl tensor in the tetrad. The frame is
determined up to time sign $s$ and spatial signed permutation $R$.
On a complex Weyl matrix this acts by $Z\mapsto RZR^t$, with
conjugation when $s\det R=-1$. The derivative index transforms
also by $\diag(s,R)$. Thus the finite orbit of $\mathcal F$
is a pointed third-jet invariant up to constant scaling.

\begin{theorem}\label{t:identify}
For almost every member, at every sufficiently late retained
event the frame stabilizer of $\mathcal F$ is trivial and a
smooth choice of its components has differential of rank four
in the event. There is a neighbourhood in which no two distinct
events have equivalent third jets up to pointed coordinates
and positive constant scaling. For $m\ge3$ in the range of
Theorem~\ref{t:jets} the physical rank there, at the retained
event, is $d_m^0-5$.

Moreover no pair of events on distinct normals in the range
of Theorem~\ref{t:jets} has equivalent third jets in the same
sense. In particular no such pair can be matched by a conformal
identification of open neighbourhoods, even if the two entire
era records agree.
\end{theorem}

\begin{proof}
We first give a useful variation of the highest jet. Keep
the lower orders fixed in $V_m$, $m=2,3,4$, and use coordinates
orthonormal at the point. Add to the metric the homogeneous
polynomial
\[
       A(\lambda X)^m/m!,\qquad \lambda=(1,n),\quad |n|=1,
              \qquad A n=0 ,
\]
where $A$ is a real symmetric trace-free spatial matrix extended
by zero in the time components. This preserves the vacuum
equations through $m-2$ exactly. Indeed the only change is the
Ricci symbol, zero by nullness, transversality and zero trace.
The Weyl derivative $\nabla^{m-2}\cW$ changes by
\[
      \tfrac12\lambda^{\otimes(m-2)}\otimes(-A+i n\times A)
\]
up to orientation. The cross product acts on columns. This
follows by taking electric and magnetic parts of the curvature
symbol with twice its $ijkl$ component equal to
$\lambda_k(\lambda_jA_{il}-\lambda_iA_{jl})-
\lambda_l(\lambda_j A_{ik}-\lambda_i A_{jk})$.

After evaluation on any prescribed nonzero real vectors in the
derivative slots these changes span all ten real dimensions of
the complex symmetric trace-free matrices. Indeed the directions
pairing nontrivially with every vector are dense on the sphere.
Divide by those pairings and take limits in the linear space of
changes using continuity of the transverse planes. Opposite
directions give real and imaginary changes separately, and
the cross product is invertible on each transverse plane.
The three coordinate axes already give the diagonal differences
and all the off-diagonals.

\subsubsection*{Stabilizers}
In $V_3$ with the second jet fixed, a nonidentity stabilizer
of \eqref{e:distinguish} imposes at least five independent
conditions. For a conjugating choice, the time derivative
component must lie in the fixed space of a conjugate-linear
operation. Its intersection with its multiple by $i$ is zero,
so it has real dimension at most five. Otherwise simplicity
forces $R$ diagonal. Take a reversed axis of the nonidentity
tetrad change. The derivative in this direction must belong to
the negative eigenspace of $Z\mapsto RZR^t$, of real dimension
at most four by inspection of the off-diagonals. Apply the
highest-order variation for $m=3$. Thus this bad set lies
locally in a finite union of smooth submanifolds of codimension
at least five.

\subsubsection*{The differential}
If a smooth choice of $\mathcal F$ has a kernel in its dependence
on the event, there are a nonzero vector $v$, an element $L$
of the Lorentz Lie algebra and a real $a$ with
\begin{equation}\label{e:frame-kernel}
    \nabla_v\cW+L\cdot\cW-2a\cW=0,\qquad
    \nabla_v\nabla\cW+L\cdot\nabla\cW-3a\nabla\cW=0.
\end{equation}
These are the changes of tetrad and of $\log b$, including
the frame action on the derivative index. The first equation
determines $L,a$ uniquely if compatible, since $\mathcal I\ne0$
removes scaling and simple eigenvalues give zero infinitesimal
stabilizer. Use a smooth local left inverse to define candidates
from the third jet and $v$ even without compatibility.
Normalize $v$ on a Euclidean three-sphere of frame components.

We prove a little more for use on a hypersurface. In the
second equation it suffices to retain the tangential derivatives
of the magnetic part for \emph{any} non-null hyperplane $H$
with unit normal $\nu$. In real Weyl tensor notation $C$,
this part is $C_{\nu i j k}$ with the three indices in $H$.
Dualizing the last two indices in $H$ gives a symmetric
trace-free matrix by the curvature identities. This definition
also applies to a timelike $H$.

At fixed third jet, $v$ and $H$, these projected equations
have rank at least twelve in the fourth derivatives. To
see this, take the null covectors $\lambda$ used above
with $\lambda(v)\lambda(\nu)\ne0$. Write $\xi=\lambda|_H$.
It ranges up to scale over an open set of non-null directions.
Choose $A$ trace-free on the spacelike two-plane in $H$
perpendicular to $\xi$, zero on its orthogonal complement.
This again annihilates the Ricci symbol since $A$ is
trace-free and $A\lambda^\sharp=0$. The curvature symbol
gives, up to a nonzero factor,
\[
                 \xi\otimes B,\qquad B\xi^\sharp=0,
                          \qquad \tr_H B=0 ,
\]
with $B$ arbitrary symmetric subject to these conditions.
Indeed dualizing $\xi_j A_{ik}-\xi_k A_{ij}$ acts by an
invertible quarter turn times a scalar on the two-plane.

For the span calculation we may use Euclidean axes in
either signature. An annihilator has its contraction with
$\xi$ scalar on $\xi^\perp$ for an open set of directions.
This is a polynomial identity after clearing the denominators
of the orthogonal projection, so it holds also after
complexifying and changing basis to the Euclidean form.
The three axis choices give six independent tensors.
For each pair $i<j$ take $\xi=e_i+e_j$, $u=e_i-e_j$ and
$w$ the remaining axis. Use $B=uu^t-2ww^t$ and
$B=uw^t+wu^t$. On the array $D_{ab}=(\xi\otimes B)_{aab}$
without summation, the first six tensors give zero, the
new ones $uu^t$ and $uw^t$. These last six are independent
by their diagonals and then their columns. This proves
the rank bound.

The choices of $v$ and $H$ cost three dimensions each.
Using local nonsingular minors and compact exhaustion,
the bad fourth jets are therefore contained in countably
many Lipschitz images of codimension at least six in $V_4$.

\subsubsection*{Pairs and simultaneous avoidance}
For a pair of events the equivalence relation in $V_3^2$ is the
image of
\[
 V_3\times G_4\times(0,\infty)\longrightarrow V_3^2,\qquad
                    (v,J,c)\longmapsto (v,c^2J^*v).
\]
The dimensions of $V_3$ and $G_4$ are $304$ and $276$.
Thus this image is covered by countably many Lipschitz images
of codimension at least $27$.

In each problem the codimension exceeds the number of event
variables, four or eight. Work on the open submersion sets
in the proof of Theorem~\ref{t:sampling}, freezing the input
coefficients after $l$. Pull back the indicated images in local
submersion coordinates and project out the event variables.
The result has measure zero in the first $l$ coefficients and
chart derivatives, since the dimensions of the parametrizing
sets are still strictly smaller than the dimension of that space.
If there is a bad event or pair, there is one for an open set
of chart derivatives at the same inputs, since badness is
invariant and the rank condition open. Fubini therefore excludes
all such events for almost every choice of the $l$ coefficients.
For measurability one may use the compact product of coefficient
intervals and exhaust the open finite charts and rank conditions
there by compact subsets. Bound all auxiliary coordinates and
inverse determinants by successive integers. The existence
conditions are then countable unions of compact projections.
Integrate over the other coefficients and take countable unions
over the ranks, charts and hit indices.

A smooth branch of $\mathcal F$ is now locally an embedding.
Shrink the neighbourhood so its image misses every nonidentity
translate, using the trivial stabilizer at the centre. This proves
the local separation. A conformal map of vacuum regions meeting
the events must be a homothety by Section~\ref{s:weyl}. Finally a
kernel in the extended infinitesimal action with vector $X$ and
constant scale gives $\dd\mathcal F(X)=0$ by naturality.
Hence $X$ vanishes there, $\mathcal I$ removes the scale, and
pointed injectivity proves that exactly five further dimensions
were removed in \eqref{e:rank}.
\end{proof}

At second order, in any member with a chosen orientation, one
can prescribe the four real components of $\tr\cW^2,\tr\cW^3$
in an open neighbourhood by varying only the inputs at the
fixed observation parameters. Indeed the variation for $m=2$
in the proof gives all trace-free diagonal variations in a
principal frame. The two complex trace differentials on them
are invertible by the Vandermonde determinant. Theorem~\ref{t:jets}
gives the claim because the traces are independent of the
continuous changes of pointed coordinates.

\subsection{Observers with identical infinite records}
The submersion in Theorem~\ref{t:existence} has a consequence
complementary to the loss of agreement in space. It gives
two-dimensional populations on which there is no loss at all.
We can keep an entire infinite record fixed as the metric
varies. The cost in dimension is bounded independently of
the length of the experiment and the order of the jets.

\begin{theorem}[Fixing the infinite record]\label{t:fibre-jets}
For almost every member, divide $J$ observations into any
number of groups. Draw independently one value $r$ of $U$
per group from its volume distribution. In each group sample
the labels independently by area on the retained part of
$U=r$. For almost every such tuple, at \emph{all} events
and orders in \eqref{e:jet-range}, the following holds.
Keep the terminal labels, the entire records and the observation
times $t_i$ fixed in nearby members. One may also keep the
shape and spacing jets \eqref{e:level-shape} fixed. In
$V_m^J$ there is a smooth submanifold
through the original tuple of codimension at most $J$ in which
the jets so attainable with retention have relative density
one at the tuple. Its tangent contains the pointed chart
directions and spans the full space together with the $J$
transverse derivatives of Proposition~\ref{p:transverse-rank}.
Thus its rank modulo pointed coordinates is at least
$J(d_m^0-1)$. Modulo motion of the points as well and
infinitesimal conformal changes, its rank for $m\ge3$ is
the full $J(d_m^0-5)$.
\end{theorem}

\begin{proof}
Use the original terminal labels $\xend_i=(y_i,z_i,x_i)$.
Their transport to the launch surface is a diffeomorphism
near the retained set, so either surface measure gives the
same null sets on each fibre. Freeze the input coefficients
after $l$, writing $a$ for the first $l$. Consider
\eqref{e:incidence} with $r_i$ common within each group and
the vector $\mathbf r$ of group values allowed to vary.
There are two smooth coordinate systems on this locus.
First use $(a,\mathbf r,(y_i,z_i)_{i=1}^J)$ since $(u_1)_x>3/4$.
Second, with all labels distinct, use $a_{\rm free}$,
$\mathbf r$, the same $y_i,z_i$ and the arrays
\eqref{e:level-shape}, including $\chi(y_i,z_i;r_i)=x_i$.
Here we eliminate one coefficient of $Q_2$ per array entry.
Indeed at specified graph jets the equations are affine in
these coefficients by \eqref{e:level-jet}. Their linear part
has full rank for all sufficiently large $l$. Polynomial
interpolation realizes arbitrary $(m+1)$-jets at the distinct
labels, the factors $x_i^5$ are nonzero, and in graph
coordinates the two restricted arrays use separate entries
of these jets. Use any invertible minor.

In the second coordinates take the measurable subset on which
all labels are retained. Almost every point of this subset
is a density point in \emph{every coordinate subspace} of
$a_{\rm free}$ through it, keeping the other variables fixed.
This is Lebesgue differentiation and Fubini for the finitely
many choices. Transfer the exceptional null set to the first
coordinates by the smooth change of variables. Integrate
over the frozen coefficients and intersect the conclusions
over $J,m,l$, partitions and all choices of minor.
Since the law in each finite block has a density, Fubini in the first coordinates
gives the asserted quantifiers on members, $\mathbf r$ and area,
using absolute continuity of the volume distribution of $U$.
This use of the incidence equations is needed because tuples
of two or more labels with identical records have zero product
volume.

Now fix the events and take $l$ large enough for
Proposition~\ref{p:transverse-rank}. Varying $a_{\rm free}$
and the charts alone, the differential misses at most $J$ dimensions,
supplied by the transverse derivatives. Keep all
pointed chart directions, independent by \eqref{e:point-rank},
and complete them to a basis of the image using a sublist of
the free coefficient directions. On this slice the evaluation
is a local embedding by the inverse function theorem applied
to a nonsingular minor. The density assertion just proved
on the slice, times an open set of chart directions, transfers
to relative density one in its image. At retained labels
\eqref{e:incidence} fixes all digits. The ranks follow from
\eqref{e:point-rank} and Theorem~\ref{t:identify}. The
transverse derivatives are used only to compute the ranks.
The realization keeps the observation parameters fixed.
\end{proof}

\subsubsection{Synchronizing the observations}
The observer can use proper time or the occurrence of a
curvature event to specify where the jet is read. Both
conventions keep the full rank modulo displacement and scale.
At a crossing there is a natural space of pointed jets,
since one real component of the curvature is already specified.

\begin{corollary}\label{c:sync-jets}
In Theorem~\ref{t:fibre-jets} one may instead fix the
remaining proper times or the numbered passages or endings
at which observations
are made. One may mix these choices. The codimension bound
in $V_m^J$ becomes $2J$. The rank modulo motion and
infinitesimal conformal changes remains $J(d_m^0-5)$ for
$m\ge3$.

At $J$ prescribed crossings the codimension bound is $J$
within the product of the hypersurfaces
\begin{equation}\label{e:crossing-surface}
             \Im S=0,\qquad
             \Re S<0\ \text{or}\ \Re S>1
\end{equation}
with the appropriate inequalities. With just finite prefixes
fixed, the attainable jets have density one in this whole
product under the hypotheses of Theorem~\ref{t:sampling}.
Sampling as there, using these crossings instead of random
times, gives an absolutely continuous law on the product.
\end{corollary}
\begin{proof}
For each event write $v_i$ for the change of its jet per
unit change of $t_i$ along the normal, using a smooth family
of pointed charts. At fixed terminal labels each of the
new times is smooth in the inputs near the original solution.
For proper time use \eqref{e:HJ} along
the extended normals, where $\dd\tau/\dd t=-N/w$ before
the common scaling. For a crossing use transversality,
with the finite history persisting on the comparison tube.
Thus changing the clock adds to the differential a sum of
terms $v_i\,\delta t_i$. Including these $J$ vectors and
the $J$ spatial derivatives of
Proposition~\ref{p:transverse-rank} restores surjectivity.
All $2J$ vectors are motions of the observation points
modulo pointed coordinates.

At a crossing, $F=\Im S$ in a local orientation has
$\dd F(v_i)\ne0$ on the corresponding factor. Solving for
the time projects its fixed-time differential by
\[
             w\longmapsto w-v_i\,\dd F(w)/\dd F(v_i)
\]
onto the tangent to \eqref{e:crossing-surface}. Projecting
the spanning vectors of Proposition~\ref{p:transverse-rank}
and Theorem~\ref{t:jets} gives the indicated ranks. Apply
the same choice of independent columns and density points
as in Theorem~\ref{t:fibre-jets}. The full submersion onto
the product for finite prefixes gives both assertions about
that case by the argument of Theorem~\ref{t:sampling}.
\end{proof}

\begin{corollary}\label{c:fibres}
There is a $\gamma>0$ such that in almost every member,
at almost every retained starting point, the following holds
for every sufficiently large $L$. Within distance
$e^{-L^\gamma}$ one can choose $\lfloor L^\gamma\rfloor$
observers, including the given one, with the very same infinite
record. At common remaining proper time $\tau_*e^{-L}$ their
third metric jets are pairwise inequivalent even up to scale
and pointed coordinates. The joint jets through order
$\lfloor L^\gamma\rfloor$ have the density-one realization
of Theorem~\ref{t:sampling}, with any finite part of this common
record kept fixed, using the fixed $t_i$. With the entire
record fixed they have the relative density-one realization of
Theorem~\ref{t:fibre-jets}, also in the synchronized form
of Corollary~\ref{c:sync-jets}.
\end{corollary}
\begin{proof}
In submersion coordinates use Fubini and planar differentiation
on the levels of $U$. Almost every point of the full-measure
set in Theorem~\ref{t:sampling} has relative area density one
in its own level. By Fubini again we may assume it admits
almost every tuple of companions in Theorem~\ref{t:fibre-jets}
for every $J$. In the indicated ball choose companions of that
set separated from one another and the centre by at least
$e^{-2L^\gamma}$. Each exclusion costs $O(e^{-4L^\gamma})$
in area out of at least $c e^{-2L^\gamma}$. The permissible
tuples therefore have positive product area. For
$0<\gamma<\kappa$ they satisfy \eqref{e:jet-range}. The
three conclusions follow by Theorems~\ref{t:identify},
\ref{t:sampling}, \ref{t:fibre-jets} and
Corollary~\ref{c:sync-jets}.
\end{proof}

This proves the remaining assertions of Theorem~\ref{t:freedom}.

\subsection{Several measurements in one particle horizon}
\label{s:clusters}

The distance in \eqref{e:jet-range} enters when we reverse
the reflections separately at different observers. Near a
single event we can make just one reversal, at higher order.
The additional order has a simple interpretation. The first
two orders of a metric variation, its value and first
derivative, can be supplied by a change of coordinates.
For each further event we need one more copy of the orders
starting at curvature.

\begin{theorem}\label{t:clusters}
In almost every member there is a set of full retained
volume with the following property. At a sufficiently late
event $p$ on one of these normals, take $q$ readings of
order $m\ge3$ with
\begin{equation}\label{e:cluster-order}
     1+M+\log(2+L)\le L^\kappa,\qquad M=1+q(m-1),
\end{equation}
where $L$ is read at $p$ and $\kappa$ is as in
Theorem~\ref{t:jets}. In a sufficiently small spacetime
neighbourhood one can use \emph{any} $q$ distinct events
on these normals. They can be on a single normal or on
observers with different records. There is no minimum
separation in space or time.

Keep all remaining proper times fixed. For each observer
either keep its terminal label and any finite prefix,
or keep its entire record and the transverse labels $y,z$,
allowing $x$ to follow the level. The attainable jets with
retention have density one at the original tuple in a
smooth submanifold of $V_m^q$ of codimension at most $4q$.
Its physical rank modulo motion and infinitesimal conformal
changes is the full $q(d_m^0-5)$.

On the record of the central observer one can keep
\emph{both} the labels and the entire record fixed. This
holds at almost every central observer, for almost every
choice by area of companions on its level and every
allocation of the readings among them and the centre.
To keep also the level jets \eqref{e:level-shape} through
order $b$ at $J$ distinct labels, replace $M$ by
$\max(M,J(b+1)-1)$ in \eqref{e:cluster-order}.

In all cases the events have pairwise inequivalent third
jets up to pointed coordinate changes and constant scale.
From each event one can reach every selected singular
end by a past timelike curve.
\end{theorem}

For example, one can use $\lfloor L^\gamma\rfloor$ observers
with the same number of readings on each, every jet of
order $\lfloor L^\gamma\rfloor$, for any $0<3\gamma<\kappa$.
The neighbourhoods can depend on the central event and the
orders. The sizes of attainable changes can also depend on
the separations.

\subsubsection{Interpolation by plane waves}
We prove the local fact about the vacuum equations that
accounts for the order in \eqref{e:cluster-order}.
At a smooth vacuum metric $\g$ an admissible variation jet
of order $m$ means an element of $T_{J^m\g} V_m$.

\begin{lemma}\label{l:coalescence}
Let a linear space of smooth solutions of $D\Ric_\g h=0$
near $p$ contain all $\lie_X\g$ for smooth local vector
fields. Suppose it gives all admissible jets at $p$ of
order
\[
                      M=1+\sum_{i=1}^q(m_i-1),\qquad m_i\ge2 .
\]
Then it gives independent admissible $m_i$-jets at any
$q$ distinct sufficiently nearby points.

One can include scalar functions on other coordinate
balls, depending linearly on the same variations, provided
all the Lie derivatives above are available with these
functions zero. On each such ball use central order
$\sum_i(l_i+1)-1$ for jets of orders $l_i\ge0$ at distinct
points of that ball. Joint surjectivity at the centres
suffices for joint surjectivity at the nearby points.
\end{lemma}
\begin{proof}
First work in Minkowski space. Put $Q=\g^{-1}(\lambda,\lambda)$,
$v=\lambda^\sharp$ for a covector $\lambda$ and let
$\odot$ denote the sum of the two tensor products. The
Ricci symbol is
\[
   2\mathcal R(\lambda)A=\lambda\odot A(v,\cdot)
                        -(\tr A)\lambda\otimes\lambda-QA .
\]
In degree $j\ge2$ the homogeneous solutions are spanned by
Lie derivatives and
\begin{equation}\label{e:null-polynomials}
              A\,\lambda(z)^j,\qquad Q=0,\qquad
                                   \mathcal R(\lambda)A=0 .
\end{equation}
In particular one may omit any finite set of hyperplane
sections of the null cone, by continuity since the symbol
rank is constant on nonzero null directions.

Here is a dual proof of the span. Represent an annihilator
of these proposed generators by a symmetric contravariant
matrix $S(\lambda)$ homogeneous of degree $j$, acting by
$S(\partial)$ and contraction at the origin. Testing Lie
derivatives gives $S\lambda=0$ identically. On the null
cone $S$ lies in the image of $\mathcal R(\lambda)^*$,
so its trace reversal $\bar S$ has the form $v\odot b$.
We can take $b$ polynomial modulo $Q$. Indeed in orthonormal
coordinates, with $v_i$ denoting the entries of $v$,
\[
       v_k^2\bar S^{ii}-2v_iv_k\bar S^{ik}
                  +v_i^2\bar S^{kk}=0\pmod Q\qquad(i\ne k).
\]
Vanishing on the real cone gives divisibility by $Q$
by division in the time variable and evaluation on both
sheets. The quotient by $(Q,v_i)$ is a domain, since the
remaining quadratic form has rank three. Thus $\bar S^{ii}$
is divisible by $v_i$ modulo $Q$. Write it as $2v_i b^i$
there. The same identities give the off-diagonal entries
since the quotient by $Q$ is a domain. Reversing the trace,
\[
       S=v\odot b-\lambda(b)\g^{-1}+Q C,\qquad b=-C\lambda
\]
with the last identity from $S\lambda=0$. Hence
$S=-2\mathcal R(\lambda)^* C$. This annihilates every
homogeneous solution by the linearized equations, proving
the span. In degrees zero and one all variations are Lie
derivatives by the symmetric gradient and its first derivative.

For distinct flat points $z_i$ use null covectors for which
$\lambda(z_i)$ are distinct. In $A f(\lambda(z))$ prescribe
the derivatives of $f$ from two through $m_i$ independently
at these arguments. Ordinary polynomial interpolation of
$f''$ takes degree at most $\sum_i(m_i-1)-1$. Integrate
twice and use independent local vector fields to supply
the Lie derivatives, including all lower orders. This
proves the flat assertion using metric polynomials of
degree $M$ and arbitrary Lie derivatives. This degree is
sharp for that assertion. On a time axis the component
$\delta R_{0101}$ has degree at most $M-2$ and is unchanged
by Lie derivatives. Its derivatives through $m_i-2$ at the
points can be arbitrary, as seen with
$\lambda=\dd z^0+\dd z^3$ and
$A=(\dd z^1)^2-(\dd z^2)^2$. A smaller degree cannot
supply this many coefficients. For scalar functions the
same interpolation along linear forms separating the
points works starting at order zero, since powers of such
forms span each homogeneous degree. For a different scalar interpolation formula see
\cite[Theorems~1 and~2]{Micchelli}.

\subsubsection*{Points approaching at different rates}
Suppose the assertion fails on a sequence of configurations
tending to the centres. We explain how to separate the
points by rescaling, retaining surjectivity at the centres
at each step. We allow several coordinate balls with
distinct lists of points. On a metric ball include all
Lie derivatives supported there, independently of the other
balls. Along the sequence the background metrics converge
smoothly and we have finitely many tuples of variations
converging smoothly whose limits span the required central
jets jointly. This holds initially by the hypothesis,
using constant sequences. With one point in each ball
openness of surjectivity gives the result. The jet spaces
vary smoothly with constant dimension by \eqref{e:Vdim}.

Otherwise take one ball with several points, let $a$ be
the first of them and $r$ their diameter. Pass to a
subsequence on which the points in $z=(x-a)/r$ converge.
There are at least two distinct limits. Denote the
required central order on the original ball by $d$.
For a metric ball use the background $\g(a+rz)$ in
components, the pullback divided by $r^2$. It converges
smoothly on compact sets to a constant metric.
Replace the variation on this ball by
\[
                            r^{-d} h(a+rz)
\]
in components, using the same rule for scalar functions.
These are invertible changes for the finite evaluations.
Lie derivatives of the new background on disjoint smaller
balls are still available, by using $r^{d+1}X((x-a)/r)$
in the original coordinates with local cutoffs.

Before the replacement we can prescribe jets through
order $d$ at $a$ jointly with the other central jets by
bounded linear combinations of the converging tuples.
Use a fixed nonsingular minor and the free jet coordinates
in \eqref{e:Vdim}. For each homogeneous solution of degree
$j\le d$ at the limiting constant metric prescribe zero
below degree $j$, the corresponding homogeneous term in
degree $j$ for the metric at $a$, and a bounded prolongation.
These choices converge by the triangular jet equations,
whose top terms at zero lower orders are the constant
coefficient equations. Prescribe zero at the other centres.
Multiply this whole tuple by $r^{d-j}$. Taylor's formula
now gives smooth convergence after replacement to the
specified homogeneous polynomial on the rescaled ball and
zero jets at the other centres. Conversely, to retain a
basis at the other centres prescribe zero through $d$ at
$a$. Those tuples tend to zero on the rescaled ball.
This argument also works for unrestricted scalar jets.

Group the points according to their distinct limits and
put disjoint balls about these limits. The central orders
$d_i$ required within the groups satisfy
$\sum_i(d_i-1)=d-1$ on a metric ball or
$\sum_i(d_i+1)=d+1$ on a scalar ball. The flat interpolation
just proved therefore supplies the joint central jets for
the new list of balls, again by a finite set of converging
tuples. All points within a group converge to its centre.
Each step increases the number of balls, so iteration ends
in the one-point case, a contradiction.
\end{proof}

\subsubsection{The readings and the labels}
\begin{proof}[Proof of Theorem~\ref{t:clusters}]
Use the space of input variations and arbitrary Lie
derivatives on a common neighbourhood of $p$. Give the
latter zero action on the terminal data. By
Theorem~\ref{t:jets} this gives all admissible metric
jets at $p$ through order $M$. For the fixed common
record include the two scalar functions
\[
                \delta u_1|_\Gamma,\qquad
                         \partial_x\delta u_1|_\Gamma
\]
on the original graph $\Gamma$ of the record in terminal
labels. Proposition~\ref{p:transverse-rank} gives the joint
central jets through the indicated maximum order. For the
record alone take $b=0$, with $J-1\le M$. Apply
Lemma~\ref{l:coalescence} to the distinct events in four
dimensions and, when required, to the distinct labels on
the graph. This gives joint surjectivity, including the
specified arrays at the labels.

After fixing those arrays, input variations and Lie
derivatives still span the full product of admissible jets.
Any smooth change in the event convention adds only motions
of the points to the input differential. In particular we
can fix proper times, and with $y,z$ and the record fixed
we can solve smoothly for $x$ since $(u_1)_x>3/4$.
Restricting to pointed charts loses at most four dimensions
per event, all supplied by motion. Theorem~\ref{t:identify}
gives the physical rank and local distinction of the third
jets after shrinking the neighbourhood. For the causal
assertion choose a point slightly farther to the past
along the central normal. Chronological relation is open
and the normals vary continuously on this fixed segment.

For retention use the density argument of
Theorem~\ref{t:sampling} in both sets of coordinates on
the population, $(y,z,x)$ and $(y,z,u_1)$. Each gives
a full-volume set of labels for which retention has density
one in every finite initial block of parameter directions
at almost every member. Take their intersection, so any
finite list works, including a mixture of the conventions.
The observation events can then be chosen arbitrarily.
Select independent columns and apply the local embedding
argument of Theorem~\ref{t:fibre-jets}, using also
differentiation on the coordinate subspaces of each block.

For the fixed labels on a common level use instead the
density points on parameter slices in
Theorem~\ref{t:fibre-jets}, selected before imposing any
separations, times or orders. By Fubini almost every
retained centre admits almost every tuple of companions
by area for all finite list sizes, with area density one
on its level. One can even require the companions to
have the same $y$ as the centre, taking almost every
choice by length. Indeed use the same two coordinate
systems there with one common $y$. Distinct $z$ give
distinct labels, so the polynomial elimination still
works. Fubini and differentiation in $z$ give positive
length locally at almost every retained centre.
\end{proof}

\subsection{Measurements at unrelated times}\label{s:unrelated}

For observers sampled by area we can also dispense with
any upper bound on the time between their measurements.
The reason is a difference of dimension. One can move an
observer in two directions while preserving its entire
record. Even if the times on all the other worldlines
are adjusted in response, each of these worldlines supplies
derivatives in just one direction.

\begin{theorem}\label{t:unrelated}
For almost every member choose $J$ normals as in
Theorem~\ref{t:fibre-jets}, with any grouping by identical
records. For almost every tuple, keep all terminal labels,
all infinite records and the level jets \eqref{e:level-shape}
through order $m\ge3$ fixed. Take $q\ge J$ observations with
the remaining proper times held fixed under variation.
In each of the following cases the attainable jets
have the relative density one and full physical rank
$q(d_m^0-5)$ of Theorem~\ref{t:clusters}.
The third jets are pairwise inequivalent up to pointed
coordinates and constant scaling.
\begin{enumerate}
\item One observation per normal at \emph{any} sufficiently
late times. There is no separation condition on the labels
and no upper bound on the times $L$ in terms of one another.
One may also take several readings on each normal within
a sufficiently small interval about its chosen time, with
arbitrary distinct times there.
\item Readings taken successively on any of the normals,
allowing repetitions at unrelated sufficiently late times.
At each choice only a locally finite set of times need
be excluded, depending on the preceding choices.
\end{enumerate}
The lower thresholds on $L$ can be taken polynomial in $q,m$.
More precisely, in addition to the fixed lower threshold of
Theorem~\ref{t:jets}, require
\[
                1+d+\log(2+L)\le L^\kappa .
\]
In part (1), at the centre of an interval containing $a$
readings take $d=1+a(m+k-1)$ with $k=16(q-1)(m+1)^2$.
In part (2) put $A=(q-1)B_m$ with $B_m=2(m+1)(m+2)^2$
and take $d=1+(A+1)(m-1)$. Each eligible time has a
neighbourhood, independent of the preceding choices,
with at most $A$ exceptions among the times distinct
from earlier readings.
\end{theorem}

\begin{proof}
Use as variables the monomial input directions and all
infinitesimal coordinate changes, allowing motions of the
points. These give solutions $h$ of the linearized vacuum
equations, together with the two angular variations
in the proof of Theorem~\ref{t:clusters}. We will show
joint surjectivity onto the metric jets and the two angular
arrays at the distinct labels. The arrays by themselves
are independent by polynomial interpolation of $Q_2$,
as in Theorem~\ref{t:fibre-jets}.

\subsubsection*{Differentiating a relation}
Use smooth linear coordinates on the admissible metric
jets given by the free entries in \eqref{e:Vdim}, in
increasing order of differentiation. In particular the
rows of order $s$ are independent on the homogeneous
variations of that order with zero lower terms. For a
Cauchy component of the second form count its order plus
one. The rows have this property smoothly on an open
coordinate neighbourhood.

Take a linear combination of rows through order $s$
at one event. Let the coefficients and the event vary
smoothly in two parameters, with independent velocities
$v_i$ and some coefficient of order $s$ nonzero at the
point in question. Differentiating the functional on $h$
through order $k$ gives $\binom{k+2}2$ independent
functionals on admissible jets
through $m+k$. Indeed if the top symbol is $P(\lambda)$,
the derivative with multi-index $\beta$ has symbol
\[
                 P(\lambda)\prod_i\lambda(v_i)^{\beta_i}
\]
of order $s+|\beta|$. The span calculation in
Lemma~\ref{l:coalescence} applies at the point. On some
open set of covectors, or relatively open set of null
covectors, $P(\lambda)$ is nonzero on a plane amplitude
which is allowed also at every higher order. Here use
\eqref{e:null-polynomials} or a Lie derivative with
amplitude $\lambda\odot b$ at unrestricted covectors.
For two independent velocities the ratio of the two
linear forms is nonconstant on every such open set,
since no hyperplane contains an open part of the null
cone. Testing at the highest order therefore excludes
every nonzero homogeneous polynomial relation. Descend
in order.

We also need an upper bound at a different event, moving
only in time. Near that event we may impose $h_{0\mu}=0$
in Gaussian coordinates for the background by adding
a Lie derivative. Solve for its normal component first
and then for its tangential components by integration in
the normal coordinate, and cut off outside a small
neighbourhood. This does not affect any of the angular
arrays or the jets at the other events. Use disjoint
neighbourhoods at the given tuple. The observed geodesic
can be taken to be a coordinate line there. By the vacuum
recursion the whole $m$-jet along the line is determined
by the six spatial components through spatial order $m$
and their time derivatives through spatial order $m-1$.
Each further time derivative requires at most
\[
  6\left(\binom{m+2}2+\binom{m+1}2\right)=6(m+1)^2
\]
new entries. In fact only the top orders of the two
arrays can contribute, since the second time derivative
uses at most two spatial derivatives of the metric and
at most one of its first time derivative. Including the
two fixed angular arrays at this label gives an upper
bound through $k$ time derivatives of
\begin{equation}\label{e:line-cost}
        B_m+6k(m+1)^2,\qquad
        B_m=6(N_m+N_{m-1})+(m+1)(m+2) .
\end{equation}
This bound applies even if the time depends on several
parameters. All such derivatives factor through the
one-variable jets on the line.

\subsubsection*{Allowing every time in the intervals}
Fix the record values of the groups. The labels then
vary independently in coordinates $(y,z)$ on the
corresponding graphs. Work in the smooth extensions near
each finite history. Use the open set of configurations
where at \emph{each individual label} the metric jets
through $m+k$ at its readings and the two angular arrays
through $m+k$ at the label can be varied jointly.
This condition holds for all the intervals in part (1)
chosen sufficiently small. Indeed apply
Proposition~\ref{p:transverse-rank} at the central event
of that normal through order $1+a(m+k-1)$ and use
Lemma~\ref{l:coalescence}, with the angular data at just
one label. For one reading only the proposition is needed.

If joint surjectivity fails, order all angular rows first,
then the metric rows event by event. Express the first
dependent row as a linear combination of preceding ones.
Mark its event and label. Consider the common zeros of
these identities on the space of label coordinates,
observation times and real coefficients of the combination.
They are smooth equations tested on each variation.
Countably many tests suffice by using monomials and
polynomial vector fields in local coordinates. Their jets
at finitely many distinct events give arbitrary vector
field jets by polynomial interpolation, also through any
higher finite order used below.

We recall a useful consequence of Sard's theorem. Except
over a null set in the label coordinates, at any such zero
there is a smooth choice of the other variables as functions
of the labels through that point for which the equations
vanish to infinite order at the point. To see this, cover
the zero set by countably many pieces on smooth submanifolds
where all the equations restricted to the submanifold
are flat at the points of the piece. Start with points of
flatness in the ambient space. At any remaining point a
derivative of one equation vanishes with nonzero gradient,
by taking one order less than its first nonzero derivative.
Use its zero hypersurface, grouping points by equation,
derivative and coordinate patch. Repeat in lower dimension.
This gives the cover by induction. Discard the critical
values of the label projection on each submanifold.
A smooth local section of the projection through the
point gives the assertion.

At such a point vary just the two coordinates of the marked
label using this section. The marked event has independent
velocities since its projection to the label surface has
rank two. Differentiate the relation through order $k$.
Restrict the variations to have zero angular arrays through
$m+k$ at this label and zero metric jets through $m+k$
at the other readings on this same normal. The marked event
still has arbitrary jets through $m+k$ by the individual
surjectivity. At events on the other normals impose the
Gaussian conditions above by independent Lie derivatives.

The marked rows now give $\binom{k+2}2$ independent
functionals. The other readings on its normal and the
moving angular arrays contribute zero. All terms from
other normals lie in a space of dimension at most
$(q-1)(B_m+6k(m+1)^2)$ by \eqref{e:line-cost}. This is
strictly smaller than $\binom{k+2}2$, since for $q>1$
we have $B_m<2k(m+1)^2$ and $k=16(q-1)(m+1)^2$.
This contradiction excludes all bad choices of times
at once. The null set conclusion transfers to the
stated sampling by area and Fubini. For measurability
one can exhaust the variable domains and nonzero minors
by compact sets, including the record values in the
projection. The equalities are closed there, and the
finite histories and coordinate patches have countable
covers.

\subsubsection*{Returning to one observer after an arbitrary interval}
Keep the labels fixed and include every angular array
from the start. Suppose the preceding readings are
independent jointly with these arrays. About any eligible
time on the next normal use Lemma~\ref{l:coalescence}
and Proposition~\ref{p:transverse-rank} through order
$1+(A+1)(m-1)$. In some interval the metric jets at
\emph{any} $A+1$ distinct times are then independent
of one another and of the angular arrays on this normal.

If $A+1$ such times all fail as choices for the new
reading, take at each a nonzero functional of its
metric jet lying in the span of the preceding rows
and the angular arrays. Restrict to variations with
the arrays at the new label zero. The $A+1$ functionals
are still independent. They remain so after imposing
the Gaussian conditions near the preceding events,
since these are distinct from the trial events.
But the remaining rows span at most $(q-1)B_m$ dimensions
by \eqref{e:line-cost} with zero time derivatives.
This proves the local bound. Any compact interval of
eligible times needs only finitely many such neighbourhoods.

In both arguments fix the angular arrays and return to
the chosen proper times and pointed chart derivatives.
As in Theorem~\ref{t:clusters} the loss is at most four
directions per reading, all supplied by motion. The
density points in the proof of Theorem~\ref{t:fibre-jets}
work for the labels independently of the observation
times, also for repeated readings since we impose the
angular conditions just once per label. Selecting
independent columns there proves the assertion with
retention. As in Corollary~\ref{c:sync-jets}, readings
at crossings can also be kept at the corresponding
crossings under variation.

\subsubsection*{Distinction without a separation bound}
We give the simultaneous null set argument for the third
jets. At any two distinct readings for which joint
surjectivity was proved, use the first coordinates in
the proof of Theorem~\ref{t:fibre-jets}, allowing the
finite input block and the two times to vary. Use just
one label variable if the readings are on the same normal.
Include two pointed chart changes and eight additional
coordinates moving the two points independently in
spacetime. At zero additional displacement the map to
$V_3^2$ is a submersion for a sufficiently large finite
block. Indeed it already has this rank using variations
fixing the angular arrays and labels together with
arbitrary Lie derivatives. The local coordinate choices
are smooth in the finite history charts.

Equivalence has codimension at least $27$ in the sense
of the Lipschitz coverings of Theorem~\ref{t:identify}.
Pull back by the submersion and project out the eight
displacements and two times. The image still has measure
zero. At an equivalent pair with zero displacements
all pointed chart changes work. Thus Fubini removes
these auxiliary changes as in that theorem. Integrate
over the frozen coefficients and use the countable
charts and ranks. This excludes such pairs simultaneously
at almost every member and almost every tuple, as claimed.
\end{proof}

\subsection{Local recovery on a hypersurface}\label{s:local-inverse}

There is a related way to see how the geometry distinguishes
infinitesimal changes at one observation. On a hypersurface
the adjoint constraint equations give the two changes of
Cauchy data under a displacement. How many derivatives of
these changes suffice to recover the displacement itself?

\begin{proposition}\label{p:order-two}
In almost every member, at every sufficiently late retained
event, the linearized constraints on \emph{any} smooth
non-null hypersurface through the event admit a differential
right inverse of order two on a neighbourhood in the
hypersurface. No differential right inverse of order one
exists there.
\end{proposition}

\begin{proof}
Take Gaussian coordinates with this hypersurface at $a=0$,
so $\g=\varepsilon\,\dd a^2+\gamma$ with $\varepsilon=\pm1$.
Write $K^\flat=\partial_a\gamma/2$, $K=\gamma^{-1}K^\flat$,
$V=\sqrt{|\det\gamma|}$, $\Pi=V(K-I\tr K)\gamma^{-1}$.
Let $L_0$ be the linearization in $(\gamma,\Pi)$ of the
constraint densities
\[
 \Big(V\big(\tr K^2-(\tr K)^2+\varepsilon\Scal_\gamma\big),
                                                  -2\cM\Big)
\]
with $\cM$ as in Section~\ref{s:finite}. The symplectic
image of $L_0^*(n,W)$, converted to variations of
$(\gamma,K^\flat)$, is
\begin{equation}\label{e:non-null}
  \left(2nK^\flat+\lie_W\gamma,\
       -\varepsilon\nabla^2 n+n\partial_a K^\flat
                                       +\lie_W K^\flat\right).
\end{equation}
As in \eqref{e:kid-equations}, variation of the scalar
curvature gives the Hessian and $\varepsilon n\Ric_\gamma$.
The kinetic terms supply
$n(2\gamma K^2-(\tr K)K^\flat)$, using the scalar constraint.
The tangential vacuum equations give
$\partial_a K^\flat=\varepsilon\Ric_\gamma+
2\gamma K^2-(\tr K)K^\flat$.

Extend $X=n\partial_a+W$ by $\partial_a n=0$ and
$\partial_a W=-\varepsilon\gamma^{-1}\dd n$.
Then $h=\lie_X\g$ has zero $a$ components, and
$(h_{ij},\partial_a h_{ij}/2)$ on the hypersurface is
\eqref{e:non-null}.

Suppose $J^2 L_0^*(n,W)=0$ at the event $p$. The tangential
vacuum equations supply the second normal derivatives, so
$J^2 h=0$ in spacetime. The Weyl tensor has zero variation.
By Codazzi the magnetic part also has zero variation through
one tangential derivative, since it uses only one derivative
of $\gamma,K^\flat$. The connection has zero variation at
$p$. Thus $v=X(p)$ and the skew map $\nabla X(p)$ satisfy
\eqref{e:frame-kernel} with zero scale and precisely the
projection of the second equation used in the proof of
Theorem~\ref{t:identify}. That proof excluded a nonzero
$v$ simultaneously for all non-null planes. Simplicity of
the Weyl matrix now gives $\nabla X(p)=0$ as well.
The differentiated Killing equations give $J^3 X=0$, then
the Hessian in \eqref{e:non-null} gives the fourth tangential
derivatives of $n$. Thus the matrix from $(J^4 n,J^3 W)$ to
$J^2 L_0^*(n,W)$ has full column rank. The rank persists
near $p$. Taking the formal adjoint of the left inverse
as in Proposition~\ref{p:kid} gives the required operator.

\emph{Necessity of two derivatives.}
At order one we can have $J^1L_0^*(n,W)=0$ with $X(p)\ne0$.
Start with arbitrary $v=X(p)$ and skew $\nabla X(p)$, ten
parameters. These prescribe the tangential first jets of
$n,W$, making $h(p)=0$. Use the second tangential derivatives of $W$
to set the first tangential derivatives of $h$ to zero by
the differentiated symmetric gradient. Use those of $n$ to
set the variation of $K^\flat$ to zero by \eqref{e:non-null}.
The third tangential derivatives of $n$ cancel the totally
symmetric part of the remaining array
$\partial_i\delta K^\flat_{jk}$. Its antisymmetrization in
$i,j$ is exactly the variation of the magnetic part, up to
sign and dualization, again by Codazzi. Hence at most five
conditions on the ten parameters remain.

For $v=0$ at most three parameters survive. Indeed the
infinitesimal Lorentz orbit of a simple Weyl tensor is a
complex three-space in the self-dual representation. The
real Weyl tensors with zero magnetic part for a fixed
non-null plane form a totally real space, since Hodge
duality exchanges electric and magnetic parts up to sign.
Its intersection with that orbit tangent has real dimension
at most three. Thus some solution has $v\ne0$. An inverse
of order one would by adjunction recover $n,W$ at $p$ from
this zero first jet, a contradiction.
\end{proof}

\section{The gravitational symplectic form}\label{sec:form}

The Hamiltonian count of four functions would give two pairs
of conjugate variables. We can make this interpretation exact
on the compact Cauchy surface. For the momentum density
$\Pi=\sqrt{\det\gamma}\,(K-I\tr K)\gamma^{-1}$, with $K$
the mixed second form for the past normal, put
\begin{equation}\label{e:compactform}
             \Omega_\Sigma=\int_\Sigma
                      \delta\Pi^{ij}\wedge\delta\gamma_{ij}.
\end{equation}
Here $\delta$ denotes the exterior derivative in the data.
Use $(y,z,x)$ for the incoming spatial labels, on a box
with $x>0$.

\begin{mainthm}[Two canonical pairs]\label{t:canonical}
One can take the four analytic inputs in Theorem~\ref{t:freedom}
to be two pairs $(P_1,Q_1),(P_2,Q_2)$ on an open ball about
zero in $E_\rho$. They prescribe the incoming velocity,
density and two intercepts by \eqref{e:canonical-input}.
There is a choice of the family $b$ of vacuum Cauchy data
with
\begin{equation}\label{e:canonical-ball}
 b^*\Omega_\Sigma=c\int_A x^5
  (\delta P_1\wedge\delta Q_1+\delta P_2\wedge\delta Q_2)
                       \,\dd y\,\dd z\,\dd x ,
\end{equation}
for a constant $c>0$. Here $A$ can be the set of retained
terminal labels of the central solution, or any fixed
measurable subset of positive volume. In particular the form
has zero kernel on the entire parameter space.
\end{mainthm}

The density in \eqref{e:canonical-ball} can be read at each
retained end from the late ADM density by subtracting explicit
spatial divergences at the curvature transitions. On the
torus, the integral depends also on the data outside the
continued regions. We prove a local result on prescribing the
pullback form. The change needed for \eqref{e:canonical-ball}
can be made in an arbitrarily small cube at an arbitrarily
late exit near a chosen end of the central solution. The
continuations beyond this cut are unchanged.

There is a related property independent of this choice of
completion. In a larger family, a change of any of the
incoming functions can be detected by pairing against
localized vacuum variations near \emph{each} retained end.
The kernel of the form on the larger family consists exactly
of infinitesimal changes of embedding
(Theorem~\ref{t:testing}). For the corresponding question on
the full space of linearized solutions with compact Cauchy
surface see Fewster and Hunt \cite{FH}.

\subsection{The symplectic density at a singular end}\label{s:canonical}

Each transition changes the canonical potential by an exact
variation and, at a curvature transition, a spatial divergence.
We now identify this divergence on intrinsic time levels. Removing
it recovers \eqref{e:incoming-form} even in the middle of a pulse.

Use the unscaled local metric. Follow the normals $n_{\rm W}$
from their terminal labels to the level $H=\log k_{\rm W}$.
Identify the level by these labels, using the spatial
coordinates after the fixed initial change of
Section~\ref{s:profiles}. Denote by $\bar\state_H$ the
triangular data of the induced metric and mixed curvature
density in these coordinates. At a retained label we take
their jets and parameter derivatives by the smooth extension
in Sections~\ref{s:normals} and \ref{s:weyl}. Each finite
portion uses only the true fields on a neighbourhood, and
the differentiated integrals along the tail converge.

Reverse the partial pulse of the current slab by
\eqref{e:inverse}, then the completed reflections by
\eqref{e:scatter}, using the actual data in each substitution.
For each curvature step, partial or complete, use the
incoming quantities and impulse so recovered to form the
sum of vector densities with values in one-forms
\begin{equation}\label{e:boundary-term}
               \mathcal J_H=\sum_Z J(D\,\delta q-B_2\,\delta f).
\end{equation}
Hold the word and $H$ fixed under differentiation. At a cut
one can use either word with the common vacuum jets.

\begin{proposition}\label{p:current}
At every retained label, uniformly as $H\to\infty$,
\begin{equation}\label{e:current}
              \delta\Theta(\bar\state_H)-
                   \Div\delta\mathcal J_H\longrightarrow
                                \omega_{\rm in}
\end{equation}
as densities, with the right side transformed by the fixed
label change. Convergence holds in the norm of bilinear
forms on the parameters and through any fixed number of
spatial derivatives of the word expressions.
\end{proposition}
\begin{proof}
In reversing from hit $i$ we need $O(i+1)$ derivatives in
addition to the fixed requested order. Take the allowances
in Theorem~\ref{t:local} sufficiently large for these, also
after the fixed factors for time and level derivatives.
All the required orders are available on the subsequent
slabs. The velocity in \eqref{e:weyl-flow} has these
derivatives bounded by $\exp(-\sqrt t/P(1+\log t))$ as
do their integrals from $t$ to infinity, enlarging $P$.
Consequently the map from terminal to current labels is
$\id+O(\eta)$ in these orders including variations. Indeed
the linear propagator is bounded by the exponential of the
integrated first derivative. In higher orders include the
parameters as constant variables. Each nonlinear term in
the iterated chain rule has at least two incoming arguments
at each nonlinear differentiation. This gives at most $k-1$
such vertices in order $k$, with at most $\exp(C(k+1)^C)$
terms. Each error contains at least one small integrated
bound. Evaluation at the implicit level costs moderate factors.

In current labels \eqref{e:graph-pulse} gives the pulse with
derivatives taken on the level. For the change of labels
with Jacobian $J_0=I+O(\eta)$ factor $CJ_0=L_0 C_0$ as
in \eqref{e:label}. Then $L_0=I+O(\eta)$, $C_0=C+O(\eta)$.
Conjugating $L_0$ by the length diagonal introduces only
moderate ratios in the lower entries. The corresponding
upper triangular metric square root stays within $\eta$ of
identity. Moving it to the right of the length diagonal
uses the same ratios in its upper entries. The mixed density
transforms by ordinary conjugation and a determinant. Thus
all triangular errors remain small. The displacement of the
evaluation point also costs only a small error.

Each inverse substitution is smooth in the required jets
with moderate bounds near the model. For the partial pulse
choose in \eqref{e:inverse} the branch whose denominator
has moderate reciprocal. At most two derivatives are lost
per step. The product of the bounds is still moderate.
The fully reversed data agree to accuracy $\eta$, including
variations, with the original free data displaced by $\phi v$
in position, where $\phi$ is the graph time. Indeed this
displacement commutes with every completed reflection when
both position and velocity are transformed.

By \eqref{e:canonical} and its completed version the left
side of \eqref{e:current} is \emph{exactly} the exterior
derivative of the canonical potential density on the fully
reversed data. The model displacement contributes to the
potential just
\[
         2\alpha\langle v,v\rangle\delta\phi+
                   2\alpha\phi\langle v,\delta v\rangle=0
\]
by the null condition. Use the small errors on the reversed
data and covariance of the free potential under the fixed
label change. This proves the proposition.
\end{proof}

At a given member we can integrate \eqref{e:current} over
any positive-volume subset of its retained labels, holding
the set fixed in taking variations. Use a measurable choice
of word at cuts. The limiting form in \eqref{e:incoming-form}
is weakly nondegenerate. Test each component by arbitrary
polynomials in its partner. These are dense in $L^2$ of
the restricted volume with weight $x^5$. An analytic
function vanishing on a positive-volume set vanishes
identically. Passing to the common units of
Section~\ref{s:compact} multiplies the form by $\mu_c^2$.
We next study the integral over the entire Cauchy torus.

\subsection{Supported changes of vacuum data}\label{s:supported}

We will use the space of exact vacuum changes in a small
closed box on a regular slice. We need both the tangent
space at a corrected pair and the regularity of the
nonlinear correction. We give estimates which will apply
also to gluing across a time interval below.

We use smooth tame maps and the surjective form of the
Nash--Moser theorem \cite{Hamilton,HT}. On the spaces here
a tame estimate has the form
$\|F(x)\|_j\le C_j(1+\|x\|_{j+r})$ for $j\ge j_0$ locally
in $x$, with $r,j_0$ fixed. For smooth tame maps one uses
such estimates for each differential with its arguments,
permitting the fixed loss to depend on the order of the
differential.

\subsubsection{Supported operators}
Write the constraints as $\Phi(b)=0$ in the Cauchy pair
$b=(\gamma,K^\flat)$, using the densities of Section~\ref{s:finite}.
Write $L_b=D\Phi_b$. For a closed box $A$ or a closed shell
$A$ between two concentric rectangular boxes, use supports in
$A$ in
the full-space norms
\[
             X_j=H^{j+2}_A\oplus H^{j+1}_A,\qquad Y_j=H^j_A
\]
with the appropriate multiplicities. Take $j_0\ge6$ and write
$X(A),Y(A)$ for the smooth intersections. These spaces are
tame direct summands of the smooth functions on a torus.
Indeed in one dimension extend from the outside of an interval
and subtract the extension, to project onto functions supported
in it. Take the three commuting coordinate projections for a
box. For the shell subtract also the extension from the inner
box, cut off inside the outer one. One can use the Seeley
extension across an endpoint from $x\ge0$ to $x<0$,
\[
        \sum_{j\ge0} a_j\,(\chi f)(-2^j x),\qquad
          a_j=\prod_{\substack{l\ge0\\l\ne j}}
                         \frac{1+2^l}{2^l-2^j},
\]
where $\chi$ is one near zero and has small support. In fact
$|a_j|\le C2^{-j(j+1)/2}$ by factoring the powers of two,
also for the finite products ending at $l=N\ge j$. Lagrange
interpolation of monomials at $-2^j$, evaluated at one, gives
$\sum a_j(-2^j)^k=1$ on taking limits. Thus all derivatives
match with bounds in every $C^k$ norm. These norms and the
Sobolev grading differ by a fixed shift.

Suppose the rank hypothesis holds near $A$ at fixed vacuum
data $b_*$. For $b$ close to $b_*$ it gives a differential
right inverse $P_b$ of $L_b$, of fixed order with coefficients
smooth in finitely many derivatives of $b$, by the same adjoint
construction. We may also use $(\gamma,\Pi)$ throughout instead of
$(\gamma,K^\flat)$ by the invertible pointwise transformation. There is also a right inverse
$R_*:Y(A)\to X(A)$ of $L_*=L_{b_*}$ bounded in all the
displayed norms, by \eqref{e:right}. In \eqref{e:divergence}
use the inner and outer half sides separately in each coordinate
to choose the sign partition and corner bumps. The same segment
argument preserves the rectangular shell. The operator has a full-space
extension whose conjugates by translations depend smoothly on
the translation in the operator norm at each level. For nearby
$b$ set
\begin{equation}\label{e:tameright}
        R_b=R_*\big(I+(L_b-L_*)R_*\big)^{-1},\qquad
                     \Pi_b=I-R_b L_b .
\end{equation}
Use coefficient cutoffs equal to one near $A$ on full spaces.
The operator added to the identity is small at level $j_0$
for finite-norm closeness. Its Neumann series preserves support
in $A$. Thus $L_b R_b=I$ there and $\Pi_b$ projects onto
the kernel.

We detail the tame estimates for this argument, which will
also be used for the nonlinear equations. At level $j_0$
the factors depend smoothly on $b$ in a fixed $C^k$ norm,
including when translating the fixed kernels. Translate the
equation with input $w$ by a vector $h$. The translated
solution in level $j_0$ depends smoothly on translated arguments
and translated fixed kernels by the inverse at this level.
Differentiate $l=j-j_0$ times in $h$ at zero. These derivatives
control the level $j$ norm. The total number of derivatives
on all arguments in each term is at most $l$. Interpolation
between levels $j_0$ and $j$ for $w$, and between $C^k$ and
$C^{k+l}$ for $b$, gives for each operator in \eqref{e:tameright}
\begin{equation}\label{e:linear-tame}
       C_j\big(\|w\|_j+(1+\|b\|_{C^{j+c}})\|w\|_{j_0}\big)
\end{equation}
in the corresponding norms, with fixed $c$. Use linearity
in $w$ and bounded low norms for $b$. The same argument with
any fixed number of variations of $b$ gives smooth tame
dependence by the translated low-order equations. It applies
to finite sums and compositions of such operators, and to
inversion of identity plus such an operator small at the
low level on full spaces. Support preservation at inversion
only needs to hold on the supported spaces.

Suppose $\Phi(b)$ has support in $A$. There is a smooth tame
correction $\mathcal P_A(b)=b+R_* f$ with zero constraints,
leaving vacuum data fixed. Solve
\[
      f+e+\Phi(b+R_*f)-\Phi(b)-L_*R_* f=0,\qquad e=\Phi(b).
\]
For full spaces allow an independent $e$ and cut off the
nonlinear difference by a fixed cutoff one near $A$. The
equation is a contraction for $f$ in $Y_{j_0}$ near zero at
nearby data, by the orders of the constraints and the product
rule. For the specified residual the iteration preserves
support and hence gives exact data. The translated implicit
equation as above gives smooth tame dependence, using the
sum of orders on the factors in each differentiated equation.
For an admissible variation $w$ differentiation gives
\begin{equation}\label{e:proj}
                 D\mathcal P_A(b)w=w-R_{\mathcal P_A(b)}
                                           L_{\mathcal P_A(b)} w .
\end{equation}
In particular this is $w$ if $w$ has support in $A$ and
is tangent to the constraints at the \emph{corrected} data.
For families with residual in a fixed collar use that
support in this formula.

\subsection{Testing the compact symplectic form near each end}
\label{s:testing}

To test variations of the four analytic inputs $\aaP$ we
use additional variations in small cubes
on the cuts \eqref{e:cuts}. An embedding variation of Cauchy
data is an infinitesimal change induced by varying the
embedding of the surface in its own development, including
a change of spatial coordinates.

\begin{theorem}\label{t:testing}
The family of Theorem~\ref{t:freedom} can be extended to a
joint smooth family $b(\aaP,u)$ on a product of open Hilbert
balls, retaining Theorems~\ref{t:existence}--\ref{t:freedom}
at each fixed $u$. Even at different $u$ a conformal
identification implies equality of $\aaP$ and has unit scale.
Put $\Omega=b^*\Omega_\Sigma$.
\begin{enumerate}
\item The kernel of $\Omega$ consists precisely of directions
giving embedding variations. All such directions have
$\dot{\aaP}=0$.
\item Any direction with $\dot{\aaP}\ne0$, allowing simultaneous
variation of $u$, pairs nontrivially with some variation
localized on the exit of each sufficiently late slab of
each retained normal.
\item At any member take $N$ independent analytic directions
with amplitudes $q_j$ and choose any retained normal. On $N$
arbitrarily late exits of its chain one can choose $N$
additional variations giving a $2N$-dimensional family with
local coordinates $(p_j,q_j)$ and form $\sum_j dp_j\wedge dq_j$,
keeping the $q_j$ unchanged. After restriction this family
is injective in unmarked conformal geometry.
\end{enumerate}
\end{theorem}

The variables $u$ of this theorem may be redundant. We
prove the kernel statement using only variations of solutions
which still have the oscillatory populations.

\subsubsection{Where to vary the data}
Use the construction in Section~\ref{s:assembly}. At every
cube $D$ of level $i$ after the first few levels use the
following closed set $B_D$ on the exit $T_D$. One small
box would suffice for Theorem~\ref{t:testing}. We use
several so that the observations in
Section~\ref{s:fronts} can also be made independently.

Trim $D$ by $3\beta_i h_i/4$ on each side. In this trimmed
cube take the union of the rectangular strips
\begin{equation}\label{e:exit-strips}
                   |x-g|\le \beta_{i+1} h_{i+1}/16
\end{equation}
about the $x$ planes of the next dyadic grid, in the
changed coordinates. Omit strips truncated in $x$ by
the trim. This finite union $B_D$ lies inside the receding
sides of the slab. It misses every child splice, since
these start at distance at least $\beta_{i+1}h_{i+1}/8$
from the child faces. Hence its prepared data are exactly
$D_{\rm out}$. Use a smooth factor $\chi_D(\aaP)$ equal to
one on $d_D\le s_i/4$ and zero for $d_D\ge s_i/2$ by the
same net construction. It is supported in the full plateau
of this node and its ancestors. We call the cube active
when $\chi_D>0$.

Write $b_D$ for the prepared data in metric variables and
choose a continuous linear map
$S_D:\ell^2\to X(B_D)$ with dense image in the smooth
topology of pairs with this closed support. Use a countable
dense sequence, giving its $j$th element a positive weight
to make its $C^j$ norm at most $2^{-j}$. We will take a further
small scalar factor separately for each $D$. On $B_D$ replace
the data by
\begin{equation}\label{e:local-input}
                Q_D=\mathcal P^D_{\aaP}
                      (b_D+\chi_D S_D u_D),
                       \qquad u_D\in\ell^2 .
\end{equation}
Here $\mathcal P^D_{\aaP}$ is the projection of
Section~\ref{s:supported}, with right inverse at $b_D$
held fixed in $u_D$. Apply the construction separately
on the finitely many disjoint boxes. Full adjoint rank holds at $b_D$
by Proposition~\ref{p:kid}. At this fixed finite node the
constants may be arbitrarily large.

For uniformity use the compact closure of a smaller ball
in a weaker radius. On the closed support of $\chi_D$ there,
take a finite cover by the neighbourhoods for
\eqref{e:tameright} and a smooth partition using squared
Hilbert distance cutoffs. Average the right inverses at
$b_D$ by this partition. This gives a right inverse $R$
with the full-space and translation bounds of
Section~\ref{s:supported}. The nonlinear projection using
$R$ exists on a common neighbourhood. In the supported
variable its derivative at the argument of
\eqref{e:local-input} is
\[
                        I-R(L_{Q_D}R)^{-1}L_{Q_D}.
\]
Thus the $u_D$ derivative has dense image in the supported
kernel of $L_{Q_D}$ at every active cube, also off zero.
At an inactive cube the derivative is zero. The difference
in \eqref{e:local-input} extends smoothly by zero.

Take the additional scalar factor on $S_D$ so small that
for $\|u_D\|\le2$ the change in triangular data is bounded
by $\eta_i$ through all mixed orders needed at this exit,
including the increased allowances of
Proposition~\ref{p:orders}, and the full adjoint rank persists.
There are only finitely many possible digits through each
fixed level by \eqref{e:arith}, so one can use the largest
of these finite orders for a given cube.
This is possible since the image under $S_D$ of a bounded
set is relatively compact in all smooth norms. At zero
factor the difference vanishes identically in $\aaP$.
Every positive derivative in $u_D$ contains the small factor.

\subsubsection{A joint limit and the regular graph}
Take $u$ in the Hilbert direct sum of the spaces for the
separate nodes. Include the change \eqref{e:local-input}
in $\widehat D_{\rm out}$ before \eqref{e:backward}.
It is disjoint from the splices and replacements there.
At entry this additional change stays at distance at least
$(3/4-1/100)\beta_i h_i$ from the faces. The entry change
now vanishes for $d_D>s_i/2$ since this includes both
the local and child cutoffs. Thus the same extension and
matching work at every finite truncation. In
\eqref{e:recurrence} there is at most one more $\eta_i$ in
the additive term. The words, cuts and parameter tests
depend only on $\aaP$. The transfer along parameter lines
applies on the joint ball with fixed slack in $u$. The
additional terms cancel in comparing two truncations on
their common levels. Thus \eqref{e:remote} gives smooth
convergence on the joint ball, including derivatives in
the direct sum norm.

At a designated exit the actual data on $B_D$ are
exactly \eqref{e:local-input}. On a collar immediately
outside $B_D$ they agree with $D_{\rm out}$, by the gap
between the strips and the child splices. Both equalities
hold in every truncation past that node. In particular a
different $u_{D'}$ has zero derivative there. Varying $u_D$ at fixed $\aaP$ changes
the metric only in the region reached towards smaller
times from $B_D$ through the ancestor chain. This too holds
at each truncation by finite propagation and addition in
the child cores, hence in the limit. The same reasoning
applies to independence at an inactive cube. Near $B_D$
one can continue a short time through the exit by the
smooth Cauchy theorem, although the continued infinite
regions lie elsewhere. The causal future towards smaller
$t$ is already inside the slabs. With the margins below,
this local continuation belongs to the maximal development
by Cauchy uniqueness.

At $u=0$ choose the regular insertion of
Section~\ref{s:compact} with the volume and optical margins.
Use that choice of $Y,\mu$, exterior extension and value
of $\tau_*$ also for nonzero $u$, recomputing the actual
launching graph by the terminal equations. In working
labels take a fixed compact region $V$ containing all
terminal positions from the central box with room. Allow
$2C_0+2$ around this box in $z$ and at least $3C_0+5$
towards the faces of the prescribed box. This is possible
by the original margins and restriction of the analytic
ball. Retain only the additional variables with $D\subset V$
at levels so late that their cuts exceed $t_a=R_1^4$.
Set the rest to zero. Every sufficiently late node of each
retained chain qualifies.

We check exact agreement in a collar at launch. On the
past side of the old graph, including time width two on
its regular side, propagation from $V$ stays within $C_0+1$
of it in $z$ by \eqref{e:speed}. The same proof applies
to the perturbed data by the common estimates, allowing
a fixed enlargement in the initial choice of $C_0$.
Up to $t_a$ the whole chart lies in a true tube by its
small diameter in labels and the inverse moderate radii,
as in Section~\ref{s:phase}. Beyond $t_a$ even the auxiliary
speeds used for the terminal equations have small integral
in $z$. Use $\|Y_z^{-1}\|\le\exp(CR_1)$ and the bound for
$N^2\gamma^{-1}$ with $\sqrt t\ge R_1^2$, including the
interpolation to the exterior values.

In particular on the exterior collar from the old graph
minus two to $t_a$ the extended log lapse is unchanged.
Indeed it equals the actual log lapse there by vertical
integration in the true tube. For subsequent times the
integrand is unchanged on the collar. Follow the old
terminal geodesic from a point on a narrower collar of
the graph. It stays in this unchanged region by the travel
bounds with spare width. It satisfies the new terminal
equations, with moderate momentum, so by uniqueness and
the action integral the graph is the same there. This
argument needs no travel bound from $t_0$ to the graph.

By smooth dependence the new graph is as close as needed
in fixed norms on restricting the ball, in particular
within the time margin used above. For uniformity one can
again take compact inclusions before restricting. The
torus extension is unchanged outside the prescribed box.
All geometric conclusions follow with the same strict
margins. In particular use the same compact sets of good
terminal labels at all $u$ for a given $\aaP$, by the
uniform margins for their positions and the continuity
of the launch densities. The jet realization for fixed
$u$ uses the same
mixed estimates and variations of the free fields. The
unmarked comparison in Theorem~\ref{t:recovery} uses the
same incoming data even for different $u$. Likewise
Proposition~\ref{p:current} holds with zero incoming component
for changes in $u$.

\subsubsection{The pairing on a late cut}
In canonical variables let $J$ send a variation $v$ to
the covector given by the density in \eqref{e:compactform}
with $v$ in its first slot. Put $L=D\mathcal F_{\rm ADM}$.
By \eqref{e:generator}, embedding variations are of the
form $J^{-1}L^*f$ with the four multipliers absorbing
the sign conventions. On a closed surface these annihilate
every solution of $Lw=0$. On an open set we will use this
identity when one of the generator and the test variation
has compact interior support.

Take any joint direction $v$ and $w$ varying only one
active $u_D$. Denote the exit data variations in the density
coordinates by $v_D,w_D$, in the common physical units,
including the change of cut if it moves. Then
\begin{equation}\label{e:local-pair}
                   \Omega(v,w)=\int_{B_D}(Jv_D)(w_D).
\end{equation}
Indeed, between cuts differentiate the canonical integral
of the two linearized solutions. For fixed lapse density
and shift the terms cancel by symmetry of the second
variation of the Hamiltonian. Changes in the multipliers
give the linearized constraints paired with test functions,
which vanish. Integration by parts is valid since the
second variation field and its multiplier changes vanish
near the lateral boundary. It stays in the common core
through every cut. Motion of a cut in the first variation
adds only an embedding term. The cut does not move under $w$.

For the last regular interval foliate from a constant time
just beyond the launch to its graph by interpolating graph
heights. The initial margins keep the slopes spacelike.
Changes in these graphs and in spatial coordinates add
only embedding variations. In the second slot they have
compact support by the collar property, and in the first
we can use compact support of the other slot. This proves
\eqref{e:local-pair}. In particular changes in distinct
$u_D,u_{D'}$ pair to zero at every member. The identity
also holds for any single smooth supported variation made
as above at a fixed finite exit.

Suppose \eqref{e:local-pair} vanishes for all variations
in $u_D$. By density the same holds for every smooth
solution of $Lw_D=0$ supported in $B_D$. At the current
data let $P$ be the differential right inverse of $L$
near these boxes. Test with $(I-PL)z$ for all smooth $z$
compactly supported in the interior. This gives
\begin{equation}\label{e:pure}
                         Jv_D=L^*P^*Jv_D
\end{equation}
there. Thus the data variation is an embedding variation
in the interior. If $v_D$ itself has smooth support in
$B_D$, the generator $P^*Jv_D$ extends smoothly
by zero and the equality holds on the whole neighbourhood.

Such a variation on an open Cauchy set gives a spacetime
Lie derivative on the local domain of dependence. Displace
the initial embedding and use the prescribed gauge for
the varied observations. In density gauge one solves the
scalar wave equation for time with the prescribed initial
value and normal derivative, then transports the spatial
coordinates. After subtraction of this infinitesimal change
the data and gauge variations vanish. Linearized uniqueness
gives zero there. For a supported change with the same
density gauge the construction has finite propagation.
Through the finite chain it then gives a supported
embedding change at launch.

\subsubsection{The kernel and conjugate variables}
If \eqref{e:pure} holds at arbitrarily late exits of a
retained chain, the analytic component of the direction
is zero. To see this apply the proof of
Theorem~\ref{t:rigidity} with $u_0=\|\dot{\aaP}\|+\|\dot u\|$
and zero scaling. One can take points inside the open germ
just before the exit. Their labels tend to the same terminal
label since the cubes shrink. At each point the reversal
uses its \emph{own} label throughout, taking the limit only
on the original first piece. The added variables have no
effect on the prescribed pulse and satisfy the same estimates
on the error through the growing orders. Thus the limiting
identity is \eqref{e:formal} with just the analytic component
on the free side. The same continuation to $x=0$ and the
density and intercept pairings give $\dot{\aaP}=0$.
The conclusion holds also for sequences of unit directions
in a fixed finite-dimensional space on which projection
onto the analytic components is injective, by taking a
convergent subsequence.

For a direction in the kernel we therefore have
$\dot{\aaP}=0$. On each active cube $v_D$ now has support
there and comes from that single variable. By
\eqref{e:pure} and propagation each individual contribution
on the torus is an embedding variation with generator
vanishing near a common exterior point. Inactive variables
contribute zero. Partial sums converge smoothly by continuity
of the joint differential in every order.

These embedding variations are closed under such limits.
Indeed \eqref{e:kid-equations} determines second derivatives
of the four generators from their first jets and the
adjoint output through one derivative. Use cyclic permutations
for the symmetric gradient, as in Proposition~\ref{p:kid}.
The same holds in canonical variables by the invertible
pointwise conversions. The generators vanish with their
first jets at the common exterior point. Integrate the
first order system along bounded length paths and apply
Gronwall to differences. The generators converge through
order one and then in all orders by the equations. This
proves the kernel assertion, the converse being immediate
from the constraints.

Finally, for $N$ independent analytic directions $v_j$,
at every sufficiently late exit of the chosen chain
\[
                 w\longmapsto(\Omega(w,v_j))_{j=1}^N,
                     \qquad w\in\ell^2_D
\]
is onto. Otherwise unit linear combinations annihilate
the range on a sequence of cubes, contradicting the
finite-dimensional conclusion above. At $N$ distinct such
exits choose directions mapping to the rows of the identity
and let $r_i$ be their amplitudes. On these $2N$ parameters
the form is nondegenerate near the given member and the
$r_i$ directions pair to zero among themselves. Write the
mixed part as $\sum B_{ij}\,dr_i\wedge dq_j$. Closedness
makes each column a closed one-form in $r$ for fixed $q$.
Integrate to functions $p_j$ vanishing at $r=0$. The
remainder after subtracting $\sum dp_j\wedge dq_j$ uses
only the $dq_j$ and is closed, so is pulled back from $q$.
Add the coefficients of a local primitive in $q$ to the
$p_j$. Invertibility of $B$ gives the claimed coordinates.

For local injectivity suppose distinct parameter pairs
approaching the given member have conformally equivalent
developments. The comparisons are isometries matching
the tori of \eqref{e:CMC}. In fixed torus coordinates the
induced maps $\psi$ tend smoothly to identity. Indeed the
two metrics converge smoothly, the isometry equation bounds
the first derivatives in both directions, and the connection
transformation gives all higher bounds. Every limit preserves
both forms and extends to a spacetime isometry by Cauchy
uniqueness, hence is the identity. Divide the parameter
differences and $\psi-\id$ by the maximum of the parameter
distance and the $C^1$ displacement. Again the connection
formula bounds the second derivatives of these normalized
displacements by their first jets and the normalized metric
differences through one derivative. Differentiating gives
smooth subsequential convergence. The limit gives an
embedding variation on the comparison torus and hence at
launch. A nonzero limiting parameter direction contradicts
nondegeneracy. Otherwise a nonzero vector field preserves
both comparison forms. Its flow extends to isometries,
again impossible. This proves Theorem~\ref{t:testing}.

\subsection{Canonical coordinates on a family of compact universes}
\label{s:completion}

We now arrange \eqref{e:canonical-ball} with just the four
inputs. There is considerable freedom in the integral on a
compact completion. A regular local result describes the
part of this freedom needed here.

\begin{theorem}\label{t:prescribe-form}
Let $b(a)$ be a smooth family of smooth vacuum Cauchy data
on a compact three-manifold, for $a$ near zero in
$E_{\rho_0}$. Suppose the prolonged adjoint matrix of
Proposition~\ref{p:kid} has full column rank at a point
of the central data. Given any smooth closed two-form
$\omega$ on the parameter neighbourhood and $\rho>\rho_0$,
there is a smooth vacuum family $\widetilde b$ on a small
ball at zero in $E_\rho$ with
\begin{equation}\label{e:form-prescription}
                  \widetilde b^*\Omega_\Sigma=\omega|_{E_\rho}.
\end{equation}
It agrees with the original family at zero. The changes can
be supported in any prescribed neighbourhood of the point
and kept small in any fixed finite norms of the data.
The same holds for the integral on a compact spatial region
if the point is in its interior.
\end{theorem}

\begin{proof}
Choose two concentric closed cubes inside the given neighbourhood
on which the rank condition holds. On the smaller one use
$b(0)$, outside the larger one use $b(a)$. Interpolate by
cutoff and solve the constraints on an intervening closed
shell by Section~\ref{s:supported}. This gives a family
$b_1(a)$ on an open ball of $E_{\rho_0}$ constant in the
parameter on the smaller cube. We construct independent
two-dimensional families in disjoint subcubes there.

\subsubsection*{A canonical plane on a small cube}
Use the notation $L,P,J$ of \eqref{e:pure} at $b(0)$ and put
\[
                      T=I-PL,\qquad D=T^*JT .
\]
The differential operator $D$ cannot vanish identically on
an open subcube. Otherwise $JT=L^*P^*JT$ there, so
\[
                     I=PL+J^{-1}L^*P^*JT .
\]
This would factor the identity on twelve functions through
the eight functions $(Lh,P^*JTh)$. For a fixed integer $c$
bounding the recovery orders, the right side in order $m$
at a point has rank at most $8\binom{m+c+3}{3}$. The left
side has rank $12\binom{m+3}{3}$, impossible for large $m$.

Take a point with a nonzero leading coefficient of $D$,
of order $d$. For the frozen homogeneous part $D_d$ choose
real tests $v,w$ compactly supported in the unit cube with
$\int w\cdot D_d v>0$, for example $w=D_d v\ne0$.
For small radius $r$ and centre $x_0$ in a fixed smaller
neighbourhood put $v_r(x)=v((x-x_0)/r)$ and likewise for
$w_r$. By rescaling and continuity, uniformly for these
centres,
\begin{equation}\label{e:plane-size}
            \int (JTv_r)(Tw_r)=\int w_r\cdot Dv_r
                                  \ \ge c_1 r^{3-d}.
\end{equation}
Both fields $Tv_r,Tw_r$ are supported linearized vacuum
data, with polynomial bounds in $1/r$ in every fixed order.

Project the affine plane with these velocities at $b(0)$
to exact supported changes in this cube, using
Section~\ref{s:supported}. The derivative at zero fixes
both velocities. On a square of size $c_2r^M$, for fixed
$c_2,M>0$, all fixed parameter and spatial derivatives
have polynomial bounds in $1/r$. To see the uniform size
of the square, rescale the inner bump in
\eqref{e:divergence} to size $r$. Its norms to every fixed
order, also for translation derivatives, have polynomial
bounds. So do the segment operators and the smoothing
remainders by the proof of \eqref{e:parametrix}. The
background coefficient bounds and the number of terms
in \eqref{e:right} are fixed. The contraction in the fixed
low level therefore has norm at most $1/2$ on a square of
the stated size. One may use fixed full-space cutoffs
equal to one near the smaller original cube. Differentiate
the translated equation in the low level, also in the
amplitudes. The inverse norm is at most two and the other
terms involve only products of polynomial bounds and lower
derivatives. This gives the estimates on the same square
in every order.

Write the form on this plane as $f(s,t)\,ds\wedge dt$.
By \eqref{e:plane-size} and the derivative bounds, $f$
is bounded below by a positive power of $r$ after a further
polynomial reduction of the square. Take
$p=s,\ q=\int_0^t f(s,z)\,\dd z$. The image contains a
square of radius $c_3 r^{M'}$ about zero and all derivatives
of the inverse there have polynomial bounds by implicit
differentiation. This gives smooth exact pairs $B_r(p,q)$
with centre $b(0)$ and integrated form $dp\wedge dq$.
The differences extend smoothly by zero with the same
bounds.

\subsubsection*{The sum over the analytic coefficients}
Choose disjoint cubes with radii $r_j=c_4(j+1)^{-2}$ in
this neighbourhood, for example along a short segment.
On the original parameter ball write
\[
           \omega-b_1^*\Omega_\Sigma=d\beta,\qquad\beta(0)=0
\]
by the radial primitive
$\beta_a(v)=\int_0^1 t(\omega-b_1^*\Omega_\Sigma)_{ta}(a,v)\,\dd t$.
Order the orthonormal monomial basis $e_j$ of $E_\rho$
by increasing degree $m_j$. Its norms in $E_{\rho_0}$ are
$\sigma_j=(\rho_0/\rho)^{m_j}$. Since there are
$4\binom{m+3}{3}$ entries through degree $m$, the numbers
$\sqrt{\sigma_j}$ decrease faster than every inverse power
of $j$. Use
\[
          p_j(a)=\frac{\beta_a(e_j)}{\sqrt{\sigma_j}},
             \qquad q_j(a)=\sqrt{\sigma_j}\,(a,e_j)_\rho .
\]
Their values are bounded by $C\sqrt{\sigma_j}\|a\|_\rho$
and their fixed derivatives by $C_k\sqrt{\sigma_j}$ on a
small ball, by compact closure in $E_{\rho_0}$ for the
bounds on $\beta$. One reduction of the ball ensures that
all coordinates lie in their respective squares.

In canonical variables the series
\[
             \widetilde b=b_1+
               \sum_j (B_{r_j}(p_j,q_j)-b(0))
\]
converges smoothly in every spatial order with all parameter
derivatives. In fact each fixed derivative is bounded termwise
by a polynomial in $j$ times $\sqrt{\sigma_j}$, using the
central value for order zero. This covers the accumulation
points of the supports. The constraints hold by disjointness
and continuity. There are no mixed terms with $b_1$ on the
supports. The additional pairing is precisely
\[
                  \sum_j dp_j\wedge dq_j
                          =d\Big(\sum_j p_j\,dq_j\Big)=d\beta
\]
on the stronger ball, proving \eqref{e:form-prescription}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:canonical}]
We arrange the incoming form \eqref{e:incoming-form} in the
common units of the torus, giving $c=2\mu_c^2/R_1$ in
\eqref{e:canonical-ball}. This requires a
change on just one late exit. At a chosen retained normal
of the central member take any sufficiently late node in
Section~\ref{s:testing} and a cube $B$ inside $B_D$ as small
as desired. Work in physical units on the exit. Keep its
full parameter plateau by restricting the ball.

At this fixed finite exit we may make an arbitrary small
smooth vacuum change supported in $B$ and propagate towards
the launch through the finite ancestor chain. Start with
the actual limiting solution. At each entrance extend the
change by zero on the region of exact agreement. The causal
margins place it in the full core at the previous exit.
Smooth dependence in every order follows from regular
Cauchy evolution, the wave equation for time and spatial
transport. Finite-norm smallness suffices to keep the
spatial estimates through the prescribed orders on this
finite stretch with a fixed slack factor. On all later
continuations the full mixed estimates are unchanged.
Use the same $Y,\mu$, exterior and value of $\tau_*$ and
recompute the graph as in Section~\ref{s:testing}. The
collar agreement and all strict margins persist. The
recovery and jet arguments use the mixed estimates only
at sufficiently late times, where the solution on the
continued regions is identical. In the extended lapse
use vertical integration on the true tubes. Interpolation
for the jets works at every larger fixed analytic radius
by the polynomial bounds on the degrees.

To compute the change of the compact integral join the
original and modified exit pairs by cutoff interpolation
in a parameter $s\in[0,1]$ followed by projection to the
constraints in $B$. The projection fixes both endpoints.
For sufficiently small changes the entire path is allowed.
Write $b_s,e_s$ for the torus and exit data as maps on the
product with the interval, and $\Omega_B$ for the integral
on the fixed cube in exit labels. The closed form
\[
                       b_s^*\Omega_\Sigma-e_s^*\Omega_B
\]
annihilates $\partial_s$ by \eqref{e:local-pair}, since
this variation has the indicated support and does not
move the cut. Thus the difference is independent of $s$.
The change of the compact form equals exactly the change
of the cube form.

Apply Theorem~\ref{t:prescribe-form} to the original exit
data with target $\omega-b_0^*\Omega_\Sigma+e_0^*\Omega_B$,
where $\omega$ is the desired right side of
\eqref{e:canonical-ball}. The rank condition holds throughout
$B$ by Proposition~\ref{p:kid}. On a small ball at a larger
radius we obtain a modified pair agreeing at zero, with
change supported in the interior of $B$. The preceding
calculation gives $b_1^*\Omega_\Sigma=\omega$. Nondegeneracy
follows by the polynomial test after \eqref{e:current}.
\end{proof}

The same construction with zero as the desired form gives
an isotropic family with the same subsequent continued
regions. The compact integral thus depends on the choice
of completion.

\subsection{Keeping a population fixed}\label{s:common-labels}

The equality of two records in one spacetime was a condition
on two observers. We now compare records in different
spacetimes at the \emph{same} terminal labels. The launch
positions can change. There is an obstruction already to
keeping the observers, even before prescribing their records.

\begin{theorem}[Common observers]\label{t:common-labels}
In the family of Theorem~\ref{t:canonical} the following hold.
\begin{enumerate}
\item If two members agree in their entire records on a
positive-volume set of common retained labels, then their
$Q_2$ agree. On any connected set of inputs retaining a
common positive-volume set of labels, $Q_2$ is constant.
\item There is a compact product $\mathcal D$ of perfect
sets of values of \emph{every} real coefficient in the four
functions, and a single compact set $A_*$ of terminal labels
retained for every member of $\mathcal D$. Its launch volume
fraction exceeds $1-\epsilon$ in each. At a dense $G_\delta$
of members of $\mathcal D$, every $v\in E_\rho$ is a limit
\begin{equation}\label{e:secant}
           v=\lim_{l\to\infty}\frac{\aaP_l-\aaP}{s_l},
       \qquad \aaP_l\in\mathcal D,\qquad s_l\downarrow0 .
\end{equation}
For variations of $(P_1,Q_1,P_2)$ alone one can keep all
records on $A_*$ exactly fixed.
\end{enumerate}
Take independent uniform coefficients in a sufficiently
small box about zero as in Section~\ref{s:sampling}. The
product $\mathcal D$ may be taken inside any set of positive
probability. Moreover any given almost sure condition on
the member and one label sampled by retained volume can
be imposed on \emph{all} of $\mathcal D\times A_*$.
\end{theorem}

For instance every member can satisfy the almost sure
conclusions of Section~\ref{sec:jets}. At the members in
\eqref{e:secant} every first variation in Theorem~\ref{t:jets}
on $A_*$ can be approached by differences of solutions
retaining the whole population. Part (1) precludes obtaining
all these variations by smooth paths.

\begin{proof}
For a retained label the angle is irrational. A continuous
map of a connected set into the irrationals is constant.
Equality of angles gives equality of $Q_2$ at the label
by \eqref{e:canonical-input}. An analytic function vanishing
on a set of positive volume vanishes identically. This proves
part (1).

For part (2) use the fixed compact label region of
Section~\ref{s:compact} with the launch measure of the
central member, normalized by the total volume of its torus.
Choose the volume losses and the input ball small enough
that each retained set has reference mass greater than
$1-\epsilon/4$ and the change in normalized launch measure
costs less than $\epsilon/4$ on any part of it. This uses
only continuity of the auxiliary launch density on the
compact region. Take the product of coefficient probability
and reference measure. If the prescribed set of members
has probability $p>0$, inner regularity gives a compact
set $B_0$ of pairs of such members and their retained labels
satisfying the given condition, of mass greater than
$(1-\epsilon/3)p$.

Enumerate the normalized monomials of the four inputs
together. In the first $j$ coordinates use the grid
$V_j=\{k/j:-j\le k\le j,\ k\in\mathbb Z\}^{j}$, with zeros
in the remaining coordinates. Form nested compact sets
\[
             B_j=\bigcap_{v\in V_j}
                        \big(B_{j-1}-(\delta_j v,0)\big).
\]
Choose $\delta_j>0$ so small that the mass lost at stage
$j$ is at most $\epsilon p\,2^{-j}/6$. Indeed translations
in these finitely many coordinates are continuous in
measure by $L^1$ continuity on Euclidean sections and
dominated convergence. Require also
$\delta_{j+1}<\delta_j/(10j^2)$.

By Fubini some section $A_*$ of the intersection at an
input $\aaP_0$ has mass greater than $1-\epsilon/2$.
Then
\[
    \mathcal D=\left\{\aaP_0+\sum_{j\ge1}\delta_j v_j:v_j\in V_j\right\}
    \qquad\text{satisfies}\qquad \mathcal D\times A_*\subset B_0 .
\]
Indeed successive inclusion gives this for finite sums,
then compactness gives it for their limits. The compact
product of grids maps homeomorphically to $\mathcal D$
since the first distinct entry dominates the tail in its
coordinate. Each coefficient varies independently in a
perfect set.

For each $k$ require the first $k$ entries of $v_j$ to have
absolute value below $1/2$ for infinitely many $j\ge k$.
This holds on a dense $G_\delta$ and almost surely for
independent uniform grid choices. To obtain \eqref{e:secant}
first take $\|v\|_\rho<1/2$. At a sufficiently late such
stage change just those $k$ entries by the first $k$
components of $v$, rounding to the nearest grid point.
After division by $\delta_j$ the error on these components
is at most $\sqrt{k}/j$. Let $k\to\infty$ and rescale to
obtain arbitrary $v$. Coordinates on which $v$ vanishes may
be held fixed, in particular $Q_2$ for variations of the
other three functions.
\end{proof}

There is also a precise distinction at the level of the
symplectic form. Prescribe $u_1$ on any set $\Lambda$ of
terminal labels at its values in a given member. In this
affine slice write $I_\Lambda$ for the space of analytic
variations of $Q_2$ vanishing on $\Lambda$, with the same
coefficient norm as before.

\begin{corollary}\label{c:fixed-pairs}
If $I_\Lambda=0$, three functions remain free. The kernel
of the restricted form \eqref{e:canonical-ball} consists
exactly of the $P_2$ variations. If $I_\Lambda\ne0$, the
form remains weakly nondegenerate. Moreover the simultaneous
realization of Theorem~\ref{t:jets} still holds within
the slice on compact sets of labels outside the common
zero set of $I_\Lambda$, with an adjusted threshold.

In particular the form remains weakly nondegenerate on
every nonempty affine slice \eqref{e:incidence}, even with
the level jets \eqref{e:level-shape} fixed.
\end{corollary}
\begin{proof}
Only $Q_2$ is restricted. If $0\ne\phi\in I_\Lambda$, all
polynomial multiples of $\phi$ are allowed. Testing against
them detects every nonzero analytic $P_2$ since $\phi\ne0$
almost everywhere. For the additional level jets use
$\phi=\prod_i|\xx-\xend_i|^{2(m+2)}$. The other three tests
are unrestricted. The case $I_\Lambda=0$ follows directly
from \eqref{e:canonical-ball}.

For the jet assertion take finitely many such functions
$\phi$ with the maximum of their moduli bounded below on
the compact set. At each interpolation point in
Lemma~\ref{l:interpolation} use the corresponding $\phi$
also at the nearby event position. For $Q_2$ multiply its
polynomial term by $\phi$ and divide the desired jet by
$\phi$ before interpolation. The same type of bound
\eqref{e:interpolation} holds by the fixed analytic margin
and the norm bound $\rho^{|\beta|}$ for multiplication by
a monomial of degree $|\beta|$. The correction of the
momentum jets uses only $P_2$. Thus the rest of the proof
applies with finitely many polynomial multiples in place
of monomials in $Q_2$.
\end{proof}

The kernel here concerns the restriction of the form to a
slice. A variation in $P_2$ alone is detectable geometrically
even when $Q_2$ is fixed. Retention under finite record
constraints is treated in Theorem~\ref{t:fibre-jets}.

\subsection{How many counts determine the angle field?}
\label{s:level-determination}

A single level has zero volume. We can take observations
approaching just one point of it, even with a single
limiting tangent. The answer depends on the shape of the
approach and on the number of eras read at each point.

Use orthonormal coordinates $(s,v)$ in the original
$(y,z)$ plane, with fixed directions and origin at the
projection of the central label $\xend$. On the level of
its record take labels $\xend_j$ with
\begin{equation}\label{e:sample-arc}
          s_j=e^{-H_j},\qquad v_j=s_j^\alpha,\qquad
                     \alpha>1,\qquad H_j\longrightarrow\infty .
\end{equation}
The last coordinate $x_j$ follows from the level equation.
In a second member require the \emph{same labels} $\xend_j$
to be retained. We do not assume that they still lie on
one level. Write $M_j$ for the number of initial counts
at $\xend_j$ which agree between the two members.

\begin{theorem}[Determination by finite records]\label{t:thin-agreement}
The background can be chosen so that for any two members
with different $Q_2$, on each level of the first angle
the common retained labels with identical records lie
in a countable union of smooth curves in that level.

Fix $\alpha$ and a sampling law of Section~\ref{s:sampling}.
One can choose $H_j$ increasing as fast as desired so
that for almost every member and almost every retained
centre the labels in \eqref{e:sample-arc} are retained
from some index on. Use this tail throughout.
\begin{enumerate}
\item For irrational $\alpha$, in comparison with any
member with different $Q_2$ the $M_j$ are eventually finite and
\begin{equation}\label{e:discrete-rates}
        \lim_{j\to\infty}\frac{\hg M_j}{H_j}
                    =k+\alpha l,\qquad k,l\in\mathbb Z_{\ge0} .
\end{equation}
Every such rate occurs in arbitrarily close members.
\item For irrational $\alpha$ the first $n_j$ counts
at each $\xend_j$, with $1\le n_j<\infty$, determine
$Q_2$ everywhere if and only if $n_j/H_j$ is unbounded.
\item For rational $\alpha$ even the entire records
at these labels leave room to change $Q_2$.
\end{enumerate}
In the cases of nonuniqueness one can add to $Q_2$ a
nonzero polynomial in $s,v$ times a scalar ranging over
a set of density one at zero, keeping the other inputs
fixed.

For any one given member the sequence can also be
chosen with retention at almost every centre. The
uniqueness assertion for irrational $\alpha$ and
unbounded ratios holds in every member whenever the
label sequence is retained.
\end{theorem}

For example take a sufficiently sparse sequence of
integers $m$. At offsets $(2^{-m},3^{-m})$, the first
$m^2$ counts at each label determine the field. At
$(2^{-m},4^{-m})$ the entire records do not. Indeed
$\log 3/\log 2$ is irrational. The labels are part of
the observations. Their launch positions can change
from one spacetime to another.

\begin{proof}
We arrange that restriction to a level cannot erase all
the Taylor coefficients of a change of angle.

\subsubsection*{Restriction to a level}
Use the freedom in Section~\ref{s:selection} to add to $b_c$
a small positive multiple of
\[
          G(y,z)=\sum_{i\ge1} e^{-N_i^2}\cos(e^{N_i}w_i),
             \qquad N_i=2^{2^i},\qquad
             w_i=\begin{cases}y,& i\text{ odd},\\z,&i\text{ even}.\end{cases}
\]
Its derivatives of order $l$ are bounded by
$\exp(C(l+1)^2)$ by completing the square in $-N_i^2+lN_i$.
On \emph{every} nonconstant analytic curve germ in the
transverse plane the derivatives of the restriction violate
every bound $\exp(C(l+1)^{3/2})$. Indeed reparametrize
analytically so that one nonconstant coordinate has increment
$\pm s^a$, by taking a root of its leading unit. Take the
subsequence of indices using this coordinate. For $N=N_i$
and one of $l=2N,2N+1$ the coefficient of $s^{al}$ from
this term has modulus at least $e^{-N^2+lN}/(\sqrt2\,l!)$.
All other terms together give at most $\exp(O(N^{3/2}))$.
Their frequencies have logarithms $M\le\sqrt N$ or $M\ge N^2$,
so it suffices to sum $C^{al}e^{-M^2+alM}$ by expansion
in the analytic increments. Composition with an invertible
analytic change preserves the proposed derivative bound
by the chain rule. The remaining terms of $u_1$ after
removal of the multiple of $x^5G(y,z)$ satisfy that bound
by \eqref{e:random}.

We claim that for any nonzero analytic $\phi$ in the input
space, $x^5\phi$ restricted to any level of $u_1$ has a
nonzero derivative of positive order at each point of the
observation box. If all vanished, the analytic function
$x^5\phi-c$, with $c$ the value of $x^5\phi$ at the point, would
vanish formally on the graph $x=\chi(y,z)$ of this level.
It is not the zero analytic function, by continuation to $x=0$.
Through the given point take a line $(y+s,z+bs)$ such that
the restriction of this function to $(s,x)$ is nonzero.
One can use any slope avoiding the roots of a nonzero
polynomial from its Taylor coefficients.

The formal series $X(s)$ of the graph on this line would then
be convergent. Here is the elementary argument. By taking
$x$ derivatives of the analytic relation if necessary, write
it as $F(s,X)=0$ with $F_x(s,X)$ of finite order $l$ in $s$.
Indeed the first nonzero coefficient of positive degree
in the formal expansion about $X$ has finite order. For $p$
the truncation of $X$ through $l$, substitute $p+s^{l+1}w$
and divide $F$ by $s^{2l+1}$. This gives an analytic equation
with nonzero $w$ derivative at $s=0$, by Taylor expansion at
$p$. The implicit function theorem gives the assertion.
Now solve the level equation formally for $G(y+s,z+bs)$, dividing
by a nonzero multiple of $X^5$. Composition with a convergent
series preserves the bound $\exp(C(l+1)^{3/2})$ by the
chain rule, a contradiction.

Apply the claim with $c=0$ at zeros of the difference
of the angles. There, a derivative of one order below
the first nonzero order vanishes with nonzero gradient.
The implicit function theorem and a countable base give
the stated covering.

\subsubsection*{Reading a Taylor coefficient}
Let $F(s,v)$ be the second angle minus the first,
evaluated on the level of the first. For irrational
$\alpha$ there is a unique monomial $s^k v^l$ of least
weight $w=k+\alpha l$ with nonzero Taylor coefficient $b$.
The claim ensures existence even at points of agreement.
Taylor expansion through any integer order greater than $w$
gives
\begin{equation}\label{e:leading-angle}
                 F(s_j,v_j)=(b+o(1))e^{-wH_j}.
\end{equation}
This uses only smoothness once a nonzero Taylor term
has been found.

For $w>0$ the common counts tend to infinity. Write
$I_n$ for the prefix interval of the central angle.
Then $|F|$ lies between the distance to the nearer end
of $I_{M_j+1}$ and the width of $I_{M_j}$. The two bounds
differ by at most a polynomial factor in $M_j$, by
\eqref{e:branch}, \eqref{e:ends} and $d_i\le Ci^2$.
Fibonacci growth gives $M_j=O(H_j)$. Hence on the
central clock, even for exceptional retained angles,
\[
                \log L_{M_j}=w H_j+O(\log H_j)
\]
by \eqref{e:clock}. At almost every centre
$\log L_n/n\to\hg$ by Section~\ref{sec:statistics},
giving \eqref{e:discrete-rates}. When $w=0$ agreement is bounded
by \eqref{e:leading-angle}. These conclusions hold for
any sequence of the indicated common labels. In particular
$M_j=O(H_j)$ suffices for uniqueness at every centre if
$n_j/H_j$ is unbounded. For one given member a sequence
retained at almost every centre follows by translating
its retained set in $(y,z,u_1)$ coordinates. By continuity
in measure choose the displacements with summable losses.

We can also test agreement at a given weight $w=k+\alpha l$,
including the critical case $n_j\sim w H_j/\hg$ for $w>0$.
Let $d_n^\pm$ be the distances
from the central angle to the right and left ends of $I_n$.
A change with this weight and leading sign $\pm$ can
preserve the specified counts only if
\begin{equation}\label{e:signed-test}
                \inf_j e^{wH_j}d_{n_j}^\pm>0 .
\end{equation}
Indeed use \eqref{e:leading-angle} on the tail. Conversely
if \eqref{e:signed-test} holds, adding $\lambda s^k v^l$
to $Q_2$ with that sign and sufficiently small modulus
keeps all angles inside their required intervals, since
the change is exactly $\lambda x_j^5 e^{-wH_j}$. The only
question left is retention.

\subsubsection*{Keeping all the sampled labels}
We prove a simultaneous assertion for countably many
nonzero polynomials $P(s,v)$, taking all monomials and,
if $\alpha=p/q$, also $v^q-s^p$. Write $P_{\xend}$ for
the polynomial centred at the transverse position of
$\xend$, in the $Q_2$ entry. For a small transverse
displacement $h$ let $\eta_h$ be the label displaced
by $h$ on the original level. At $h=0$ it is $\xend$.
Write $E$ for the measurable set of input and retained
label pairs, extending its indicator by zero. Put
\[
    J_h(\lambda)=\one_E(\aaP+\lambda P_{\xend},\eta_h).
\]
For each $P$ we claim convergence in mean for the
product of the input law and label volume as $h\to0$,
\begin{equation}\label{e:label-maximal}
  |J_h(0)-J_0(0)|+
   \sup_{0<r<1}\frac1{2r}\int_{-r}^r
                     |J_h(\lambda)-J_0(\lambda)|\,\dd\lambda
                              \longrightarrow 0 .
\end{equation}

To prove this freeze the inputs outside a finite initial
block containing all the translates of $P$. Use Lebesgue
measure on this block and the labels. At fixed input the
change $\xend\mapsto\eta_h$ has uniformly bounded Jacobian
and inverse Jacobian since $(u_1)_x>3/4$ and we are
translating in level coordinates. Work inside a slightly
larger box for the level equation. For fixed $\eta_h$
the direction $P_{\xend}$ is now \emph{constant} in the
block, since its centre is obtained by subtracting $h$
in the transverse plane.

Approximate $\one_E$ on this section in $L^1$ by a
continuous function of compact support. For this function
\eqref{e:label-maximal} tends uniformly to zero. For an
error of $L^1$ norm $\delta$, the measure where its
maximal average exceeds $b>0$ is at most $C\delta/b$,
uniformly in $h$. Indeed change to $\eta_h$ and apply
the one-dimensional maximal inequality along the fixed
direction in the block, then integrate over the remaining
variables. The same estimate holds at $\lambda=0$ by
change of variables. This proves convergence in measure
on the section. Absolute continuity in the finite block,
boundedness and integration over the frozen tail give
the assertion. The same coordinates and differentiation
on lines show that for each fixed $h$, zero is a
Lebesgue point of $J_h$ with value $J_h(0)$ almost surely.

Take $h_j=(s_j,v_j)$ in the chosen axes. Choose $H_j$
so large at each step that the means in
\eqref{e:label-maximal} for the first $j$ polynomials
are below $2^{-j}$. This works also along any prescribed
sequence tending to infinity by passing to a subsequence,
simultaneously for any fixed finite list of exponents.
For almost every pair the expressions
are summable in $j$ for every polynomial. Impose also
the Lebesgue point conclusions at $0$ and at every $h_j$.
At a retained centre all $J_{h_j}(0)$ are eventually one.
For each polynomial the simultaneous condition
$J_{h_j}(\lambda)=1$ on this tail has density one at zero.
Indeed any finite part does, as does $J_0(\lambda)=1$,
and the remaining differences cost at most the tail sum
in \eqref{e:label-maximal} at every radius.

This realizes every rate by its monomial and proves
sufficiency in \eqref{e:signed-test}. If $n_j/H_j$ is
bounded, choose an integer $k>\hg\sup_j n_j/H_j$.
Both signs work with $w=k$, since
$-\log d_n^\pm=\hg n+o(n)$ at the chosen centres.
Unbounded ratios force uniqueness by
\eqref{e:discrete-rates}. For rational $\alpha=p/q$ the
polynomial $v^q-s^p$ vanishes on the entire sequence,
so all the records can be kept. This proves the theorem.
\end{proof}

\subsection{Recovering the field with one bit per era}
\label{s:one-bit}

Suppose the observers report only whether each era has
length one. Long identical strings of these bits need
not put two angles close together. To decide whether
the underlying field has changed, we take several readings
at each spatial scale. The readings locate a change
from the two records at the limiting observer to a
product law. This change is visible even when the two
fields agree at that observer.

In \eqref{e:sample-arc} use groups of $J_j$ labels on the
same level as the centre, with offsets
\begin{equation}\label{e:groups}
  s_{ji}=e^{-H_j}z_{ji},\qquad v_{ji}=s_{ji}^\alpha,
       \qquad 1<z_{ji}<2,\qquad 1\le i\le J_j .
\end{equation}
Let $J_j\to\infty$ as slowly as desired. In a comparison
at these labels write $u$ for the first angle on the
level, $u'$ for the second angle at the centre and
$u'_{ji}$ for its values at the sampled labels. Write
$\Pi_n(a,b)$ for the empirical distribution of pairs
of words of fixed length $d$ from the two records, using
starting positions $1,\ldots,n$. The last $d-1$ positions
may equally well be omitted. Write $\mu_d$ for the
Gauss distribution of a word of length $d$.

\begin{theorem}\label{t:one-bit}
In Theorem~\ref{t:thin-agreement} one can choose the
scales and offsets in \eqref{e:groups} so that for almost
every member and almost every retained centre all groups
are retained from some index on. Use these groups. For
any fixed nonconstant map from counts to a finite alphabet,
in particular the single bit above, the first $n_j$ symbols at each
label of group $j$ determine $Q_2$ precisely when $\alpha$
is irrational and $n_j/H_j$ is unbounded.

For irrational $\alpha$ compare with \emph{any} member
having a different $Q_2$ and retaining these labels.
On the original level let $w$ be the least \emph{positive}
weight of a nonzero Taylor term of the second angle at
the centre. Set
\[
  b_j=\max\{b:|I_b(u')|\ge e^{-wH_j}\},\qquad m_j=\min(n_j,b_j).
\]
For $n_j\to\infty$ with $n_j=o(H_j\sqrt{J_j})$ we have
\begin{equation}\label{e:group-law}
 \frac1{J_j}\sum_{i=1}^{J_j}\left\|
  \Pi_{n_j}(u,u'_{ji})-\frac{m_j}{n_j}\Pi_{m_j}(u,u')
         -\left(1-\frac{m_j}{n_j}\right)\mu_d\otimes\mu_d
                      \right\|_{\tv}\longrightarrow0 .
\end{equation}
The comparison member and the sequence $n_j$ can be
chosen after the labels. The same member is used in all groups.
\end{theorem}

When $u'=u$ the first term of the mixture in
\eqref{e:group-law} has the diagonal law of identical
Gauss words in the limit, with weight
$\min(1,wH_j/(\hg n_j))+o(1)$. For $H_j=o(n_j)$
in the stated range, the limiting law is pure product
even if the central angles differ. Thus for all but a
vanishing fraction of the labels in each group, the
frequency of differing bits approaches $2p(1-p)$, where
$p=\log_2(4/3)$.

\begin{proof}
We need the product law uniformly over smooth changes
of angle. After a change of scale, only a short Taylor
polynomial is needed to distinguish all the relevant
possibilities.

\subsubsection*{Testing a word at selected times}
Fix a word $B$ of length $d$ and $0<\epsilon<1$.
For any $L\le n$ and $e_i\in\{0,1\}$ the set of tails
$t\in(0,1)$ satisfying
\begin{equation}\label{e:masked}
 \left|\sum_{i=0}^{L-1}e_i
     \big(\one_B(T^i t)-\mu_d(B)\big)\right|>\epsilon n
\end{equation}
has Lebesgue measure at most $e^{-cn}$ for large $n$,
even after enlargement by $e^{-An}$, for some $c,A>0$.
Here $\one_B$ tests the next $d$ digits.

Indeed after conditioning Lebesgue measure on any prefix
the relative density of the tail with respect to $\gauss$
is uniformly Lipschitz by \eqref{e:branch}. After a fixed
gap the conditional probability of $B$ is therefore within
$\epsilon/4$ of $\mu_d(B)$ by Section~\ref{s:gauss}.
For gap length $g$ split the sum into residue classes
modulo $d+g$. In each class subtract the conditional expectations
given the digits through the preceding test. The first
test in each class costs at most one. The resulting bounded
martingale differences have exponential tails for deviations
of order $n$, by iterating the conditional exponential
moment bound $1+C\lambda^2$ for $|\lambda|\le1$.

For the enlargement discard points with denominator
above $e^{Cn}$ through $n+d$ digits at exponentially small
cost. Indeed on any prefix the next digit $a$ has bounded
conditional moment of $(1+a)^{1/2}$ by \eqref{e:branch}.
Iterate and use the product bound on denominators.
There are $O(e^{2Cn})$ remaining cylinders, counting the two
expansions of their reduced endpoints. Away from strips
of width $e^{-An}$ at their ends, enlargement adds no
points there. Take $A>2C+1$.

\subsubsection*{Choosing the offsets}
Write $J=J_j$ and $H=H_j$. Take $H\ge j+J$ sufficiently
large at each step. The retention proof using
\eqref{e:label-maximal} works with all $J$ labels, by
requiring the means for the first $j$ polynomials below
$2^{-j}/J$ for every displacement of size at most $4e^{-H}$. This is uniform in the choices
of the $z_{ji}$. Also require the Taylor coefficients
and remainder constants through order $J$ for the second
angle on a level of the first to be bounded by $e^H$.
This uses only uniform finite derivative bounds in the
two members and $(u_1)_x>3/4$.

Choose the $z_{ji}$ independently and uniformly on $(1,2)$.
Here is a property of almost every choice. Use the function
$a_\sigma$ of \eqref{e:ends} and any fixed integer $K$.
Consider tests \eqref{e:masked} on
\begin{equation}\label{e:group-net}
 t(z)=a_\sigma^{-1}\left(\sum_{k+l\le K(1+n/H)}
                  c_{kl} z^{k+\alpha l}\right),\qquad
      0\le\sigma\le1,\quad |c_{kl}|\le e^{Kn}.
\end{equation}
Require the sum inside the inverse to take values
in $[-1/4,5/4]$ and $|t'|\ge e^{-cn/4}$ throughout $[1,2]$.
Use the same fractional linear formula slightly outside
$[0,1]$. For
\[
           H/(\log H)^2\le n,\qquad n=o(H\sqrt J)
\]
the fraction of offsets at which $t$ falls within
$e^{-An}/3$ of the exceptional set in \eqref{e:masked}
tends to zero, uniformly in these functions, $L$ and
choices of the weights $e_i$.

Indeed a uniform net to error $e^{-An}/3$ has size at most
\[
                    \exp(C_K n(1+n/H)^2)
\]
by quantizing the coefficients and $\sigma$ to $e^{-C'_K n}$,
with representatives satisfying the requirements.
The constants here may depend on $A,\alpha$. The inverse
has bounded derivatives on the indicated range. For each
representative the probability of hitting the enlarged set
at one draw is at most $e^{-3cn/4}$ by monotonicity and
the derivative bound. For a fraction at least $\delta>0$ of
the draws the probability is at most $2^J e^{-3cn\delta J/4}$.
Even multiplying by the net size and $(n+1)2^n$ for all
choices of weights and lengths, this is at most $e^{-c' nJ}$ for large
$j$ and $n\le c''H\sqrt J$ with $c''>0$ sufficiently small.
Sum over $n$ in this range and over $j$. Take countably
many $K,B$ and rational $\delta,\epsilon$. Fix the resulting
offsets, which can also be taken distinct in each group.

\subsubsection*{From the angle to the tail}
The second centre is retained by compactness. The weight
$w$ exists by the positive order assertion in the proof
of Theorem~\ref{t:thin-agreement}, even when $u'\ne u$.
On the arc in \eqref{e:groups} its second angle is
\[
                  V(z)=u'+e^{-wH}(b z^w+o(1)),\qquad b\ne0,
\]
in $C^1[1,2]$ by Taylor expansion. The digit bounds
and Fibonacci growth give
$H/\log H\ll b_j\ll H$ with constants depending on $w$.
Put $b_*=b_j-\lceil C_0\log H\rceil$ for a sufficiently
large fixed $C_0$. Then $V([1,2])\subset I_{b_*}(u')$
and its cylinder width $W$ satisfies
\[
      e^{-wH}\le W\le e^{-wH+O((\log H)^2)} .
\]
Indeed stepping back $C_0\log H$ digits increases width
by a power of $H$ as large as needed. Each step costs
at most a polynomial in $H$ by \eqref{e:arith}, and the
two fractional distances in \eqref{e:ends} are bounded
below by inverse polynomials.

For $n=n_j>b_*$ take the tail after this prefix.
By \eqref{e:ends} it is $a_\sigma^{-1}(Z(z))$, where
$\sigma=q_{b_*-1}/q_{b_*}$ for the second centre and $Z$
is the oriented displacement of $V$ from the endpoint
for tail zero, divided by $W$. Its derivative in modulus
is at least $e^{-O((\log H)^2)}$. Approximate $V$ in
$(s,v)$ by its Taylor polynomial through
$\lfloor K(1+n/H)\rfloor$, which is below $J$ eventually.
After normalization by $W$ the error in $C^1[1,2]$
is below $e^{-2An}$ for large fixed $K$. Indeed at degree
$D$ it is at most
$e^{(1+w)H}(2e^{-H})^D$ times a polynomial in $D$.
The constant term of $Z$ is bounded by one. All positive
terms have weight at least $w$ and hence bounded
coefficients after rescaling. For weights above $w+1$
use the bound $e^H$ and for the remaining finitely many
use the fixed Taylor coefficients. Thus the approximating
tail meets the conditions of \eqref{e:group-net}, since
$n\gg H/\log H$.

In \eqref{e:masked} take $L=n-b_*$ and let $e_i$ indicate
the occurrence of a given word in the first record
starting at $b_*+1+i$.
The sum of the $e_i$ divided by $n$ equals $(1-b_*/n)$ times
its Gauss probability up to $o(1)$, by typicality of
the first record. The offset property proves the product
term for each pair of words with error tending to zero
in mean absolute value over the group. This gives total
variation by exhausting the product probability by finite
sets. Up to $b_*$ the second record equals the central
one, with at most $d-1$ straddling words. If $n\le b_*$
this alone suffices. Replacing $b_*$ by $b_j$ costs
$o(1)$ since they differ by $O(\log H)$ and $b_*\gg H/\log H$.
This proves \eqref{e:group-law}.

Finally if $n_j/H_j$ is unbounded, take a subsequence on
which it tends to infinity and use just the first
$\min(n_j,\lfloor H_j J_j^{1/4}\rfloor)$ symbols there.
The product law gives a positive frequency of different
symbols for every nonconstant coding. In the other cases
the polynomials in Theorem~\ref{t:thin-agreement} preserve
even the requested prefixes of full counts. Indeed the
monomial $s^k$ at every offset is bounded by $2^k e^{-kH_j}$
and the simultaneous retention argument applies.
\end{proof}

\subsection{A prescribed set of changes of angle}
\label{s:angle-sets}

There is a sharp size test for keeping a whole population
while varying the angle. It concerns the populations selected
by the estimates of Sections~\ref{sec:word} and~\ref{s:compact}.
The power in the test comes from the bound $d_j\le Cj^2$
used to separate the reflections.

\begin{theorem}\label{t:angle-sets}
Let $T$ be a nonempty compact subset of any finite-dimensional
space of analytic inputs for $Q_2$. Denote by $N_j(T)$
the largest number of elements at mutual distances at least
$2^{-j}$ in that space. In the family of
Theorem~\ref{t:thin-agreement}, vary $Q_2$ over $hT$
with the other three functions zero. For every sufficiently
small $h>0$ there is a compact set of terminal labels retained
throughout $hT$ with launch volume fraction greater than
$1-\epsilon$ in each member if and only if
\begin{equation}\label{e:angle-test}
                         \sum_{j\ge1}\frac{N_j(T)}{j^2}<\infty .
\end{equation}
If the sum diverges, even positive common volume is impossible
for any allowed $h>0$, however the other three inputs vary.
\end{theorem}

For example let a single coefficient range over
$\{\sum_{l\ge1} b_l 2^{-2^{\beta l}}:b_l\in\{0,1\}\}$,
$\beta>0$. Here $N_j\asymp j^{1/\beta}$ by separating the
terms above scale $2^{-j}$ and bounding the tail. All these
sets have box dimension zero. A common population of the
indicated size is possible exactly for $\beta>1$.

\begin{proof}
Multiplying the set by a fixed positive constant affects
the indices in the test by a bounded shift. We use the
input norm and abbreviate $N_j=N_j(T)$. Convergence implies
$N_j=o(j)$ by summing from $j$ to $2j$, and also
$\sum_j N_{Bj}/j^2<\infty$ for every fixed positive integer
$B$ by monotonicity.

\subsubsection*{Retaining all the labels together}
In Section~\ref{s:compact} take a compact set of central
successes with strict margins and enough volume to spare.
The fixed grid exclusions need no further change. For each
dyadic $n$ use a $2^{-\lceil 20 n^{40}\rceil}$ net in $T$.
For $0<h\le1$ this tests all perturbations at that scale
by the last part of Proposition~\ref{p:selection}, with
a fixed relaxation. The volume lost is at most
$C e^{-n^3} N_{\lceil20n^{40}\rceil}$, summable.

At era $j$ use a $2^{-Bj}$ net for a sufficiently large
fixed integer $B$. For one net point we may exclude
$q_{j-1}>e^{Aj}$ at exponentially small cost in volume,
with $A$ fixed large. Use the conditional moment bound in the proof of
Theorem~\ref{t:one-bit}.
For large $j$ also exclude $1/u_j$ within $C'/j^2$ of
either endpoint of $(0,1)$ and the two near coincidences
in \eqref{e:arith} with a strict margin, after dividing
their expressions by $u_j$. Choose $C_0\ge2$ there and
$C'$ large enough for the digit bound. The total cost
per net point is $O(j^{-2})$ by Section~\ref{s:geometry}.

The inverse branch for $1/u_j$ costs at most $4e^{2Aj}$
in derivative on this cylinder. The distance to each
endpoint therefore allows the change $O(2^{-Bj})$ of
angle for $B$ large. The past parameter $\xi_j$ has bounded
derivative on the prefix by \eqref{e:eras}. Thus the
relaxed tests hold for every input covered by this net,
with total loss $O(N_{Bj}/j^2)$. Passing all sufficiently
late tests ensures irrationality as well, since the angles
lie strictly inside cylinders of unbounded order.

Take both tails sufficiently late for their sums to fit
the volume margin, allowing for the fixed launch Jacobian
bound. Then choose $h$ small enough for the remaining finite
tests on the central compact set and for continuity of the
launch volume, exactly as in Section~\ref{s:compact}.
Intersect the closed relaxed conditions for every member.
This proves sufficiency.

\subsubsection*{Exclusions near rationals}
For necessity absorb $h$ into $T$. Write
$u_a=u_1^c+x^5a$ for $a\in T$. On the angle circle modulo
one let $E_j$ consist of intervals of radius
$\delta_j=c\,2^{-2j}/j^2$ about all reduced fractions with
$2^j\le q<2^{j+1}$. For $c>0$ sufficiently small all retained
angles avoid $E_j$ for large $j$. Indeed the two finite
expansions ending at $p/q$ give adjacent cylinders of widths
at least $1/(2q^2)$ by \eqref{e:branch}. In either, the
length $n$ of the expansion is $O(j)$ by Fibonacci growth.
Distance at most $\delta_j$ forces $t_n\le 8c/j^2$,
contrary to the bound on $d_{n+1}$.

We give the interval estimates used here and again in
Section~\ref{s:excursions}. For fixed $q,q'$ the number
of pairs of distinct reduced centres modulo one at distance
at most $s$ is bounded by $2qq's$. Indeed their nonzero
determinants are multiples of $\gcd(q,q')$ of magnitude
at most $qq's$, with at most $\gcd(q,q')$ solutions per
determinant modulo joint translation. Thus for $j<k$,
multiplying by $2\delta_k$ and summing with $s=\delta_j+\delta_k$
gives
\begin{equation}\label{e:overlap-bands}
             |E_j\cap E_k|\le C/(j^2k^2).
\end{equation}
The intervals within a band are disjoint for large $j$.
For any arc $I$, separation of their centres gives
\begin{equation}\label{e:arc-bands}
             |I\cap E_j|\le C j^{-2}(|I|+2^{-2j}),
       \qquad j^2|I\cap E_j|\longrightarrow c_* |I|
\end{equation}
with $c_*>0$. For the limit, the number of reduced centres
of denominator $q$ in $I$ is
$|I|\varphi(q)+O(\sum_{d\mid q}1)$ by inclusion and exclusion.
Summing Euler's totient $\varphi(q)=q\sum_{d\mid q}\mu(d)/d$
with the M\"obius function $\mu$ over the band
gives $(9/\pi^2+o(1))2^{2j}$ since
$\sum_d\mu(d)/d^2=6/\pi^2$. The two endpoint errors are
negligible.

\subsubsection*{Different angle fields}
Let $A_{ja}$ be the event $u_a\in E_j$ in the fixed observation
box, with coordinate volume. Then $j^2\one_{A_{ja}}$ tested
against any continuous function tends to $c_*$ times the
integral of that function, uniformly in $a$. Use the coordinates
$(y,z,r=u_a)$, with uniformly bounded Jacobians in both
directions. The arc limit is uniform in the endpoints by
monotonicity and continuity of the limit, so it applies on
each vertical interval with the uniformly continuous weights.

We claim, for $j\le k$ and $d=\|b-a\|\ge2^{-k}$, that
\begin{equation}\label{e:different-angles}
                 |A_{ja}\cap A_{kb}|\le C/(j^2k^2).
\end{equation}
Use $r=u_a$ and write $u_b=r+d w$, where
$w=x^5(b-a)/d$. On a level of $r$, the proof of
Theorem~\ref{t:thin-agreement} gives a nonzero directional
derivative of $w$ of some order $l\ge1$ in $(y,z)$ at every
point. By compactness, including $a$ and the unit sphere
of directions $(b-a)/d$, a finite cover by coordinate boxes
suffices, with a fixed direction and order on each and
absolute derivative bounded below. Enlarge the observation
box slightly for these charts.

On a line in this direction partition into intervals of
length $\rho=2^{-k/3}$, with a last piece of length at most
$\rho$. Pieces meeting $|w'|<\rho$ have total length
$O(\rho^{1/(l-1)})$ for $l>1$, and are absent for $l=1$
at large $k$. Indeed the second derivative is bounded, so
on such pieces $|w'|\le C\rho$. In a set of length $s$
one can choose $l$ points separated by $s/(2l)$.
Their divided difference of order $l-1$ is at most
$C_l\rho/s^{l-1}$ and bounded below by the derivative
condition. On every remaining full piece the derivative
varies by at most a fixed factor and $r+dw$ has image
length at least $d\rho^2\ge2^{-5k/3}$. Thus
\eqref{e:arc-bands} gives a fraction $O(k^{-2})$ in $E_k$
also on the line. Integrate first on the level and then
over $r\in E_j$ to obtain \eqref{e:different-angles}.

\subsubsection*{Accumulated exclusions}
Choose nested maximal $2^{-j}$ separated subsets $T_j$ of
$T$ by extending each to the next. Their sizes are comparable
to $N_j$ by finite-dimensional packing. When the sum diverges,
\[
             \frac{\displaystyle\sum_{j=1}^n
                      \sum_{a\in T_j}\one_{A_{ja}}}
                  {\displaystyle\sum_{j=1}^n |T_j|/j^2}
                  \ \rightharpoonup\ c_*
                  \qquad\text{in }L^2 .
\]
Indeed the continuous tests have this limit. For boundedness
in $L^2$ the diagonal terms cost just a constant times the
denominator before normalization. Use \eqref{e:overlap-bands}
for repetitions of the same $a$ and \eqref{e:different-angles}
for distinct entries, since both entries then belong to
the finer separated set. This bounds the remaining terms by a constant times the square
of the denominator. Testing the weak limit against
the indicator of any common retained set proves that its
volume is zero.
\end{proof}

\subsection{How regular must the four functions be?}\label{s:quasi}

The evolution estimates use finitely many derivatives
at each reflection. The argument that recovers a function
from one history uses all orders at a single point. The
distinction leads to a precise threshold for the pairing
in \eqref{e:canonical-ball}.

Use the cube $(-1,1)^3$ containing the closures of the
boxes in Section~\ref{s:profiles}. Write
$T_k(\cos\theta)=\cos(k\theta)$ and
$T_\nu(\xend)=\prod_{i=1}^3 T_{\nu_i}(\xi_i)$.
For $\rho,\beta>0$ define the real Hilbert space
$H_{\rho,\beta}$ of quadruples by
\begin{equation}\label{e:chebyshev}
 \begin{gathered}
     f_r=\sum_{\nu\in\mathbb N^3} a_{r\nu} T_\nu,\qquad
     \sum_{r=1}^4\sum_\nu e^{2\rho W(|\nu|)}|a_{r\nu}|^2<\infty ,
     \\
     \ell(t)=\log(e+t),\qquad W(n)=n/\ell(n)^\beta .
 \end{gathered}
\end{equation}
This space contains $E_R$ continuously for every $R>1$.
Indeed each monomial of degree $n$ has a Chebyshev
expansion with nonnegative coefficients summing to one
and degrees at most $n$, by expanding powers of cosines.
Its norm is thus at most $\exp(o(n))$.

\begin{theorem}\label{t:quasi}
For $0<\beta\le1$ and any $\rho>0$ one may use an open ball in
$H_{\rho,\beta}$ in place of $E_\rho$ in
Theorems~\ref{t:existence}, \ref{t:freedom} and
\ref{t:canonical} and in the preceding results of
Sections~\ref{sec:jets} and~\ref{sec:form}. Use the normalized Chebyshev basis
for coefficient sampling and for the product of perfect
sets. There are sampling laws for which almost surely
the following holds at every interior point. On every
nonconstant real analytic curve germ $\gamma$ through the
point, every combination
$\sum_{r=1}^4 b_r(s) f_r(\gamma(s))$ with real analytic
coefficients not all identically zero has Taylor radius
zero. This includes curves with zero initial velocity.
With the background of Theorem~\ref{t:thin-agreement}
the angle itself has Taylor radius zero on every such
curve in the observation box.

For $\beta>1$ the right side of \eqref{e:canonical-ball}
on $H_{\rho,\beta}$ has infinite-dimensional kernel for
every $\rho>0$ and every compact population of retained
labels as in Theorem~\ref{t:existence}.
\end{theorem}

The threshold concerns the integral on the indicated
labels. The freedom to change the integral by changing
the surrounding data is a separate matter.

\begin{proof}
On each compact interior box the unit ball satisfies,
for every derivative of order $k$,
\begin{equation}\label{e:denjoy}
     |\partial^k f|\le M_k=C^{k+1}k!\,D_k,\qquad
                     D_k=\prod_{j=1}^k\ell(j)^\beta .
\end{equation}
First take angular derivatives with $\xi_i=\cos\theta_i$.
Cauchy--Schwarz bounds these by a constant times
$\sup_{n\ge0} n^k e^{-\rho W(n)/2}$.
Writing $t=W(n)$ gives $n\le C t\ell(t)^\beta$.
For $k>0$ substitute $t=kz$ and use
$\ell(kz)\le(1+z)\ell(k)$. This gives
$(C k\ell(k)^\beta)^k$, sufficient by
$\ell(j)\ge(j/k)\ell(k)$ for $1\le j\le k$.

We give the closure details also for use with formal
series below. Bounds \eqref{e:denjoy} with variable $C$
are preserved by taking a fixed number of derivatives,
products, composition and solving a nonsingular implicit
equation. The same holds with $D_k=(k!)^{s-1}$,
$s\ge1$. Indeed in Taylor coefficients the bound in
degree $k$ is $C^{k+1}D_k$ after increasing $C$.
For $k$ positive integers $j_i$ with sum $j$, log convexity gives
\[
             D_k D_{j_1}\cdots D_{j_k}\le D_1^k D_j
\]
by concentrating the excess over one in one index.
This proves the composition bound by comparison with
convergent geometric series, including the change back
by $\arccos$. For implicit solution first translate to
zero and solve out the linear term in the unknown.
In recursive substitution a term of degree $j$ has
at most $j-1$ nonlinear vertices and $j$ linear leaves.
Applying the same inequality up the tree costs at most
$D_j$ times a constant to the power $j$. The sum with
the $D$ factors removed is bounded by the convergent
implicit solution for geometric majorants of the coefficients. This
argument works formally, and uniformly for actual jets
where the linear inverse is uniformly bounded.

For $\beta\le1$ the class is quasianalytic, meaning
that a zero jet forces the function to vanish. Here is
Bang's argument \cite[Lemma~2.1]{NSV}. On a line segment
with bounds \eqref{e:denjoy} put
\[
       B(x)=\max_{j\ge0}\frac{|f^{(j)}(x)|}{e^j M_j},
       \qquad r_p=M_p/M_{p-1}=Cp\ell(p)^\beta .
\]
The maximum is continuous by uniform decay. Taylor
expansion for $j<p$ with remainder of order $p-j$,
using $M_{j+i}/M_j\le r_p^i$ for $i\le p-j$, gives
\[
     B(y)\le\max(B(x),e^{-p})\exp(e r_p |x-y|).
\]
For $j\ge p$ the bound is immediate. Going from zero to
a positive value requires crossing from $e^{-p}$ to
$e^{1-p}$ for every sufficiently large $p$. The required
lengths $1/(er_p)$ have divergent sum. Apply this on
lines through a point with zero jet. In particular a
positive-volume zero set forces identical vanishing,
since at a density point any first nonzero Taylor term
would exclude a cone.

\subsubsection*{The construction}
Use successively stronger weights $\rho$ in
\eqref{e:chebyshev}. At mesh $e^{-a}$ in a weaker norm,
truncation at degree $C(1+a)\ell(a)^\beta$ followed by
quantization gives a net of the unit ball with
\[
        \log(\#\text{net})\le C(1+a)^4\ell(a)^{3\beta}.
\]
In Proposition~\ref{p:selection} this is $o(A_n^5)$
for $a=10A_n$. By \eqref{e:denjoy} the cost in the
first $2n+11$ derivatives is at most $\exp(C n\ell(n))$,
so the error through the quadratures is still less
than $e^{-8A_n}$. For \eqref{e:canonical-input} only the
real lower bounds on the denominators are needed.
The complex discs in \eqref{e:logtest} are in independent
jet variables. The density estimate \eqref{e:jointdensity}
is unchanged. The logarithms of the derivative bounds
and covering numbers remain polynomially bounded in the
order and log inverse mesh, as required in
Sections~\ref{s:assembly} and~\ref{s:orders}.

Multiplication by any coordinate is bounded, since
$2xT_j=T_{j+1}+T_{|j-1|}$ and adjacent weights have
bounded ratio. Thus the interpolation costs in
Lemma~\ref{l:interpolation} and Corollary~\ref{c:fixed-pairs}
still satisfy \eqref{e:interpolation}. Every polynomial
direction uses finitely many coefficients, as required
for sampling. The singular values for inclusion from
$\rho$ to $\rho_0<\rho$ are $e^{-(\rho-\rho_0)W(n)}$
with multiplicities $4\binom{n+2}2$. In decreasing order
they decay faster than any inverse power, as needed in
Theorem~\ref{t:prescribe-form}.

For \eqref{e:formal} and \eqref{e:moebius} take any
finite transverse jet. Its coefficients in $x$ satisfy
\eqref{e:denjoy} since the central additions are analytic
in $x$. This remains true of the inverse in $x$ of the
angle, by the implicit bound. Thus the identities still
continue to zero. Once the labels agree, quasianalyticity
in all three variables applies to the input differences
and variations. This gives recovery, rigidity and detection
by local variations as before. The positive-volume
uniqueness property gives weak nondegeneracy and part~(1)
of Theorem~\ref{t:common-labels}.

Finally in Theorem~\ref{t:thin-agreement} the function
$x^5\phi-c$ still has a nonzero Taylor series. The formal
equation for the graph after the substitution and division
there now has Gevrey order at most two, by \eqref{e:denjoy}.
Division by a fixed power only shifts the coefficient
bounds by a fixed order. The implicit bound with $s=2$
puts the graph in the same formal class. Composing with
the other terms in the angle preserves the bound
$\exp(C(l+1)^{3/2})$ in order $l$ since the graph
contributes at most $\exp(C(l+1)\ell(l))$ by the
partition of derivative orders. This gives the same
contradiction and supplies the derivative condition
in \eqref{e:different-angles}. The argument of
Theorem~\ref{t:one-bit} uses uniform derivative bounds
only up to the finite order $J_j$ before choosing $H_j$,
so applies without change.

\subsubsection*{What an analytic curve can see}
Take independent uniforms of half widths
$c(1+|\nu|)^{-2}$ at zero in the normalized basis.
Their squared widths are summable. The curve and the
coefficients may be chosen \emph{after} the four functions
are known.

Work in angular coordinates, writing $F(\theta)=f(\cos\theta)$
componentwise. Let $a\ge1$ be the first positive order of
a nonzero derivative of the curve. By an invertible analytic
change of parameter one component of its angular representation
is $\theta_l\pm s^a$. Indeed take the $a$th root after removing
the sign and the factor $s^a$ from the increment. Divide the
coefficients by one of least vanishing order, so $b_r=1$ for
some $r$. Neither operation changes whether the Taylor series
has positive radius. Write the resulting combination as
$\phi(s)=b(s)\cdot F(\theta+u(s))$, where $u=O(s^a)$.
We show simultaneously for all these choices that
\begin{equation}\label{e:growth-input}
      0<\limsup_{k\to\infty}
      \frac{|[s^k]\phi|^{1/k}}{\ell(k)^{\beta/a}}<\infty .
\end{equation}

Fix the discrete choices, a compact interior angular box
and a bound $R^{i+1}$ for every coefficient of degree $i$
of $u,b$. Put $D=\ell(m)^\beta$. Consider the coefficients of
$\phi(z/D^{1/a})$ through degree $4am$. Their absolute values
and Lipschitz constants are at most $e^{Cm}$, using the
distance
\[
 |\Delta\theta|+\sum_{i=0}^{4am} D^{-i/a}
                         (|\Delta u_i|+|\Delta b_i|).
\]
Indeed in the sum norm on truncated polynomials the scaled
$u$ costs $O(1/D)$ and $b$ costs $O(1)$. In the expansion
of $F$ at $\theta$ only degrees $j\le4m$ occur. By
\eqref{e:denjoy} their coefficients are bounded by
$C^{j+1}D^j$. Differentiating this expansion once in the
coefficients or centre costs at most another polynomial
in $m$ and $D$. This proves the estimates and the upper
bound in \eqref{e:growth-input}.

Thus for any fixed $A>0$, to approximate these readings
to $e^{-Am}$ we need only $\exp(o(m^2))$ trials. Indeed
in the displayed distance we may omit degrees above
$C_A m/\log D=o(m)$ for sufficiently large $C_A$, by
the geometric tail. Quantize the remaining entries and
the centre to mesh $e^{-(A+C+2)m}$, taking representatives
in the allowed set.

For any one trial use the $m$ degrees $2aj$, $m\le j<2m$.
Put $H=mD$. Take integers $n_i$ within two of $(m+i)D$,
$1\le i\le m$, with $|\cos(n_i\theta_l)|$ bounded below.
One of two consecutive integers works since $\sin\theta_l$
is bounded away from zero. Freeze all but the pure modes
$T_{n_i}$ in coordinate $l$ of input $r$. On rescaling
their uniforms to $[-1,1]$, the matrix of these $m$
readings has entries
\[
 (-1)^j\frac{m^{2j}}{(2j)!}
   c(1+n_i)^{-2}e^{-\rho W(n_i)}
                       \cos(n_i\theta_l)(n_i/H)^{2j}.
\]
Its determinant has modulus at least $e^{-Cm^2}$. Each
row and column factor costs at most $e^{Cm}$ in the
inverse bound since $W(n_i)=O(m)$. In the Vandermonde
determinant left after removing also $(n_i/H)^{2m}$,
the differences of squared ratios are at least
$c'|i-i'|/m$. Their product is bounded below by
$e^{-Cm^2}$ since $\sum_{h=1}^m\log(m/h)\le m$.

The conditional probability that all $m$ readings are
at most $2e^{-Am}$ in modulus is therefore at most
$e^{(C-A)m^2}$. Choose $A>C+1$ and sum over the trials
and $m$. Almost surely at least one reading exceeds
$e^{-Am}$ for every choice and all large $m$. Undoing
the scaling gives the lower bound in \eqref{e:growth-input}.
Countable exhaustion proves the assertion for the inputs.
On vertical curves zero radius persists after multiplication
by $x^5$ and addition of $u_1^c$ for $x>0$. On all other
curves, even for exceptional inputs, convergence would
give the forbidden bound of Theorem~\ref{t:thin-agreement}
for the restriction of $G$, by solving for it in the
angle formula.

\subsubsection*{Beyond the threshold}
For $\beta>1$ every open subbox contains the support of
a nonzero input. Choose $1<\delta<\beta$. On a circle
convolve uniform probabilities on intervals centred at
zero of half widths
\[
                    a_j=\frac{c}{j\ell(j)^\delta},\qquad j\ge1 .
\]
The sum of the widths is finite and can be as small
as desired. The Fourier coefficients of the limit are
$\prod_j\sin(ka_j)/(ka_j)$. At large $|k|$ the first
$\lfloor c'|k|/\ell(|k|)^\delta\rfloor$ factors have
modulus at most $1/2$ for a fixed small $c'>0$.
Thus the limit has a smooth density. Translate and
add its reflection to obtain an even function supported
over a prescribed interval under cosine. Take the product
in the three variables and descend by cosine.
For $n=|\nu|$ one index is at least $n/3$. The resulting
coefficient decay $O(\exp(-c'' n/\ell(n)^\delta))$
suffices for every $\rho$ in \eqref{e:chebyshev}.
The compact population has empty interior, so even
inside the observation box there are infinitely many
disjoint open subboxes avoiding it. Each gives a kernel
direction.
\end{proof}

\subsection{Arbitrary finite observations}\label{s:fronts}

The estimates of Section~\ref{sec:jets} came from reversing
the curvature transitions. They apply regardless of how
the data between the continued regions are chosen within
the estimates. What can the gravitational field in those
gaps do to the observations?

Consider one past light cone. The spatial section of
the cone is so thin in one direction, compared with
its extent in another, that a part of the light front
must pass between two of the continued regions. Waves
from there can change the curvature at the vertex with
arbitrarily little change of the motion and orientation
of an observer. This gives the following form of independence.

\begin{theorem}\label{t:fronts}
In the extended family $b(\aaP,u)$ of
Theorem~\ref{t:testing} keep $\aaP$ fixed. At every
member, choose any finite number of distinct sufficiently
late events on retained normals, including any number of
readings on the same normal. Keep all the terminal labels
and remaining proper times fixed. On each normal use
the parallel tetrad determined by the limiting Weyl axes
of Proposition~\ref{p:axes}, with a local choice of signs
and order.

In exponential coordinates of these tetrads one may
prescribe independently all nearby vacuum metric jets
at the events, of arbitrary finite orders. The lower
threshold on $L$ is independent of the orders, number of
events, their separations and their relative times.
One can choose $u$ and the parallel tetrads smoothly
in the prescribed jets. The entire retained population
in terminal labels and all its records can stay fixed.
\end{theorem}

Thus in each order $m\ge2$ an event contributes
\begin{equation}\label{e:front-count}
                     4\binom{m+1}3+6\binom m2
\end{equation}
dimensions in its frame. Indeed in \eqref{e:Vdim} fix
the metric at the point and divide out the pointed
coordinate changes with identity differential. Each
orbit has a unique representative in exponential
coordinates by the geodesic equation. The normalizations
at successive orders are triangular. Section~\ref{sec:germs}
gives a description of these jets by functions on a box
and on a sheet.

\begin{proof}
Use the supports \eqref{e:exit-strips}. Since the tests
and the cuts depend only on $\aaP$, use the same retained
labels at every $u$ in a small ball. As in
Section~\ref{s:compact} take a fixed compact region of
labels with strict insertion and volume margins before
varying $u$. All good labels there remain available.

\subsubsection*{A light front in a gap}
Fix one of the events $p$ at time $t$, put $T=\sqrt t$
and work in the changed coordinates of the grid.
Write $\xend$ for its terminal label and set
\[
           B=-(\ell_1+\ell_2)(p),\qquad
           \sigma_*=\sigma^1(p),\qquad F=N\Omega^{-1}.
\]
Regard $\sigma_*$ as a constant spatial covector.
We have $T/P\le B\le TP$. At time $t$ within a small
distance $\eta$ of $\xend$,
\begin{equation}\label{e:thin-cone}
              |F|\le e^{-B}\mbd,\qquad
              |\sigma_* F|\le e^{-B}\eta .
\end{equation}
In fact \eqref{e:directions} gives the first bound and
$\sigma^1F=e^{\ell_1+\ell_2}(e^{X+Y},0,0)/\alpha$.
At least one of $X,Y$ is inactive, so $e^{X+Y}\le\eta$.
The spatial derivatives of $\ell_i,C$ are moderate and
the displacement of $p$ from $\xend$ is small.

Take the first level $i$ with $h_i\le\exp(-B-\sqrt B)$,
and its cube $D$ on this chain. The exit $T_D$ is far
beyond $t+1$ and $\chi_D=1$. Indeed $i$ grows as a
positive power of $B$ by \eqref{e:grid}, whereas the
current hit index is polynomially bounded in $\log T$.
For any fixed moderate and small factors at $t$ we have
\begin{equation}\label{e:front-mesh}
        e^{-B}\eta\ll\beta_{i+1}h_{i+1},
        \qquad \mbd h_{i+1}\ll\beta_i h_i,
        \qquad \mbd h_i\ll e^{-B}
\end{equation}
with ratios tending to zero. Indeed if $p_0>1$ denotes
the exponent in \eqref{e:grid}, the step in $-\log h_i$
is comparable to $B^{1-1/p_0}$. It dominates every power
of $\log T$ and is smaller than $T/P$ for any fixed
polynomial $P$ in $1+\log T$.

For an exit point $z$ within $\beta_i h_i/5$ of $\xend$,
a causal connection to $p$ requires
\begin{equation}\label{e:front-slab}
                        |\sigma_*(z-\xend)|\le e^{-B}\eta .
\end{equation}
Indeed follow all paths from $z$ towards decreasing time
to $t$. They stay inside the ancestor chain by the face
margins. Their displacement is small by the integrable
speed bounds. At the position of each point of a path,
the vertical down to $t$ is available. Apply
\eqref{e:cone-integral} on that vertical and
\eqref{e:thin-cone} at its base. The integral costs
at most $TP$. The same argument on the normal up to
infinite time gives in fact
$|\xx(p)-\xend|\le e^{-B}\eta$, since its speed in
the $F$ frame is small by \eqref{e:chars}.

On the other hand one can reach the interior of a strip
\eqref{e:exit-strips} by a timelike curve from $p$.
Take the grid plane nearest the last coordinate of
$\xend$. During one time unit use velocity $aF_3$,
$|a|\le1/2$, where $F_3$ is the last column. Its $x$
component before multiplication by $a$ is comparable
to $e^{-B}$ by \eqref{e:directions}, \eqref{e:active}
and the spatial derivative bounds. By continuity we
can arrive on the plane with $|a|\le C e^B h_{i+1}$.
The total displacement is at most $\mbd h_{i+1}$.
Continue vertically to the exit. This is inside the
strip with room by \eqref{e:front-mesh} and the
$\beta_i h_i$ margin of the label. Moving the endpoint
by $\beta_i h_i/10$ in $y$ stays in the strip but violates
\eqref{e:front-slab}, since $\sigma_*(\partial_y)=1$.

In the interior of this strip the boundary of the causal
past of $p$ therefore projects along $\partial_y$ onto a
set containing an open disc. Use the interval just found
and nearby parallel intervals. Reachability is closed here
by the strict margins and compactness on the finite chain.
The boundary points are reached by achronal null segments.
Any other given event in the interior of such a segment
can occur for at most one endpoint. Otherwise one can
join two of the segments at that event with a corner,
giving a timelike connection. With equal tangents they
would agree by uniqueness. Thus we can avoid all the
other observation events, discarding also any that are
endpoints.

The map from directions at $p$ to the projected exit
points is smooth on the open set of directions reaching
the strip interior through the chain. By Sard's theorem we can
take the segment with this map of rank two. There is
no conjugate point to $p$ at the exit by this rank,
nor in the interior by achronality
\cite[Theorem~6.16 and Remark~6.17]{Minguzzi}.
Both the absence of conjugate points and avoidance of
the other events persist on an open patch of directions.

\subsubsection*{Vacuum waves reaching just one observation}
Take a ray in this patch. On a narrow tube from $p$ to
the exit there is a real optical function $\phi$ with
this ray as generator and $\phi(p)=0$. For example,
extend the ray a little beyond $p$ in the opposite
direction. From this new vertex there is still no
conjugate point up to the exit, by the Jacobi equation,
compactness away from the vertex and the expansion near
it. Move the vertex along a timelike curve. The resulting
null cones give regular coordinates near the ray, using
two angular coordinates and time on each cone. The vertex
parameter is transverse by first variation, since its
variation pairs nontrivially with the null tangent.
Take this parameter as $\phi$. Shrink the tube to miss
the other events and to end strictly inside the strip.

Write $h$ for a metric variation and
\[
   (Ch)_b=\nabla^a h_{ab}-\tfrac12\nabla_b\tr_\g h,\qquad
   Ph=-2D\Ric_\g h+\lie_{(Ch)^\sharp}\g .
\]
Here $C$ denotes the linearized wave gauge. The operator
$P$ is the covariant wave operator plus terms of order
zero by commuting covariant derivatives, and $CP=\Box C$
by the linearized Bianchi identity in vacuum. For
$\lambda=\dd\phi$ write $C_\lambda$ for the symbol.
On the null cone $\ker C_\lambda=\ker\mathcal R(\lambda)$
by the Ricci symbol of Lemma~\ref{l:coalescence}.

For any $s\ge2$ and any $A\in\ker C_{\lambda(p)}$
construct an approximate solution
\begin{equation}\label{e:packet}
        h_\omega=(i\omega)^{-s}e^{i\omega\phi}
                       \sum_{j=0}^M(i\omega)^{-j} A_j ,
          \qquad A_0(p)=A .
\end{equation}
With $A_{-1}=0$ solve successively
\[
      (2\nabla_{\lambda^\sharp}+\Box\phi)A_j=-P A_{j-1}.
\]
At time $t$ take compactly supported data in the tube
satisfying $C_\lambda A_j=-C A_{j-1}$. This is possible
since contraction with a nonzero vector on symmetric
matrices is onto covectors, and trace reversal is
invertible. The leading datum can have the requested
value by a smooth local projection. These equations for
the gauge hold throughout the tube. Indeed in the formal
expansion $P h_\omega=0$ implies $\Box C h_\omega=0$,
so the successive gauge amplitudes solve homogeneous
transport once the earlier ones vanish. The supports
travel in the tube. Truncation and extension by zero
therefore give errors in both equations tending to zero
in any prescribed finite norms by choosing $M$ large.

At the exit take the induced linearized Cauchy data.
Their constraint error tends to zero through arbitrarily
many fixed orders by the normal Einstein equations.
Subtract the differential right inverse of
Proposition~\ref{p:kid} at the current data applied to
this error. The correction stays in the strip. Retain
the four free time components and restore the time
derivatives from the corrected pair and $Ch=0$ as in
\eqref{e:reduced}. These changes tend to zero through
the required orders. Solve $Ph=0$ back to $t$. The
constraints give zero normal derivative of $Ch$, so
this is an exact linearized vacuum solution. Ordinary
wave energy on the finite chain makes the difference
from \eqref{e:packet} tend to zero in any fixed $C^l$
needed here. At each interface extend the change by
zero into the parent. The support stays inside the
matching margins just as in Section~\ref{s:testing}.
No uniform energy constant in the number of cuts is
needed.

Take real parts. The resulting variation tends to zero
in $C^1$ and in every required jet at the other events
between $t$ and the exit. At $p$ its derivatives below
$s$ tend to zero and the derivative of order $s$ tends
to
\begin{equation}\label{e:one-symbol}
                     A\otimes\lambda(p)^{\otimes s}.
\end{equation}
Here and below the approximation order $M$ is taken
sufficiently large for the finite list in question.

\subsubsection*{The observers and their frames}
The tetrads are fixed before the observations are chosen.
A supported change at one exit leaves the continuing
histories unchanged on the side of larger $t$. The
normal and its remaining proper time are unchanged there
by terminal uniqueness. So is the parallel frame, since
its axes are determined by this unchanged part of the
history and a discrete choice fixed by continuity.
We can therefore start there and use the linearized
solution in the wave gauge to compute the variations of
the observations.
For the density gauge solution $h_d$ solve
$\Box X^\flat=-Ch_d$ with $X=0$ at the exit and normal derivative
chosen to give the desired four time components of
$h_d+\lie_X\g$. This field is in the wave gauge since
$C(\lie_X\g)=\Box X^\flat$. It has
the same Cauchy variation, so agrees with our wave by
uniqueness. The generator has the same propagation
margins and extends by zero through the same interfaces.
The measurements in exponential
coordinates are invariant under this simultaneous change
of metric, observer and tetrad.

On the finite interval back to $t$, the variations of
the geodesic positions and parallel frames tend to zero
by the $C^1$ estimate and the ordinary differential
equations. The initial variations vanish also on a
different branch entering the affected chain at an
earlier cut, by support away from that branch. Thus
\eqref{e:one-symbol} gives the same top variation after
passing to the exponential chart and applying the linear
normalization of its degree $s$. All lower terms tend
to zero. These conclusions hold in the closure of the
variations from $u_D$, since the supported Cauchy
variations can be approximated smoothly by those of
\eqref{e:local-input}.

\subsubsection*{Independence}
Suppose a nonzero functional on the product of the
framed tangent jets annihilates all $u$ variations.
Take $p$ of smallest $t$ among its nonzero components,
and at $p$ the smallest order $s$ through which that
component factors. Necessarily $s\ge2$. On the homogeneous
terms of degree $s$ it gives a nonzero functional after
exponential normalization. Equivalently it acts on the
homogeneous linearized vacuum jets, annihilating Lie
derivatives of homogeneous vector fields of degree $s+1$.
By \eqref{e:one-symbol} it annihilates every null wave
in the open patch. These suffice in
Lemma~\ref{l:coalescence}. Indeed the symbol kernels
have constant rank and depend analytically on the null
direction. Vanishing on a patch extends around the sphere.
The span in that lemma gives a contradiction.

Thus the differential is onto. Use finitely many
directions and the ordinary submersion theorem to
prescribe the jets exactly. This proves
Theorem~\ref{t:fronts}.
\end{proof}

\subsection{Exact observations with the angle field fixed}\label{s:choice}

One can also choose the data in the gaps as functions
of the four incoming fields. We give a choice for which
the last theorem has a counterpart within the family of
two canonical pairs. In fact a change of one
function of just \emph{one} variable suffices for all
the finite observations. This makes it essential to
distinguish the count of physical fields from the rank
at finitely many events.

\begin{theorem}\label{t:exact}
In Theorem~\ref{t:canonical}, including the version in
Theorem~\ref{t:quasi}, one can choose the completion
so that the following hold. Keep $Q_2$ fixed and use
the frames of Theorem~\ref{t:fronts}. In parts (1)--(3)
it suffices to add to any one of $P_1,Q_1,P_2$ an
entire function of $y$ alone or of $z$ alone, real on
the real axis. Either variable works, even keeping any
finite initial set of input coefficients fixed.
\begin{enumerate}
\item At every member, for any finite list of distinct
sufficiently late events on retained normals, the
differential to the framed jets of Theorem~\ref{t:fronts}
is onto. The terminal labels and remaining proper times
are held fixed, with the extension convention of
Section~\ref{s:jets}. The orders can be arbitrary and
the same normal can be used repeatedly.
\item At every member there is a set of full retained
volume such that for \emph{every} such list on these
normals all nearby framed vacuum jets are attained with
the selected labels still retained. The inputs realizing
the prescribed jets can be chosen differentiably at the
original readings, taking the original input there.
\item At almost every member no two distinct sufficiently
late events on retained normals have equivalent third jets
up to pointed coordinates and constant scaling. In every
order $m\ge3$ the physical rank is $d_m^0-5$ per event
for every finite list.
\item Allowing entire additions to all three fields,
one may in (2) independently prescribe nearby values of
any finite list of independent linear measurements of
these fields. They may be sums of integrals against finite
signed measures on the cube and finite order derivatives
at interior points. Require each measure in total variation
to give zero mass to each vertical through a label being
kept, and each evaluation point to lie off these verticals.
The verticals are the original $x$ lines.
\end{enumerate}
One lower threshold on $L$ suffices throughout. The sizes
of the neighbourhoods and derivative bounds can depend
on all the choices.

In (2) and (4) one can also retain entire sequences of
observers. Fix a set $\mathcal D$ of small transverse
displacements with
\begin{equation}\label{e:cloud}
     \#\{h\in\mathcal D:|h|\ge e^{-t}\}
                              \le C(1+t)^C,\qquad t>0 .
\end{equation}
At each member take any finite number of centres in a set
of full retained volume depending on $\mathcal D$. Keep
them and all retained labels obtained by displacements
in $\mathcal D$ on their respective levels. The finite
observations can be made on any of these normals.
\end{theorem}

In particular the groups in Theorem~\ref{t:one-bit}
satisfy \eqref{e:cloud} since $H_j\ge j+J_j$. Thus we
can keep the very observers whose bits determine $Q_2$,
and prescribe along with the observations all moments
through any finite degree of the other three fields
against $x^5\one_A$ in \eqref{e:canonical-ball}.
These are the pairings with polynomial variations
of the conjugate fields. We may also take arbitrarily
many observers on a single level through almost every
retained label by area differentiation.

The result uses the dependence of the surrounding data
on the inputs. The freedom in the incoming pairs themselves
was measured before this choice in Sections~\ref{sec:jets}
and~\ref{s:canonical}.

\begin{proof}
Use three successively stronger Hilbert norms indexed by
$i=0,1,2$. Write $w_i(n)$ for their weights on coefficients
of degree $n$, either $\rho_i^n$, $1<\rho_0<\rho_1<\rho_2$,
or $e^{\rho_i W(n)}$ in \eqref{e:chebyshev} with positive
strictly increasing $\rho_i$. Take the extended family of
Theorem~\ref{t:fronts} in the weakest norm. Use $Z_l$
for the monomial of degree $l$ in one variable or for $T_l$,
respectively.

\subsubsection*{Dependence of the surrounding data}
Let $e_j$ be an orthonormal basis of the Hilbert space
of the additional variables $u$. For each of the three
functions mark the following modes on both axes,
\[
  Z_{k^2}(\theta),\qquad \theta=y,z,\qquad
                 \sigma_k=w_0(k^2)/w_1(k^2),\qquad k\ge1 .
\]
Define a linear map $S$ on the middle space by sending
these modes, normalized there, to
$\sqrt{\sigma_k}\,e_{j(k)}$, and all other modes to zero.
Take $j(k)$ to be one plus the exponent of two in $k$.
Thus every fixed index occurs with bounded gaps. The map
is bounded since its squared Hilbert--Schmidt norm is
$6\sum_k\sigma_k<\infty$. Use
\begin{equation}\label{e:completion-choice}
                        u=S\aaP .
\end{equation}
The estimates of Section~\ref{sec:jets} persist by bounded
linear substitution. Now prescribe the form of
Theorem~\ref{t:canonical} on the strongest ball by the
proof in Section~\ref{s:completion}. The single correction
there takes place at a fixed finite exit. Choose the
threshold so that observations are beyond this exit.
The later metric, clocks from the singular end and
limiting Weyl axes are unaffected.
All volume and insertion margins persist on a smaller ball.

Fix a finite list and one of the six choices of function
and axis. In local coordinates let
$F(\aaP,u)\in\mathbb R^d$ be the framed readings before
substitution, using the fixed terminal labels, times and
limiting axes of Proposition~\ref{p:axes}.
We can use this smooth map on an open neighbourhood
even for members losing the labels. The finitely many
necessary tubes persist and one uses the extended
normals and clocks there. The map agrees with the
actual observations wherever the labels are retained.
Some $d$ columns of $D_uF$ on the $e_j$ form a basis at
$(\aaP,S\aaP)$ by Theorem~\ref{t:fronts}.
For each of these indices choose $k$ arbitrarily large
with $j(k)=j$. The corresponding marked direction divided
by $\sqrt{\sigma_k}$ after normalization in the middle
space gives $e_j$ under $S$ and has weakest norm
$\sqrt{\sigma_k}$. Thus the differential of
$f(\aaP)=F(\aaP,S\aaP)$ has full rank already on a
finite set of the chosen input coefficients above any
fixed degree. This proves part~(1).

Framed realization implies realization in pointed charts
by allowing arbitrary chart derivatives. Indeed one can
first write the requested jet in exponential coordinates
of any orthonormal tetrad and then undo this coordinate
change. Apply the avoidance argument of
Theorem~\ref{t:identify} on the finite coefficient blocks,
now with all distinct pairs of late events included. The
codimension $27$ still exceeds the eight event variables,
also for pairs on the same normal. The single-event rank
argument is unchanged. This proves part~(3).

\subsubsection*{Slack in the finite tests}
For fixed $Q_2$, the arithmetic conditions and grid
margins do not change. Use a fixed compact set of
candidate labels with the insertion margins of
Section~\ref{s:compact}. The only further tests for
retention are the polynomial and incidence tests of
Proposition~\ref{p:selection}. We specify the closed
relaxation used there. In both tests at dyadic $n$
replace $A_n=n^{40}$ by $4A_n+\chi(x)$, with $|\chi|<1$.
Here $x$ is the original last coordinate and $\chi$ is
a small positive multiple of $G(x,x)$ with $G$ from the
proof of Theorem~\ref{t:thin-agreement}.

For every member, equality in any of these inequalities
at retained labels is a null condition in volume.
Indeed on an original vertical line every tested
polynomial in the initial jets has Gevrey order at
most two in $x$, by the analytic central profiles in
this variable, the quadratures and \eqref{e:denjoy}.
The same holds locally for the logarithm of its absolute
value away from zeros. The nonzero requirements hold on
the closed tests by the derivative argument in
Section~\ref{s:assembly}. At equality the logarithms used
to solve for $\chi$ are thus regular. An accumulation
of equalities there would give $\chi$ a Gevrey jet of
order two by Rolle's theorem, which is impossible. Apply
Fubini and take the countable union. The continuous
thresholds preserve the finiteness, closedness and
margin properties used in the construction.

Fix \emph{any} member $\aaP$. Vary the chosen function
above the prescribed degree $N$ by $r_j w(v)$, where
\begin{equation}\label{e:probe}
 r_j=2^{-j},\qquad
 w(v)=\sum_{l>N} v_l\,\frac{Z_l(\theta)}{l!}.
\end{equation}
In part (4) instead use all three fields and in each
use all products $Z_\nu$ of the three coordinate modes
with coefficients $v_{r\nu}/|\nu|!$. Use independent
uniform variables on $[-1,1]$ and take $j$ large enough
to stay inside the ball. These series are entire since
the modes grow at most exponentially in their degree on
compact sets. They range over a compact set in the
strongest norm.

Take the labels in \eqref{e:cloud} from one retained
centre, including the centre. They form a compact set.
At scale $n$ test the centre and only the retained labels
with $|h|\ge e^{-n^{41}}$. Their number grows at most
polynomially in $n$.
At these representatives use the tighter threshold
$3A_n$ when treating large $n$. Indeed passing this test
at the centre gives the required relaxed tests at all
omitted labels by the jet neighbourhoods following
\eqref{e:logtest}. In fact the jet displacement is at
most $e^{-10A_n}$ for large $n$ by the uniform derivative
bounds. This also takes $2A_n$ to $3A_n$.

At almost every retained centre for all sufficiently large
$j$ we have the following.
\begin{enumerate}
\item For $n^{50}\le j$ the required relaxed tests hold
at all the labels for every $v$.
\item At each dyadic $n$ with $n^{50}>j$ the probability
in $v$ of failing a $3A_n$ test at any representative
is at most $e^{-n^3/2}$.
\end{enumerate}
Indeed at fixed input the displacement map in level
coordinates has uniformly bounded Jacobians in both
directions. The losses at $2A_n$ from
Proposition~\ref{p:selection} are therefore summable
even over the representatives. Almost surely all pass
at large $n$. For $n^{50}\le j$ the radius in
\eqref{e:probe} preserves $3A_n$ there. For the finitely
many earlier tests use strictness on the compact set,
which holds almost surely by countability and the same
coordinate change. For the second property integrate
in the centre first. For each $v$ the levels have not
changed, so the loss is at most a polynomial times
$e^{-n^3}$. Apply Markov's inequality and sum over
$j<n^{50}$ and dyadic $n$. Intersect over the choices
in \eqref{e:probe} including all cutoffs and the
three-field version. The centres can thus be selected
before the observations and measurements.

\subsubsection*{Directions preserving one test}
At an original label $\xend$ let $\theta_0$ be its
coordinate on the chosen axis. For any large dyadic $n$ we can find $d$
polynomial directions which preserve the entire vector
$\zeta$ of tests at this label and scale, yet give
uniformly independent columns on the observations.
For each of the $d$ selected indices of $D_uF$
take the first $k>2n+14$ with $j(k)$ that index. In
the chosen function use
\begin{equation}\label{e:invisible}
             \frac{[c(\theta-\theta_0)]^{k-1} Z_{k^2-k+1}(\theta)}
                        {\sqrt{w_0(k^2)w_1(k^2)}} ,
\end{equation}
where $c=1$ for monomials and $c=2$ for Chebyshev
polynomials. All derivatives through $2n+12$ vanish on the vertical
line through the label. Thus at \emph{any} input,
adding any linear combination in the ball preserves the
tested jets, including the transverse momentum jets
obtained by integration along this line. The two traces
and the coordinate change are fixed.

Multiplication by $c\theta$ raises the index by one
with coefficient one and in the Chebyshev case also
lowers it by one. Thus the numerator uses only indices
in $((k-1)^2,k^2]$, with coefficient one at $k^2$ and
sum of absolute coefficients at most $4^{k-1}$.
The image under $S$ is exactly $e_{j(k)}$ and the
weakest norm is at most $4^{k-1}\sqrt{\sigma_k}$,
tending to zero also in the quasianalytic case.
Write the $d$ directions in the $v$ coordinates of $w$
as the columns of $B_n$. Since $k=2n+O(1)$ with a
constant depending on the list, even with the factorial
in \eqref{e:probe} these columns cost at most
$\exp(C n^2\log n)$ per entry.

For part (4) let $G$ now denote the linear map giving
the additional measurements, of rank $p$. The map is
continuous even in the weakest norm by uniform convergence
of the series and their derivatives. For the Chebyshev
basis use \eqref{e:denjoy} at interior points and
$|T_l|\le1$ for the measures on the cube.
Choose polynomial columns with image $I_p$ under $G$,
using density. At a representative with transverse
position $Y_0$ multiply each column by
\begin{equation}\label{e:vanish-line}
 \left[1-\left(1-\frac{|Y-Y_0|^2}{8}\right)^a\right]^{n+7},
        \qquad Y=(y,z),\qquad a=\lceil\log^2(n+2)\rceil .
\end{equation}
This polynomial vanishes through order $2n+12$ on
the vertical. It lies between zero and one on the real
cube and converges smoothly to the constant one at positive
distance from the vertical. Indeed at a fixed positive distance
the inner power with any such derivatives decays faster
than any inverse power of $n$.

The resulting $G$ matrix tends to $I_p$ uniformly in the
representative. For any sequence pass to a subsequence
with limiting label in the compact set to be retained. Use
convergence away from its vertical and dominated convergence
for the measures. Invert the matrix to give columns $R_n$
with $G R_n=I_p$. Their strongest norms are bounded by
$\exp(C n\log^2 n)$ since both degree and log coefficient
bounds are $O(n\log^2 n)$, also after conversion to the
Chebyshev basis.

Use \eqref{e:invisible} in the first field on the $y$
axis, replacing each such column $b$ by $b-R_n G b$.
The correction tends to zero even in the strongest
norm, since $|G b|\le C4^k\sqrt{\sigma_k}$.
Include $R_n$ as the last $p$ columns. All columns still
preserve the tested jets. In $v$ coordinates their cost
remains at most $\exp(C n^2\log n)$ including the factorials.
Thus we have matrices $B_n$ for either version, taking
$p=0$ without additional measurements.

\subsubsection*{Conditioning on exact values}
Include $G$ as the last components of $f$ and set $D=d+p$.
Write
\[
         f_j(v)=\frac{f(\aaP+r_j w(v))-f(\aaP)}{r_j}.
\]
On the whole cube $D f_j B_n$ for $n^{50}>j$ has the form
\[
              \begin{pmatrix} M+o(1)& *\\ 0&I_p\end{pmatrix},
\]
uniformly as $j\to\infty$, with the fixed invertible
matrix $M$ of $D_u F$ columns. This follows by continuity
in the weakest space and the additional variables using
\eqref{e:invisible}. No bound on the upper right block
is needed. The same calculation at the original input
gives rank $D$ on finitely many coefficients. Choose a
fixed block $I$ of $D$ independent columns and write
$v=(v_I,v')$. Then $D_I f_j$ converges uniformly to
a fixed invertible matrix.

For every $b$ in a fixed ball about zero in $\mathbb R^D$
we can solve
\[
          f_j(v)=b,\qquad v_I=\psi_j(b,v')\in(-1/2,1/2)^D
\]
whenever $\|w(0,v')\|_2$ is small enough. Here the
subscript $2$ denotes the strongest norm. Indeed
$f_j(0,v')$ is then small, and the uniform derivative
estimate gives the solution by contraction. For any
small $\epsilon>0$ let $V$ be the set where
$\|w(0,v')\|_2\le\epsilon$ and
each coordinate of $v'$ of degree $l$ has modulus at
most $1-(2+l)^{-5}$. This set has positive probability
by uniform smallness of the tails in \eqref{e:probe}
and summability of the excluded margins even with
$O((1+l)^2)$ modes of degree $l$.

Take one representative at scale $n$ with $n^{50}>j$.
Suppose its test with threshold $3A_n$ fails at the
solution for a subset $V_0$ of $V$.
Thicken this part of the graph by the map
\begin{equation}\label{e:thicken}
 (v',z)\longmapsto
       (\psi_j(b,v'),v')+\delta_n B_n z,\qquad
                    |z|_\infty\le1,\qquad \delta_n=e^{-n^{5/2}} .
\end{equation}
The image stays inside the cube for large $j$ by the
coordinate margins, the degree bound $O(n^2)$ and
the cost $\exp(C n^2\log n)$. It consists
entirely of failures at the same label, by the vanishing
on the vertical. The map is one-to-one. Indeed two
preimages would give two solutions differing along the
columns of $B_n$. Equality of the last $p$ measurements
forces the coefficients of the last $p$ columns in this
difference to vanish. Integrating the first $d$ rows on
the segment averages matrices $M+o(1)$, so the other
coefficients vanish too. The absolute Jacobian is
\[
       \delta_n^D
          \left|\det\big((D_I f_j)^{-1}D f_j B_n\big)\right|
                     \ \ge c\,\delta_n^D .
\]
This is ordinary finite-dimensional change of variables.
Freeze all coordinates outside $I$ and the support of
$B_n$, differentiate the implicit equation and eliminate
the identity block. Integrate the resulting volumes in
the frozen coordinates. Thus
\[
       \mathbb P(V_0)\le C\exp(D n^{5/2}-n^3/2)
\]
by the second property after \eqref{e:probe}.
Sum over $n^{50}>j$ and the polynomially many
representatives of all the chosen centres. For large
$j$ this costs less than $\mathbb P(V)$, uniformly in
$b$. The tests at the centres cover the omitted labels
and the first property covers the earlier scales.

Finally let $H$ be the smooth inverse on the fixed block
$I$ alone, with $H(0)=0$ and
$f(\aaP+H(b))=f(\aaP)+b$. Each solution found above
differs in input from $\aaP+H(r_j b)$ by at most
$C r_j\epsilon$ in the strongest norm. Indeed replacing
$v'$ by zero with the same $v_I$ costs at most $\epsilon$
in the normalized input and $C\epsilon$ in $f_j$, and
the inverse on $I$ is uniformly Lipschitz. One can let
$\epsilon$ decrease to zero sufficiently slowly with $j$.
Every sufficiently small nonzero target change is $r_j b$
with $b$ in the outer half of the fixed ball. Choosing
one solution for each target thus gives derivative
$DH(0)$ at zero, proving parts~(2) and~(4).
\end{proof}

\section{Independent changes of the singularity in disjoint regions}
\label{sec:independent}

The four functions can be distinguished by following
one history to its end. Even the weaker regularity in
Theorem~\ref{t:quasi} ties their values in distant
regions together. We now allow independent choices
in a countable collection of regions. At late times the
metric near each observer will depend only on the choice in
that region. The two integrations in the incoming constraints
and the matching of solutions at earlier times both matter
for this assertion.

\begin{mainthm}[Spatial localization]\label{t:independent}
Given $\epsilon>0$, there is a family as in
Theorem~\ref{t:existence} with a sequence of disjoint closed
cubes $D_j$ of terminal labels, each containing an open cube
$B_j\Subset D_j^\circ$. In each $B_j$ take independently
a quadruple $\aaP_j=(P_{1j},Q_{1j},P_{2j},Q_{2j})$ in an
open ball about zero in $E_\rho$. The following hold.
\begin{enumerate}
\item The retained observers with labels in $\bigcup_j B_j$
occupy a volume fraction greater than $1-\epsilon$ at launch.
Each cube contributes positive volume. In $B_j$ the incoming
data are given by \eqref{e:canonical-input} with $w_j\aaP_j$
in place of $\aaP$, for a fixed smooth weight $w_j$ supported
in $\overline B_j$ and positive inside. In particular
\[
                 U=u_1^c+x^5w_j Q_{2j}.
\]
Changing $\aaP_j$ leaves all incoming data outside $D_j$
unchanged, including the momenta. All members can have
the same lifetime $\tau_*$ on their retained populations.
\item In $B_j$ retention depends only on $\aaP_j$.
If two choices agree in this entry, the metrics agree
on a neighbourhood of the entire sufficiently late part
of each of these retained histories in common coordinates.
The corresponding normals agree there as well.
\item The unmarked conformal geometry determines all the
entries. The jet realization of Theorem~\ref{t:jets} holds
on compact subsets of each $B_j$, varying only $\aaP_j$,
with a threshold allowed to depend on the compact subset.
\item The torus data are continuous in the product topology
and smooth in any finite number of entries. One can arrange
that the compact symplectic form pulls back to
\begin{equation}\label{e:sum-form}
 c\sum_j\int_{A_j}x^5w_j^2
  (\delta P_{1j}\wedge\delta Q_{1j}+
    \delta P_{2j}\wedge\delta Q_{2j})\,\dd y\,\dd z\,\dd x ,
\end{equation}
where $c=2\mu_c^2/R_1$ and $A_j$ is the retained part of
$B_j$ at the central member. The form extends to a Hilbert space of variations
as in \eqref{e:hilbert-sum} and has zero kernel there.
\end{enumerate}
\end{mainthm}

It is the singular histories that can be changed independently.
The metric on the regular Cauchy surface can respond to
changes in many regions.

\subsection{Keeping observers in every region}
Use Corollary~\ref{c:window} in choosing the background.
Fix a small $\delta>0$ for the volume losses.
Choose the root and a compact set $E_0$ of strict successes
at zero input as in Section~\ref{s:assembly}, of relative
volume at least $1-\delta$ there. Use original labels on
this set. By differentiation and Egorov's theorem take a
compact $P\subset E_0$, losing at most another fraction
$\delta$, with the fraction of $E_0$ in every ball about
each point of $P$ greater than $0.999$ at all radii below
a common $r_0$. Keep $P$ in the interior with the margins
for the launching graph, reducing the initial losses if
necessary.

Cover $P$ up to a null set by disjoint closed cubes $D_j$
centred on it, with half sides $r_j<\min(r_0/10,e^{-R_1^2})$,
by Vitali's theorem. Use only cubes inside the working
region. We can require infinitely many cubes near each
point of a finite $e^{-R_1^2}$ net of $P$. Indeed take
$P$ to be the support of its volume and forbid the net
points in the closed cubes. Any finite union misses a
neighbourhood of each such point. Take $B_j$ concentric
of half side $(1-2\delta)r_j$. The total volume lost
in the margins is $O(\delta)$ times the root volume.

Take $w_j$ to be a small positive constant times
\eqref{e:window} for $B_j$. Use Lemma~\ref{l:strip} in an
open strip starting at the upper face of $B_j$, with the
same transverse projection as $B_j$. Include in this strip
the entire interval from that face until both momenta have
been restored. Keep it within the concentric cube of half
side $(1-\delta)r_j$, with volume less than $\sigma |D_j|/2$
for a fixed $\sigma$ much smaller than $\delta^3$. Thus each change of the full data has compact
support in the interior of $D_j$. The changes can be added
because their supports are disjoint. In particular at a point
of $B_j$ the complete jets used in the tests are precisely
those of the single change $w_j\aaP_j$ without the strip.
Outside the cubes we have the original jets, including
at accumulation points by the smooth convergence below.

\subsubsection{Size of the changes}
In place of the successive analytic radii of
Section~\ref{s:assembly} use a finite scale of Hilbert norms
\begin{equation}\label{e:hilbert-sum}
       \sum_{j\ge1}e^{-2b j}\|\aaP_j\|_\rho^2 ,
\end{equation}
displaying the squares. Increase $\rho$ and decrease $b>0$
strictly from one level to the next. At the second level
$(\rho_1,b_1)$ take the product $\mathcal A$ of the
closed balls of radii $e^{b_1 j}$ in $E_{\rho_1}$. It
contains the unit Hilbert ball there and is compact at
the first level $(\rho_0,b_0)$. Indeed the tails in
$j+|\beta|$ decay exponentially in the first norm.
An $\exp(-s)$ net thus costs at most
$\exp(C(1+s)^5)$ elements by truncation and quantization.

Choose the constants in $w_j$ so small that on a fixed
first-level ball containing $\mathcal A$ with room,
the changes including the strip have mixed derivatives
through order $k$ bounded by $2^{-j}\exp((k+1)^3)$ for
every $k$, and are as small as required in fixed low orders.
Take each multiplier $a_j$ of \eqref{e:window} small enough
also that $a_je^{2b_0j}$ is below the input radius in
Corollary~\ref{c:window}. Use rescaled Gevrey bumps in the
strips. This simultaneous choice is possible. For a fixed cube
before the final reduction of its amplitude $a_j$ the
bounds have the form $a_j\exp(C_j(k+1)^2)$. Indeed the
fixed background estimates after \eqref{e:random} and the
rescaled bumps give such bounds for the factors. In the
strip the matrix $M$ of Lemma~\ref{l:strip} uses the fixed
background and has bounded inverse for this cube. Products,
integration and matrix inversion preserve the indicated
bound by the chain rule, since the sum of the positive
orders in a product is at most $k$ up to a fixed shift.
For parameter derivatives one can complexify on a fixed
larger ball after the initial amplitude reduction, keeping
the denominators away from zero. This proves convergence in
all orders. It also gives all the initial derivative estimates
needed in Sections~\ref{s:selection}--\ref{s:orders}.

Use as retained candidates $E\subset E_0$ the labels passing
the closed relaxed tests, removing also the open strips.
In each $D_j$ the loss from $E_0$ can be kept below
$\sigma |D_j|$, uniformly on $\mathcal A$. Choose a finite
truncation with the uniform tail loss in the \emph{whole}
original box less than $\sigma |D_j|/2$, using
\eqref{e:arith} and Corollary~\ref{c:window} for the
single change. Reduce $a_j$ further to preserve the finitely
many earlier tests on $E_0\cap\overline B_j$. Elsewhere
outside the strip nothing changes. These choices are
independent for all $j$.

For a centre $c_j$ of $D_j$ we have the useful bound
\begin{equation}\label{e:centre-margin}
 \frac{|E\cap B(c_j,r)|}{|B(c_j,r)|}>0.99 ,
                   \qquad r_j/4\le r<r_0 .
\end{equation}
Indeed if a change from a different cube meets this ball,
its half side is at most $r/\delta$ by the unused outer
margin. The cubes whose losses matter, including $D_j$,
therefore have summed volume at most $C(r/\delta)^3$.
Take $\sigma$ small enough. Also $E\cap B_j$ has positive
volume uniformly in the choices for this cube.

\subsection{Local dependence beyond a finite time}
Use $E$ as witnesses in Section~\ref{s:assembly} and
$\mathcal A$ as the parameter set in the definition of
$G_D$. The extra power in the net size is harmless in
the cutoff estimates. For a grid cube $D$ let $\mathcal I_D$
be the set of indices $j$ for which $D_j$ meets its
double cube, using the fixed label change. The initial
fields there and the witnessing tests in $D$ use only
these indices. Moreover $\mathcal I_{D'}\subset \mathcal I_D$ for each child.
We choose the cutoff $\theta_D$ on $\mathcal A$ to depend
only on this projection.

In detail $G_D$ is a product of its projection onto
$\mathcal I_D$ with the full unused factors of $\mathcal A$.
Make two cutoffs by the net construction on the two
projections, using distances to the two factors in the
first Hilbert norm. Take each equal to one through $s_i$
and zero from $4s_i/3$ on, by decreasing the net mesh
by a fixed factor. Their product is one for $d_D\le s_i$
and zero for $d_D\ge 2s_i$ by orthogonality. The second
cutoff is identically one on $\mathcal A$.

All the other choices in preparing a cut can be fixed
by the cube and the finite word, using the same bumps,
matrix inverses and unique small corrections. An entry time
uses also the parent centre. Therefore on a retained chain
from the first level whose doubled parent lies in $B_j$,
the preparation and all subsequent replacements in
\eqref{e:backward} depend just on $\aaP_j$. This is true
in every finite truncation. The limit thus agrees exactly
on the common late region whenever this entry agrees.
Terminal uniqueness in \eqref{e:chars} gives the same
assertion for the normals. More generally the same argument
works at any retained label at positive distance from
all the cubes in which the two choices differ.

\subsubsection{Selection in the regular chart}
At zero input apply the averaging in Section~\ref{s:compact}
using $E_0\cap\bigcup_j B_j$ for both position maps.
It covers all but $O(\delta)$ of the root volume and
loses nothing to the strips. Use strict volume margins.
Keep as variable all cubes meeting these good geodesic
labels from the central box enlarged by one unit.
Freeze all other entries at zero and keep the original
indices in the norm. Every kept cube fits in
the chart with spare width. Indeed the terminal map back
to the graph has bounded first derivatives in labels and
the inverse of the insertion chart has derivative at most
$\exp(CR_1)$ by \eqref{e:reg-chart}. Continuing along
segments of length $O(e^{-R_1^2})$ thus costs less than
one in $z$. In particular the extra unit admits all
sufficiently small cubes accumulating at a net point
near any of these labels in the central box. Each such
cube contains positive volume of $E_0$ in its interior
$B_j$. Hence infinitely many cubes are kept. For these labels the intrinsic
histories also fit, by the additional travel of at most
$2C_0$ as in Section~\ref{s:ends}.

The union of the kept cubes has compact closure inside
the protected margins. On a smaller parameter ball these
inclusions persist, with the maps defined also on a fixed
neighbourhood of the closure. The volume requirements persist as
well. For the geodesic fraction it suffices first to take
a finite subcollection with the required volume at zero,
then preserve the finite tests there and use the uniform
tail estimate separately in each of these finitely many
cubes. We may take the compact retained population from
$E$ in the closure of the union of the kept $B_j$, and
use all protected candidates for intrinsic comparisons.
For the latter we can use the same volume argument.
Use the fixed central value of \eqref{e:mark} on the
smaller ball, possible by the initial time margins.
Complete the data on the torus in the common units of
Section~\ref{s:compact}. This proves the geometric
construction, leaving the unmarked comparison to be checked.

\subsection{Recovering a localized change}
Suppose two distinguished histories match as in
Theorem~\ref{t:recovery}, for labels in $E$. Its proof
through \eqref{e:moebius} applies here. At either
label the formal angle is now represented by the central
profile, possibly plus one term $x^5 w_j Q_{2j}$ in a
cube interior. Each representative is analytic in $x$
down to the lower face of that cube, with all transverse
jets. There the extra term is flat.

Continue the identity of angles with $x'$ given by
\eqref{e:moebius} towards decreasing $x$, using the
representatives just described. Both real angles are
strictly increasing in their own last coordinate, with
derivative bounded above and away from zero. Thus $x'$
decreases, stays bounded and cannot meet a pole. At
the first lower face reached, discard the flat term
on the side reaching it, on both sides if simultaneous.
The two remaining representatives have identical Taylor
series there after substitution. They are analytic across
that face, so the identity continues. This reasoning
works coefficient by coefficient for every finite
transverse jet. After at most two such operations we
reach zero on both sides with the central profiles.
As in Section~\ref{s:recovery}, the terms through degree
four force the labels to coincide and the entire
relabelling jet to be the identity.

At a common label in $B_j$ the density relation continues
to the lower face, where both densities equal the same
positive central density. Outside the interiors the
densities already have their central values. Thus the
scale is one. Inside $B_j$ equality of the original free
jets now gives equality of all four entries of $\aaP_j$
by division by $w_j$ and analyticity. In particular for
a self-map every matched history is fixed. The compact
comparison argument from \eqref{e:CMC} proves triviality
of the conformal group. The local exclusion of conformal
Killing fields in Theorem~\ref{t:rigidity} used only the
Wronskian and the finite estimates, so it is unchanged.

For two different choices we must find a matched history
in \emph{each} kept cube. On the comparison tori any
identification is arbitrarily close to identity in $C^1$
after shrinking the parameter ball. Indeed otherwise
a sequence approaching the central solution would have
a subsequence converging to a symmetry of that solution
by the isometry and connection equations, as in the
last part of Theorem~\ref{t:testing}. In the terminal
coordinates of the intrinsic histories it gives a map
$\phi$ close to identity in $C^1$ on a fixed neighbourhood
of all the kept cubes. Use the smooth extended flows
to the comparison surfaces, which are diffeomorphisms
onto their images there. Wherever the source and image
are both candidates the argument above gives $\phi(\xend)=\xend$.

Put $d=|\phi(c_j)-c_j|$. If $d\ge r_j/16$, take the
ball of radius $4d<r_0$ about $c_j$. Its half-radius
ball maps into it. Since the Jacobian is greater than
$1/2$, \eqref{e:centre-margin} at radius $4d$ leaves
a matched point in the half-radius ball, as
$0.03<1/8$. This is impossible for $\|D\phi-I\|<1/4$.
Thus $d<r_j/16$. Repeat the volume argument at radius
$r_j/2$ to obtain a match in $B_j$. This determines
$\aaP_j$ for every kept index.

\subsubsection{Local jets and the compact form}
For jet realization in a compact subset of $B_j$, divide
the prescribed input jets by $w_j$ in
Lemma~\ref{l:interpolation}. The additional logarithmic costs
are polynomial in the order by positivity and analyticity
there. In the correction of the momentum jets replace the
weight in the determinant by $cu_x w_j W_0$. The integration
below the lower face gives zero. The endpoints are bounded
away from that face. Thus the two test subintervals in the
first interval can be taken in its upper half, with $w_j$
bounded below. The same triangular proof and transverse
interpolation work, since the extra strip lies above all
endpoints. This gives Theorem~\ref{t:jets} locally with
the stated threshold.

Finally apply Theorem~\ref{t:prescribe-form} on one late
exit exactly as in Section~\ref{s:completion}. Its proof
works for \eqref{e:hilbert-sum} since the singular values
of inclusion decay exponentially in $j+|\beta|$ with only
polynomial multiplicities. The target \eqref{e:sum-form}
is continuous even at the weaker norm by the small
amplitudes. It is the integral of the incoming form over
the indicated labels. On the strips $\delta u=0$, so
their momentum corrections contribute no two-form.
Testing in a single entry at a time as after
\eqref{e:current} proves weak
nondegeneracy. The one exit change has no effect on the
continued regions beyond that finite level. Restrict
the ball again to retain the comparison margins at the
regular surface. A sufficiently small product of equal
open balls at the final analytic radius lies inside the
last Hilbert ball, continuously
by the summable weights. This gives all the asserted
choices and proves Theorem~\ref{t:independent}.

\subsubsection{Quasianalytic inputs}
Theorem~\ref{t:independent} holds also in $H_{\rho,\beta}$
for $0<\beta\le1$. In \eqref{e:hilbert-sum} the decay
between levels is now exponential in $j+W(|\nu|)$, so
the logarithm of the net size at mesh $e^{-s}$ is
$O((1+s)^5\ell(s)^{3\beta})$. The derivative bounds
\eqref{e:denjoy} suffice for the strip estimates and
polynomial interpolation as in Theorem~\ref{t:quasi}.
For recovery, on each compact interval above a lower face
inside the cube the weight is analytic in $x$ with
its transverse jets.
Use quasianalytic continuation there and take limits of
all derivatives at the face by smoothness. After discarding
the flat term the remaining representatives are
quasianalytic across the face, which is enough to continue
the identity. The final division by $w_j$ takes place
strictly inside $B_j$.

\subsection{Simultaneous observations across regions}

Localization changes the order of the quantifiers in
Theorem~\ref{t:exact}. A single spacetime can realize
infinitely many prescribed observations with the entire
angle field fixed. Finiteness is needed only within each
region.

\begin{corollary}\label{c:many-readings}
In Theorem~\ref{t:independent}, also with quasianalytic
inputs, one can choose the family so that at every member
there is a set of full retained volume in $\bigcup_j B_j$
with the following property. On its normals allow all observations with
$L>L_0(\xend)$, where the threshold is locally bounded
in this union. In each $B_j$ choose any finite list of
distinct such events, possibly with repetitions of the
observer, and any finite jet orders.

Every tuple in a product of neighbourhoods of the original
framed vacuum jets can be realized simultaneously, keeping
the selected terminal labels retained, their remaining
proper times fixed and the angle field unchanged everywhere.
In each region it suffices to add an entire function of
$y$ or of $z$ to any one of $P_{1j},Q_{1j},P_{2j}$.
The neighbourhoods may depend on the region and the list.
\end{corollary}

\begin{proof}
Before prescribing the compact form, introduce the additional
variables of Section~\ref{s:testing} only at grid cubes
whose doubled parent lies in some $B_j$, using the fixed
coordinate change. Group these variables as $u^{(j)}$ according
to that index, with the Hilbert direct sum norm.
As for $\theta_D$ above, choose $\chi_D$ using the two
projections so that on $\mathcal A$ it depends only on
$\aaP_j$. The prepared pair at such a cube already depends
only on this entry. The partition for the right inverses
in \eqref{e:local-input} can be chosen on this one factor
as well. Indeed use the compact closure of its projection
in the weaker norm where the cutoff can be nonzero,
using the same preparation there. The small factors on each
cube can be chosen separately as in that construction.
Thus the joint extension retains the asserted local
dependence, now on $(\aaP_j,u^{(j)})$.

For labels in a compact subset of $B_j$ every sufficiently
late doubled parent on their chains is inside $B_j$.
Take the threshold so that all the cuts used in
Theorem~\ref{t:fronts} have this property and the readings
are beyond the single cut used to prescribe the compact
form. This is possible locally uniformly by the grid
sizes and the time bounds at each fixed level.
The proof of that theorem now gives surjectivity
using $u^{(j)}$ alone within this region. In particular
the relative orientations at repeated readings are
determined by the later metric there.

Between two further levels of \eqref{e:hilbert-sum} use
the substitution \eqref{e:completion-choice} in each entry,
multiplying its right side by $e^{-b j}$ for the exponent
$b$ of the stronger level. This is a bounded map into
the direct sum by the uniform one-entry bound. In each
fixed entry the extra factor is nonzero, so the proof
with the square degrees in Section~\ref{s:choice} is
unchanged up to fixed constants. Prescribe the compact
form at one last stronger level as above.

For retention use the same relaxed thresholds as in
Section~\ref{s:choice}. On vertical lines inside $B_j$
the local weight is analytic. Every tested jet has the
same Gevrey bound in $x$ locally, by the quadratures.
The test losses for this entry follow from
Corollary~\ref{c:window}, with a fixed change of volume
normalization. The directions in \eqref{e:invisible}
still preserve all the tested jets after multiplication
by the weight, since they vanish to the required order
along the whole vertical. The strip lies above the
integration intervals. This proves part~(2) of
Theorem~\ref{t:exact} separately in each $B_j$,
using an exhaustion by compact subsets.

Take the union of the resulting full-measure sets.
The observation at each chosen label depends just on
the entry for its own region, with the discrete frame
choice made there. The parameter domain contains the
product of the allowed balls. We can therefore make
all the choices at once.
\end{proof}

\section{Spatial profiles of the Weyl tensor}\label{sec:field}

There are two ways to arrange a spatial measurement.
Observers can wait for the same numbered ending, or read
their instruments after the same elapsed proper time.
In the first experiment the continued fraction branch
already determines the shape of the profile. In the second
we have to locate the observers within their different
epochs.

\subsection{Recovering earlier eras from spatial derivatives}
\label{s:derivatives}

A single scalar profile gives another way of measuring the
information rate. Take the value of $S$ at the $n$th ending
on neighbouring normals. Invert the second function in
\eqref{e:events}, defining
\begin{equation}\label{e:reading-V}
   V_n=\Lambda^{-1}(\Re S)-1,\qquad
       \Lambda(u)=\frac{27u^2}{4(u^2-1)^3},\qquad 1<u<2 .
\end{equation}
Here $\Lambda$ decreases from infinity to one. These are smooth
readings in an open neighbourhood of each retained starting
point on $\Sigma$, using just a finite segment. Indeed the
transverse crossings persist and the remaining parts of that
segment have strict margins from the cuts in the complex plane
away from the crossings. Use the metric on $\Sigma$ for
differentiation. For calibration take the first such profile
and put
\begin{equation}\label{e:Dread}
           \mathcal D=\frac{\nabla V_1}{|\nabla V_1|^2},
           \qquad a=\mathcal D V_n,\qquad b=\mathcal D(\mathcal D V_n).
\end{equation}
The second derivative here includes the variation of the
calibrating vector field.

Both this observation and the one at fixed proper time
use the same arithmetic fact. Suppose a model reading $v$
is related to the angle by a fractional linear map
\[
          U=\frac{p_0+p_1v}{r_0+r_1v},\qquad
   p_1r_0-p_0r_1=\varepsilon=\pm1,\qquad
                    Q=(r_0+r_1v)^2 ,
\]
with integer coefficients, $v>0$, $r_i\ge0$ and
$\sqrt Q\ge m=\max(1,r_1)$. Let the calibrating field $D$
satisfy $|DU-1|+|D^2U|\le c$. For measured
$V,a,b$ differing from $v,Dv,D^2v$ at most by
\begin{equation}\label{e:reading-errors}
                   c/m^2,\qquad c\sqrt Q/m,\qquad cQ ,
\end{equation}
respectively, put $h=b/(2a^2)$. For sufficiently small
absolute $c$, $\operatorname{sign}a=\varepsilon$ and
$(r_0,r_1)$ is the unique primitive pair of nonnegative
integers $(i,j)$ in the strip
\begin{equation}\label{e:strip}
   0<i+jV\le2\sqrt{|a|},\qquad
   |j-h(i+jV)|\le1/(5\sqrt{|a|}).
\end{equation}
Indeed $v'=\varepsilon Q$ and $v''=2r_1 Q^{3/2}$ in $U$.
Thus $a=\varepsilon Q(1+O(c))$ and
$h=r_1/\sqrt Q+O(c/Q)$, since $(DU)^2$ cancels in the
ratio. The error from replacing $v$ by $V$ in the second
test is $O(c/\sqrt Q)$, so the true pair lies in the strip.
The change $(i,j)\mapsto(i+jV,j-h(i+jV))$ has determinant
one. Any two candidates therefore have integer determinant
of absolute value at most $4/5$.

\begin{theorem}\label{t:derivatives}
For the constructions with sufficiently large starting
scale, at every retained point the pair recovered by
\eqref{e:strip} from $V_n,a,b$ is
\begin{equation}\label{e:decode}
          (q_n,q_{n-1}),\qquad \operatorname{sign}a=(-1)^{n-1}.
\end{equation}
Thus the two profiles through second spatial order
determine $n$ and the entire record through that ending.
The conclusion holds under additional measurement errors
as in \eqref{e:reading-errors} with $m=\max(1,q_{n-1})$
and $Q=Q_n=(q_n+q_{n-1}t_n)^2$.
For each integer $k\ge1$ one has almost surely
\begin{equation}\label{e:Lyapunov}
              \lim_{n\to\infty}\frac1n\log\|\nabla^k V_n\|=k\hg .
\end{equation}
Jointly with \eqref{e:calibrated} in both senses of
Theorem~\ref{t:clock}, $G_*|\nabla V_n|/L_n$ has limiting law
given by $(1+st)(1+t)/(1+t-st)$ on the same square.
Its cluster interval is $[1,4]$ almost surely.
\end{theorem}

To recover the record for $0<s_n<1$, use
$s_n=[0;d_n,\ldots,d_2]$ from the denominator recursion.
The two finite expansions have opposite length parity, so
the sign gives the correct one. Reverse and put $d_1=1$ first.
Zero means the first ending, and one means the second ending
with $d_2=1$.

\begin{proof}
Use label coordinates on the graph of \eqref{e:mark}. Extend
$U$ by the smooth terminal map and take the local inverse
branch in \eqref{e:branch} for $t_n$ as a function of $U$.
For each fixed $k$ at the point,
\begin{equation}\label{e:Verr}
              |J^k(V_n-t_n)|\le\exp(-R_n/P(1+\log R_n)).
\end{equation}
For $k\le2$ this applies from the start, and for higher orders
at sufficiently late endings. In fact parameterize nearby
normals by their terminal labels in the auxiliary construction.
On an open neighbourhood of the retained finite segment the
coefficients are the true ones. In phase at the last curvature
pulse of the era, the scalar and its derivatives differ from
the model at the terminal label by $\eta$, using
\eqref{e:terminal-bounds} with derivatives and the differentiated
comparison in Section~\ref{s:weyl}. The phase derivative of
the imaginary part at the ending and $\Lambda'$ have moderate
reciprocals. Implicit differentiation of the two root equations,
actual and model, therefore preserves the small error at every
required order. For the model \eqref{e:reading-V} gives $t_n$.
The change back to launching labels has bounded derivatives,
moderate in the required low orders.

The coefficients of $\mathcal D$ and their first derivatives
are moderate at the initial scale. Indeed in computing this
quotient one can remove the constant normalization and multiply
the inverse graph metric by $e^{2\ell_3}$. The result is
$B_3\otimes B_3+O(\eta)$ with derivatives by the initial
gaps and small graph tilt. Moreover $|B_3 U|$ is bounded
below. The last dual on the free piece pulls back to a
multiple close to one of the original $\partial_x$ by
\eqref{e:label}, and $(u_1)_x$ is bounded below. The
coframe and terminal map errors are small. This proves the
assertion by \eqref{e:Verr} with $n=1$. Since $\mathcal D V_1=1$
and $t_1=U-1$ we get
\[
                 \mathcal D U=1+O(\delta),\qquad
                 \mathcal D^2 U=O(\delta)
\]
with arbitrarily small $\delta$ for large $R_1$.
The errors from \eqref{e:Verr} through two $\mathcal D$
derivatives multiplied by $Q_n$ are also smaller than
$\delta$, uniformly since $R_n=R_1 Q_n$. Apply
\eqref{e:strip} to \eqref{e:branch}, decreasing the
measurement constant to leave room for these errors.

Higher differentiation of the fractional linear inverse gives
\[
 \nabla^k V_n=k!(-1)^{(n-1)k}Q_n^k
       \left(\frac{s_n}{1+s_nt_n}\right)^{k-1}
       (\dd U)^{\otimes k}+O_{k,x}(Q_n^{k-1}).
\]
Every other partition uses fewer derivatives of the fractional
linear function. Since $s_n\ge1/(1+Cn^2)$ for $n\ge2$ and
$Q_n$ grows at least exponentially, the leading term dominates.
Use \eqref{e:width} and $Q_n w_n=(1+s_nt_n)^2/(1+s_n)$
to obtain \eqref{e:Lyapunov}. The formula at the proper time
scale follows by \eqref{e:clock} and $G_*=H_*/|\nabla U|$.
Its defining continuous function ranges from one to four on
the closed square.
\end{proof}

In the forward direction, with exact readings, the first
$\lfloor L_n/(1+\log L_n)^B\rfloor$ digits of $V_n$ after
the leading zero give the corresponding counts after era $n$
for all large $n$ with a fixed $B$. Indeed for an $l$-digit
forward interval the digit bounds and \eqref{e:ends} give
distance of $t_n$ from its ends at least
$\exp(-C(l+2)\log(n+l+2))$, by bounding its denominator by the
product of the digits increased by one. Since $L_n$ is comparable
to $R_n$ by \eqref{e:ending}, take $B$ large enough for
\eqref{e:Verr} to be much smaller. This extrapolation requires
much greater precision than recovery of the preceding eras.
See also the prediction result at passages in \cite{Prescribed}.

\subsection{Synchronizing the readings}

Let the observers all read $S$ after the same elapsed proper
time. Write $S_L$ for this field and use the bounded reading
$W_L=|S_L|/(1+|S_L|)$, with $L=\log(\tau_*/\tau)$ and
$\ell=\log L$. A universal spatial profile emerges at distances
of order $1/L$ on the initial surface. The scale is random at
a given era. At a given proper time it is fixed up to the
calibration $G_*$.

\begin{mainthm}[The common proper time law]\label{t:common}
On the population in Theorem~\ref{t:existence} the following
statements hold.
\begin{enumerate}
\item As $L\to\infty$, $S_L$ converges in law to the Kasner
value $27u^2(1+u)^2/[4(1+u+u^2)^3]$ with the probability
density \eqref{e:kasnerdensity} on $1<u<\infty$. In spatial
units $G_*/L$ the field $W_L$ has a limiting profile, stationary
and mixing in the direction of $\nabla U$ and constant in
the two tangential directions. Its joint evolution with
$\ell$ is given by the horocycle and geodesic flows on
the space of unimodular lattices in the plane
(Theorem~\ref{t:field}). The limits hold over any fixed
positive-volume subpopulation and also for Ces\`aro averages
in $\ell$ on almost every normal.
\item For radii $r_L\to0$ with $Lr_L\to0$, the oscillation
of $W_L$ on the retained initial ball tends to zero in
probability over its centre. For $Lr_L\to\infty$, the
distribution of $W_L$ in the ball converges weakly in
probability to its universal one-point law.
\item In the case $Lr_L\to\infty$, prescribe any unbounded
set of observation times and any such radii in advance.
The convergence holds at almost every fixed centre if and
only if
\begin{equation}\label{e:radius-test}
         \sum_{j\ge1}\ \sup_{j\le\log L<j+1}
                        \frac1{Lr_L}<\infty ,
\end{equation}
taking zero for empty intervals. In the divergent case
almost every centre has a sequence of times at which
$\sup_{\cK\cap B(x,r_L)}|S_L|\to0$, and another sequence
giving the universal law.
\end{enumerate}
\end{mainthm}

For example the borderline for $Lr_L=\ell(\log\ell)^\alpha$
with continuous observation is $\alpha=1$. Thus on scales much larger
than $1/L$ a whole neighbourhood can repeatedly approach
a flat Kasner regime, even though this has vanishing
probability at a fixed late time. Theorem~\ref{t:periodic}
gives all intermediate laws as well. We then reconstruct
the entire elapsed record from two spatial measurements,
at launch and at a common late time. Using the complex
signal and one time derivative permits observation even
at a crossing (Theorem~\ref{t:all-times}).

\subsection{Kasner epochs on the space of lattices}\label{s:lattice}

We turn to Theorem~\ref{t:common}. Take a reading of the Weyl
tensor on all the normals at one remaining proper time $\tau$.
There may be many passages between the last ending and this
reading. We need to locate the individual epochs within an era.
Throughout the lattice calculation use
\[
           L=\log(\tau_*/\tau),\qquad \ell=\log L,\qquad
           H_*=R_1F_\infty,\qquad G_*=H_*/|\nabla U| .
\]
The last two functions are positive and continuous on the
compact population by \eqref{e:affine}. The finite intercept
coefficients are continuous there by the strict margins on
every finite word, and the convergence is uniform. The formula
for $G_*$ extends the almost sure calibration of
Theorem~\ref{t:clock}.

The relation of the continued fraction coding to geodesics on
a modular surface is classical \cite{Series,MM}. Compare also
the renewal theorem of Sinai and Ulcigrai \cite{SU}. For the
physical readings we use a fundamental region whose two ends
are placed at the times of curvature passages.

\subsubsection{The region}
On the space $\mathcal X=SL(2,\mathbb R)/SL(2,\mathbb Z)$ of
unimodular lattices in the plane let $m$ be Haar probability.
Use the actions by left multiplication
\[
      a_r=\begin{pmatrix}e^{-r/2}&0\\0&e^{r/2}\end{pmatrix},
      \qquad h_z=\begin{pmatrix}1&0\\z&1\end{pmatrix}.
\]
Take a basis with columns
\begin{equation}\label{e:columns}
       v=\binom{a}{\epsilon b},\qquad
       w=\binom{\xi a}{-\epsilon u b},\qquad
       a=\frac1{b(u+\xi)},\quad
       u>1,\quad \xi,b>0,\quad \epsilon=\pm1 .
\end{equation}
The determinant is $-\epsilon$. Impose the inequalities
\begin{equation}\label{e:epoch}
  \begin{gathered}
       C_-<b^2<C_+,\qquad C_+=\frac{\xi+1/u}{u+\xi},\\
       (u+\xi)C_-=
       \begin{cases}
           (u+1-\xi)/(u(u+1)),&0<\xi\le1,\\
           \xi-u/(u+1),&\xi\ge1 .
       \end{cases}
  \end{gathered}
\end{equation}
We allow integral $\xi$, needed in Section~\ref{s:closed}. The reading of the lattice
is $u$. As $r$ increases, $a_r$ multiplies $b^2$ by $e^r$.
At $C_+$ make the change of basis
\begin{equation}\label{e:nextbasis}
 \begin{array}{c|c|c}
       &(v',w')&(u',\xi',b',\epsilon')\\ \hline
   u>2 &(v,w+v)&(u-1,\xi+1,b,\epsilon)\\
   1<u<2 &(w+v,v)&(1/(u-1),1/(1+\xi),(u-1)b,-\epsilon).
 \end{array}
\end{equation}
In each row $(b')^2$ is exactly the new $C_-$. The second
row ends an era.

\begin{lemma}\label{l:haar}
The strict charts \eqref{e:columns}--\eqref{e:epoch} give
unique representatives on an open set of full measure. In
each sign the probability element is
\begin{equation}\label{e:haar}
             \frac6{\pi^2}\frac{\dd u\,\dd\xi\,\dd b}{(u+\xi)^2 b}.
\end{equation}
\end{lemma}

\begin{proof}
First consider lattices with no nonzero point on either
coordinate axis. Order the successive minima of the absolute
second coordinate by increasing positive first coordinate.
Thus a new minimum is recorded at each vector with smaller
absolute second coordinate than all those with smaller positive
first coordinate. Both projections are dense, so these records
are infinite in both directions. On any compact subinterval of
positive first coordinates there are only finitely many, by
comparison with a record farther left. There are no ties.

For a record $v$ let $w_0$ be its predecessor. The rectangle
\[
             (-v_1,v_1)\times(-|(w_0)_2|,|(w_0)_2|)
\]
has no nonzero lattice point. The two second coordinates have
opposite signs since otherwise the difference would be inside.
Also $v_1|(w_0)_2|\le1$ by comparison of the half-size rectangle
with a fundamental region. Distinct points in its interior
cannot be lattice translates. Thus the absolute determinant is
a positive integer less than two. Conversely a basis of
\eqref{e:columns} with $0<\xi<1$ has the empty rectangle, by
checking integer combinations with like and unlike signs.
It gives precisely such a pair of records.

The next record is $w_0+d v$ with $d=\lfloor|(w_0)_2|/|v_2|\rfloor$
by the converse. The other bases of \eqref{e:columns} with
this $v$ are obtained by taking $w=w_0+kv$, $0\le k<d$.
Thus \eqref{e:nextbasis} runs over the entire list in order.
Towards one end $b\to\infty$ while $C_+\le1$. Towards the
other end $|v_2|,|(w_0)_2|\to0$ and at the start of an era
$b^2/C_-\le4|(w_0)_2|^2$. The consecutive time intervals
therefore cover the whole line apart from their endpoints.
The axis conditions and endpoint equalities are Haar null
in group coordinates. Strict representatives are unique even
on exceptional lattices admitting them, since a double
representation would persist on an open set.

The volume element before normalization on each sign is
\[
        \frac{|\dd v_1\,\dd v_2\,\dd w_1|}{v_1}
                     =\frac{\dd u\,\dd\xi\,\dd b}{(u+\xi)^2 b}.
\]
Indeed restrict Lebesgue measure on matrices by the determinant
and use \eqref{e:columns}. To normalize, group epochs into eras
starting with $t=1/u$, $s=\xi\in(0,1)$. Write
\[
       C(t,s)=\frac{1+t-st}{(1+t)(1+st)},\qquad
            (t',s')=(Tt,1/(\lfloor1/t\rfloor+s)).
\]
The first lower endpoint is $t^2 C(t,s)$ and the last upper
endpoint is $C(t',s')$. Throughout the era the measure
$\dd u\,\dd\xi/(u+\xi)^2$ is $\dd t\,\dd s/(1+st)^2$
on the corresponding domains. The total time of the era is
\[
               -2\log t+\log C(t',s')-\log C(t,s).
\]
The last two terms cancel in the integral by invariance of the
square measure. The integral of $\dd b/b$ gives half the
time. Summing both signs gives total mass $\hg\log 2=\pi^2/6$.
\end{proof}

The marginal density of $u$ is
\begin{equation}\label{e:kasnerdensity}
\begin{aligned}
  p(u)&=\frac6{\pi^2}\int_0^\infty
                     \log(C_+/C_-)\frac{\dd\xi}{(u+\xi)^2}\\
      &=\frac{12}{\pi^2}\left(\frac{u\log u}{u^2-1}
       +\frac{\log((u+1)/u)}{2u+1}
       -\frac{(u+1)\log(u+1)}{u(u+2)}\right),\qquad u>1 .
\end{aligned}
\end{equation}
For the last step integrate by parts. The logarithm vanishes
at zero and infinity and is continuous at one. Its derivative
is $(\xi+1/u)^{-1}$ plus $(u+1-\xi)^{-1}$ below one and
minus $(\xi-u/(u+1))^{-1}$ above one. Use partial fractions.
The density is asymptotic to $(12/\pi^2)(\log u)/u^2$ at
infinity. Sampling at fixed time weights each epoch by its
duration. Counting instead each passage with equal weight
gives infinite mass, as in the billiard description \cite{DL}.
Indeed the return measure at era starts has digit of infinite
mean and mean era time $\hg$.

\subsubsection{The clock of each passage}
Put $B^2=L/H_*(x)$ and form the lattice
\begin{equation}\label{e:physical-lattice}
       M_L(x)=a_{\log(L/H_*(x))}h_{U(x)}\mathbb Z^2
           =\{(q/B,B(qU-p)):p,q\in\mathbb Z\} .
\end{equation}
After the first $n\ge3$ eras take the epoch with $k$ preceding
passages of era $n+1$, $0\le k<d_{n+1}$. Use the vectors for
$(q_n,p_n)$ and $(q_{n-1}+kq_n,p_{n-1}+kp_n)$. The determinant
identity gives \eqref{e:columns} with
\begin{equation}\label{e:epoch-data}
 \begin{gathered}
         u=1/t_n-k,\quad \xi=s_n+k,\quad
         b^2=L/(H_*Q_{n+1}),\quad \epsilon=(-1)^{n-1},\\
                   Q_{n+1}=(q_n(u+k)+q_{n-1})^2 .
 \end{gathered}
\end{equation}
These bases run through \eqref{e:nextbasis} from a finite
initial pair. Their consecutive ranges of $L$ in
\eqref{e:epoch} cover all sufficiently late times except the
boundaries. The thresholds for each finite prefix are uniformly
bounded by \eqref{e:arith}.

In the vacuum metric let $L_-,L_+$ be the logarithmic clocks
at the two consecutive passages on either side of this epoch.
We claim
\begin{equation}\label{e:pass-clock}
              L_\pm=H_* Q_{n+1} C_\pm(u,\xi)
                        +O(P(1+\log Q_{n+1})).
\end{equation}
In fact the passage phase in \eqref{e:events} costs only a
polynomial in the logarithm of the scale. The same calculation
as for \eqref{e:ending} gives the depth sum for the upper
passage with $u$ from \eqref{e:epoch-data} and the actual
past parameter in \eqref{e:unshifted}. The latter differs
from $\xi$ by $O(q_n^{-2})$ by \eqref{e:past}. This costs
$O(R_{n+1}/q_n^2)$ in the clock, at most polynomial in
$1+\log Q_{n+1}$ for fixed $R_1$ by the digit bounds.
Use \eqref{e:nextbasis} for the lower passage. In particular
the relative errors go to zero uniformly by
$1/(u+1)^2\le C_-< C_+\le1$ and \eqref{e:arith}.
At an era change the ending and the corresponding passage
are within a polynomial in $\log L$ of one another in this
clock.

\subsubsection{Readings away from the passages}
Write
\begin{equation}\label{e:kasnerS}
    S_{\rm K}(u)=\frac{27u^2(1+u)^2}{4(1+u+u^2)^3},\qquad
                 W(M)=\frac{S_{\rm K}(u)}{1+S_{\rm K}(u)}
\end{equation}
for the Kasner value and its bounded version on lattices.
Use zero off the strict charts. At observations with distance
from every passage greater than $\sqrt L$ in the $L$ clock,
\begin{equation}\label{e:epoch-error}
       S_L(x)=S_{\rm K}(u)+O\!\left(\exp(-\sqrt L/P(1+\log L))\right)
\end{equation}
for the actual epoch parameter in \eqref{e:epoch-data}.
Indeed on the slab of a curvature hit $L$ lies between
$R/P$ and $RP$. Along the normal the derivative of $L$ in
coordinate time is $N/(w\tau)$ by Section~\ref{s:normals},
between $1/(RP)$ and $P/R$. The phase derivative at the limiting
label is $2u/R$. Thus the phase is at least $\sqrt L/P$
away from the passage phase, itself of size at most $P$.
Use the appropriate tail in \eqref{e:mu}. At a swap use
the unchanged Kasner spectrum. The same error holds with
any fixed number of spatial derivatives at sufficiently
late times, using the local branch of $U$ for $u$.
As in \eqref{e:Verr} the finite normal segments extend smoothly
to neighbouring starting points. The implicit time at fixed
proper length has moderate derivatives by \eqref{e:time},
and differentiation of the tails costs only moderate factors.

On compact subsets of the strict lattice charts both adjacent
boundaries are a fixed relative distance away. By
\eqref{e:pass-clock} the physical and lattice epochs therefore
agree there at all sufficiently large $L$, and
\eqref{e:epoch-error} applies. This comparison concerns values
at one common proper time, including in the long eras.

\subsection{A spatial field and two mixing flows}\label{s:horocycles}

In the lattice description a change in $\ell$ moves the
observation by the geodesic flow $a_r$. A small spatial
displacement at fixed $\ell$ moves it by the horocycle flow
$h_z$. We first give the equidistribution argument and then
derive the joint law of the two observations.

\subsubsection{Equidistribution}
For a compactly supported continuous test $\varphi$ and an
integrable weight $\rho$ on a fixed interval,
\begin{equation}\label{e:thickening}
    \int\varphi(a_r h_t M)\rho(t)\,\dd t\longrightarrow
            \int\varphi\,\dd m\int\rho(t)\,\dd t
                     \quad(r\to+\infty),
\end{equation}
uniformly for $M$ in compact sets and $\rho$ in compact sets
in $L^1$. Also $h_t\mathbb Z^2$ is generic for the forward
$a_r$ flow for almost every $t$.

Here are details using the $SL(2,\mathbb R)$ case of the
mixing theorem of Howe and Moore \cite{HM}. On the zero-mean
subspace of $L^2(m)$ the unitary operators converge weakly
to zero as the group elements leave compact sets. Indeed
factor the matrices by rotations and $a_r$. By strong
continuity and compactness of rotations it suffices to take
$r\to+\infty$. Any weak subsequential limit of translates of
a vector by $a_r$ is fixed by all $h_z$, since
$a_{-r}h_z a_r=h_{e^{-r}z}$. Such a vector is fixed also
by the positive diagonal group. Use for $c>0$
\[
   h_{(1/c-1)/v}
    \begin{pmatrix}1&v\\0&1\end{pmatrix} h_{(c-1)/v}
                 =\begin{pmatrix}c&v\\0&1/c\end{pmatrix}.
\]
The displacement of the vector tends in norm to zero
as $v\to0$, by the two outer invariances
and unitarity. Invariance under the upper unipotents follows
by diagonal contraction. This gives the entire group, so the
vector is constant by transitivity, for instance by smoothing
by convolution. It is therefore zero. This proves mixing of
both flows.

To get \eqref{e:thickening} take smooth weights and thicken
$h_t$ on the left by upper unipotent and diagonal parameters
near identity with smooth probability densities. These are
smooth product coordinates on an open subset of the group.
After application of $a_r$ the upper unipotent contracts and
the diagonal change remains small. Thus the test error is
uniformly small. For fixed thickening the initial densities
on $\mathcal X$ form a compact family in $L^2$ for $M$ in
a compact set. Locally lift $M$ to the group and periodize
the translated smooth densities, using only finitely many
translates in compact charts. Apply mixing uniformly by a
finite net, then let the thickening decrease. Approximation
by smooth weights and a finite net give the stated uniformity
for $L^1$ weights. The same product coordinates give the
genericity assertion by the ergodic theorem and Fubini for a
countable determining family of tests. Upper unipotent
contraction and invariance of time averages under fixed time
shifts remove the extra coordinates.

In particular the law of $M_L(x)$ tends to $m$, jointly with
$x$ with limiting product law. For constant $H_*$ this follows
from \eqref{e:thickening} and absolute continuity of $U$
under volume restricted to any measurable subset. Approximate
$\log H_*$ uniformly by simple functions, which changes the
lattice by uniformly small diagonal elements. This proves
the assertion and gives tightness since the limit has mass one.
The empirical law with Ces\`aro sampling of $\ell$ tends to
$m$ on almost every normal by genericity and absolute continuity.
The shift $-\log H_*(x)$ is fixed on the normal. Since the
strict charts have full measure,
\eqref{e:pass-clock}--\eqref{e:epoch-error} now give the
one-point law of Theorem~\ref{t:common} in both senses.

\subsubsection{The profile at the transition scale}
Use $E_x:\mathbb R^3\to T_x\Sigma$ orthonormal with first
axis along $\nabla U(x)$, chosen in local frames. Set
$W_L=0$ at omitted starting points. The following limit
includes joint observations at different proper times.
\begin{theorem}\label{t:field}
With either sampling in Theorem~\ref{t:common}, the fields
\begin{equation}\label{e:field}
   (r,z)\longmapsto
     W_{e^r L}\left(\exp_x^\Sigma(G_*(x) E_x z/L)\right)
       \quad\Longrightarrow\quad
   (r,z)\longmapsto W(a_r h_{z_1}M),\qquad M\sim m ,
\end{equation}
converge in law in local $L^1$, jointly with the restrictions
to finitely many fixed $r$ in spatial local $L^1$ and with
the central values at those times. The limit is independent
of $x$ under volume sampling. At $r=0$ the limiting profile
on the first axis determines $M$ already through second order
at the origin.
\end{theorem}

\begin{proof}
For the point $y$ in \eqref{e:field} when retained there is
an exact identity
\begin{equation}\label{e:displace}
     M_{e^r L}(y)=a_{r+\log(H_*(x)/H_*(y))}
              h_{L(U(y)-U(x))/H_*(x)}\,M_L(x).
\end{equation}
On bounded sets the multiplier tends uniformly to $a_r h_{z_1}$
by continuity of $H_*$ and the Taylor formula for $U$.
At density points of $\cK$ the missing offsets have measure
$o(1)$ in each bounded ball in $z$. This error tends also to
zero in probability over $x$ by bounded convergence.

For $m$-almost every $M$, almost every $(r,z)$ and also almost
every $z$ at the listed times give strict charts in the limit,
by invariance and Fubini. The finitely many central values
also have strict charts almost surely. The map from the lattice
to these limiting observations is continuous at such $M$ in the
stated spaces by bounded convergence. The same argument works
along any sequence of physical observations with $M_L(x)\to M$
and the omitted volumes tending to zero. Indeed off the omitted
offsets \eqref{e:displace} puts the lattices in compact subsets
of the strict charts eventually at each of the indicated
offsets, so \eqref{e:epoch-error} applies. For the integral
of the difference one can count the omitted offsets separately.
Restrict the limiting lattice to a compact set of these continuity
points of probability arbitrarily near one. A finite cover by
small neighbourhoods there gives the sequential estimates with
arbitrarily small error for large $L$ and small omitted volumes.
The union of these neighbourhoods has at least the same limiting
lower probability. This proves the convergence.

On a strict branch the reading at $h_z M$ near zero is
\begin{equation}\label{e:horocycle}
               u(z)=u-\frac{\epsilon z/b^2}
                                 {1+\epsilon z/[b^2(u+\xi)]}
\end{equation}
by \eqref{e:columns}. Hence $\epsilon=-\operatorname{sign}u'(0)$,
$b=|u'(0)|^{-1/2}$ and $\xi=2u'(0)^2/u''(0)-u$.
The function $S_{\rm K}$ decreases strictly from one to zero
with nonvanishing derivative for $u>1$. These derivatives
are therefore recovered from the bounded profile. Its
smooth germ at zero is fixed even by its local $L^1$ class.
\end{proof}

In particular at a single time the limiting spatial signal
is stationary and mixing in the first direction and constant
in the two tangent directions. The central temporal signal
is also stationary and mixing. Without the calibration $G_*$
in \eqref{e:field} the spatial argument in the limit is
$z_1/G_*(x)$.

\subsection{When one ball samples the limiting law}\label{s:excursions}

For radii $r_L\to0$ with $Lr_L\to0$, the oscillation of
$W_L$ on the retained ball tends to zero in probability
over the centre. Indeed the group elements in
\eqref{e:displace} at the same time tend to the identity
uniformly on these balls. Use compact subsets of the strict
charts and \eqref{e:epoch-error}. For $Lr_L\to\infty$ the
opposite conclusion about sampling the distribution requires
attention to the excursions of the lattice outside compact sets.

\begin{lemma}\label{l:expanding}
Denote the Euclidean shortest vector length by $\delta(M)$.
For $A\to\infty$, allowing $M$ to vary, the law of
$a_{\log A}h_z M$ for $z$ drawn from a fixed compactly
supported probability density tends to $m$ if and only if
\[
                         A\delta(M)^2\to\infty .
\]
\end{lemma}
\begin{proof}
If the product stays bounded on a subsequence, the transformed
shortest vector has uniformly bounded length and first component
tending uniformly to zero. This excludes convergence to $m$.
Indeed any convergent sequence of these lattices has a nonzero
vertical vector of bounded length in the limit. A small open
set about a lattice having no such vector is missed eventually.

For sufficiency, lattices with $\delta$ bounded below form
a compact set when we impose a closed lower bound. Complete
a shortest vector to a basis, reducing the other projection
onto it modulo its length. The perpendicular projection has
length $1/\delta$. Comparing with the shortest vector bounds
$\delta$ above and both basis vectors are bounded. Thus by
\eqref{e:thickening} we need consider only $\delta\to0$.

Write a shortest vector as $\delta(c,d)$ and first expand
by $A_0=\delta^{-2}$. After $a_{\log A_0} h_z$ the vector is
\[
                              (\delta^2 c,d+zc).
\]
On a fixed bounded interval, except on a set of length
$O(\eta)$ where $|d+zc|<\eta$, its length is bounded above
and below. Indeed for sufficiently small $|c|$ the exceptional
set is empty. The vector is primitive and all independent
vectors have length bounded below by the determinant.
Hence these intermediate lattices are in a compact set.
Partition the interval into pieces of length $1/A_0$,
omitting the end pieces and those meeting the exceptional
set. The length lost is $O(\eta+1/A_0)$. On each remaining
piece the intermediate lattices are $h_{[0,1]}M'$ with $M'$
in the compact set. Use \eqref{e:thickening} uniformly for
the remaining expansion $A/A_0=A\delta^2\to\infty$. First
use continuous probability densities, approximated by
constants on these pieces, then $L^1$ approximation and
$\eta\downarrow0$.
\end{proof}

At a density point of $\cK$ replace $H_*(y)$ by $H_*(x)$ in
\eqref{e:physical-lattice} for lattice tests on the ball.
This gives a uniformly small left diagonal change. By
\eqref{e:parabolic} the resulting law agrees up to $o(1)$
in total variation with that of
\[
     a_{\log A} h_{|\nabla U(x)|Z} M,\qquad
     A=\frac{Lr_L}{H_*(x)},\qquad
     M=a_{\log(1/r_L)}h_{U(x)}\mathbb Z^2 .
\]
If $Lr_L\to\infty$, Lemma~\ref{l:expanding} therefore gives
convergence of the original lattice law to $m$ exactly when
\begin{equation}\label{e:short}
    D(L,x)=\min_{(p,q)\in\mathbb Z^2\setminus\{0\}}
         L\big((q r_L)^2+(qU(x)-p)^2\big)\longrightarrow\infty .
\end{equation}
Indeed $A\delta(M)^2=D(L,x)/H_*(x)$. This suffices to give
the limiting law for $W_L$ in the ball by \eqref{e:epoch-error}
on compact subsets of the strict charts. Under volume sampling
of $x$ the intermediate $M$ tends in law to $m$ for any
deterministic $r_L\to0$ by \eqref{e:thickening}. Thus
\eqref{e:short} holds in probability. Every sequence has a
subsequence with \eqref{e:short} almost surely. This proves
the convergence in probability in Theorem~\ref{t:common}.

\subsubsection{An entire ball near a flat Kasner regime}
Suppose $D(L,x)\to0$ along a sequence. Then $M_L(y)$ escapes
to infinity uniformly for all retained $y$ in the ball, by
using the minimizing pair, the Lipschitz bound on $U$ and
the bounds on $H_*$. We claim
\begin{equation}\label{e:escape}
           \sup_{y\in\cK\cap B(x,r_L)} |S_L(y)|\longrightarrow0 .
\end{equation}
If a reading is within $\sqrt L$ of a passage in the $L$
clock, use the $u$ of this passage. The window lies inside
the curvature slab since the cuts are at least $R/P$ away
in this clock. If $u$ stays bounded, \eqref{e:pass-clock}
gives upper and positive lower bounds on $L/(H_*Q_{n+1})$
using $1/u^2\le C_+\le1$. Thus \eqref{e:epoch-data} supplies
a lattice vector $v$ with length bounded above and away from
zero, incompatible with escape by the determinant and
primitivity. So $u\to\infty$ and the curvature formula
\eqref{e:mu} gives $S_L=O(1/u^2)+o(1)$ throughout such a
window. Outside the windows use the incident $u$ of the next
passage. If bounded, $C_-\ge1/(u+1)^2$ and \eqref{e:pass-clock}
at both passages give the same contradiction. Thus $u\to\infty$
and \eqref{e:epoch-error} gives the claim there as well.
In both cases the normalized expansion eigenvalues approach
the flat Kasner triple and the normalized spatial bracket tends
to zero, by the equations in Section~\ref{s:limits}.

\subsubsection{The series test without a regularity assumption}
For any unbounded set of observation times and any fixed
radii with $r_L\to0$, $Lr_L\to\infty$, put
\[
       f_j=\inf_{j\le\log L<j+1} Lr_L ,
\]
with the infimum over observation times only. A bounded
value of $D(L,x)$ in this interval requires a nonzero
$q$, $|q|\le C e^{j/2}/f_j$ and $|qU-p|\le C e^{-j/2}$.
The union in $U$ has measure $O(1/f_j)$. Summability therefore
gives \eqref{e:short} almost surely.

The converse gives more information about the return to a
rational angle. When $\sum1/f_j=\infty$, choose one time
$L_j$ in each nonempty interval with $L_j r_{L_j}\le2f_j$.
Put
\[
        X_j=\sqrt{L_j},\qquad Y_j=1/(r_{L_j}X_j),
        \qquad m_j=Y_j/X_j .
\]
Discard indices with $Y_j<\sqrt{X_j}$ at summable cost.
For almost every $U$ the pairs
\begin{equation}\label{e:returns}
       (q/Y_j,\ X_j(qU-p)),\qquad q>0,\quad \gcd(p,q)=1 ,
\end{equation}
visit every open rectangle in $(0,\infty)\times\mathbb R$
infinitely often.

Indeed fix a bounded rectangle $I\times J$ away from the
vertical axis and work on the circle of $U$ modulo one.
The event $A_j$ is a disjoint union, for large $j$, of
intervals $p/q+J/(qX_j)$ with $q/Y_j\in I$. The reduced
centres are separated by at least $c/Y_j^2$, while the
lengths are comparable to $\Delta_j=1/(X_jY_j)$.
For each fixed arc $B$,
\[
          |A_j\cap B|/m_j\longrightarrow
                       6|I||J||B|/\pi^2 .
\]
Use the reduced-centre count in the proof of
\eqref{e:arc-bands}, now with weight $|J|/(qX_j)$.
The sum of $\varphi(q)/q$ for $q/Y_j\in I$ is
$(6/\pi^2+o(1))|I|Y_j$ by the same divisor formula.
The endpoint errors are negligible.

For $j<k$, coincidences of reduced centres contribute at
most $C Y_j^2\Delta_k$ if $Y_k\asymp Y_j$, hence at most
$C m_j X_j/X_k$, and nothing otherwise. For distinct
centres use the determinant count of \eqref{e:overlap-bands}
at distance $C(\Delta_j+\Delta_k)$. Multiply by the smaller
interval length and sum over denominators to find
\[
       |A_j\cap A_k|\le C(m_jm_k+m_j X_j/X_k).
\]
Thus $\sum_{j\le N}\one_{A_j}/\sum_{j\le N}m_j$ is bounded
in $L^2$, since $X_j/X_k\le e^{(1+j-k)/2}$. Its weak limit
is a positive constant by the arc calculation. On any
set missing all sufficiently late events from a given
index its integral tends to zero. Such sets are null.
Intersect over rational rectangles to prove \eqref{e:returns}.

In particular $D(L,x)$ has lower limit zero almost surely.
Use \eqref{e:escape}. A further sequence giving the universal
law exists almost surely by convergence in probability.
This completes Theorem~\ref{t:common}.

\subsection{All limiting distributions in large balls}\label{s:closed}

Even when the radius is much larger than $1/L$, the
observers in a ball can sample a distribution intermediate
between the universal law and the flat Kasner value.
The additional laws come from closed horocycles. A
single projected displacement determines the period.

Let $\omega_{\rm H}$ be the universal law of $S_{\rm K}(u)$
in Theorem~\ref{t:common}. Put $\omega_h=\delta_0$ for
$0\le h<1$. For $h>1$ let $\omega_h$ be the law of
$S_{\rm K}(u)$ for the following density on $u>1$,
\begin{equation}\label{e:periodic-law}
 p_h(u)=\sum_{\substack{i,j\ge1\\(i,j)=1}}
     \frac{2}{(iu+j)^2}\,
     \one_{\{C_-(u,j/i)<h^2/(iu+j)^2<C_+(u,j/i)\}} .
\end{equation}
Only $i,j\le h$ occur. For $1<h\le2$ the density is
simply $2/(1+u)^2$. Denote this law of $S_{\rm K}$ by
$\omega_{1+}$.

\begin{theorem}\label{t:periodic}
At any retained density point, for any $r_L\to0$ with
$Lr_L\to\infty$, the distribution of $S_L$ in the ball
tends weakly to $\omega_{\rm H}$ if and only if
\eqref{e:short} holds. Even convergence of the bounded
reading $W_L$ to its universal law suffices.

For a prescribed observation set and radii failing
\eqref{e:radius-test}, at almost every centre the full
set of subsequential laws of $S_L$ consists of
$\omega_{\rm H}$, all mixtures of $\delta_0$ and
$\omega_{1+}$, and
\begin{equation}\label{e:height-mixture}
      \mathbb E\,\omega_{|\alpha+\lambda Z|},
       \qquad \alpha,\lambda\ge0,\quad
                  (\alpha,\lambda)\ne(1,0),
\end{equation}
where $Z$ has density \eqref{e:parabolic}.
\end{theorem}

\begin{proof}
\emph{Closed horocycles.}
The lattices with primitive vertical vector $(0,h)$, $h>0$,
have bases
\[
                    (0,h),\qquad (1/h,h\theta),
                       \qquad \theta\in\mathbb R/\mathbb Z .
\]
The action $h_z$ translates $\theta$ by $z/h^2$. Suppose
$h>1$ and take $\theta$ uniform. Start with the two vectors
of first component $1/h$ straddling the horizontal axis.
Take the one with smaller absolute second component as $v$
and the other as $w$. Then $\xi=1$ and $u$ is the ratio
of the larger to the smaller absolute component, irrational
almost surely. The lower boundary in \eqref{e:epoch} is
$h=1$. As $h$ increases apply \eqref{e:nextbasis}. The first
components remain of the form $i/h,j/h$ for coprime positive
integers $i,j$, so $\xi=j/i$ and $b=h/(iu+j)$. At an upper
boundary
\begin{equation}\label{e:upper-height}
                   h^2=(iu+j)(j+i/u)\ge(i+j)^2 .
\end{equation}
The process reaches every finite height since $i+j$ increases.
Each boundary has probability zero for fixed $h>1$, as
\eqref{e:upper-height} is nonconstant in $u$ and each finite
change of $u$ is fractional linear. We allow integral $\xi$
in the strict charts, whose uniqueness still holds.

Conversely such a pair belongs to the lattice exactly when
\[
     i\theta\equiv\epsilon/(iu+j),\qquad
     j\theta\equiv-\epsilon u/(iu+j)\pmod1 .
\]
For each sign these equations have a unique solution modulo
one by coprimality, with $|\dd\theta/\dd u|=(iu+j)^{-2}$.
This gives \eqref{e:periodic-law} and the assertion up to
height two. Both first components in a strict chart are at
most one, since $(u+\xi)^2 C_-\ge\max(1,\xi^2)$ by
\eqref{e:epoch}. This gives the finite cutoff.

\emph{The distribution of heights.}
Consider a sequence along which $D(L,x)$ is bounded.
Take a minimizing pair $(p,q)$ in \eqref{e:short}, with
$q>0$ for large $L$. Write $B=\sqrt{L/H_*(x)}$,
$g=|\nabla U(x)|$. Passing to a subsequence, let
\begin{equation}\label{e:height-data}
       (\alpha_L,\lambda_L)
       =B\big(|qU(x)-p|,q g r_L\big)
                           \longrightarrow(\alpha,\lambda).
\end{equation}
First freeze $H_*$ at the centre. With
$\sigma=\operatorname{sign}(qU(x)-p)$ and
$Z_L=\sigma(U(y)-U(x))/(g r_L)$ the lattice at $y$
contains the primitive vector
\[
             (\sigma q/B,\ \alpha_L+\lambda_L Z_L).
\]
Its first component tends to zero since $Lr_L\to\infty$.

Unless both limits vanish, the pair of $Z_L$ and the
lattice converges to the following law. Draw $Z$, then
sample the closed horocycle of height $h=|\alpha+\lambda Z|$
uniformly. Indeed heights
near zero have arbitrarily small limiting probability.
Elsewhere the primitive vector lies in a compact annulus,
which gives tightness by the determinant bound. Any limit
retains this primitive vector in local lattice bases.
The joint limit is invariant under $h_z$ acting on the
lattice alone. In \eqref{e:displace} replace $Z_L$ by
$Z$ at cost $o(1)$ in total variation. Acting by $h_z$
then amounts to translating the argument of the lattice
by $\sigma z/(B^2g r_L)=o(1)$. This costs $o(1)$ in
$L^1$ for the density and $o(1)$ in the first coordinate.
Invariance for rational $z$ suffices to make the conditional
circle law uniform. Restoring $H_*$ changes the lattices
by a uniformly small diagonal factor.

\emph{The threshold at height one.}
Above height one the comparison on strict charts gives
$\omega_h$. To deal with the threshold itself, write
$(e,d)$ for the actual primitive vector after restoring
$H_*$, reversing it if necessary so $d\ge0$. We have
\begin{equation}\label{e:vertical-error}
 |e|+L^{-1/2}=o(\lambda_L),\qquad
       d=|\alpha_L+\lambda_L Z_L|+o(\lambda_L).
\end{equation}
Indeed $q\ge\sqrt L/P(1+\log L)$ by the digit bounds
and the best approximation inequality
$|qU-p|\ge1/(q_j+q_{j+1})$ for $q_j\le q<q_{j+1}$,
from the empty rectangle in Lemma~\ref{l:haar}.
Thus $r_L\le P/L$ and $\lambda_L\ge1/P$.
For any $A>0$ the oscillation of $H_*$ in this ball
is $O_A((1+\log L)^{-A})$. In \eqref{e:affine} stop at
the first $R\ge(1+\log L)^{2A+2}$. Then $\log R=O_A(\log\log L)$.
The finite coefficient has derivatives at most
$\exp(P(\log\log L))$ on a ball of radius
$\exp(-P(\log\log L))$ by
Section~\ref{s:slabs}, and the remaining tail satisfies
the required bound. The terminal label maps are smooth.
This proves \eqref{e:vertical-error}.

If $(1-d)/(|e|+L^{-1/2})\to+\infty$, the physical
reading tends to zero. Use the incident epoch within
$\sqrt L$ of a passage, as in \eqref{e:escape}, and the
current epoch elsewhere. A bounded $u$ would give bounded
columns $v,w$ with first components at most $1+O(L^{-1/2})$
by \eqref{e:pass-clock} and the lower boundary of the
chart. Their determinants with $(e,d)$ would be integers
of absolute value less than one, an impossibility.
Hence $u\to\infty$, giving the assertion as in the proof
of \eqref{e:escape}. This includes the case $\alpha=\lambda=0$.

Only $(\alpha,\lambda)=(1,0)$ can place positive mass
at height one. Take a further limit
$(\alpha_L-1)/\lambda_L\to t$ in the extended line.
For $Z<-t$ the preceding argument gives zero. For $Z>-t$
we claim the law is $\omega_{1+}$. Indeed in the limiting
lattice use the two straddling columns at height one.
Lift them to the converging lattices. Their difference
up to sign is exactly the primitive vector, by discreteness
in local bases. Thus
\[
               \xi=1+O(|e|),\qquad b=d/(1+u).
\]
Almost surely the limiting $u$ is finite and greater than
one. The excess over the lower boundary, in units of
$(1+u)^{-2}$, is $d^2-1+O(|e|)$, positive and much larger
than $L^{-1/2}$ by \eqref{e:vertical-error}. The upper
boundary stays separated by \eqref{e:upper-height}.
Thus these columns give the physical epoch as well by
\eqref{e:pass-clock}, and \eqref{e:epoch-error} applies.
The limiting $u$ has density $2/(1+u)^2$ by the uniform
circle law. All these comparisons apply along sequences
converging to the indicated full-measure sets of limiting
arguments, as in Theorem~\ref{t:field}.

\emph{Distinguishing and attaining the laws.}
At bounded heights the laws obtained either have an atom
at zero or give $u>v$ probability $O(1/v)$ by the finite
sum \eqref{e:periodic-law}. The Haar probability is of
order $(\log v)/v$ by \eqref{e:kasnerdensity}. Both
$S_{\rm K}$ and its bounded version distinguish these
tails. This proves necessity of \eqref{e:short}, and
sufficiency follows from Lemma~\ref{l:expanding}.

In the divergent case \eqref{e:returns} gives every pair
of limits in \eqref{e:height-data} by fixed rescalings
at $x$. The reduced pair giving the return is a minimizer
for large $L$, since two independent vectors with bounded
$D$ would have determinant $O(1/(Lr_L))$ in the integer
coordinates. All threshold mixtures occur by taking
$\alpha=1+t\lambda$ and then letting $\lambda\downarrow0$
in \eqref{e:height-mixture}, using closedness of the set
of subsequential laws. The universal law already occurs
by convergence in probability.
\end{proof}

\subsection{Two readings at fixed proper times}\label{s:snapshots}

The reconstruction of Section~\ref{s:derivatives} can be
performed with no crossing observations. Take two spatial
profiles of $\Re S$, the first at launch and the second after
the same elapsed proper time on all the normals. Apply the
inverse of $S_{\rm K}$ of \eqref{e:kasnerS} when the value
lies in $(0,1)$. Call the results $V_0,V_L^{\rm time}$ and set
\[
     D=\frac{\nabla V_0}{|\nabla V_0|^2},\qquad
     a=D V_L^{\rm time},\qquad b=D^2 V_L^{\rm time}.
\]

\begin{theorem}\label{t:snapshots}
Take $L$ sufficiently large and at distance greater than
$\sqrt L$ in this clock from every passage on the normal.
Let $n$ be the number of completed eras and $k$ the number
of passages so far in the current era. With $V=V_L^{\rm time}$
the recovered pair in \eqref{e:strip} is
\begin{equation}\label{e:snaprecover}
        (kq_n+q_{n-1},q_n),\qquad \operatorname{sign}a=(-1)^n.
\end{equation}
The conclusion holds under the errors \eqref{e:reading-errors}
with $m=q_n$ and $Q=Q_{n+1}$. The excluded windows have
finite length in $\ell$ on each retained normal and their
probability at a common $L$ tends to zero.
\end{theorem}

\begin{proof}
By \eqref{e:epoch-error} and the digit bounds, the second
reading agrees with $u$ in \eqref{e:epoch-data} through any
fixed order with error at most $\exp(-\sqrt L/P(1+\log L))$,
increasing $P$ after inversion. The margins from zero and one
and $|S_{\rm K}'|$ have inverse polynomial lower bounds in
$1+\log L$. The initial graph lies deep in a Kasner regime,
with a fixed compact range $1<u_1<2$. Thus $V_0-U$ is small
through second order in launching labels. The proof of
Theorem~\ref{t:derivatives} gives $DU=1+O(\delta)$,
$D^2U=O(\delta)$ with arbitrarily small $\delta$ at large
starting scale. The finite initial requirements here can
also be imposed in Section~\ref{s:tail}.

Apply \eqref{e:strip} to the inverse branch
\[
      U=\frac{p_n(u+k)+p_{n-1}}{q_n(u+k)+q_{n-1}},\qquad
                         L/P\le Q\le LP
\]
by \eqref{e:epoch-data} and \eqref{e:pass-clock}.
Divide the first entry of \eqref{e:snaprecover} by the
second to obtain $k+s_n$. Take its integer part for $k$
since $n\ge3$ at large $L$, then read the digits using
the parity of $n$ as in Section~\ref{s:derivatives}.
The windows in $\ell$ have lengths $O(L_p^{-1/2})$ at passage
times $L_p$, summable by the digit and growth bounds. At
a common $L$ use the limiting full measure of the strict
charts and \eqref{e:pass-clock}, as for \eqref{e:epoch-error}.
\end{proof}

For any fixed $j\ge1$ outside the windows,
\[
 \nabla^j V_L^{\rm time}=
       j!(-1)^{jn}Q^j(u+k+s_n)^{1-j}(\dd U)^{\otimes j}
                 +O_{x,j}(Q^{j-1}).
\]
This follows by further differentiation of the same fractional
linear formula. The logarithmic growth exponent relative to
$\log L$ is $j$. On applying the spatial scaling $G_* E_x/L$
of \eqref{e:field} the leading tensors are exactly the
derivatives at zero in \eqref{e:horocycle}, since
$b_{\rm lat}^2=L/(H_*Q)$ for the lattice parameter $b_{\rm lat}$.
Thus the convergence in Theorem~\ref{t:field} includes these
central spatial jets to every fixed order by the comparison on
compact subsets of strict charts. With exact readings the
continued fraction of $V_L^{\rm time}$ also predicts the
current and following counts through
$\lfloor\sqrt L/(1+\log L)^B\rfloor$ digits for a sufficiently
large fixed $B$, adding $k$ to the first digit. Use the
endpoint bound at the end of Section~\ref{s:derivatives}
with the error in \eqref{e:epoch-error}.

\subsubsection{Reading through a transition}

The complex Weyl eigenvalues carry a ratio whose modulus
is almost constant throughout a curvature transition.
This permits prediction also inside the passage windows.
In fact one event suffices, even if no observer through
it has been specified.

\begin{theorem}[Reconstruction at every late time]\label{t:all-times}
Use fixed units and put $X=\log(|\mathcal I|^{1/4})$.
At any sufficiently late event on a causal curve to a
retained end, the metric three-jet determines the number
of passages still to come before the next ending and
at least
\begin{equation}\label{e:forecast}
              \left\lfloor X/(1+\log X)^B\right\rfloor
\end{equation}
subsequent complete era lengths for a fixed $B$. The
prediction is common to all causal continuations through
the event to retained ends.

On a normal the same prediction uses only $S,\partial_L S$
and $L$, with $L$ also in place of $X$ in \eqref{e:forecast}.
Given in addition the spatial two-jets of $\Re S$ at launch
and of $S$ at this common proper time, using the launch
metric, one recovers the complete ordered list of passages
and endings up to and including the observation.
These assertions use exact readings.
\end{theorem}

\begin{proof}
Use the roots of \eqref{e:weyl-cubic} to form the three
pairwise ratios of moduli, with either choice of numerator
for each pair. For the logarithm $f$ of such a ratio
measure the rate
\[
          |\mathcal I|^{-1/4}
             \big|\g^{-1}(\dd f,\dd f)\big|^{1/2}
   \qquad\text{or, on a normal,}\qquad |\partial_L f| .
\]
Use smooth branches of the roots even at a tie of moduli.
The first expression requires only curvature and its first
derivative and is independent of orientation.

On a curvature slab the moduli up to common scale are,
in a suitable order,
\begin{equation}\label{e:read-pulse}
          1,\quad u,\quad y=(1+u^2-2u\tanh s)^{1/2}
\end{equation}
up to $\eta$. Here $u$ is the incident parameter at the
terminal label. By Sections~\ref{s:weyl} and \ref{s:ends}
the error estimate includes a time derivative and
$Ne_i f=O(\eta)$ for each spatial axis. The estimate
for the ratios also holds through two label derivatives
on the normal population, using the time change in
\eqref{e:epoch-error}. The first two entries have constant
ratio in the model. For the other two pairs the rates
up to $\eta$ are the same, namely
\[
        \frac{u\sech^2s}{y^2}
        \begin{cases}
          2u/(R N|\mathcal I|^{1/4}),&\text{for the metric jet},\\
          \dd s/\dd L,&\text{on the normal}.
        \end{cases}
\]
Indeed taking the square root of the absolute Lorentzian
square changes the absolute time component by at most the
spatial norm. Both coefficients of $\sech^2s$ are bounded
above and below by powers of $1+\log R$. Use
$1/P\le RN|\mathcal I|^{1/4}\le P$ by the Weyl bounds.
On swaps the model rates vanish.

We have $R/P\le X\le RP$ by the same bounds and the depth
estimates, and similarly for $L$ on normals. Choose $A$
large enough that the errors above are $o(\epsilon^3)$
for $\epsilon=\exp(-X/(1+\log X)^A)$, using $L$ instead
for normal readings. There are two cases.

\emph{Some rate exceeds $\epsilon$.}
There is a unique pair with rate below $\epsilon/2$.
Take $V$ to be its larger modulus divided by the smaller.
Then $V=u+O(\eta)$. Compare the remaining modulus with
the two of this pair. The passage has occurred precisely
if it is at most the larger, and the ending if it is at
most the smaller. These tests are exact by the tie
criterion and the order of crossings in Section~\ref{s:weyl}.
In the continued fraction of $V$ subtract one from the
integer part if the passage has occurred. If the ending
has also occurred, discard this now zero entry.

\emph{All rates are at most $\epsilon$.}
Take $V$ to be the middle modulus divided by the smallest.
On a curvature slab $\sech^2s\le P\epsilon$. The model is
then in a tail with strict ordering by inverse polynomial
margins. Formula \eqref{e:read-pulse} gives $u$ in the
incoming tail and $u-1$ or $1/(u-1)$ in the outgoing
tail up to $O(\sqrt\epsilon)$, also through second spatial
order on the normals. Indeed two label derivatives of the
tail error cost at most moderate factors. On a swap the
same ratio gives the Kasner parameter directly up to $\eta$.
Use the continued fraction of $V$ without any adjustment.

In either case the resulting list starts with the
remaining passage count followed by complete era lengths.
The endpoint estimate after Theorem~\ref{t:derivatives}
with $B>A+2$ ensures this through \eqref{e:forecast},
allowing for the first two entries. The construction
depends only on the stated readings, so gives the same
prediction for every indicated continuation.

For the elapsed record use $V$ before adjusting its
digits. Calibrate by $V_0$ and $D$ as above. Equations
\eqref{e:strip} and \eqref{e:snaprecover} recover the
counts on entering the transition in the first case and
the current counts in the second. In the first case
append exactly the crossings identified by the two
comparisons of moduli.
\end{proof}

\section{The view from a single event}\label{sec:sky}

For light in a homogeneous Bianchi~I universe, Fleury, Pitrou
and Uzan \cite{FPU} compute the Jacobi matrix along the
entire ray. For relations between billiard statistics and
angular patterns see \cite{Lecian}. Here a change in viewing
direction can change the entire sequence of eras seen by
the light ray.

At a single event of $\Sigma$, let a light ray run to the past
from each direction of the sky, with unit energy at launch.
On the ray one can read the invariant $S$ and the energy
$E_{\rm W}$ measured by the principal Weyl observer of
Section~\ref{s:weyl}. Denote by $s_1\ge s_2$ the two principal
lengths of the infinitesimal light beam per unit angular
displacement at the vertex. Its area per unit solid angle is
$s_1s_2$. For clocks use
\[
          K=\log(k_{\rm W}/k_*),\qquad
                    L_{\rm a}=\log(\lambda_*/\lambda),
\]
where $k_{\rm W}$ is the positive contraction of the principal
observer and $\lambda$ is remaining affine length. Use fixed
positive units.

\begin{mainthm}[Angular chaos and optical lengths]\label{t:sky}
The solutions can be taken with a compact set of observation
points of volume fraction greater than $1-\epsilon$. At each
point there is a compact set of directions of solid angle
fraction greater than $1-\epsilon$ with the following properties.
\begin{enumerate}
\item The rays run to ends of Theorem~\ref{t:existence}. The
initial parameter $U$ of their records is the restriction of a
smooth submersion on the sky. The rates \eqref{e:rates} and the laws of
Theorems~\ref{t:information}, \ref{t:tests} and
  \ref{t:finite-record} hold in angle
with clock $K$ at the endings. The field, sampling and series
laws of Theorem~\ref{t:common} hold with $L=K$ or $L=L_{\rm a}$
and the respective one-point laws of \eqref{e:tilted}.
\item In either clock the three numbers
\[
                  \frac1K(-\log s_1,-\log s_2,\log E_{\rm W})
\]
converge in law to the increasing rearrangement of a draw
from \eqref{e:universal} on the simplex. This holds on every
positive-area subpopulation and empirically in $\log L$ on
almost every retained ray. The same law describes the three
logarithmic lengths of an infinitesimal triad of comoving
normals at common remaining proper time.
\end{enumerate}
For any fixed $A>0$ one can impose the analogous conclusions
also for unit mass particles in a ball of spatial momenta
$|v|\le A$ at launch. In both cases one can vary position at
fixed components as well as components at fixed position, as in
Sections~\ref{s:phase}--\ref{s:simplex}.
\end{mainthm}

For example, on almost every retained ray the cluster set of
$-\log(s_1s_2)/L_{\rm a}$ is $[0,1/2]$, and that of
$\log E_{\rm W}/L_{\rm a}$ is $[1/4,1/2]$. The two are related
by the largest simplex coordinate. The instantaneous tidal
force in affine units and the rate of change of beam area
have their own joint law with the Weyl reading in
Theorem~\ref{t:beam}. Theorem~\ref{t:optical-extrema}
gives their full cluster set, including the extreme
values reached during a transition.

\subsection{From a light cone to the singularity}\label{s:phase}

We next show that the same spatial variation can be detected
from a single observation event. Positions and initial
directions now vary independently. The proof has two parts.
On a long regular interval we estimate the differential of
the geodesic flow in phase volume. On the infinite remaining
interval we obtain a smooth limiting map by excluding two
small sets of momenta at each hit.

Use the chart $z$ and metric in the regular units $\mu^2\g$
of Section~\ref{s:compact}. Write $\xx=Y(z)$ and keep $z$
constant on the vertical lines. Use spatial covectors $p$
in these coordinates on $t$ levels. The Hamiltonians for
null and unit timelike geodesics are respectively
\begin{equation}\label{e:ray-H}
 H_m=(m^2 n^2+|D^t p|^2)^{1/2},\qquad
 n=\mu N,\quad D=Y_z^{-1}N\Omega^{-1},\qquad m=0,1 .
\end{equation}
Thus $\dot z=(H_m)_p$, $\dot p=-(H_m)_z$ with a dot denoting
a $t$ derivative. At launch let $v$ be spatial momentum in the
orthonormal frame obtained from the ordered graph tangents by
Gram--Schmidt. Use $1\le|v|\le2$ for light for the moment,
and any fixed ball $|v|\le A$ for massive observers.

\subsubsection{An interval of small spatial variation}
Put $t_b=\max g+1$ on a fixed enlarged chart and $t_a=R_1^4$.
The entire chart from the graph to $t_a$ is in the nested
solution. Indeed take a retained normal starting in the
central box. Its displacement from its terminal label and the
label diameter of the entire chart are at most
$\eta_1=\exp(-R_1/P(1+\log R_1))$. Up to $t_a$ the original
tube width is at least $\exp(-P(1+\log R_1))$. Take spare
space for the travel of all rays in the calculation. All
estimates below are uniform for the fixed chart size and
bounded momentum range as $R_1$ is increased. The later cuts
of Section~\ref{s:strips} can all be taken after $t_a$.

Let $\omega=-\sum v_i(\xx_0)$ for the initial free velocities
at the insertion centre, $p_i^*$ its increasing Kasner triple.
As in the speed proof, with $k$ the matrix of $NK$ in the
triangular frame,
\[
        D_t=D((\tr k)I-\mathcal T(k)),\qquad n_t=n\tr k .
\]
The first two $z$ derivatives of $k$ are small of size $\eta_1$
by the moderate label bounds and \eqref{e:reg-chart}. At the
graph $D=\omega I+O(\eta_1)$, $n=\omega+O(\eta_1)$ through
two $z$ derivatives. Here and below $\eta_1$ allows enlargement
of its polynomial. The conversion of launch data $(z,v)$ to
$(z_b,p_b)$ at $t_b$ differs from identity by $o(1)$ in $C^1$.
Indeed the tilt and orthonormalization errors are small. Over
the subsequent time at most two, $n/\omega,D/\omega$ and
their inverses are bounded in these orders and the Hamiltonian
vector field with first derivatives is $O(1/R_1)$.
The conversion has bounded density tending uniformly to one.
On the annulus use the same estimates on a slightly larger
annulus for injectivity on nearby pairs, and uniform value
closeness on separated pairs.

The symmetric part of the coefficient on the right of $D$
is at most $-c/R_1$ through $t_b+c'R_1^2$ and remains negative
by the proof of \eqref{e:cone-integral}. Thus for $t_b\le t\le t_a$
\begin{equation}\label{e:ray-small}
   \|D\|_\infty+\|n\|_\infty
    \le\frac{C}{R_1}\exp[-c\min((t-t_b)/R_1,R_1)],
      \qquad |\partial_z^j(D,n)|\le\eta_1\quad (j=1,2).
\end{equation}
For the derivatives solve the same row equations with sources
bounded by $\eta_1$ successively. The time interval costs only
a power of $R_1$. We have $|\dot z|\le\|D\|$ and
$|\dot p|\le\eta_1(1+|p|)$. All trajectories stay in a fixed
larger chart and bounded range of momenta, away from zero for
light.

Define the Kasner comparison
\[
 H^*(s,v)=\left(m^2e^{-2s}+\sum_i e^{-2(1-p_i^*)s}v_i^2\right)^{1/2},
 \quad \phi(v)=\int_0^\infty H^*_v\,\dd s,\qquad
 J(v)=\int_0^\infty H^*_{vv}\,\dd s .
\]
On $|v_3|\ge\delta>0$ these integrals converge uniformly since
$H^*\ge\delta e^{-(1-p_3^*)s}$ and $p_3^*$ stays away from one.
For $m=1$ the matrix $J$ is positive definite. For $m=0$ it
has kernel $\mathbb R v$ and is positive definite on $v^\perp$.
Both lower bounds are uniform on the indicated compact sets
by using only $0\le s\le1$.

\begin{lemma}\label{l:shear}
For fixed $\delta$ on this range the actual flow at $t_a$
satisfies, with the derivative estimate in volume measure,
\begin{equation}\label{e:shear}
 (z_a,p_a)=(z+\phi(v),v)+o(1),\qquad
  \partial_{z,v}(z_a,p_a)
                   =\begin{pmatrix}I&J(v)\\0&I\end{pmatrix}+o(1).
\end{equation}
\end{lemma}
\begin{proof}
On each fixed interval of $s=\omega(t-t_b)$ the coefficients
of $H_m/\omega$ through two spatial derivatives converge to
those of $H^*$ in the sense of comparison with the given
initial triple. Indeed $k/\omega$ is close to $-\diag(p_i^*)$
and use the row equations. The same holds for the flow with
first derivatives by ordinary differential equations. The
tail of the speed bound after $s=S$ has integral at most
$C e^{-cS}+o(1)$ for fixed $S$, proving uniform convergence
of the values.

For derivatives it may be costly to differentiate the norm
in \eqref{e:ray-H} pointwise when $D$ is nearly singular.
Put $F=(mn,D^tp)$ and use the full Hessian
\[
     \nabla^2 H_m=B+C,\qquad
     B=(\nabla F)^t(\nabla^2|\cdot|)_F\nabla F\ge0,\qquad
                      C=\tfrac{F}{|F|}\cdot\nabla^2 F .
\]
Then $C_{pp}=0$, $C_{zp},C_{zz}=O(\eta_1)$. On fixed enlarged
rectangles of positions and balls of momenta or annuli the
divergence theorem in momenta and then positions gives
\[
 \int\tr B_{pp}\,\dd z\,\dd p\le C'\|D\|_\infty,\qquad
 \int\tr B_{zz}\,\dd z\,\dd p\le\eta_1 .
\]
Use $|\nabla_z H_m|\le\eta_1$ on the faces. The mixed block
has integral bounded by a constant times the geometric mean
by positivity and Cauchy--Schwarz. The flow since $t_b$
preserves phase volume. Integrating also in time gives
\[
   \iint_{t_b+S/\omega}^{t_a}
      |\nabla^2 H_m(t,z(t),p(t))|\,\dd t\,\dd z_{\rm in}\,\dd v
                                      \le C e^{-c S}+o(1).
\]
Outside arbitrarily small volume the integral along a ray is
arbitrarily small by taking $S$ large first. The variational
equation then makes the derivative of this tail close to the
identity. The first interval derivatives are bounded by the
comparison with $J$ uniformly in the truncation after $R_1$
is taken sufficiently large. This gives \eqref{e:shear}.
\end{proof}

\subsubsection{A canonical map to the end}
For $t\ge t_a$ factor
\begin{equation}\label{e:ray-factor}
 r=N e^{-\ell_3}=e^{\ell_1+\ell_2}/\alpha,\qquad
 \frac{H_m}r=\left(m^2\mu^2e^{2\ell_3}+
        |e^{\ell_3}\Omega^{-t}Y_z^{-t}p|^2\right)^{1/2}.
\end{equation}
The last three components use $Y_z^{-1}B_i$ paired with $p$
and multiplied by $e^{X+Y},e^X,1$ respectively in the root
notation \eqref{e:roots}. These factors and $e^{\ell_3}$ are
moderate through the available orders. Indeed the log lengths
are sorted up to $O(P)$ by the broken line comparison and
$\ell_3\le-T/P$, $T=\sqrt t$. The factor $r$ is small and
its derivatives are bounded by moderate multiples of $r$.
In the regular chart allow additionally $\exp(C_j R_1)$ at
each fixed order $j$ for $\mu,\Omega_g,Y_z^{-1}$ and derivatives
by \eqref{e:reg-chart} and the initial estimates.

Multiply $H_m$ by $\chi(t H_m/r)$, with a smooth cutoff zero
up to one and one from two onwards. Multiply also by fixed
cutoffs in the enlarged position and momentum ranges and by
the weights of Section~\ref{s:normals}, interpolating the
product to zero at the exterior. At a cut the weights and all
jets agree on the common support. In later applications use
the smooth filling of Section~\ref{s:tail} on the tubes before
taking this product. The auxiliary Hamiltonian is smooth
even at zero null momentum. Its derivatives of each fixed
order $j$ are bounded by
\[
                  \exp(C_j R_1+P_j(1+\log T))\eta(t)
\]
at sufficiently late times, from $t_a$ itself for orders up
to two. Indeed in the differentiated norm we have $H_m/r\ge1/t$
on the support that matters. The displayed bound is still
small since $T\ge R_1^2$.

This gives a smooth limit $(Z,p_\infty)$ of the Hamiltonian
flow, a symplectic diffeomorphism of the extended phase space
from any $t\ge t_a$. The first variations have integrable
coefficients and higher variations have integrable sources
by induction. The symplectic identity passes to the limit.
The map from $t$ differs from the identity in $C^1$ by
$\eta(t)$, giving invertibility also by contraction. From
$t_a$ this error is at most $\exp(-R_1^2/P(1+\log R_1))$.

Require that $\xend=Y(Z)$ be a retained terminal label and
for every slab along that label impose
\begin{equation}\label{e:ray-strips}
            |p_\infty\cdot Y_z(Z)^{-1}B_3^\pm(\xend)|\ge 1/R ,
\end{equation}
where the signs indicate the two free pieces at this hit.
All other compact range cutoffs are taken with room.
We check that the flow on such trajectories is the true
one. On every slab after $t_a$, also the one containing it,
replace the last two components inside \eqref{e:ray-factor}
by the model at $\xend$ and use terminal arguments $Z,p_\infty$.
This costs $\eta$ by the displacement estimates, absorbing
the factor $\exp(CR_1)$. At $Y,Z$ root transitions the last
dual vector is fixed by \eqref{e:changes}. At an $X$ exchange
it becomes $B_3^- - J_+F B_2$ with $B_2$ fixed. In this
model $e^{2X}=J_+^2 F(1-F)$ by \eqref{e:pulse}. Thus every
covector $a$ satisfies
\begin{equation}\label{e:swap-square}
 e^{2X}a(B_2)^2+a(B_3)^2
        =(1-F)a(B_3^-)^2+F a(B_3^+)^2 .
\end{equation}
Consequently $H_m/r\ge 1/(2R)>2/t$ with room by the scale
bounds. The positions lie inside the original tubes. Any
subsequent deletions are avoided by the terminal margin of
Section~\ref{s:ends}, since even the fillings obey the travel
bounds. The entire trajectory is physical, with agreement of
all derivatives on neighbourhoods of each finite segment.
In particular on a fixed solution
\begin{equation}\label{e:ray-energy}
               \log H_m=\log r+O(P(1+\log T)).
\end{equation}

\subsubsection{Volume and partial differentials}
Positions $Z$ corresponding to retained labels occupy an
arbitrarily large fraction of the regular box. Indeed the
map from launch to terminal positions for the normals in
density labels has derivative $I+O(\eta_1)$ near the compact
population. The determinant of $Y_z$ varies by relative
$O(\eta_1)$ in the entire box by \eqref{e:reg-chart} and the
bound on $V_g/V_g(0)$ for the spatial density. Allow the fixed
margin for total travel, choosing the box sufficiently large
first. All fractions can use coordinate volume to error $o(1)$.

At a retained position the two vector lengths in
\eqref{e:ray-strips} are at least one since the last component
of $B_3^\pm$ is one and $\|Y_z\|<1$. Each excluded strip of a
bounded momentum ball costs at most $C/R$. The sum over hits is
bounded by
\[
                  \frac C{R_1}
                   \sum_{j\ge1}(1+j)^2 4^{-\lfloor(j-1)/2\rfloor}
\]
by the digit bounds, with constants chosen before increasing
$R_1$. These tests are closed on the compact label set by
continuity on each finite prefix class. Phase volume is
preserved between $t_b$ and infinity, and launch conversion
has determinant tending to one. Thus the bad terminal positions
and momentum strips together cost arbitrarily little of the
original phase volume.

For light impose \eqref{e:ray-strips} with $4/R$ on the
annulus. Upon normalizing launch momentum to unit length,
the finite physical flows preserve positions and scale
momenta by the same factor. The thresholds still hold with
room. Hence the rescaled trajectories follow the auxiliary
flow as well. The complete position differentials scale by
the chain rule at each finite time and then by convergence.
Radial integration gives the corresponding volume conclusion
on the unit sky.

Finally Lemma~\ref{l:shear} and the terminal estimates give
in measure on $|v_3|\ge\delta$
\begin{equation}\label{e:angle-rank}
                         Z_z=I+o(1),\qquad Z_v=J(v)+o(1),
\end{equation}
restricting the latter to angular tangents for light. One
can discard $|v_3|<\delta$ and small angular caps about the
third axis at arbitrarily small cost. On the remaining ranges
the third coordinate tests $J$ nontrivially, uniformly, by
the lower bounds and for light the projection of the third
axis to $v^\perp$. On the other hand the gradient of
$U=u_1(Y(Z))$ in $Z$ is nonzero with normalized direction
tending uniformly to the third axis up to sign. Indeed use
$Y_z=\mu^{-1}\Omega_g^{-1}(I+O(\eta_1))$, the initial length
gaps and $B_3u_1$ bounded away from zero after the fixed
label change. Thus both partial differentials of $U$ are
nonzero. We may retain full rank of $Z_v$ and both tests on
compact sets with strict margins, excluding arbitrarily small
additional volume. The open extensions are given by the smooth
maps above. To get the section assertions in
Theorem~\ref{t:sky} start with losses smaller than a sufficiently
small multiple of $\epsilon^2$ and use Fubini and Markov,
then compact subsets. The change to the final constant units
does not affect the assertions.

\subsection{Light beams, energies and comoving lengths}\label{s:lengths}

We compute six readings supplied by the metric. These include
the lengths of a beam from a single event and the energy recorded
on it. Write
\[
    K=\log(k_{\rm W}/k_*),\qquad L_{\rm a}=\log(\lambda_*/\lambda)
\]
using any fixed positive units $k_*,\lambda_*$. One may also
take the total affine length of each trajectory for $\lambda_*$
on the compact sets of Section~\ref{s:phase}. It is continuous
there by finite-interval continuity and uniform tail estimates.
For light take launch energy one. Let $s_1\ge s_2$ be the
singular values of the Jacobi map from angular tangents with
their round metric to the screen. For massive rays take
$s_0\ge s_1\ge s_2$ from the initial momentum components to
the rest space, varying at fixed launch point. For comoving
normals instead vary the position on $\Sigma$ and use
$s_1\ge s_2\ge s_3$ for the singular values of the spatial
differential at fixed remaining proper time. All dimensional
quantities in logarithms use fixed units.

\begin{proposition}\label{p:lengths}
On the retained phase sets of Section~\ref{s:phase} put
$D=-\sum_i\ell_i$, $M=-\ell_3$ in the density slicing. The
Jacobi maps have full rank at all sufficiently late times and
\begin{equation}\label{e:length-clock}
 \begin{aligned}
        K&=D+O(P),& L_{\rm a}&=D+M+O(P),\\
        \log E_{\rm W}&=M+O(P),&
             \log s_i&=\ell_i+O(P),\qquad i=1,2 .
 \end{aligned}
\end{equation}
For massive rays $\log s_0=O(P)$. On the normal population
$\log s_i=\ell_i+O(P)$ for $1\le i\le3$. The bounds are
uniform with polynomial costs in $1+\log T$ on each solution.
\end{proposition}
\begin{proof}
Use \eqref{e:Hder}, $E=H_m/n$, \eqref{e:ray-energy} and
\eqref{e:energy-clock} for the clocks and energy. In particular
the uniform affine tails follow also from these estimates.
Let $Y_i$ be the variations of spatial position at fixed $t$
in the density labels, with unit input bases. They converge
with full limiting rank by \eqref{e:angle-rank}. The fixed-$t$
representatives differ by multiples of the tangent from the
affine Jacobi fields. These are orthogonal to the tangent by
the mass constraint and zero initial displacement.

For light the spatial momentum $\pi$ therefore annihilates
both $Y_i$. It tends to a nonzero limit. Thus in these labels
$Y_1\times Y_2=c\pi$ with $|c|$ bounded above and below away
from zero. The screen Gram matrix is the spatial Gram matrix.
By the minor identity for $\gamma^{-1}$,
\begin{equation}\label{e:beam}
  s_1s_2=V_\gamma E|c|\quad(m=0),\qquad
  s_0s_1s_2=V_\gamma E|\det Y|\quad(m=1)
\end{equation}
in consistent metric units. For the second formula project
to the rest space, using $\gamma+\pi\otimes\pi$ on the
spatial representatives. Both products are
$\exp(\ell_1+\ell_2+O(P))$.

The ordered singular values of the spatial coframe are
$\exp(\ell_i+O(P))$ by the moderate bounds on $C,C^{-1}$
and the ordering up to $O(P)$. Also $\ell_1\le P$.
Multiplication by a bounded matrix gives the upper bounds on
the null screen. For massive rays the additional bounded row
$\pi$ raises the index in each upper bound by at most one,
by restricting also to the kernel of this row. The product
identities now give all lower bounds.

For the normals the spatial differential at fixed $t$ converges
to an invertible map, and variations at fixed remaining proper
time are orthogonal by the Gauss lemma. Projection changes
spatial lengths by factors between one and $E=1+o(1)$.
This gives the three assertions there.
\end{proof}

\subsubsection{Changing the clock of the lattice}
We allow the interpolation
\[
               L=(1-\beta)K+\beta L_{\rm a},\qquad 0\le\beta\le1 .
\]
These clocks are strictly increasing. Use $\beta=0$ also for
the normal observations with $L=\log(\tau_*/\tau)=D+O(P)$.
Define $M_L$ as in \eqref{e:physical-lattice} with $H_*$ at
the terminal label. For $u,\xi$ in \eqref{e:columns} set
$D_u=1+u+u^2$, $p=(-u,1+u,u(1+u))/D_u$. On the interval
$C_-\le x\le C_+$ of \eqref{e:epoch} put
\begin{equation}\label{e:depths}
 \begin{gathered}
  d(x)=\frac{(0,1/u,\xi)}{u+\xi}+(x-C_+)p,\qquad
  m(x)=\max_j d_j(x),\\
  x_\beta=x+\beta m(x),\qquad C_\pm^\beta=C_\pm+\beta m(C_\pm).
 \end{gathered}
\end{equation}
The entries of $d$ sum to $x$. The interval is exactly where
they are nonnegative, since $d_1=0$ at the right and the larger
of the two zeros of $d_2,d_3$ is $C_-$. The map $x\mapsto x_\beta$
is strictly increasing with slopes between $2/3$ and two.

The meaning of $x$ is total depth in units $F_\infty R_{n+1}$
in \eqref{e:epoch-data}. Assign names to the axes by their
velocities before the next curvature collision. At that
collision \eqref{e:unshifted} gives the first vector in
\eqref{e:depths} up to $O(q_n^{-2})$ in these units. Moving
backwards, the rates of depth divided by their sum are $p$
with the permutations undone. Sort the depths at each time
to recover $-\ell_i$ in increasing order up to $O(P)$ after
restoring the scale. Indeed use \eqref{e:actual-line}, the
single-pulse formula, and $R_{n+1}/q_n^2\le P$ at fixed $R_1$.
If a pulse straddles the join, the two affine continuations
are within $O(P)$ for the part assigned to the other epoch.
Changing spatial position along a causal curve adds only the
error of \eqref{e:confined}. Thus in the new clock
\[
            L_\pm=H_*Q_{n+1}C_\pm^\beta+O(P).
\]
Passages and corresponding endings are still within $P$ of
one another. At distance greater than $\sqrt L$ from the
passages the phase separation is at least $\sqrt L/P$ as in
\eqref{e:epoch-error}, using $\dd L/\dd t$ of order $1/R$
up to polynomials by \eqref{e:energy-clock} and \eqref{e:Hder}.

Replace \eqref{e:epoch} by $C_-^\beta<b^2<C_+^\beta$. This
gives a fundamental region with the same Haar element
\eqref{e:haar}. Indeed at each join the two triples of depths
agree up to permutation and change of $R$ by \eqref{e:three}.
Thus \eqref{e:nextbasis} identifies the new endpoints too.
The covering argument is unchanged since the endpoints have
changed by factors in $[1,2]$. On a strict chart solve
$x_\beta=b^2$ and set
\begin{equation}\label{e:simplex}
                \rho_j=d_j(x)/x,\qquad y=\max_j\rho_j .
\end{equation}
Let $\rho_{(1)},\rho_{(2)},\rho_{(3)}$ be their increasing
rearrangement.

\begin{theorem}\label{t:beam}
For the indicated light and massive families one has the
joint limit in law at clock $L$
\begin{equation}\label{e:beam-law}
   \left(S,\frac{-\log s_1}K,\frac{-\log s_2}K,
                       \frac{\log E_{\rm W}}K\right)
      \Longrightarrow (S_{\rm K}(u),\rho_{(1)},\rho_{(2)},y)
\end{equation}
with the lattice drawn by Haar probability in the new charts.
For normals use $-\log s_3/K$ in place of the energy term.
For the noncomoving families use also $i=\arg\max_j\rho_j$.
Then, jointly, for $j,k$ the two remaining indices,
\begin{equation}\label{e:instant}
 \left(\lambda k_{\rm W}E_{\rm W},\
             \lambda^2\|\mathcal R\|,\
          \frac{\dd\log\mathcal A}{\dd\log\lambda}\right)
 \Longrightarrow
 \left(\frac1{1+p_i},\
       \frac{|p_i(p_j-p_k)|}{(1+p_i)^2},\
       \frac{1-p_i}{1+p_i}\right).
\end{equation}
Here $\|\cdot\|$ is operator norm and $\mathcal A$ is the
respective product in \eqref{e:beam}. The limits hold on any
positive-volume subpopulation of launch phases or of a retained
position or momentum section, and empirically in $\log L$ on
almost every such trajectory. The profile limit of
Theorem~\ref{t:field} holds with bounded continuous readings
of this list on the corresponding spaces.
\end{theorem}

\begin{proof}
On compact subsets of the strict charts the error in
\eqref{e:beam-law} as a function of $M_L$ tends uniformly
to zero by Proposition~\ref{p:lengths} and the passage and
depth comparisons above. For \eqref{e:instant} omit also the
null sets of ties in \eqref{e:simplex}. Then the gaps of
depths are of order $L$ on compact subsets. The direction is
asymptotically the spatial axis of largest depth up to sign.
Indeed the two smaller factors in \eqref{e:ray-factor} are
exponentially suppressed there, while $H_m/r\ge1/(2R)$.
All pulses are far away. These estimates persist on any
fixed subsequent interval of $s$ in Section~\ref{s:strength}
since this costs only bounded depth changes. The equations
there give $\dot Q/Q\to1+p_i$ and
$\|\mathcal R\|/Q^2\to |p_i(p_j-p_k)|$ uniformly on such
intervals. Thus $\lambda Q\to(1+p_i)^{-1}$ by the
uniform exponential majorant in \eqref{e:tail-energy}. In \eqref{e:beam} the log derivatives of $|c|$
and $|\det Y|$ in $s$ tend to zero. The terminal Hamiltonian
bounds give small time derivatives of the positions and
momenta and their first variations, with the fixed label
change on this solution. The other log derivatives, of
$V_\gamma$ and $E$, tend to $-1$ and $p_i$ respectively.
Use $\dd s/\dd\log\lambda=-\lambda Q$.

For each form of sampling the smooth submersion gives absolute
continuity of $U$ and $H_*$ is continuous on the retained
compact set. Equidistribution and the offset identity of
Section~\ref{s:horocycles} apply verbatim in these dimensions.
The omitted equalities are Haar null. This proves all the
convergences.
\end{proof}

\subsection{A common law for three logarithmic scales}
\label{s:simplex}

The Kasner exponent emphasized by the affine clock is the
one on the shortest spatial axis. Surprisingly the distribution
of the three lengths in logarithmic units is unaffected by
the change in clock.

\begin{proposition}\label{p:law}
In the open simplex $\rho_j>0$, $\sum\rho_j=1$ with axes
labelled by increasing Kasner exponent, the joint probability
in Theorem~\ref{t:beam} is
\begin{equation}\label{e:tilted}
   \frac6{\pi^2}
   \frac{D_u\,\dd u\,\dd\rho_1\,\dd\rho_2}
        {[(u+1)^2\rho_1+u^2\rho_2+\rho_3]^2}
                \frac{1+\beta p_i}{1+\beta\rho_i},
       \qquad i=\arg\max_j\rho_j,\quad u>1 .
\end{equation}
For every $\beta$ the ordered triple alone has the law of
the increasing rearrangement of a draw from
\begin{equation}\label{e:universal}
           \frac{\sqrt2}{\pi}
              (1-\rho_1^2-\rho_2^2-\rho_3^2)^{-3/2}
                                       \,\dd\rho_1\,\dd\rho_2 .
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{e:depths} and the Kasner identities,
$(\one-p)\cdot d=1/D_u$. Hence
\[
       x^{-1}=(u+1)^2\rho_1+u^2\rho_2+\rho_3,\qquad
       \frac1{u+\xi}=x((u+1)\rho_1+u\rho_2).
\]
These are global inverse formulas at each $u$. Indeed
$x^{-1}-u((u+1)\rho_1+u\rho_2)=(u+1)\rho_1+\rho_3>0$,
giving $\xi>0$. The identities determine $d$ on the line
\eqref{e:depths} and positivity places $x$ inside the interval.
The absolute Jacobian of $(1/(u+\xi),\log x)$ in
$(\rho_1,\rho_2)$ is $D_u x^2$. At fixed $\xi$,
$\dd\log x_\beta/\dd\log x=(1+\beta p_i)/(1+\beta\rho_i)$.
Use \eqref{e:haar} and sum both signs to get \eqref{e:tilted}.

Permute the three axes uniformly before forgetting their names.
The six permutations fill the Kasner circle with angular
coordinate $\theta$ satisfying $|\dd\theta|=\sqrt3\,\dd u/D_u$.
For $\beta=0$ the joint element becomes
\[
            \frac1{\sqrt3\,\pi^2}
             \frac{\dd\theta\,\dd\rho_1\,\dd\rho_2}{(1-p\cdot\rho)^2}.
\]
Write $p=\one/3+\sqrt{2/3}\,e$ with $e$ unit in the plane
of sum zero. With angular origin in direction $\rho-\one/3$
the denominator before squaring is $A-B\cos\theta$, where
$A=2/3$, $B=\sqrt{2/3}\,|\rho-\one/3|$. Differentiating
$\int_0^{2\pi}(A-B\cos\theta)^{-1}\dd\theta=2\pi/\sqrt{A^2-B^2}$
in $A,B$ gives \eqref{e:universal} and
$\mathbb E_0[p\mid\rho]=\rho$. Thus the extra factor in
\eqref{e:tilted} has conditional mean one for every $\beta$.
\end{proof}

For $y=\max\rho_j$ alone the density is
\[
   \frac6{\pi(1+3y)}
    \begin{cases}
     (3y-1)/((1-y)\sqrt{y(2-3y)}),&1/3<y<1/2,\\
     1/\sqrt{y(1-y)},&1/2<y<1 .
    \end{cases}
\]
Indeed fix the largest coordinate and integrate the two others
as $(1-y)/2\pm z$ for $2|z|<\min(3y-1,1-y)$, multiplying by
three. For example $\Pr(y>1/2)=(6/\pi)\arctan(1/2)$.

For almost every ray the last three entries of
\eqref{e:beam-law} have the whole closed ordered simplex as
their cluster set. The empirical law has full support there
and even at the transitions Proposition~\ref{p:lengths} and
$\ell_1\le P$ restrict every limit to that simplex. Hence
\begin{equation}\label{e:affine-ratios}
  \frac{-\log\mathcal A}{L_{\rm a}},\qquad
                           \frac{\log E_{\rm W}}{L_{\rm a}}
\end{equation}
have joint limiting law $((1-y)/(1+y),y/(1+y))$ and respective
cluster intervals $[0,1/2]$ and $[1/4,1/2]$. In particular the
area tends to zero even along subsequences with zero limiting
exponent.

\subsubsection{Angular resolution}
On any positive-area compact section of a retained sky use
solid angle and spherical distance. In Section~\ref{s:resolution}
the projection of a disk replaces that of a three-ball, so use
\[
 p(z)=\tfrac2\pi\sqrt{(1-z^2)_+},\qquad
                 \Psi(v)=\int_0^{\min(v,1)}p(z)\,\dd z .
\]
All applications of the projected density in
Section~\ref{sec:statistics} use only boundedness,
symmetry, positivity in the interior and $L^1$ continuity
under small dilations. Thus the information rate, the
transition window and the tests of Theorems~\ref{t:tests}
and \ref{t:finite-record} hold on the sky. For the ending
calibration with clock $K$
use the spherical gradient to form $G_*$. In the interpolated
clock the factor $A(t,s)$ of \eqref{e:clock} must be multiplied by
\[
                  1+\beta\,\frac{\max(s,(1-s)(1+t))}{1+t-st}.
\]
This follows from \eqref{e:depths} at $u=1+t$, $\xi=1/s-1$.
Use $H_*$ and $G_*=H_*/|\nabla U|$ as defined by the terminal
data when inserting this factor into the joint laws. On a ball
of massive momenta or in spatial sections use the original
projected density and the corresponding gradient.

The profile has units $G_*/L$ in all these cases. The proof
of the shrinking ball statements in Section~\ref{s:excursions}
applies with this change of clock. The endpoint bounds
in the escape argument change only by factors in $[1,2]$,
and the one-point law of $S$ is now the marginal of
\eqref{e:tilted} under $S_{\rm K}$. This completes
Theorem~\ref{t:sky}.

Theorem~\ref{t:periodic} also holds with the new marginal,
the appropriate projected density, and $C_\pm^\beta$ in
\eqref{e:periodic-law}. The height threshold is now
$h_*=\sqrt{1+\beta}$. Indeed for $i=j=1$ the lower
boundary is $h_*^2$ in squared height, since two depths
vanish at once. The successive upper boundaries become
\[
          (iu+j)(j+i/u+\beta\max(j,i/u)).
\]
They are nonconstant on each piece and at least $(i+j)^2$.
The finite sum still has $i,j\le h$, and the tilted Haar
density differs from the original by bounded factors
bounded away from zero.

For clarity, if $u$ stays bounded in the argument below
threshold, put $i=\det(v,(e,d))$, $j=\det(w,(e,d))$.
These are bounded nonnegative integers for small $e$.
If one vanishes, the primitive vector equals a column
up to sign. For $v$ vertical to within $|e|$ one has
$1/\xi=O(|e|)$ and for $w$ one has $\xi=O(|e|)$.
In either case the two boundaries give
$d^2=h_*^2+O(|e|+L^{-1/2})$. Otherwise
$\xi=j/i+O(|e|)$ and $d=b(iu+j)$. At $\xi=j/i$ the
lower boundary in squared height is $h_*^2$ for $i=j=1$
and at least four for the other pairs, by reversing one
change in \eqref{e:nextbasis}. These bounds exclude
$(h_*-d)/(|e|+L^{-1/2})\to+\infty$. The lift from above
at threshold uses the same two straddling columns and
the same uniform circle law.

\subsection{The largest tidal forces along a ray}\label{s:optical-extrema}

The distribution in \eqref{e:instant} misses some readings
that occur infinitely often. Write
\[
        Z=\lambda k_{\rm W}E_{\rm W},\qquad
        T_{\rm tid}=\lambda^2\|\mathcal R\|,\qquad
        A_{\rm opt}=\frac{\dd\log\mathcal A}{\dd\log\lambda}.
\]
In the limiting law the three are functions of just one
number. Indeed $p_j+p_k=1-p_i$, $p_jp_k=-p_i(1-p_i)$
give
\begin{equation}\label{e:optical-curve}
     \tfrac12\le Z\le\tfrac32,\qquad
     T_{\rm tid}=|1-Z|\sqrt{1-4(1-Z)^2}\le\tfrac14,\qquad
     A_{\rm opt}=2Z-1 .
\end{equation}
All $Z$ in this interval are in the support by
\eqref{e:tilted}. A curvature transition can produce more
than ten times this upper bound on the tidal force.

\begin{theorem}\label{t:optical-extrema}
On almost every light or massive trajectory in
Theorem~\ref{t:beam}, the separate cluster sets of
$Z,T_{\rm tid},A_{\rm opt}$ are respectively
\begin{equation}\label{e:optical-range}
          [1/2,13/8],\qquad
          [0,41^{5/2}/(1800\sqrt5)],\qquad [0,2] .
\end{equation}
Their joint cluster set is the closure of the following
two families.
\begin{enumerate}
\item Take any Kasner triple $p$ and a unit vector $v$
with $v_i=0$ for some $i$. Let $j,k$ be the other indices
and $D_a=p_a(1-p_a)$. Then
\begin{equation}\label{e:swap-readings}
 \begin{gathered}
 Z=\int_0^\infty\frac{e^{-r}\,\dd r}
             {\sqrt{v_j^2 e^{2p_j r}+v_k^2 e^{2p_k r}}},\\
 T_{\rm tid}=Z^2|D_i-v_k^2D_j-v_j^2D_k|,\qquad
 A_{\rm opt}=Z(1-p_jv_j^2-p_kv_k^2).
 \end{gathered}
\end{equation}
\item Take $1\le u<\infty$, $-1<y<1$, $D=u+1/u$,
$\nu\in\{u,1/u\}$ and $b=D+\nu$. Then
\begin{equation}\label{e:pulse-readings}
 \begin{gathered}
 Z=\mathfrak b_\nu(D,y)=\frac{(D-y)(b+2y)}{b^2-4},\qquad
 A_{\rm opt}=\frac{(D-\nu)(b+2y)}{b^2-4},\\
 T_{\rm tid}=\frac{(b+2y)^2}{(b^2-4)^2}\sqrt{b^2+9-6by}.
 \end{gathered}
\end{equation}
\end{enumerate}
The upper and lower bounds hold asymptotically on every
trajectory of these retained families.
\end{theorem}

\begin{proof}
The energy tends to infinity by \eqref{e:ray-energy} since
$\ell_3\le-\sqrt t/P$. Thus all normalized directions in
the limit calculation of Section~\ref{s:strength} are null.
For massive particles the longitudinal row and column of
$\mathcal R/Q^2$ tend to zero by the wedge argument there.
The derivative estimates for \eqref{e:beam} used in the proof
of Theorem~\ref{t:beam} apply also during the pulses. In
particular, by the energy equation, at all late times
\[
            A_{\rm opt}= Z(1-P_s(v,v))+o(1)
\]
with $v$ the spatial velocity and $P_s$ as in
Section~\ref{s:strength}.

At an $X$ exchange the first velocity component is
negligible by \eqref{e:ray-factor} and $Y\le-R/P$,
using $H_m/r\ge1/(2R)$ and the moderate factors.
The first axis is a Kasner eigenvector in the limit.
During either other transition the last spatial direction
dominates by the same argument with $X$ inactive.
Thus in a Kasner limit at most two components in a
suitable eigenbasis are nonzero. Equation~\eqref{e:axis-integral}
gives $Z$. In the screen basis along axis $i$ and
$v_k e_j-v_j e_k$ use the difference of the two electric
entries as in Section~\ref{s:ends}. This gives
\eqref{e:swap-readings}.

A nonzero limiting bracket requires a curvature pulse.
Use \eqref{e:tau-shape} with $y=\tanh z$. The dominant
axis is the one with greater depth at the hit, the axis
with $\nu=u$ for $u\xi>1$ and $\nu=1/u$ for $u\xi<1$ in
\eqref{e:unshifted}. Its entry of $P_s$ tends to
$(\nu-y)/(D-y)$, and \eqref{e:horizontal} gives $Z$.
For the screen of an axial ray in a diagonal complex Weyl
frame, the norm of the null tidal matrix at unit energy
is the modulus of the difference of the two transverse
Weyl eigenvalues. Indeed the diagonal and off-diagonal
components of the trace-free screen matrix are the
electric and magnetic differences up to signs, by the
spatial curvature identity in Section~\ref{s:ends} and
the definition of the magnetic part. In the notation of
Section~\ref{s:weyl} the difference for $W$ has magnitude
\[
       \frac{a^2}{4}|3(y-i\sqrt{1-y^2})-b| .
\]
Divide by $(Nk_{\rm W})^2\sim a^2(D-y)^2/4$ and multiply
by $Z^2$. This gives \eqref{e:pulse-readings}.

To see that the full list occurs, the incoming pairs
$(u,\xi)$ in \eqref{e:unshifted} accumulate almost surely
on every $u>1,\xi>0$. For the first hit in each era use
the dense square orbit of Section~\ref{s:resolution} and
\eqref{e:past}. For $\xi$ between $l$ and $l+1$ start
near $(u+l,\xi-l)$ and take $l$ subtractions. This allows
both orders of the last two depths at any $u$ and all
finite phases, giving the second family by continuity.

For the first family take distinct exponents. In the
open simplex of Proposition~\ref{p:law} choose the two
specified depths equal and larger than the third. The
inverse formulas there give an interior time of a flight
with this tie. Since the two slopes differ, the order
reverses on a short interval about that time, with both
depths still larger than the third. Approximate this
flight by the recurrent pairs just obtained. At both
ends of the interval the ray aligns with the deeper
axis. Throughout the interval the other eigenline has
negligible velocity projection and the eigenvalues of
$P_s$ remain separated. Indeed the exchange only rotates
the two eigenlines by Section~\ref{s:weyl}. By continuity
every intermediate squared projection occurs. Taking
limits gives \eqref{e:swap-readings}, including repeated
exponents by closure.

Finally in \eqref{e:swap-readings} we have $Z\le3/2$,
$0\le A_{\rm opt}\le2$ and $T_{\rm tid}\le25/16$ since
$-4/9\le D_a\le1/4$. In \eqref{e:pulse-readings} the
maximum of $Z$ occurs at $u=\sqrt3$, $\nu=1/u$,
$y=\sqrt3/4$ by \eqref{e:horizontal}. The area rate is at
most $x^2/(x^2-2x+2)\le2$ with $x=1/\nu$, by setting
$y=1$. For the tidal force maximize first in $y$ at
$(b^2+36)/(30b)$, allowing the interval to extend up
to the zero of the radicand. This gives
\[
         \frac{16(4b^2+9)^{5/2}}{225\sqrt5\,b^2(b^2-4)^2},
\]
decreasing in $b^2\ge8$ by logarithmic differentiation.
At $b^2=8$ the phase is admissible, with $u=\sqrt2$ and
$\nu=1/u$. The other endpoints in \eqref{e:optical-range}
already occur in \eqref{e:optical-curve}. Each reading is
continuous at late times, so all intermediate limits occur.
\end{proof}

\section{Particle horizons and the common record}\label{s:horizon}

Take the event $p_L(x)$ on the normal from $x$ at remaining
proper time $\tau_*e^{-L}$. Write $E_L(x)$ for the set of
$z\in\cK$ whose singular ends can be reached by a past
causal curve from $p_L(x)$. Thus $x\in E_L(x)$. Let $m_L$
be the length of the common prefix of all their records,
possibly infinite. There are two ways to measure the size of $E_L$.
Besides its volume we can measure its area among the
observers having exactly the same infinite record as $x$.
Use the conditional probability $\nu_u$ of $\nu$ on $U=u$,
given by normalizing $\dd\mathrm{area}/|\nabla U|$ there.

Carry $U$ along the normals. In the metric at common
remaining time $\tau$ let
\[
     \Delta_L=\tau|\nabla_\tau U|,\qquad A_L=-\log(s_1s_2),
\]
using the comoving lengths of Proposition~\ref{p:lengths}.
At density points the gradient is independent of the smooth
extension. Thus $\Delta_L$ measures the change in angle
over one remaining lifetime at unit spatial speed.

\begin{theorem}[The common record in a particle horizon]\label{t:horizon}
At almost every $x$ as $L\to\infty$,
\begin{align}
 -\log\nu(E_L(x))&=2L-\log L+O_x(\log\log L),\label{e:cone-volume}\\
 \log\frac{\operatorname{osc}_{E_L(x)}U}{\Delta_L}
   &=O_x(\log\log L),\label{e:cone-angle}\\
 -\log\nu_{U(x)}(E_L(x))&=2L-\log L+\log\Delta_L+O_x(\log\log L).
 \label{e:cone-section}
\end{align}
Thus the logarithm of the volume splits into contributions
across and along a level of $U$. Moreover
\begin{equation}\label{e:cone-width}
 \begin{aligned}
 -\log\nu(C_{m_L}(x))&=\log L_{m_L}(x)+O_x(1)
               =-\log\Delta_L+O_x(\log L),\\
 -\log\Delta_L&=A_L+O_x(P(1+\log L)).
 \end{aligned}
\end{equation}
In particular $\hg m_L/L$ has limiting law $1-y$
from Proposition~\ref{p:law}, both over any positive-volume
subpopulation and empirically in $\log L$. Its almost sure
cluster set is $[0,2/3]$.
\end{theorem}

Only $(1+o(1))\log L/\hg$ eras have been completed at
$p_L(x)$ almost surely, by \eqref{e:clock}. All the others
in the common prefix are still to come. How far this
agreement extends is controlled by the two largest lengths
of the comoving triad.

\subsection{Measuring a horizon across and along a level}
\begin{proof}[Proof of Theorem~\ref{t:horizon}]
Use terminal labels throughout, writing $\xend$ for the label
of $x$. Volume on the launch surface becomes a smooth positive
density restricted to the compact label set, and $U$ becomes
$u_1$. We first establish a transversality property of the
incoming data that persists through arbitrarily many changes
of frame.

\subsubsection*{The angle on the shortest axis}
At each free piece in the changed labels we have
\begin{equation}\label{e:angle-axis}
                           |B_3 u_1|\ge1/\mbd .
\end{equation}
Indeed the logarithmic tests in Section~\ref{s:selection}
bound its relative variation by a moderate factor in any
moderate direction of the independent jets. To find such
a direction, work at the end of a word of length at most
$n$, using the first applicable dyadic $n$. Parametrize the
null velocity density there by
$h_3=-(\vd)_1-(\vd)_2$ and the original angle $u_1$.
This parametrization and its inverse are moderate by
reversing the velocity reflections and using $h_3\ge1/(RP)$.
Keep the positions and $p_q$ fixed and set $\delta u_1=x-x_0$
at the level of jets about the point with last coordinate $x_0$.
Solve the linearized free momentum constraint for the
$x$ derivatives of $p_f,p_w,h_3$ with zero pure transverse
variations. Equation~\eqref{e:symbol-row} applies since the
last row is independent of the angle at fixed $h_3$.
Thus the variation is moderate through order $4n+30$ and
$\delta(B_3 u_1)=1$.

Reverse the word and the label change as in
Section~\ref{s:jets}. Subtract the spatial action
\eqref{e:shift} vanishing at the point and a shift of
intercept along the velocity to get a variation of the
independent incoming jets through $2n+10$. These operations
are moderate and \eqref{e:quadrature} recovers the required
momentum derivatives. The intercept shift has no effect on
the angle or coframe. The spatial action changes $B_3 u_1$
at the point by a moderate multiple of itself, since $u_1$
is a scalar and the last dual vector transforms by a factor
under \eqref{e:label}. Hence $1\le\mbd |B_3 u_1|$, as claimed.

\subsubsection*{The size of the past in a single spatial metric}
Write $t$ for the density time of the event and $T=\sqrt t$.
Here $P$ denotes a polynomial in $1+\log T$ or $1+\log L$.
Put $F=N\Omega^{-1}$ and measure distances in the labels
in the Riemannian metric $N^{-2}\gamma$ at time $t$, in
which the columns $F_i$ are orthonormal. Work in the original
tubes, using also the auxiliary filling of Section~\ref{s:tail}
when necessary. The bound in \eqref{e:cone-integral} has
integral at most $TP$ in $s$. On a path to a retained end
it applies at the label of each point back to time $t$, by
\eqref{e:confined} and the original tube margins. Hence
the distance travelled in the fixed metric is at most $TP$.
For a normal it is at most $\eta$ since its physical speed
is small. Thus $E_L(x)$ is inside the ball of radius $TP$
about $\xend$ in this metric. Conversely it contains every
retained label in the ball of radius
$r=T/P_0(1+\log T)$ for a sufficiently large polynomial $P_0$.
Indeed the event and the point of the other normal at $t+4r$
are at distance less than $2r$. Join them in $4r$ time units
by a path of speed below $3/4$ in the fixed metric. It is
timelike since $r\|\mathcal T(k)\|$ is as small as desired
throughout that interval. These paths stay inside the original
tubes by the small label speeds and the tube margins, including
across a cut. Even with the filling they avoid all deletions by
the terminal margin in Section~\ref{s:ends}.

These reachability sets have closed graph at finite times.
Indeed converging endpoints and initial events allow passage
to a causal limit on every bounded strip, by the uniform
speed bounds and the strict margins in Section~\ref{s:ends}.
The uniform tail bound \eqref{e:confined} gives the limiting
end. Thus the volumes and the common prefix lengths used
here are measurable.

\subsubsection*{Volume and area of the balls}
Evaluate $D,M$ of Proposition~\ref{p:lengths} at $(t,\xend)$
and put $B=D-M$. Moving to the point of the normal costs
only $\eta$. We have $D=L+O(\log L)$ by \eqref{e:time},
$B=A_L+O(P)$ and $B\ge L/P$. Form a chart centred at $\xend$
by successive flows of $F_1,F_2,F_3$ for times $z^1,z^2,z^3$
as in Section~\ref{s:limits}. On boxes of any fixed polynomial
size in $T$ the label displacements are still small. In the
$F$ frame the chart differential has the form
\[
              I+a e_{12}+b e_{13}+O(\eta),\qquad
                   |a|+|b|\le C |z| P/T .
\]
Indeed all brackets in that frame are small except the first
component of $[F_2,F_3]$, bounded by $P/T$ by
\eqref{e:directions}--\eqref{e:brackets} and \eqref{e:active}.
Keeping just this entry gives a shear in the transport
equations of Section~\ref{s:limits}. Its matrix and inverse
grow at most linearly in flow time, so the remaining terms
still give small errors by variation of constants.
Along a unit speed path the last two chart speeds are
bounded by two, and the first by $C(1+|z^3|P/T)$ since
the shear arises only during the third flow. Thus the
ball of radius $TP$ fits in a box of side $TP$ with a larger
polynomial. Balls of radii $r,3r$ contain and are contained
in boxes of comparable radii, increasing $P_0$ if needed.
The volume density in $z$ is comparable to
$|\det F|=e^{-2D}/\alpha^3$.

In the same boxes
\[
  \nabla_z u_1=e^{-B}(v_*+O(\eta)),\qquad
                         1/\mbd\le |v_*|\le\mbd ,
\]
with $v_*$ constant on the box. In fact the scaled components
$e^B F_i u_1$ vary by $\eta$ by the moderate label derivatives
in \eqref{e:directions}. The first component is small since
at least one of $X,Y$ is inactive, so the shear costs only
a small error. For the lower bound on the other two
components use \eqref{e:angle-axis} on either side of the
pulse and \eqref{e:swap-square} with $a=\dd u_1$ at
an $X$ exchange.

Put $b_*=e^{-B}|v_*|$, taking $v_*$ from the derivative
at zero. We have
\begin{equation}\label{e:angle-gradient}
               \Delta_L=\frac{\tau b_*}{\mu_c N}(1+O(\eta)).
\end{equation}
Indeed the inverse normal label map at fixed $t$ has
derivative $I+O(\eta)$, so the covector on that slice has
$F$ components of norm $b_*(1+O(\eta))$. Its spacetime
extension annihilates the normal geodesic tangent, which
has small physical tilt. Thus the spacetime norm in the
final units, equal to the length on the $\tau$ slice, gives
\eqref{e:angle-gradient}. In particular $-\log\Delta_L=A_L+O(P)$.

On balls of radii $r,3r$ the ambient volume and ambient
volume per unit angle at the central level are respectively
comparable to
\[
                 r^3e^{-2D},\qquad r^2e^{-2D}/b_* .
\]
For the latter, integrate along a coordinate of largest
slope. The level projects onto a disk of radius at least
$c r$ in the other coordinates by the nearly constant
gradient. In the large ball use $TP$ in place of $r$ for
upper bounds, valid at every level. The angle range there
has length at most $TP b_*$.

\subsubsection*{Differentiation on the shrinking balls}
In the $r$ balls the fraction of retained labels tends to
one almost everywhere, also in the central level for its
area per unit angle. The eccentricity in the original labels
can grow exponentially. We use monotonicity in time instead
of a bound on this eccentricity.

Indeed \eqref{e:cone-integral} gives
\[
       \|F(t)^{-1}F(s)\|r(s)\le r(t)\qquad (s\ge t)
\]
since $(\log r)'\le1/(2t)$. Thus an $r(s)$ ball meeting
an earlier $r(t)$ ball lies in the corresponding $3r(t)$
ball. The vertical comparison applies throughout the later
ball by the margins of the original tubes. For either
ambient measure, take the balls missing at least a fraction
$\delta>0$ of retained points at times beyond $t_0'$.
In the area argument fix the level and take centres only
on it. From a finite collection select disjoint balls in
order of increasing time. The triples cover the collection,
and their total measure is at most a constant times
$\delta^{-1}$ times the measure outside the retained set
within a shrinking neighbourhood of that compact set.
This tends to zero as $t_0'\to\infty$. The bound passes
to the union by openness and a countable subcover.
For joint measurability it suffices to test rational times
and fixed rational multiples of $r$ up to two. A bad ball
at any time lies in a slightly larger such ball of comparable
measure by local continuity of the metrics. Integrate the
section conclusion over the angle.

Consequently the volume of $E_L(x)$ and its normalized
conditional area are $T^3 e^{-2D}$ and $T^2 e^{-2D}/b_*$
respectively, up to factors between $1/P$ and $P$ with
constants allowed to depend on $x$. For the oscillation,
divide the volume lower bound by the upper bound per unit
angle. This gives $T b_*$ up to the same factors.
Now $T$, $\tau/N$ and $L$ differ only by such factors by
\eqref{e:time}, and $e^{-D}=\alpha N$. Using
\eqref{e:angle-gradient} gives
\eqref{e:cone-volume}--\eqref{e:cone-section}.

Finally, for $m=m_L$ the oscillation is at most $w_m$ and
at least $w_{m+1}/P(1+m)$ by \eqref{e:ends} and
\eqref{e:arith}, since some end leaves the next cylinder.
In particular $m=O(L)$ by Fibonacci growth. Consecutive
width ratios cost at most a polynomial in $1+m$. Apply
\eqref{e:mass} and \eqref{e:clock} to obtain
\eqref{e:cone-width}. Almost surely $\hg m_L=A_L+o(L)$
by \eqref{e:width}. The law and the cluster set now follow
from Theorem~\ref{t:beam} and Proposition~\ref{p:law}.
\end{proof}

\subsection{The shape seen at a common proper time}

The fluctuations in the size of the horizon have a simple
law when measured locally. For a Kasner triple $p$ with
$\max p_i<1$, let $\mathcal B_p$ be the convex body in
$\mathbb R^3$ with support function
\begin{equation}\label{e:kasner-body}
  H_p(b)=\int_0^\infty
             \left(\sum_j b_j^2 e^{-2(1-p_j)s}\right)^{1/2}\dd s .
\end{equation}
Its boundary is parametrized by the light rays of the
Kasner comparison in Section~\ref{s:phase}. Put
$V=\Vol_\Sigma(\cK)$ and $J_L=s_1s_2s_3$, and use the
density $f$ of the initial angles in \eqref{e:mass}.

\begin{proposition}\label{p:horizon}
Jointly with the normal readings in Theorem~\ref{t:beam},
in both senses of sampling,
\begin{equation}\label{e:cone-shape}
 \left(
   \frac{J_L V\nu(E_L)}{\tau^3},\
   \frac{\operatorname{osc}_{E_L}U}{2\Delta_L},\
   \frac{J_L V\Delta_L f(U)\nu_U(E_L)}{\tau^3}
 \right)
 \Longrightarrow
 \left(
    |\mathcal B_p|,\ \frac1{1-p_i},\
       |\mathcal B_p\cap\{z_i=0\}|_2
 \right),
\end{equation}
where $|\cdot|_2$ is area and $i=\arg\max\rho_j$ in
\eqref{e:tilted} with $\beta=0$. The middle limit has tail
probability asymptotic to $(6/\pi^2)(\log a)/\sqrt a$ at $a$.

In launch volume alone, for a positive calibration $c(x)$
specified below,
\begin{equation}\label{e:cone-tail}
   \frac{e^{2L}\nu(E_L(x))}{L c(x)}
       \ \Longrightarrow\ Y=(1-p\cdot\rho)|\mathcal B_p|,
    \qquad \Pr(Y>a)\sim\frac{12}{\pi^2}\sqrt{\frac{2\pi}{a}} .
\end{equation}
\end{proposition}

\begin{proof}
Consider a converging sequence of the lattices $M_L$ with
limit in a strict chart, with distinct depths. In the notation
of Theorem~\ref{t:horizon} we now have $T$ comparable to
$L$. Indeed nullness and \eqref{e:actual-line} give
\[
        2F_\infty t=D^2-\sum_j\ell_j^2+O(LP),
\]
and the limiting depth proportions are interior. The
scale $R$ is comparable to $L$ by \eqref{e:depths}, so
$\omega=-\tr k$ is of order $1/T$. The distances in time
to all collisions are at least $cT^2$ by the strict
inequalities on the epoch and the depths. For clock $s=\omega(t'-t)$ and spatial
coordinates $w=\omega z$ of the preceding proof, permute
the axes according to increasing Kasner exponent.
On compact boxes the light cones converge to those of
\eqref{e:kasnerlimit}. Use Section~\ref{s:limits} or the
row equation for $F$, with negligible initial brackets.
In the case of additional deletions this calculation uses
the auxiliary filling on the original tubes.

Up to $s=\sqrt T$ the bound in the fixed spatial metric
for the speed in these rescaled units decays at least as
$Ce^{-cs}$, since the exponents stay separated from one
throughout this part of the gap. The rest of the travel
tends to zero by \eqref{e:cone-integral}. These bounds
apply throughout the boxes of side $TP$ used above.
Likewise $\tau\sim\mu_c N/\omega$ by integration on bounded
$s$ intervals, exponential decay to $\sqrt T$ and
\eqref{e:time} for the remaining tail.

The displacements reachable in the limiting Kasner metric are
\[
      \int_0^\infty \diag(e^{-(1-p_j)s})a(s)\,\dd s,
                      \qquad |a(s)|\le1 .
\]
They form a compact convex set by weak star compactness,
with support function \eqref{e:kasner-body}
by pointwise maximization. The sets of reachable retained
labels in $w$ therefore lie inside any fixed enlargement
$(1+\delta)\mathcal B_p$ eventually and contain all retained
labels in $(1-\delta)\mathcal B_p$. For the inner inclusion,
a sufficiently long fixed interval already reaches this
smaller set with a strict speed margin by uniform convergence
of support functions and the interior ball. On this interval
the paths remain timelike after small corrections linear
in time at the endpoints, joining the initial event to the
other normal there. The terminal margin excludes any entry
into a deletion. The outer inclusion follows by integrating
the cone bounds on a fixed interval and then using the
uniform travel estimate on the tail.

In these coordinates the ambient densities and the angles
satisfy, uniformly on compact boxes,
\[
  \frac{J_L}{\tau^3}\frac{\dd\Vol_\Sigma}{\dd w}=1+o(1),
      \qquad \frac{u_1-u_1(\xend)}{\Delta_L}=\pm w_i+o_{C^1}(1).
\]
Indeed $J_L$ times the launch density in terminal labels
is $\mu_c^3 e^{-D}(1+o(1))$ by the normal label differential
and small tilt, and the chart Jacobian is
$N^3 e^D/\omega^3$ up to relative $o(1)$. For the angle use
\eqref{e:angle-gradient} and \eqref{e:angle-axis}. All other
directions are exponentially suppressed by the gaps in depth.

The differentiation argument above applies also with
$r=C T$ for each positive integer $C$ at times with
bracket coefficients of $F$ bounded by $1/T$ at the centre.
Indeed on these boxes the shear is bounded in terms of $C$
and the same volume and area comparisons apply. In the
rational time approximation allow the bound $2/T$.
All the strict chart sequences here have negligible brackets.
Thus almost surely the discarded points cost $o(1)$ in
both rescaled measures. The volume and central section
limits follow by letting $\delta\downarrow0$, using the
angle as a coordinate for the section. Both extreme values
are approached from the interior by positive-volume caps,
and $H_p(e_i)=1/(1-p_i)$. These arguments are uniform on
compact subsets of the indicated charts apart from the
discarded fractions, which also tend to zero in probability.
Equidistribution as in Section~\ref{s:horocycles} proves
\eqref{e:cone-shape}.

Only $i=3$ gives an unbounded middle entry, then equal to
$D_u=1+u+u^2$. In \eqref{e:tilted} the part with $i\ne3$
contributes $O(u^{-2})$ to the marginal density at large
$u$, since $\rho_1+\rho_2\ge1/2$ there. Integrate the leading
term of \eqref{e:kasnerdensity} from $u\sim\sqrt a$ to
infinity to obtain the tail.

For \eqref{e:cone-tail} write $j_\Sigma$ for the launch volume
density in terminal labels. Take
\[
           c(x)=\frac{j_\Sigma(\xend)\tau_*^2}
                    {\mu_c^2 V\alpha(\xend)F_\infty(\xend)} .
\]
On the same strict charts $J_L j_\Sigma\sim\mu_c^2\alpha\tau\omega$
and $L\omega\sim F_\infty/(1-p\cdot\rho)$ by
\eqref{e:depths} and the first identity in the proof of
Proposition~\ref{p:law}. This proves the asserted limit.

As $u\to\infty$, divide the third coordinate of $\mathcal B_p$
by $D_u$. The support function tends uniformly on unit vectors
to $|(b_1,b_2)|+|b_3|$. Indeed split \eqref{e:kasner-body}
at $s=\sqrt{D_u}$. The last component contributes negligibly
before this split and the first two negligibly afterwards.
Thus the rescaled body tends to the unit disk times $[-1,1]$
and $|\mathcal B_p|\sim2\pi D_u$. Put $r=\rho_1+\rho_2$.
Since
\[
         D_u(1-p\cdot\rho)=u^2r+O(ur+1),
\]
the tail event forces $u^2r\to\infty$, and there
$Y\sim2\pi u^2r$ uniformly. After integrating the split of
$r$ between the two entries, the density in \eqref{e:tilted}
is asymptotic to $6/(\pi^2u^2 r)$ on the same range.
Integrate over $0<r<1$ and $u>\sqrt{a/(2\pi r)}$, with
arbitrarily small relative changes in the threshold,
to get \eqref{e:cone-tail}.
\end{proof}

\subsection{Fluctuations in the number of common eras}

The field and the horizon use very different parts of the
same continued fraction. The field on the scale $1/L$
depends to high accuracy on a short initial string. The
number of eras common to the horizon tests the much longer
string whose intervals have width about $\Delta_L$.

For a Haar lattice $M$ put
\[
        b_M(r)=e^r(1-y(a_r M)),\qquad r\in\mathbb R ,
\]
using \eqref{e:simplex} with $\beta=0$. This function extends
continuously across changes of basis by \eqref{e:depths}.
On a piece with maximal depth along axis $i$ its derivative
with respect to $e^r$ is $1-p_i>0$.

\begin{theorem}\label{t:horizon-motion}
Under both samplings of Theorem~\ref{t:horizon} we have,
jointly with the field of Theorem~\ref{t:field},
\begin{equation}\label{e:cone-motion}
 \left(
       \frac{A_{e^rL}}L,\
       \frac{\hg m_{e^r L}-A_{e^r L}}{\sigma\sqrt{L/\hg}}
 \right)_{r\in\mathbb R}
  \ \Longrightarrow\
       \big(b_M(r),\,\mathsf B(b_M(r))\big)_{r\in\mathbb R},
\end{equation}
where $\mathsf B$ is a standard Brownian motion independent
of the lattice $M$ specifying the field. The convergence
is locally uniform in law, with linear interpolation of the
counts at integer values of their clock. This interpolation
has vanishing effect in the displayed units.
\end{theorem}

In particular, for a single observation the limiting fluctuation
in units $\sigma\sqrt{A_L/\hg}$ is standard normal independent
of the limiting spatial profile. The variance in units of
$\sqrt L$ depends on the same lattice as the profile.

\begin{proof}
We first prove the joint convergence of $(M_L,G_L)$ to
independent Haar and Brownian draws, with $G_L$ as in
\eqref{e:Brownian}. Begin with $H_*=1$ and Gauss probability
for $t_1$. Write $\mathcal F_q$ for the first $q$ digits and
take a bounded Lipschitz test $\psi$ on paths restricted to
$[0,R]$. Put $Y_L=\psi(G_L)-\mathbb E\psi(G_L)$. We have
\begin{equation}\label{e:cone-memory}
        \|\mathbb E(Y_L\mid\mathcal F_q)\|_1
                  \le C_\psi\sqrt{(q+1+\log L)/L},\qquad L\ge2 .
\end{equation}
Indeed erase the first $q+l$ increments, keeping those
times in the path at zero. By Lemma~\ref{l:Brownian} this
costs $O(\sqrt{(q+l)/L})$ in mean uniform distance, using
the sums in \eqref{e:width} with error $O(L^{-1/2})$.
The remaining increments depend only on $t_{q+l+1}$.
Conditional on $\mathcal F_q$, $t_q$ has uniformly bounded
Lipschitz density relative to $\gauss$ by \eqref{e:branch}.
Thus the remaining law differs from its unconditional law
in total variation by $O(\rho^l)$. Take $l$ a sufficiently
large multiple of $1+\log L$.

For a smooth compactly supported test $\varphi$ on
$\mathcal X$, $\varphi(M_L)$ can be read to error $O(1/L)$
from $\lceil(1+\log L)^2\rceil$ digits. Indeed the remaining
uncertainty in the horocycle parameter is at most $L w_q$
for $q$ digits, by \eqref{e:displace} and Fibonacci growth.
Thus \eqref{e:cone-memory} also gives the product limit
against any fixed cylinder weight, hence any integrable
weight by approximation. Use \eqref{e:thickening} and
Lemma~\ref{l:Brownian} for the marginals.

For empirical sampling put $X_L=\varphi(M_L)Y_L$, allowing
also $\varphi=1$. For $2\le L'\le L$ use
$q=\lceil 3+R L'/\hg+(1+\log L)^2\rceil$. Then $G_{L'}$ on
$[0,R]$ is $\mathcal F_q$ measurable. Both lattice tests
have $\mathcal F_q$ approximations of error $O(1/L)$.
Hence
\[
              |\mathbb E(X_{L'} X_L)|
                 \le C\sqrt{(L'+(1+\log L)^2)/L}.
\]
The average in $\log L$ up to $T$ has second moment $O(1/T)$.
Taking square integer $T$ and using boundedness in between
gives almost sure convergence to zero. Use countable
convergence determining tests on each compact time interval,
including tests of the marginals. Lemma~\ref{l:Brownian}
and the empirical Haar law now give the empirical product
limit. For general $H_*$ translate the lattice as in
Section~\ref{s:horocycles}, a fixed translation on each
history and approximable by simple choices in volume.
The argument of Theorem~\ref{t:field} therefore gives the
same joint convergence with the spatial field.

Finally $A_{e^r L}/L$ converges jointly to $b_M(r)$ at any
finite set of times by the strict chart calculation.
This holds locally uniformly. Indeed $-\ell_1-\ell_2$
along one normal is Lipschitz in the clock $L$ at late times. Its time
derivative has size $O(-\tr k)$, including the small
transport error, and $\tau k_{\rm W}$ is bounded by
\eqref{e:energy-clock}. The difference from $A_L$ is
$O(P)$ by Proposition~\ref{p:lengths}.

Let $m=m_{e^r L}$. Uniformly on compact $r$ intervals,
\[
      -\log w_{m+1}=A_{e^r L}+O_x(P(1+\log L))
\]
by \eqref{e:cone-width}, \eqref{e:mass} and the digit bound.
Over one integer step in the clock the nondecreasing count
changes by at most $O_x(P)$ by Fibonacci growth. Thus
interpolation is harmless. We have $\hg m/L-A_{e^r L}/L\to0$
locally uniformly almost surely by \eqref{e:width}.
The second path in \eqref{e:cone-motion} differs uniformly
on compact intervals from $-G_L(\hg m/L)$ by $o(1)$.
Composition at the limiting continuous paths gives
\eqref{e:cone-motion}, since a change of sign preserves
Brownian law.
\end{proof}

\subsection{The first era on which a horizon splits}\label{s:branching}

At the last common ending the observers in the horizon
have the same first $m_L$ era lengths. How much of the
interval allowed by this information do their angles fill?
Put
\[
      h_L=\tfrac12\operatorname{osc}_{E_L}U,\qquad m=m_L,\qquad
                          Z_L=\log\frac{w_m}{2h_L}.
\]
At almost every centre $0<h_L$ and $m<\infty$ eventually.
By \eqref{e:mass}, $\exp Z_L$ also measures
$\nu(C_m)/(2h_L f(U))$ up to a relative $o(1)$.

Use the invariant square $(t,s)$ of \eqref{e:calibrated},
its successor $(t',s')$ and $d=\lfloor 1/t\rfloor$. Put
\[
  r_d(s)=\frac{1+s}{(d+s)(d+s+1)},\quad
  H=-\log r_d(s),\quad
  B(t,s)=-\log\big(2\min(a_s(t),1-a_s(t))\big).
\]
Here $r_d$ is the ratio of child to parent width. In
the following law the square is weighted by a time interval
which can have zero length.

\begin{theorem}\label{t:branching}
Jointly with \eqref{e:cone-shape} and \eqref{e:cone-motion},
in both senses of sampling, $(t_m,s_m,Z_L)$ converges to a
triple $(t,s,z)$ independent of the lattice and Brownian
motion in \eqref{e:cone-motion}. Its law is
\begin{equation}\label{e:branch-law}
    \frac6{\pi^2}\frac{\dd t\,\dd s\,\dd z}{(1+st)^2},
    \qquad B(t,s)<z<H+B(t',s'),\qquad 0<t,s<1 .
\end{equation}
In particular
\begin{equation}\label{e:branch-tail}
     \Pr(e^z\le 2)=\frac{\log 2-1/2}{\hg},\qquad
     \Pr(e^z>a)\sim\frac{48(\sqrt2-1)}{\pi^2\sqrt a}.
\end{equation}

Draw a retained end $y$ within the horizon by normalized
launch volume. The conditional law given $x$ of the entire
string at $y$ starting at era $m+1$, encoded by $t_m(y)$,
converges jointly in law as a random probability measure
with the total variation metric. Its limit is the law of
\begin{equation}\label{e:branch-neighbour}
       a_s^{-1}\big(a_s(t)+\tfrac12 e^{-z}(1-p_i)v_i\big),
               \qquad v\ \text{uniform on }\mathcal B_p ,
\end{equation}
given the two limiting draws in \eqref{e:cone-motion}
and \eqref{e:branch-law}. Here $p,i$ are as in
Proposition~\ref{p:horizon}.
\end{theorem}

Thus the angles span at least half the available interval
in only about eight per cent of observations. The reciprocal
of the fraction spanned has infinite mean in the limit.

\begin{proof}
The spatial field uses the lattice orbit at time about
$\log L$. To locate the first possible disagreement we need
the same orbit at the much later time $-\log h_L$. We first
show that
\[
                    \widehat M_L=a_{\lambda_L}h_U\mathbb Z^2,
                      \qquad \lambda_L=-\log\Delta_L,
\]
has a Haar limit independent of $(M_L,G_L)$.

\subsubsection*{Sampling in volume}
Work in rectangular submersion coordinates. Fix the
transverse coordinates and use Lebesgue measure on $1<U<2$,
inserting the volume weight at the end. Put $b=L^{1/4}$.
Freeze $\lambda_L,H_*$ on each cylinder of depth $\lceil b\rceil$
that meets the retained set in this section, using values at
a retained point. The errors tend uniformly to zero. Indeed
$H_*$ is continuous there and the widths are exponentially
small in $b$. For $\lambda_L$ use \eqref{e:angle-gradient}.
At fixed $L$ the density time has moderate derivatives by
\eqref{e:time}. After division by $e^{\ell_1+\ell_2}$,
the components $F_j u_1$ and their first derivatives cost
moderate factors, with norm at least inverse moderate at
the centre by the proof of Theorem~\ref{t:horizon}. Thus
on this cylinder the logarithm varies by $o(1)$, using the
smooth tubes of inverse moderate radius. Here all moderate
bounds are of the form $\exp(P(1+\log L))$.
Freezing $U$ as well in $M_L$ costs $o(1)$ by
\eqref{e:displace}. Keep $U$ variable in $\widehat M_L$.

Denote the frozen time by $\lambda$, between $L/P$ and
$CL$. Stop at the first $n$ for which
$-\log w_n\ge\lambda-2b$. Use only stopping cylinders
meeting the retained set. On them $n=O(L)$ and
\[
                  b\le\lambda+\log w_n\le 2b
\]
by \eqref{e:arith}, since the overshoot is $O(\log L)$.
The stopping depth exceeds $\lceil b\rceil$ by the same
digit bound. Under uniform volume in the angle on this
whole cylinder the lattice at time $-\log w_n$ runs over
a horocycle segment of parameter length one in a compact
set. Indeed the two columns for $q_n,q_{n-1}$ are bounded
by \eqref{e:branch}. Hence \eqref{e:thickening} gives
uniform convergence to Haar probability at time $\lambda$.

To include $G_L$, omit the next $2k$ digits after the stop,
where $k=\lceil 6b\rceil$. More precisely, keep the path
through $w_n$, keep it constant during these $2k$ steps,
then add the normalized sums of $g_0$ starting at $t_{n+2k}$.
By \eqref{e:width} and \eqref{e:arith} this changes it
by $O(b\log L/\sqrt L)$ on retained points. A continuous
compactly supported lattice test at time $\lambda$ can be
read to uniform $o(1)$ from the digits through $n+k$
since the horocycle error is $O(e^{2b}2^{-k})$. Given these
digits the law of $t_{n+2k}$ under Lebesgue measure is
within $O(\rho^k)$ of $\gauss$ in total variation by
Section~\ref{s:gauss}. Thus the mean of any bounded
Lipschitz test of the modified path given these digits
depends only on the stopping cylinder up to $o(1)$.
Subtracting its Haar integral from the lattice test
consequently gives mean $o(1)$ against the path test and
the frozen first lattice on each whole stopping cylinder.

The actual variables have only been approximated on the
retained set. Sum first over the whole cylinders just used,
with any fixed bounded cylinder weight. Such weights
approximate the desired volume density, extended by zero,
in $L^1$. Use boundedness of all tests. Integrate in the
transverse coordinates. This proves the asserted independence
in volume.

\subsubsection*{Sampling on one normal}
In a short interval $0\le r\le c$ with $M_{e^rL}$ staying
in a compact subset of a strict chart of distinct depths,
\[
       \lambda_{e^rL}=\lambda_L+(1-p_i)(e^r-1)L+o(1)
\]
uniformly. Indeed this interval lies in a free gap with
the same shortest axis. In \eqref{e:angle-gradient}
$\tau/(\mu_cN)\sim1/\omega$ as in Proposition~\ref{p:horizon}.
The dominant component of $F_j u_1$ is, up to relative
$o(1)$, a constant times the exponential of the sum of
the other two free log lengths by \eqref{e:directions}
and \eqref{e:angle-axis}. Their rate is $-(1-p_i)\omega$,
and the change in $L$ equals $\omega$ times the change
in density time up to $o(1)$ by the same proper time estimate.

For almost every observer the orbit $a_v h_U\mathbb Z^2$
is generic. Thus the average of a continuous compactly
supported test of $\widehat M_{e^rL}$ over $0\le r\le c$
tends to its Haar integral on these intervals. In the affine expression
in $e^r$ the time range has length comparable to $L$ and
endpoints $O(L)$. Approximate the weight $\dd r=\dd(e^r)/e^r$
by steps and use genericity at the endpoints.
Averaging first over such windows changes the Ces\`aro
average in $\log L$ only by a vanishing boundary term.
Indeed start on a compact set of $(M_L,G_L)$ with strict
charts of distinct depths and arbitrarily high empirical
probability. Take $c>0$ small enough to keep the chart
strict and any given continuous test of these two variables
nearly constant on the window, using
$G_{e^rL}(s)=e^{-r/2}G_L(e^r s)$. The other starting points
cost arbitrarily little by boundedness. This proves the
independence also for empirical sampling.

\subsubsection*{The last common cylinder}
Replacing $\Delta_L$ by $h_L$ translates the second lattice
in the limit by $a_{\log(1-p_i)}$ by \eqref{e:cone-shape}.
Its conditional Haar law is unchanged. On this lattice
use successive records as in Lemma~\ref{l:haar}. Take
\eqref{e:columns} with $\xi=s$, $u=1/t$ and put
$e^z=1/(2a^2(1+s))$. On a physical lattice at this scale
the column pair of $q_n,q_{n-1}$ gives
$(t,s,z)=(t_n,s_n,\log(w_n/(2h_L)))$. The interval of
radius $h_L$ stays in the parent and leaves the child
precisely under the strict inequalities in \eqref{e:branch-law},
away from equalities. This is \eqref{e:ends}.

These inequalities select a unique pair almost surely.
Indeed in the list of successive records $z$ decreases
by $H$ at each step, and $z-B(t,s)$ is nonincreasing by
nesting of the intervals, or by the same branch formulas.
There is thus at most one strict change of sign.
Since $|\dd b/b|=|\dd z|/2$ at fixed $t,s$, the Haar
element \eqref{e:haar} summed over signs gives
\eqref{e:branch-law}. Its integral is one by invariance
of the square and $\mathbb E H=\hg$, since $s'=1/(d+s)$
and $H=-2\log s'+\log(1+s')-\log(1+s)$.

On a strict chart of this second lattice the selected
columns for nearby physical lattices do come from
convergents. One may translate by a bounded diagonal time
into the interior of \eqref{e:epoch} for this pair with
$0<s<1$, and use \eqref{e:epoch-data} and uniqueness.
By the cap argument in Proposition~\ref{p:horizon} the two
extremes about $U$ in units of $h_L$ tend to $-1,1$.
Thus the strict tests give exactly $n=m_L$. In the same
units the angle distribution in the horizon tends in
total variation to that of $(1-p_i)v_i$. Indeed in the
rescaled body the omitted volume tends to zero and the
projection converges in $C^1$ up to sign, so use the change
of variables of \eqref{e:parabolic} and symmetry.
Inverting \eqref{e:ends} gives \eqref{e:branch-neighbour}.
The density varies continuously in $L^1$ on strict charts
by this same argument. Restriction to compact subsets of
arbitrarily large limiting measure gives the joint limits.

Finally under the invariant square $a_s(t)$ is uniform
given $s$. Thus $B(t,s)$ is exponential of mean one.
Given $s,d$ the probability coordinate on the child is
again uniform, so $B(t',s')$ has this same law independently
of $H$. Subtracting the two endpoint distribution functions
in \eqref{e:branch-law} shows that $z$ is the sum of two
independent variables, a mean-one exponential and a
variable with density $\Pr(H>v)/\hg$ on $v>0$. This density
equals $1/\hg$ up to $\log 2$ since $r_d\le1/2$, giving
the first probability in \eqref{e:branch-tail}.
Given $s$ the digit probabilities are $r_d(s)$, so summing
from $d\sim\sqrt{1+s}\,e^{v/2}$ and integrating gives
\[
       \Pr(H>v)\sim e^{-v/2}\int_0^1\frac{\dd s}{\sqrt{1+s}\log2}
             =\frac{2(\sqrt2-1)}{\log2}e^{-v/2}.
\]
Integration and convolution with the exponential give
\eqref{e:branch-tail}.
\end{proof}

\section{Long eras and rare curvature pulses}\label{sec:signal}

\label{s:signals}
The limit at a common proper time has real speciality index.
What happens to the imaginary part? In the complex plane
each curvature transition traces a pulse \cite{Bini}. A long
era gives two signals. There is a high, narrow peak just
\emph{before} the era begins. During the era itself there are
many low pulses. We will see both in integrals against the
physical clock. In particular the small time gap between a
passage and the ending that follows it predicts the size of
both contributions.

Use $L=\log(\tau_*/\tau)$ on a normal, and
$L=(1-\beta)K+\beta L_{\rm a}$, $0\le\beta\le1$, on the light
and massive trajectories of Theorem~\ref{t:beam}. In coefficients
involving $\beta$ take $\beta=0$ for normals. For each
$p>0$ we study the integral of $|\Im S|^p\,\dd L$. Powers refer
to the dimensionless ratio \eqref{e:readings}. Its largest peaks
occur near a zero of the denominator of the normalized model.

\subsection{The clock during a pulse}
Write $w$ for the shifted phase $s$ in \eqref{e:mu}, so that
$z=w+\log((u+1)/(u-1))$. Use the model at the terminal label,
and write $\mathcal S_u(w)$ for $S_0$ there. Let $w_p,w_e$
denote the two phases in \eqref{e:events} when there is an
ending. To fix a model clock only its derivative is needed.
Put
\[
 A=u+1/u,\qquad n(z)=\sqrt{\cosh z}\,e^{-Az/2},\qquad
 h(z)=-n'(z)/n(z)=(A-\tanh z)/2 .
\]
For the incoming parameters $u,\xi$ of \eqref{e:unshifted} put
$\nu=u$ if $u\xi>1$ and $\nu=1/u$ otherwise. Define
\begin{equation}\label{e:pulse-clocks}
 \begin{aligned}
 D_{\rm n}&=-\log\int_z^\infty n(y)\,\dd y,&
 D_K&=\log(h(z)/n(z)),\\
 D_{\rm a}&=-\log\int_z^\infty\cosh y\,e^{-(A+\nu)y/2}\,\dd y,&
 D&=\begin{cases}
 D_{\rm n}&\text{on normals},\\
 (1-\beta)D_K+\beta D_{\rm a}&\text{on rays}.
 \end{cases}
 \end{aligned}
\end{equation}
In this section a prime on $D$ denotes differentiation in $w$.

\begin{lemma}\label{l:pulse-clock}
On a curvature slab of era $j$, for all sufficiently large $j$,
\[
 cu\le L_w,D'\le Cu,\qquad
 \sup_{|w|\le j^2}|L_w-D'|\le C e^{-c j^2}.
\]
One may use any past having the same digits back through era two
in place of the initial past in \eqref{e:eras}. In particular
the errors in replacing the physical pulse integrals by
\begin{equation}\label{e:model-integral}
     I_p(u,\xi)=\int_{\mathbb R}|\Im\mathcal S_u(w)|^p D'(w)\,\dd w
\end{equation}
are absolutely summable over all passages. The integrals on the
intervening frame transitions are summable as well.
\end{lemma}

\begin{proof}
With $a=2u/R$ one has $\dd w/\dd t=a$ and
$Nk_{\rm W}/a=h(z)+O(\eta)$ by \eqref{e:tau-shape} and
\eqref{e:Hder}. The logarithmic derivative of $N$ in $w$ is
$-h+O(\eta)$, including the displacement along the trajectory.
The derivative of $K$ is $h+h'/h+O(\eta)$, comparable to $u$
by the trace inequalities of Theorem~\ref{t:strength}.
For either remaining length use $N/(aE\lambda)$ and
\eqref{e:energy-clock}, taking $\lambda=\tau$ on a normal.
For a positive integrand with negative logarithmic derivative
between two positive constants, the same bounds hold for its
tail integral, by integration of the derivative. This proves
the model bounds too, since $A+\nu\ge 2\sqrt2$ and
$(A+\nu)/2-\tanh z$ is comparable to $u$.

Throughout $|w|\le 3j^2$ the two large depths at the collision,
proportional to $(1/u,\xi)$ by \eqref{e:depths}, differ by at
least $R/P$. Indeed at the first hit use \eqref{e:arith} and
after a subtraction use $\xi\ge1$. The first depth and the
changes in this interval are polynomially bounded in $j$.
Here $R$ grows at least exponentially, $\log R=O(j\log(j+2))$
on a fixed solution, and the cuts are beyond both ends of
the interval. Changing the initial past costs $O(q_{j-1}^{-2})$
by \eqref{e:past} and the inverse branches. Thus it leaves
the choice of $\nu$ unchanged. The momentum bound following
\eqref{e:ray-factor} aligns the ray with the deepest axis to
accuracy $\eta$, including for unit mass. Its diagonal entry
in \eqref{e:tau-shape} gives
\[
               (\log E)_w=(\nu-\tanh z)/2+O(\eta)
\]
by the energy equation of Theorem~\ref{t:strength}. On the
normal this derivative is $O(\eta)$ by \eqref{e:terminal-bounds}.

Consequently the ratios of $N/E$ to its value at $w$ agree
with the corresponding integrand ratios of \eqref{e:pulse-clocks}
to relative error $O(\eta)$ from $w$ to $w+j^2$ for $|w|\le j^2$.
The fraction of either tail beyond this interval is at most
$e^{-cuj^2}$ by the lower bounds just proved. Taking reciprocals
of the normalized integrals proves the derivative estimate.

On the whole slab $S$ agrees with $\mathcal S_u$ up to
conjugation and $O(\eta)$ by Section~\ref{s:weyl}. The model
is polynomially bounded and its imaginary part is bounded
by $P\sech w$. Use the power inequality for $p\le1$ and the
mean value theorem otherwise. The total clock width per slab
is at most $RP$ and the number of slabs per era is polynomial.
The errors, including the tails $|w|>j^2$ and the $O(\eta)$
imaginary parts at the swaps, are therefore summable.
\end{proof}

\subsection{A close pair of crossings}
Let $\delta=u-1\downarrow0$ and $w_*=\operatorname{artanh}(1/2)$.
Uniformly on bounded $w$ intervals one has $D'=1/2+O(\delta)$.
Indeed $\tanh z=1+O(\delta^2)$ from there onwards,
$A=2+O(\delta^2)$ and $\nu=1+O(\delta)$. Apply the slope
bounds for the two tail integrals. Since $w_e-w_p\sim4\delta/3$,
the clock readings at the ending and its preceding passage satisfy
\begin{equation}\label{e:pulse-gap}
            L_e-L_p\sim 2\delta/3 .
\end{equation}
Here and in taking the peak limit, inverse powers of $\delta$
cost only polynomials by \eqref{e:arith}. Up to conjugation,
locally uniformly in $v$,
\begin{equation}\label{e:cubic}
 \delta^3 S\left(w_*+\frac{2\delta v}{\sqrt3}\right)
       \longrightarrow \frac{-i b}{(1-iv)^3},
                      \qquad b=\frac{3\sqrt3}{4}.
\end{equation}
In fact $\mu_*=e^{-2\pi i/3}$ at the limit in \eqref{e:mu},
$\partial_w\log\mu=-i\sqrt3/2$ there and
$1+\mu+\mu^2=(\mu^3-1)/(\mu-1)$. Its modulus is comparable
to $\delta+|w-w_*|$ near this point by the invertible real
differential. Elsewhere it stays bounded below. Thus the maxima
of $|S|$ and $|\Im S|$ on the slab are both asymptotic to
$b\delta^{-3}$.

A change of variable fixing the two crossings gives the error
needed even after subtracting a mean. Set $X=u^2$,
$Y=1+X-2u\tanh w$, $\Delta=X-1$ and
\[
 r=\frac{2u\tanh w-1}{\Delta},\qquad
 J(r)=\frac{|r(1-r)|}{(1-r+r^2)^3}.
\]
The two crossings are now at zero and one. The factorization
in Section~\ref{s:weyl} gives the exact identities
\begin{equation}\label{e:fixed-crossings}
 |\Im\mathcal S_u|=\frac{27u\sech w}{4\Delta^3}
             (XY+X+Y)J(r),\qquad
 \dd w=\frac{\Delta}{2u\sech^2w}\,\dd r .
\end{equation}
On a fixed small neighbourhood of $w_*$ the smooth factors
in the integral, including $D'$, differ from their limiting
values by $O(\delta(1+|r|))$. The interval in $r$ extends
to distances comparable to $\delta^{-1}$ on both sides.
Outside the neighbourhood $|\Im\mathcal S_u|\le C\delta\sech w$.
Since $J(r)=O((1+|r|)^{-4})$, it follows that
\begin{equation}\label{e:strong-pulse}
 I_p\sim B_p\delta^{1-3p}\quad(p>1/4),\qquad
 B_p=\frac{b^p}{\sqrt3}\int_{\mathbb R}
                      |\Re(1-iv)^{-3}|^p\,\dd v .
\end{equation}
For the constant use $r\to(1+\sqrt3 v)/2$ in \eqref{e:cubic}.
At $p=1/4$ the bound is $O(\delta^p(1+|\log\delta|))$ and
below it $O(\delta^p)$. For $p>1/4$ the absolute
error in \eqref{e:strong-pulse} is at most
\[
 C_p'\left(\delta^p+\delta^{2-3p}
                  \int_0^{C/\delta}(1+r)^{1-4p}\,\dd r\right)
              =O_p(1+\delta^{2-3p}).
\]
For example $B_1=9\sqrt3/16$, by differentiating $v/(1+v^2)^2$.

\subsection{The weak pulses in a long era}
At the other extreme, with $y=\tanh w$, the same factorization
gives, uniformly as $u\to\infty$,
\[
 u^2|\Im\mathcal S_u(w)|=
        \tfrac{27}4 |2y-1/u|\sech w\,(1+O(1/u)).
\]
Except possibly on the first hit, $\nu=u$, so that
$D'/u=(1+\beta)/2+O(1/u)$ uniformly by the slope bounds.
Thus
\begin{equation}\label{e:weak-pulse}
 \begin{aligned}
 I_p&=A_p u^{1-2p}+O_p(u^{-2p}),\\
 A_p&=\frac{1+\beta}{2}\left(\frac{27}{4}\right)^p
       \int_{\mathbb R}|2\tanh w\sech w|^p\,\dd w
   =\frac{1+\beta}{2}\left(\frac{27}{2}\right)^p
              \mathrm B\left(\frac{p+1}2,\frac p2\right).
 \end{aligned}
\end{equation}
Indeed translating the zero in $|y|^p$ by $1/(2u)$ costs
$O_p(1/u)$ in $L^1((1-y^2)^{p/2-1}\dd y)$. On $|y|\le1/2$
integrate its locally integrable derivative, and near the
endpoints the derivative is bounded. On the first hit we
always have the bound $O_p(u^{1-2p})$ for $u\ge2$.

\subsection{Two consecutive eras}
Write $\pi$ for the square law in \eqref{e:calibrated}, using
$(t,s)$ at the start of an era. Put
\[
 d=\lfloor1/t\rfloor,\quad t'=1/t-d,\quad
 d'=\lfloor1/t'\rfloor,\qquad
 F_p(t,s)=\sum_{k=0}^{d-1}I_p(1/t-k,s+k).
\]
One can separate the two contributions at a fixed amplitude.
For $v=|\Im S|$ and a fixed $H>0$ split $v^p$ into
\begin{equation}\label{e:cap}
               \min(v^p,H^p),\qquad (v^p-H^p)_+ .
\end{equation}
For the last hit of an era the part retained by the cap
has its own scale. At $w=w_*+\delta^{1/4}v$ with $v\ne0$,
\eqref{e:fixed-crossings} gives $|\Im\mathcal S_u|\to4\sqrt3/v^4$,
since $r\sim(3/4)\delta^{-3/4}v$. For $p>1/4$ this gives
\begin{equation}\label{e:clipped-hit}
 \int\min(|\Im\mathcal S_u|^p,H^p)D'\,\dd w
 \sim\frac{4p}{4p-1}(4\sqrt3)^{1/4}H^{p-1/4}\delta^{1/4}.
\end{equation}
Use the bound $C\min(1,|v|^{-4p})$ on a fixed neighbourhood
of $w_*$ and $O(\delta^p)$ for the integral outside, then
integrate the limiting capped power with weight $1/2$.

Write $F_p^-,F_p^+$ for the corresponding parts of $F_p$,
in this order. Both functions of $v^p$ are Lipschitz with
constant one, so the summable error of Lemma~\ref{l:pulse-clock}
applies also to each part. Put
\[
      q_-=2-2p,\quad q_+=3p-1,\quad q=\max(q_-,q_+),\qquad
      d_-=d,\quad d_+=d'.
\]
For $q_\pm>0$ the respective expansions are
\begin{equation}\label{e:era-cost}
 \begin{aligned}
 F_p^-&=\frac{A_p}{q_-}d^{q_-}
       +O\left(1+d^{q_--1}+\one_{\{p=1/2\}}\log d\right),\\
 F_p^+&=B_p(d')^{q_+}+O\left(1+(d')^{q_+-1}\right).
 \end{aligned}
\end{equation}
For $q_\pm\le0$ the corresponding quantity is bounded,
except that $F_1^-=A_1\log d+O(1)$. All constants are
uniform in the past.

Indeed for sufficiently large $u$ the entire pulse lies
below $H$. Sum \eqref{e:weak-pulse} down to $2+t'$.
Integral comparison of the main terms and the exceptional
first term cost $O(1+d^{1-2p})$, and the errors sum as
$\sum_{j=2}^d j^{-2p}$. The bounded range of $u$ contributes
$O(1)$ to the capped integral, even at the last hit, by the
tail bound outside a fixed neighbourhood of $w_*$. Only
the last hit can give unbounded excess. Apply
\eqref{e:strong-pulse} with $\delta=t'=1/(d'+O(1))$.
The peak anticipating a long era and the weak pulses
within it thus involve the \emph{same} large digit,
shifted by one place.

\subsection{Extreme passages shared by nearby observers}\label{s:extremes}

Sample one observer by volume, or one direction by solid angle,
in any of the populations of Theorems~\ref{t:existence}
and \ref{t:beam}. We may first restrict to any fixed measurable
part of positive measure. All probabilities refer to a single
spacetime. Fix $L_0>1$ beyond launch and observe until $L=e^T$.
Write $L_{e,n},L_{p,n}$ for the readings at the $n$th ending
and the last passage before it. Form the points
\begin{equation}\label{e:extreme-points}
 \left(\frac{\log L_{e,n}}{T},
        \frac{2}{3T(L_{e,n}-L_{p,n})}\right),
                         \qquad L_0\le L_{e,n}\le e^T .
\end{equation}

\begin{theorem}[Extreme passages]\label{t:extremes}
The point measure in \eqref{e:extreme-points} converges in law
for the vague topology on $[0,1]\times(0,\infty]$ to a Poisson
measure $\mathcal N$ of intensity
\begin{equation}\label{e:intensity}
       \mu(\dd x\,\dd z)=c\,\dd x\,\frac{\dd z}{z^2},\qquad
       c=\frac1{\hg\log 2}=\frac6{\pi^2}.
\end{equation}
Jointly, the maxima of $|\Im S|$ and $|S|$ on the observation
interval, divided by $T^3$, both tend in law to $bZ^3$ with
$Z$ the largest mark of $\mathcal N$. Thus
$\Pr(Z\le z)=e^{-c/z}$ for $z>0$.

Sample a neighbour by the same volume or angle on the retained
ball of radius $r_T\to0$ with $-\log r_T/T\to a\ge0$. Its limiting
measure agrees with the first on $x<a$ and is independent on
$x>a$. In particular the probability that the largest peaks
come from the same numbered era tends to
\begin{equation}\label{e:peak-prob}
       \frac{\bar a}{2-\bar a},\qquad \bar a=\min(a,1).
\end{equation}
The joint law holds on any fixed finite rooted tree of such
samples. At each edge copy the parent's measure up to its dividing
time and take a fresh independent measure afterwards. Children
are sampled independently conditional on their parent.
\end{theorem}

For instance at separation scale $e^{-T/2}$ the probability
of sharing the largest peak tends to $1/3$. We next keep
the integrated signal. For a real Lipschitz function $f$
on $[0,1]$ define
\[
 J_{p,T}(f)=\int_{L_0}^{e^T}
                f\left(\frac{\log L}{T}\right)|\Im S(L)|^p\,\dd L ,
 \qquad
 C_p=\begin{cases}
 A_p/q_-&p<3/5,\\
 A_p/q_-+B_p&p=3/5,\\
 B_p&p>3/5 .
 \end{cases}
\]
Use the following integrals of the same Poisson measure,
compensating small points in mean square when indicated,
\begin{equation}\label{e:stable-variables}
 \mathcal Z_r(f)=\int f(x)z^r(\mathcal N-\chi_r\mu)(\dd x\,\dd z),
 \quad r>1/2,\qquad
 \chi_r=\begin{cases}
          0&r>1,\\
          \one_{\{z\le1\}}&r=1,\\
          1&r<1 .
         \end{cases}
\end{equation}
For $q=\max(2-2p,3p-1)$ let $d_*$ be the digit of the
dominant term, $d$ for $p\le3/5$ and $d'$ otherwise. Use
the centring
\begin{equation}\label{e:stable-centre}
 \hg m_{p,T}=
 \begin{cases}
 \mathbb E_\pi F_p&q<1,\\
 \mathbb E_\pi(F_p-C_p d_*^q)+C_p b_{q,T}&1\le q<2,\\
 0&q\ge2,
 \end{cases}
 \qquad b_{r,T}=\mathbb E_\pi[d^r\chi_r(d/T)] .
\end{equation}
The expectations are finite by \eqref{e:era-cost}. For
$1<q<2$ subtracting the finite mean of the remainder is
immaterial on the leading scale. It will let us see a
smaller contribution when changing clocks.

\begin{theorem}[Integrated signal]\label{t:stable}
Jointly with Theorem~\ref{t:extremes}, for any finite list
of powers $p>0$, weights $f$ and clocks on each trajectory,
\begin{equation}\label{e:stable}
 \frac{\widehat J_{p,T}(f)}{T^q}
 =\frac{J_{p,T}(f)-Tm_{p,T}\int_0^1 f(x)\,\dd x}{T^q}
            \ \Longrightarrow\ C_p\mathcal Z_q(f).
\end{equation}
All choices on one trajectory use one $\mathcal N$.
For $f=1$ the law is stable of index $1/q$.
For $q>1$ and $f\ge0$ the Laplace transform at one is
\[
 \mathbb E e^{-C_p\mathcal Z_q(f)}
   =\exp\left(-c\,\Gamma(1-1/q)\int_0^1(C_pf)^{1/q}\,\dd x\right).
\]
\end{theorem}

Indeed the stable index follows by changing marks to $z^q$ in
\eqref{e:intensity}, and the transform by integrating
$1-e^{-C_pf z^q}$ against that intensity. For example at $p=1$
the uncentred integral divided by $T^2$ has a positive stable
limit of index $1/2$. At $p=1/2,2/3$ its leading scale for
$f=1$ is $T\log T$. Between them the mean is finite and the
fluctuation scale is at least $T^{4/5}$. It is smallest at
$p=3/5$, where the two effects add at each atom.

\subsection{Separating large peaks from small pulses}

Clipping at a fixed amplitude as in \eqref{e:cap} gives two
measurements $J^\pm_{p,T}$ from one record. Centre each by
\eqref{e:stable-centre} with $(F_p,q,d_*)$ replaced by
$(F_p^\pm,q_\pm,d_\pm)$ and with the corresponding coefficient
$C_p^-=A_p/q_-$ or $C_p^+=B_p$ from \eqref{e:era-cost}
when needed. The two scales are
\[
       s_r(T)=
       \begin{cases}
       T^r&r>1/2,\\
       \sqrt{T\log T}&r=1/2,\\
       \sqrt T&r<1/2 ,
       \end{cases}
             \qquad r=q_-,q_+ .
\]
At the shared boundary let $\mathcal Z_{1/2}(f)$ be a
centred Gaussian family independent of $\mathcal N$ with
covariance $c\int_0^1 f g$ for weights $f,g$.

\begin{theorem}[Clipped signal and excess]\label{t:clipped}
Use either sign and write $r=q_\pm$, $F=F_p^\pm$.
Jointly with \eqref{e:stable}, for any finite list
of these readings and clipping levels, the limit of
$\widehat J_{p,T}^\pm(f)/s_r(T)$ is
\begin{equation}\label{e:clipped}
           \begin{cases}
           C_p^\pm\mathcal Z_r(f)&r\ge1/2,\\
           \mathcal G_F(f)&r<1/2 .
           \end{cases}
\end{equation}
Here $\mathcal G$ is centred Gaussian independent of both
$\mathcal N$ and $\mathcal Z_{1/2}$. Its covariance is
\begin{equation}\label{e:bulk}
 \mathbb E\,\mathcal G_F(f)\mathcal G_{F'}(g)
   =\frac1{\hg}\sum_{j\in\mathbb Z}
        \mathbb E_\pi\big[Y_F(Y_{F'}\circ\widehat T^j)\big]
                              \int_0^1 f g ,
 \qquad Y_F=F-\frac{\mathbb E_\pi F}{\hg}(-2\log t),
\end{equation}
with $\widehat T$ the square transformation of
Section~\ref{s:resolution}. The series converges absolutely.
For nonzero weights the individual variances are
positive for every fixed $H>0$. All limiting random
measures, including the Gaussian ones, follow the same
copying rule on trees as in Theorem~\ref{t:extremes}.
\end{theorem}

In particular the excess at $p=1/2$ and the capped
signal at $p=3/4$ see the \emph{same} Gaussian fluctuation
on the scale $\sqrt{T\log T}$. It is independent of the
largest peaks. For $1/2<p<3/4$ both measurements are
controlled by the same Poisson points, usually with
different powers. On a ray one can separate them also
by changing the clock, without any amplitude cutoff.

\begin{corollary}[Two clocks]\label{c:two-clocks}
For $1/2\le p\le3/4$ on the same ray, each integral
using its own endpoints and centring,
\begin{equation}\label{e:clock-separation}
 \left(\frac{\widehat J_{\rm a}-\widehat J_K}{s_{q_-}(T)},
       \frac{2\widehat J_K-\widehat J_{\rm a}}{s_{q_+}(T)}\right)
 \Longrightarrow
 \left(\frac{A_p^0}{q_-}\mathcal Z_{q_-}(f),
                   B_p\mathcal Z_{q_+}(f)\right),
\end{equation}
where $A_p^0$ is the value at $\beta=0$.
\end{corollary}

\subsection{A joint limit for sums over eras}

We prove the three theorems and the corollary together.
For extremes of continued fraction digits see Ghosh,
Kirsebom and Roy \cite{GKR}. Here we need the extremes
with their times, the centred sums of powers and two
Gaussian limits on different scales.

Start with stationary two-sided digits under $\pi$. At
era $j$ the coordinates are $t=[0;d_j,d_{j+1},\ldots]$
and $s=[0;d_{j-1},d_{j-2},\ldots]$. For integrable functions
$V,W$ of blocks separated by $l\ge0$ intervening digits,
\begin{equation}\label{e:digitmix}
 |\mathbb E(VW)-\mathbb E V\,\mathbb E W|
             \le C\rho^l\mathbb E|V|\,\mathbb E|W|
                  \qquad (0<\rho<1).
\end{equation}
Given the past $s$, the conditional density of $t$ relative
to $\gauss$ is $(\log2)(1+s)(1+t)/(1+st)^2$, uniformly
Lipschitz. Apply Section~\ref{s:gauss} before testing
against the later block.

Call a centred square integrable function $Y$ approximable
here if it has bounded centred approximations on the
$2l$ digits about the start of the era with $L^2$ error
$O(e^{-c_0 l})$, for some $c_0>0$. Bounds on the approximations
may depend on $l$. Such functions have exponentially decaying
cross covariances by approximating at a quarter of the
separation and applying \eqref{e:digitmix}. Set $x_j=\hg j/T$
and sum over $1\le j\le T/\hg$.

\begin{lemma}\label{l:joint-digits}
For $r\ge1/2$, approximable $Y$, and bounded piecewise
continuous weights, one has the joint limits
\begin{align}
  \sum_j\delta_{(x_j,d_j/T)}&\Longrightarrow\mathcal N ,
                       \label{e:digit-points}\\
  \frac{\sum_j f(x_j)(d_j^r-b_{r,T})}{s_r(T)}
                  &\Longrightarrow\mathcal Z_r(f),\label{e:digit-sum}\\
  \frac{\sum_j f(x_j)Y\circ\widehat T^{j-1}}{\sqrt T}
                  &\Longrightarrow\mathcal G_Y^0(f).\label{e:bulk-sum}
\end{align}
Use $\chi_{1/2}=1$. The last family is centred Gaussian
with covariance \eqref{e:bulk} using the given $Y$ in place
of $Y_F$. It is independent of the other two limits.
\end{lemma}

\begin{proof}
We can first use bounded functions of fixed digit blocks
in \eqref{e:bulk-sum}. Indeed the sum of absolute covariances
of the approximation error tends to zero. At separations
up to $4l$ use its $L^2$ bound and beyond that the same
quarter-separation argument, retaining the original
approximant on each side. This controls the error uniformly
in $T$.

\emph{The digit terms.}
Write $\mathbb P(d\ge n)=\log(1+1/n)/\log2$. At $r=1$,
for example, with $m=\lfloor T\rfloor$,
\[
          b_{1,T}=\frac{\log(m+1)-m\log(1+1/(m+1))}{\log2}.
\]
Test the points against a nonnegative continuous function
$G(x,z)$ supported away from $z=0$ and take a characteristic
function for a finite sum of the second line. Before
centring, the factors are
\[
 \psi_j=\exp\left(-G(x_j,d_j/T)
               +i\sum_r f_r(x_j)d_j^r/s_r(T)\right),\qquad
            \gamma_T=\sup_j\mathbb E|\psi_j-1|=o(T^{-1/2}).
\]
The bound follows by cutting at $d=T$ and using the tail
formula.

With independent digits of this law the logarithm of the
transform, before centring, is $\sum_j\mathbb E(\psi_j-1)+o(1)$.
After centring the terms with $r>1/2$ together with the
point test give
\[
  \int\left(e^{-G+i\sum_{r>1/2} f_r z^r}-1
          -i\sum_{r>1/2}f_r z^r\chi_r(z)\right)\dd\mu .
\]
Indeed the tail formula gives the Riemann limit on compact
mark intervals away from zero. Near zero the compensated
integrand is $O(z^{1+\delta})$ for some $\delta>0$ and
near infinity $O(1+z^{1-\delta})$, controlling both tails
by the same formula. At $r=1/2$ discard $d>T$ in this term
at total mean cost $O(1/\sqrt{\log T})$. On $d\le T$ the
cost of its product with the other increments is bounded by
\[
       C\frac{T}{\sqrt{T\log T}}\,
         \mathbb E\big[\sqrt d\,(d/T)^{1/2+\delta}
                                   \one_{\{d\le T\}}\big]=o(1)
\]
for sufficiently small $\delta$. The quadratic term gives
$-(c/2)\int_0^1 f_{1/2}^2$ by the formula for $b_{1,T}$,
and the cubic remainder is $O((\log T)^{-3/2})$. These are
the transforms of precisely the first two limits.

\emph{The effect of the dependence.}
Keep successive blocks of $m=\lfloor T^{1/8}\rfloor$ digits
separated by $C_0\log T$ omitted positions. Omitting $o(T)$
fixed positions costs $o_{\rm P}(1)$ in all three lines.
For the points and digits above $T$ use the tail bound,
including the centring cost when $r<1$. Below $T$ use
the mean for $r>1$. For $1/2\le r\le1$ use \eqref{e:digitmix}
to bound the centred variance per position, including
all cross terms, by
\[
     C\,\mathbb E[d^{2r}\one_{\{d\le T\}}]\le C's_r(T)^2/T .
\]
For the last line use summable covariances.
By \eqref{e:digitmix} the expectations of the retained
block transforms factor with total error $o(1)$ for
$C_0$ large, since the unnormalised factors have modulus
at most one and the extra block lengths in $Y$ are fixed.

In one block let $Y_j$ be any real linear combination
of the bounded local variables with their weights.
Divide out the independent digit factors and put
\[
        1+u_j=\frac{\psi_j}{\mathbb E\psi_j}e^{iY_j/\sqrt T}.
\]
The denominators in every partial product cost at most
$\exp(Cm\gamma_T)$. Uniformly,
\[
  \mathbb E u_j=-\frac{\mathbb E Y_j^2}{2T}+o(T^{-1}),\qquad
  \mathbb E[u_i u_j]=-\frac{\mathbb E[Y_iY_j]}T
                +O(T^{-2})+o(T^{-1})\rho^{|j-i|}\quad(i\ne j).
\]
For the first equality expand the exponential and use
$\gamma_T=o(T^{-1/2})$. For the second subtract the means.
The remainder $u_j-iY_j/\sqrt T$ has $L^1$ norm
$O(\gamma_T+T^{-1})$. Apply \eqref{e:digitmix} for disjoint
local blocks. For overlapping blocks use boundedness of
the $Y_j$ and \eqref{e:digitmix} on the two distinct
single digits, absorbing the fixed separation into the
constant. Likewise at three distinct indices
$\mathbb E|u_i u_j u_k|=O(T^{-3/2})$.

Expand the product through pairs, leaving the later factors
intact after a third increment. The expectation on this
block is therefore
\[
  1-\frac1{2T}\mathbb E\Big(\sum_{\rm block}Y_j\Big)^2
              +o(m/T)+O(m^3 T^{-3/2}).
\]
The errors sum to $o(1)$. The block variances sum after
division by $T$ to the covariance expression in
\eqref{e:bulk}, by Riemann sums at each fixed lag and
summable domination. This proves the joint transform
limit. Bounded expected counts on compact mark sets give
tightness for the point measures.
\end{proof}

These conclusions persist under absolutely continuous
changes of the stationary law. For a density depending
on finitely many digits delete the first $O(\log T)$
terms and use \eqref{e:digitmix} with the fixed block
approximations. Approximate a general density in $L^1$.
The digits generate the square by shrinking cylinders
in both directions. For the spacetime population we start
at $j=2$ with $t=t_1$ and attach a conditional past by
$\pi$. The fixed first digit and shifts of one position
in the time arguments have no effect on the limits.
Bounds in probability transfer by absolute continuity.

\subsubsection{Square integrable terms of the signal}

The functions $Y_F$ in \eqref{e:bulk} are approximable.
So are the centred remainders in \eqref{e:era-cost}
whenever $1/2\le q_\pm\le5/4$. All these functions have
an envelope $C(1+d^\gamma+(d')^\gamma)$ for some
$\gamma<1/2$, hence a moment of order $2+\delta$ for
some $\delta>0$.

On a cylinder of $l$ digits on each side of the era
start, $l\ge2$, the diameters of $t,s$ are at most
$Ce^{-c_0 l}$. Omit cylinders meeting $|s-t|\le2Ce^{-c_0 l}$
or having $d$ or $d'$ above $M=e^{\kappa l}$. Their
total probability is exponentially small. On each
remaining cylinder the choice of $\nu$ in
\eqref{e:pulse-clocks} is fixed at each hit. Only at
$k=0$ does it use the sign of $s-t$. The oscillation of
either signal is at most $C M^C e^{-c_0\min(p,1)l}$.
Indeed $1+1/(M+1)\le u\le M+1$, $|\partial_t u|\le(M+1)^2$,
and the imaginary part in \eqref{e:mu} and its $u$ derivative
are bounded by $CM^C\sech w$. The model slopes and their
$u$ derivatives at fixed $w$ cost at most $CM^C$. For a
tail integral write the inverse slope as the integral of
the integrand ratio at $z+y$ and $z$, $y\ge0$. The ratio
is bounded by $e^{-cy}$ and differentiation costs at most
$CM^C(1+y)$ times this bound. Use the lower bound $c/M$
on the inverse slope. The power inequality for $p\le1$
or the mean value theorem otherwise proves the claim.
The subtracted powers are fixed on each cylinder, and
$-2\log t$ satisfies the same type of estimate.

Take $\kappa$ small, use one value per remaining cylinder
and zero on the omitted cylinders, then centre. The
$L^2$ error is exponentially small by the moment bound.
This proves approximability.

\subsubsection{Positive variance}

We show that a long block of constant digits forces a
nonzero fluctuation. Suppose \eqref{e:bulk} gives zero
variance for $F=F_p^\pm$ with $r<1/2$ and put $Y=Y_F$.
For every positive probability finite digit event $E$,
\begin{equation}\label{e:zero-var}
          \sum_{j\in\mathbb Z}
              \mathbb E_\pi[Y\circ\widehat T^j\mid E]=0 .
\end{equation}
Indeed take the limiting covariance of normalized sums
of $Y$ and of the centred indicator of $E$, and divide
by $\pi(E)$. Terms at distance $l$ from the block of $E$
are $O(e^{-c_1 l})$ uniformly in $E$. To see this use
the preceding cylinder argument at half this distance.
The envelope on omitted cylinders still has exponentially
small integral after conditioning, by \eqref{e:digitmix}.
Use the oscillation bound elsewhere and \eqref{e:digitmix}
on the local approximation.

Prescribe a run of $n$ digits equal to a large fixed $N$.
For all but the last position $d=d'=N$. If $0<r<1/2$,
$F$ grows there as a positive multiple of $N^r$, whereas
the subtracted clock term grows as a positive multiple of
$\log N$, since $-2\log t=2\log N+O(N^{-2})$. If $F$ is bounded, only the latter grows.
Here $\mathbb E_\pi F>0$ even for the excess, by the
unbounded peak heights. In either case $Y$ has constant
sign bounded away from zero throughout the interior
of the run. This contradicts \eqref{e:zero-var} as
$n\to\infty$. The finitely many boundary terms cost
$O_N(1)$ by the envelope and \eqref{e:digitmix}.

It remains to check $F_1^-$. On the same run the sum
before the last hit of each era is
\[
             A_1\log N+C_*+O(1/N)
\]
for a constant independent of the surrounding digits.
In fact replace $j+t'$ by $j$ for $2\le j\le N$ at cost
$O(t'/j^2)$ per hit, using $\nu=u$, and allow $O(1/N)$
for the exceptional first hit. For $u\ge2$ the imaginary
part and its $u$ derivative are bounded by $Cu^{-2}\sech w$
and $Cu^{-3}\sech w$, by factoring out $u^{-2}$ in
\eqref{e:mu}. The slopes have bounded $u$ derivatives.
For the integral slopes the differentiated integrand ratio
above is bounded by $Cy e^{-cuy}$, since the logarithmic
slopes have bounded $u$ derivatives. Clipping is Lipschitz.
Now sum $A_1/j+O(j^{-2})$ using \eqref{e:weak-pulse}.

By \eqref{e:clipped-hit} the capped last hit contributes
a positive multiple of $(t')^{1/4}\sim N^{-1/4}$ to leading
order. Thus even if the logarithmic term cancels the clock
term and $C_*=0$, this last hit gives a strict sign for
$Y$ for large $N$. This completes the proof of positivity.

\subsection{Putting the pulses on the physical clock}

We now relate the time marks and the centring to the same
sum of increments. On era $j\ge2$ put
\[
     a_j=-2\log t_{j-1},\qquad
     H_j=\sum_{i=2}^{j-1} a_i.
\]
By \eqref{e:width}, \eqref{e:clock} and the corresponding
endpoint bounds in Section~\ref{s:lengths},
\begin{equation}\label{e:era-positions}
       \log L_{e,j}=H_{j+1}+O(1),\qquad
       \log L=H_j+O(\log(j+2))\quad\text{on era }j .
\end{equation}
For the second bound use $a_j=O(\log(j+2))$ by the digit
bounds. It holds on the entire slabs, since a cut is between
successive hits, also for swaps assigned to either adjacent
era. The estimates are uniform for each fixed solution.
All relevant indices are $O(T)$ by Fibonacci growth.
On this range
\[
        \max_j|H_j-\hg j|=O_{\rm P}(\sqrt T),\qquad
        N_T=\max\{j:H_{j+1}\le T\}=T/\hg+O_{\rm P}(\sqrt T).
\]
Here $O_{\rm P}$ denotes boundedness in probability after
division by the indicated scale. Use the maximal bound of
Lemma~\ref{l:Brownian} and absolute continuity of the
initial angles.

Only a bounded number of eras about $N_T$ can contribute
a partial or mismatched final term, even on comparing
different clocks, since each two consecutive increments
have sum at least $\log4$. All digits there are tight.
In fact the lattice at $L=e^T$ converges in law to Haar
measure. On compact subsets of strict charts with
irrational $u,\xi$, the current digit
$\lfloor u\rfloor+\lfloor\xi\rfloor$ and any fixed number
of surrounding digits are bounded. Use
\eqref{e:epoch-data} and both continued fractions.
These compact sets can be taken of probability arbitrarily
near one, and the physical comparison holds on their
small neighbourhoods. Thus the cost at the endpoint
is $O_{\rm P}(1)$ for every fixed power.

For either part of \eqref{e:cap} use $F_j$ for the
corresponding observable at era $j$ of the coupled
stationary model. Up to the following error the actual
integral equals
\begin{equation}\label{e:physical-sum}
        \sum_{2\le j\le N_T} f(H_j/T) F_j .
\end{equation}
Indeed the initial interval, last terms and replacement
of pulse integrals cost $O_{\rm P}(1)$ by the preceding
argument and Lemma~\ref{l:pulse-clock}. Changing the weights
costs at most $C\log(T+2)/T$ times the uncentred sum.
Over $n$ consecutive stationary indices this sum is
\[
       O_{\rm P}\left(
        \begin{cases}
           n&r<1,\\
           n\log(n+2)&r=1,\\
           n^r&r>1
        \end{cases}\right)
\]
by \eqref{e:era-cost}, integrability or \eqref{e:digit-sum}.
The weight error is thus $o_{\rm P}(\sqrt T)$ even for
$r=5/4$, and $o_{\rm P}(T^r)$ above that.

\subsubsection{Centring on the three scales}

For $r\ge1/2$ replace $N_T$ and $H_j/T$ in
\eqref{e:physical-sum} by $\lfloor T/\hg\rfloor$ and
$x_j$. The error is $o_{\rm P}(s_r(T))$. Use the same
uncentred bound on a deterministic band of $C\sqrt T$
indices about $T/\hg$, first taking $C$ large. For the
weights use $O_{\rm P}(T^{-1/2})$ times the full bound.
A shift of one index for $d'$ costs still less by the
Lipschitz property and tightness of the endpoint terms.
For $1/2\le r\le1$ the centred remainder of
\eqref{e:era-cost} costs $O_{\rm P}(\sqrt T)$ by summable
covariances. For $r>1$ the uncentred error is at most
$\varepsilon d_\pm^r+C_\varepsilon$ per era. Apply
\eqref{e:digit-sum} and then let $\varepsilon\downarrow0$.
Replacing deterministic centring sums by integrals costs
$O(\log(T+2))$ at most. This proves \eqref{e:clipped}
for $r\ge1/2$.

For $r<1/2$ subtract the centring in \eqref{e:physical-sum}
by replacing $F_j$ with the centred $Y_{F,j}$ from
\eqref{e:bulk}. The additional cost is $O(\log(T+2))$
by the Riemann sum with mesh intervals $a_j/T$.
For these centred variables replacing $N_T,H_j/T$ by
the same deterministic choices costs $o_{\rm P}(\sqrt T)$.
Here are details to account for the dependence of the
weights on the digits. Partition into blocks of length
$m=\lfloor T^{1/4}\rfloor$. Inside each block freeze both
weights at its start, at total cost $O_{\rm P}(m\log T)$.
The sum of the absolute block sums is $O_{\rm P}(T/\sqrt m)$
by the covariance bound. Multiply by the maximal weight
difference $O_{\rm P}(T^{-1/2})$. In the terminal band
of $C\sqrt T$ indices even the sum of absolute block sums
is $O_{\rm P}(\sqrt{T/m})$. An unfinished block in this
band costs $o_{\rm P}(\sqrt T)$, since the expected sum
over its blocks of $(\sum_{\rm block}|Y_{F,j}|)^2$ is
$O(m\sqrt T)$. This proves the replacement. Now use
\eqref{e:bulk-sum}.

Adding the two parts gives \eqref{e:stable}, since only
the larger exponent contributes unless they coincide.
The centring adds exactly except for a possible $O(T)$
term when $q\ge2$, harmless on that scale. On a ray
for $1/2\le p\le3/4$ consider
\[
               F_p^{\rm a}-2F_p^{K,-}-F_p^{K,+}.
\]
Both leading terms in \eqref{e:era-cost} cancel because
only $A_p$ doubles. The remainder after subtracting its
mean is approximable since $q_\pm\le5/4$. Its integral,
centred by the same combination of \eqref{e:stable-centre},
is $O_{\rm P}(\sqrt T)$ by \eqref{e:physical-sum} and
the argument for \eqref{e:bulk-sum}. This proves
\eqref{e:clock-separation} on both scales.

Finally the mark at ending $n$ is asymptotic to $d_{n+1}/T$
whenever $d_{n+1}\to\infty$, by \eqref{e:pulse-gap}.
For bounded $d_{n+1}$ the phase separation and slope lower
bound give marks $O(1/T)$. By \eqref{e:cubic} the peaks at
large digits are asymptotic to $b d_{n+1}^3$, and elsewhere
they are bounded for bounded next digit. A digit above $BT$
costs probability $O(1/B)$ over the whole range. Together
with \eqref{e:era-positions}, \eqref{e:digit-points} and the
terminal band bounds this proves the joint point and maximum
assertions.

\subsubsection{Sharing an extreme}

For a centre of law $\nu$ the neighbour at radius $r$ has
density relative to $\nu$ at $y$ bounded by
\[
            \int_{B(y,r)}\frac{\dd\nu(x)}{\nu(B(x,r))}\le C.
\]
Cover $B(y,r)$ by a bounded number of sets of diameter less
than $r$. On each such set the denominator dominates its
mass. Iterate on the finite tree, allowing a bounded density
at the root. All errors tending to zero in probability for
one trajectory thus remain negligible jointly.

Omit bands of radius $\delta>0$ about the dividing times,
and about zero and one. This has vanishing cost as
$\delta\downarrow0$ by Lemma~\ref{l:joint-digits} with
interval restrictions, the continuity in probability of
all the limiting integrals on shrinking intervals and the
density bound. For the ordinary Gaussian terms use bounded
approximations on fixed blocks as in the proof of that lemma.
At an edge with parameter $a$, up to $\lfloor(a-\delta/2)T/\hg\rfloor$
all digits eventually agree for almost every parent.
Beyond $\lfloor(a+\delta/2)T/\hg\rfloor$ the conditional law
of the entire tail tends to the Gauss law in total variation,
using \eqref{e:small} and \eqref{e:large} for indices in range.
The errors tend to zero in mean also for the varying parent
laws. Outside the bands the fixed blocks fit inside the
copied part or the fresh tail. Expose the children successively
and apply the joint digit lemma on each time interval.
The limiting random measures have independent restrictions
on disjoint intervals. This proves the tree law.

For a pair the largest mark among the three independent
parts of lengths $\bar a,1-\bar a,1-\bar a$ belongs to the
common part with probability \eqref{e:peak-prob}. It is unique
almost surely. On the common part the two copies have the
same digit index, and independent parts have distinct limiting
locations. The gap from the second largest distinct mark and
the peak comparison give the same conclusion for the actual
maximizing eras.

\section{Free functions for a vacuum germ}\label{sec:germs}

The rank in \eqref{e:rank-intro} counts Taylor coefficients.
To pass to observations on open sets we need a description
which also distinguishes smooth changes flat at the centre.
There is such a description for any vacuum metric.

\begin{theorem}\label{t:germs}
The smooth vacuum metric germs at a point with specified
orthonormal tetrad, up to local isometries taking one tetrad to
the other, correspond bijectively to four arbitrary smooth real
function germs of three variables and six of two variables at
the origin. Both constructions can be made by smooth tame maps
on successively smaller boxes near any fixed representative.

For each $l\ge2$ the vacuum $l$-jets in exponential coordinates
of the tetrad correspond diffeomorphically to the jets through
$l-2$ of all ten functions. With the six functions fixed,
the four functions give two canonical pairs off the central
sheet in the sense of \eqref{e:two-pairs}. On the restrictions
of all ten functions to a coordinate box and its sheet,
the kernel of the integrated form consists exactly of
variations of one sheet function, the normal connection
coefficient $f$ in \eqref{e:corner}.
\end{theorem}

Two symmetric hyperbolic systems in a spatial direction
give the correspondence. One solves the constraints in
prescribed coordinates. The other recovers those coordinates
by evolving a surface in a given spacetime. They have the
same characteristic speeds in the gauge used for the germ.
For related approaches see
the evolutionary formulation of the constraints in
\cite{Racz} and the prescription of four scalars up to
low harmonics in the exterior problem of \cite{CK}.

\subsection{A spatial Cauchy problem for the constraints}\label{s:leaves}
Consider a metric $\gamma$ and a covariant second form
$K^\flat$ on a box with coordinates $(x,y^1,y^2)$. Here
the lapse $N$ and shift $\beta$ refer to the \emph{spatial}
foliation by $x$ levels. Write
\begin{align*}
 \gamma&=N^2\dd x^2+h_{AB}(\dd y^A+\beta^A\dd x)
                             (\dd y^B+\beta^B\dd x),\\
 \varsigma&=\log\sqrt{\det\gamma},\quad
 \zeta=\log\sqrt{\det h},\quad h=e^\zeta\hat h,\quad
 \det\hat h=1,\quad N=e^{\varsigma-\zeta},\\
 D_x&=\partial_x-\lie_\beta,\qquad n=N^{-1}(\partial_x-\beta),
 \qquad S=(2N)^{-1} D_x h,\qquad \theta=\tr_h S,\\
 \kappa&=K^\flat(n,n),\qquad k_A=K^\flat(n,\partial_A),\qquad
 Q_{AB}=K^\flat_{AB}=\tfrac12 Hh_{AB}+q_{AB},\qquad
 \tr_h q=0 .
\end{align*}
In $D_x\zeta$ we treat the logarithm in these coordinates
as a scalar function.
Use $a^1=\log\hat h_{11}$ and $a^2=\hat h_{12}$ for the
two coordinates of $\hat h$. Define
\begin{equation}\label{e:pair-coordinates}
     \psi=\kappa-\tfrac12 H,\qquad
     \pi_I=e^{-\zeta}\tr
     (\hat h^{-1}q\hat h^{-1}\partial_{a^I}\hat h),
                \qquad I=1,2 .
\end{equation}
The pairing is invertible in $q$ by positivity on trace-free
forms. In fact the full canonical density of \eqref{e:theta} is
\begin{equation}\label{e:leaf-potential}
 \Theta=e^\varsigma\big(
 -2H\delta\varsigma+2N^{-1}k_A\delta\beta^A
             -2\psi\,\delta\zeta+\pi_I\delta a^I\big).
\end{equation}
To see this evaluate $\delta\gamma$ on the fixed basis
$(n,\partial_A)$. The first row is
$(2\delta\log N,N^{-1}h_{AB}\delta\beta^B)$ and the
tangential block is $\delta h$. Contract with the
trace-subtracted second form.

\begin{proposition}\label{p:leaf-data}
Vacuum Cauchy pairs in fixed spatial coordinates have
unrestricted local data
\begin{equation}\label{e:leaf-data}
 \mathfrak d(\gamma,K^\flat)=
 \big((\varsigma,\beta^A,a^I),(\psi,\pi_I)\,;\,
               (\zeta,\theta,H,k_A)|_{x=0}\big).
\end{equation}
These are eight functions on a box and five on its central
sheet. Recovery on smaller boxes is unique and smooth tame
near fixed smooth data. For Cauchy $m$-jets use the first
five functions through order $m$, the next three through
$m-1$, and on the sheet $\zeta$ through $m$ and the other
four through $m-1$.
\end{proposition}

\begin{proof}
Use $D,\Delta,\Div$ for the leaf metric $h$, with
$\Delta=D^A D_A$, and set $\ell=\dd_y\log N$. The scalar
curvatures satisfy
\begin{align*}
 \Scal_\gamma&=\Scal_h-|S|^2-\theta^2
                     -2N^{-1}D_x\theta-2N^{-1}\Delta N ,\\
 \Scal_h&=e^{-\zeta}\Scal_{\hat h}-\Delta\zeta .
\end{align*}
The lapse term contributes $+2\Delta\zeta$ and reverses
the sign of the second derivative. With the definitions
above the constraints read
\begin{equation}\label{e:spatial-evolution}
\begin{aligned}
 D_x\zeta&=N\theta+\partial_A\beta^A,\\
 2N^{-1}D_x\theta-\Delta\zeta
  &=e^{-\zeta}\Scal_{\hat h}-2\Delta\varsigma
       -|S|^2-\theta^2-2|\ell|^2\\
  &\quad+2\kappa H+H^2-2|k|^2-|Q|^2,\\
 N^{-1}D_x H-\Div k&=\kappa\theta-S:Q+2\ell\cdot k ,\\
 N^{-1}(D_x k)_A-\partial_A H
  &=\partial_A\psi-(\Div q)_A-\theta k_A+\kappa\ell_A-Q_{AB}\ell^B .
\end{aligned}
\end{equation}
For the momentum equations one may transport $y$ by
$\partial_x-\beta$, so that the shift vanishes and $D_x$
becomes $\partial_x$ on leaf tensors. In such coordinates
\[
 \nabla^\gamma_n n=-\ell^\sharp,\qquad
 \nabla^\gamma_n\partial_A=S_A{}^B\partial_B+\ell_A n,\qquad
 \nabla^\gamma_A\partial_B=D_A\partial_B-S_{AB}n .
\]
In the normal equation the $n\kappa$ terms cancel. In the
tangential equation the two contractions of $S_A{}^B k_B$
cancel and $\partial_A(\kappa+H)-\tfrac12\partial_A H
=\partial_A(H+\psi)$.

Use the first equation to evaluate $S$. For the blocks
$(\theta,\partial_A\zeta)$ and $(H,k_A)$ the symmetrizers
are $\diag(1,h^{-1}/2)$ and $\diag(1,h^{-1})$.
Indeed $D_x$ commutes with the leaf differential on scalars.
The derivative definitions propagate, and the remaining
terms use at most two derivatives of the first five
prescribed fields and one of the next three. Solve in both
$x$ directions \cite{Kato} by extending to a torus in $y$
and using finite propagation on smaller boxes. For smooth
tame dependence, commute spatial derivatives through the
first order system. In the commutator a high coefficient
norm multiplies only a low solution norm, by the product
estimate in Section~\ref{s:transfer}. Integrating first the
low energy gives bounds linear in the high norms with fixed
loss. Each variation solves the same principal system with
products involving at most one derivative of earlier
variations, apart from the prescribed fields. Difference
estimates on one further order identify these derivatives.
Finally recursion in increasing number of $x$ derivatives
gives the jet assertion. In particular the number of input
coefficients is exactly $D_m$ of Section~\ref{s:jets}.
\end{proof}

\subsection{Normalizing the slice by a tetrad}\label{s:pairs}
Denote the tetrad at $p$ by $(T,n,e_1,e_2)$, with $T$ timelike.
We seek a spacelike embedding $F(x,y)$ starting with the sheet
\begin{equation}\label{e:sheet}
                F(0,y)=\exp_p(y^A e_A) .
\end{equation}
Transport $T,n$ along its radii by the normal connection of
the sheet. Prescribe $T$ there as unit normal to the slice
and $n$ as normal to the sheet within it, towards increasing
$x$. Identify tangent vectors with their images under the
embedding and use $K^\flat_{ij}=\g(\nabla_i T,F_j)$,
$F_j=\partial_j F$. On the whole slice put
\begin{equation}\label{e:unit}
                 \varsigma=0,\qquad \beta=0,\qquad \psi=0 .
\end{equation}
The potential \eqref{e:leaf-potential} is now simply
$\pi_I\delta a^I$.

Gauss' lemma, the normal components of the geodesic equation
and normal parallel transport give at $x=0$
\begin{equation}\label{e:radial}
   h_{AB} y^B=y^A,\qquad
   S_{AB}y^A y^B=Q_{AB}y^A y^B=k_A y^A=0 .
\end{equation}
Conversely differentiation of the first identity gives
$\Gamma(h)^A_{BC}y^B y^C=0$. The next two identities make
the radii ambient geodesics, and the last fixes transport of
the normals along them. Thus these equations recover the
geometric prescription \eqref{e:sheet} including the normal pair.

Put $m=(-y^2,y^1)^t$. All data satisfying \eqref{e:radial}
are given uniquely by
\begin{equation}\label{e:corner}
   h_0=I+c\,mm^t,\quad S_0=mb^t+bm^t,\quad
   Q_0=md^t+dm^t,\quad k_0=fm .
\end{equation}
These are six unrestricted functions of $y$ since $b,d$ each
have two components. Indeed a smooth vector perpendicular
to $y$ is a smooth multiple of $m$, by division of the
components by the corresponding coordinate functions.
Apply this twice to the symmetric $h_0-I$. For $S_0$ divide
the diagonal entries by $-2y^2$ and $2y^1$, respectively,
using their vanishing on the two axes. The off-diagonal entry
is then fixed away from the axes and hence everywhere.
The proof for $Q_0$ is identical. These divisions have smooth
tame integral formulas. Positivity of $h_0$ holds near the
origin for every $c$.

We have determined the initial $\zeta,\theta,H,k$ and also
$a_0,a_{x,0},\pi_0$ by $h_x=2NS$ and
\eqref{e:pair-coordinates}. Take the four remaining arbitrary
smooth functions $A^I,P_I$ of $(x,y)$ by putting
\begin{equation}\label{e:four-patch}
     a=a_0+xa_{x,0}+x^2 A,\qquad \pi=\pi_0+xP .
\end{equation}
Solving \eqref{e:spatial-evolution} recovers the full sheet
data, including $S_0,Q_0$. Vacuum evolution gives the required
spacetime with the specified frame at the point. For variations
fixing \eqref{e:corner} the identity \eqref{e:leaf-potential} gives
\begin{equation}\label{e:two-pairs}
                 \delta\Theta=x^3\sum_{I=1}^2
                                  \delta P_I\wedge\delta A^I .
\end{equation}
In fact we can determine the entire kernel on a box.
For general variations integrate
$\delta\pi_I\wedge\delta a^I$. Test first against independent
variations of $A,P$ supported off the sheet. A kernel
vector must have $\delta a=\delta\pi=0$ there and hence
everywhere. At $x=0$ this makes $\delta h_0$ proportional
to $h_0$. Its radial contraction vanishes, so $\delta h_0=0$.
Now $\delta a_{x,0}=\delta\pi_0=0$ make $\delta S_0$ and
$\delta Q_0$ proportional to $h_0$, and again the radial
contractions give zero. Thus $\delta c,\delta b,\delta d$
and then $\delta A,\delta P$ vanish. Conversely $f$ enters
neither $a$ nor $\pi$. This proves the kernel assertion,
in particular weak nondegeneracy as soon as $f$ is held
fixed. The integral is on the chosen slice patch. The
form on a Cauchy torus includes the surrounding data.

\subsection{Recovering the slice and the free functions}\label{s:slicing}

We give a direct evolution for the embedding in the spatial
direction $x$. It works in an arbitrary smooth Lorentz
metric, with the volume density, shift and the scalar
$\psi$ prescribed. The point of using a first order system
is to be able to compare two embeddings on an open set by
finite propagation.

\begin{proposition}\label{p:slice}
Start with a parametrized spacelike two-surface and an
orthonormal normal pair $(T,n)$ on it, with $T$ timelike.
Prescribe smooth functions $\varsigma,\beta^A,\psi$ of $(x,y)$.
There is a unique germ of spacelike embedding $F$ extending
the surface at $x=0$, with the given unit slice normal $T$
and $n$ pointing towards increasing $x$ there, such that
\[
 \log\sqrt{\det\gamma}=\varsigma,\qquad
 \gamma_{xA}=h_{AB}\beta^B,\qquad
 K^\flat(n,n)-\tfrac12 h^{AB}K^\flat_{AB}=\psi .
\]
Here $n$ remains the normal to the leaves within the slice.
The solution depends smoothly and tamely on the metric
and data on smaller boxes.
\end{proposition}
\begin{proof}
Take as unknowns $F$, two independent spacelike tangents
$E_A$ along $F$ with positive Gram matrix $h$, and the
orthonormal pair $(T,n)$ perpendicular to them. The pair
adds one boost variable. Write $\nabla$ for the pullback
connection and set
\[
 N=e^{\varsigma}/\sqrt{\det h},\qquad
 k_A=\g(\nabla_A T,n),\qquad
 M^B Z=h^{BC}\big(\g(n,Z)E_C+\g(E_C,Z)n\big).
\]
Start with $E_A=\partial_A F$ on the sheet. Solve
\begin{equation}\label{e:slice-system}
\begin{aligned}
 F_x&=Nn+\beta^A E_A,\\
 \nabla_x E_A&=(\beta^B I-NM^B)\nabla_B E_A
      +(\partial_A\beta^B)E_B+N(\partial_A\varsigma)n+N k_A T,\\
 \g(\nabla_x T,n)&=\beta^A k_A+
                 N\big(\psi-\tfrac12 h^{AB}\g(T,\nabla_A E_B)\big).
\end{aligned}
\end{equation}
For an actual embedding the second equation is the derivative
of the first in $y^A$, using $\nabla_A E_B=\nabla_B E_A$.
Making this interchange before solving gives a symmetric
system.

Indeed use the following components of a state differential
in addition to $\dot F$,
\[
       \nabla_\delta E_A=p_A^B E_B+a_A n+b_A T,\qquad
       c=\g(\nabla_\delta T,n).
\]
Here $\nabla_\delta$ is covariant differentiation along the
variation. These are invertible linear coordinates since
$c$ determines the remaining boost. They absorb the
connection terms involving derivatives of $F$. With
$D=\partial_x-\beta^A\partial_A$, the principal system in
these components is
\[
 \begin{array}{ll}
 Dp_A^C=-Nh^{BC}\partial_B a_A,&
 Da_A=-N\partial_B p_A^B,\\
 Db_A=N\partial_A c,&
 Dc=\tfrac12 Nh^{AB}\partial_A b_B .
 \end{array}
\]
The equation for $F$ has no spatial derivatives. The positive
form
\[
    \sum_A(h_{BC}p_A^B p_A^C+a_A^2)+h^{AB}b_A b_B+2c^2
\]
symmetrizes the displayed blocks. Their nonzero characteristic
speeds relative to $D$ at a leaf covector $\xi$ are
$\pm N|\xi|_h$ and $\pm N|\xi|_h/\sqrt2$, precisely those
of the constraint evolution. Add any positive form on
$\dot F$. Thus the local Cauchy theorem \cite{Kato}
applies in both directions. The same commuted energy
estimates as for the constraints give smooth tame dependence,
using composition with the ambient metric and its connection.

It remains to verify that $E_A$ are the tangents. Put
$W_A=E_A-\partial_A F$, $C_{AB}=\nabla_A E_B-\nabla_B E_A$,
$C=C_{12}$ and $\cB^A=\beta^A I-NM^A$. Subtraction and
commutation give
\[
 \nabla_x W_A=-\cB^B C_{AB},\qquad
 \nabla_x C=\nabla_A(\cB^A C)
   +R(F_x,F_1)W_2-R(F_x,F_2)W_1 ,
\]
where $F_A=\partial_A F$. For the first equation use
$\partial_A\log N=\partial_A\varsigma-
h^{BC}\g(E_C,\nabla_A E_B)$. For the second, take the
curl of the first, using $C=\nabla_1 W_2-\nabla_2 W_1$.
The matrices $\cB^A$ are symmetric for the positive metric
obtained by reversing the sign on $T$. This homogeneous
linear system has zero initial data. Hence $W=C=0$.
Equations \eqref{e:slice-system} now give all three
prescriptions and uniqueness follows from the same evolution.
\end{proof}

Apply the proposition to \eqref{e:sheet} in the exponential
coordinates of the tetrad, with all three prescriptions
zero. Normal transport along the radii supplies the initial
pair smoothly in the metric. By finite propagation the
embedding on a smaller box is determined by the metric in
the given exponential box and the data on the intervening
sheet. The smaller box can be fixed for all nearby metrics.
Indeed the speeds are bounded on a common interval and the
embeddings stay in a compact subbox. Thus the construction
in Section~\ref{s:pairs} is reversed by recovering the embedding
and using \eqref{e:corner}, \eqref{e:four-patch} with smooth
divisions. In the other direction uniqueness for
\eqref{e:spatial-evolution} gives back the Cauchy pair on
a smaller box and vacuum uniqueness gives back the germ.

\subsubsection{Taylor orders}
The order $l-2$ jets of the functions in \eqref{e:corner}
give $h_0$ through $l$ and $S_0,Q_0,k_0$ through $l-1$.
With the four other jets they give $a,\pi$ through $l,l-1$,
respectively. Use \eqref{e:spatial-evolution} to compute $\zeta$
through $l$ and $H,k$ through $l-1$, in increasing numbers
of $x$ derivatives of the first order variables. The Cauchy
jet gives the metric jet by Gaussian evolution and passage
to exponential coordinates.

Conversely, in exponential coordinates the sheet is linear.
Its normals through $l$ follow from orthogonality and radial
normal transport using the metric through $l$. Recursion
in $x$ in \eqref{e:slice-system} gives $E_A,T,n$ through
$l$, since the connection uses just one metric derivative.
The first equation then gives $F$ through $l+1$, and hence
the required Cauchy jet.
The divisions in \eqref{e:corner} and \eqref{e:four-patch}
give precisely the asserted orders.

These smooth recursions apply also to formal vacuum jets.
Indeed the induced jets obey the constraints by Gauss and
Codazzi. The spatial recursion reproduces them, and the
spacetime recursion of Section~\ref{s:jets} then reproduces
the original metric jet. In particular the dimension in
framed exponential coordinates is
\begin{equation}\label{e:framed-count}
              D_l-4N_{l+1}+10=4\binom{l+1}3+6\binom l2 .
\end{equation}
Equivalently, start from \eqref{e:Vdim}, fix the metric
at the point and remove all pointed coordinate jets through
$l+1$ with identity differential by the unique exponential
normalization. This proves Theorem~\ref{t:germs}.

\section{Control from a shell of vacuum data}\label{sec:control}

We turn to observations on open sets within the oscillating
spacetimes. The following two results allow additional
changes of the surrounding data. The first is stated in
terms of a Cauchy pair in any prescribed spatial coordinates.
The second uses the functions of Theorem~\ref{t:germs}.

\begin{mainthm}[Local Cauchy freedom]\label{t:patches}
In a solution constructed for Theorems~\ref{t:existence}
and \ref{t:sky} with strict volume margins one can choose a
countable set of retained normals whose starting points have
closure of volume fraction greater than $1-\epsilon$.
There is a choice of infinitely many events on each normal
tending to the singularity. The choice can include one preassigned
normal from a density point of the population. List the
events in decreasing order of remaining time $\tau_j$.
There are spacelike coordinate cubes $K_j$ centred on
these events with smaller open cubes $O_j\Subset K_j^\circ$
about their centres, integers $m_j<\infty$ and numbers
$\epsilon_j>0$. On each $K_j$ take any smooth vacuum Cauchy
pair within $\epsilon_j$ of the original one in $C^{m_j}$.
All these choices can be made independently.

There is a single smooth development with compact Cauchy
surface satisfying Theorems~\ref{t:existence},
\ref{t:information}, \ref{t:common} and \ref{t:sky}, with
the reconstruction, horizon and pulse laws of
Sections~\ref{sec:field}, \ref{s:horizon} and \ref{sec:signal}, in which the
following hold.
\begin{enumerate}
\item Each selected normal is represented by a retained normal
with its original record and lifetime. At every assigned
$\tau_j$ it passes through the centre of a spacelike copy
of $O_j$ carrying the prescribed pair. The components of
the parallel tetrad determined by the limiting Weyl
axes in Proposition~\ref{p:axes} can be fixed in the
respective slice frames at all its events.
\item Each new starting point is a density point of the
retained population. Let $P_*$ be the closure of the
selected points after omitting the extra preassigned
point if it is isolated. Its volume fraction exceeds
$1-\epsilon$. Each patch
is crossed by a positive-volume set of retained normals.
\item A conformal identification of any two of these maximal
developments is an isometry. It identifies the normals and
parallel tetrads just specified. In particular the spacetime
metric germs in exponential coordinates of these tetrads
must agree at every prescribed event.
\end{enumerate}
The torus data can be kept arbitrarily close to the original
data in any preassigned finite norms. They can be chosen
continuously in the product of the smooth topologies of the
prescribed pairs.
\end{mainthm}

Across the construction a selected normal is followed by its
terminal label. Its point on the regular surface may move.
The pairs are given on neighbourhoods
of the closed cubes. The slice frames use the unit normal
and Gram--Schmidt on the ordered coordinate tangents. The time
vector of the parallel tetrad is the velocity of the chosen
observer. The sizes of the patches and of the allowed changes
can decrease very rapidly. The rest of the Cauchy data can
depend on all the prescriptions.

\begin{mainthm}[Smooth free functions]\label{t:smooth}
In Theorem~\ref{t:patches} there are independent choices at
each $\tau_j$ of four arbitrary smooth functions on a closed
three-dimensional box and six on its central two-dimensional
sheet, in open neighbourhoods of the original functions.
These are the coordinates of the full vacuum germ in the
parallel frame of the observer, as in Theorem~\ref{t:germs}.
The four functions form two canonical pairs in the sense
of \eqref{e:two-pairs}. The unmarked conformal geometry
determines all the functions on their entire prescribed
boxes. The torus data depend continuously in the product
topology and smoothly in any finite number of entries.
No nonzero variation in finitely many entries gives a Lie
derivative plus an infinitesimal conformal change on the
development.
\end{mainthm}

For example, one can prescribe every Taylor coefficient
of the spacetime metric in the parallel exponential charts
at all the events, subject to the vacuum equations and
closeness through a finite order at each event
(Corollary~\ref{c:formal}).

\begin{corollary}[Independent prescriptions at identical records]
\label{c:level-patches}
In both theorems one can arrange that $R=U(P_*)$ is compact
of positive length. On each level $U=r$ for $r\in R$, the
part of $P_*$ on the level has positive area. Let $Q_r$ be
the support of this area. For any countable dense subset
$R_0$ of $R$ one can select the observers densely in $Q_r$
for every $r\in R_0$, with independent prescriptions even
among observers on the same level.

The retained normals crossing infinitely many prescribed
patches form a set of Hausdorff dimension zero in the initial
surface. They contain a dense $G_\delta$ in $P_*$ and a
Cantor set of pairwise different records. For a dense
$G_\delta$ of $r$ in $R$, including $R_0$, they also contain
a dense $G_\delta$ in $Q_r$, hence a Cantor set with
\emph{one and the same} record.
\end{corollary}

The prescriptions are made at the selected centres.
Other observers crossing the patches sample the resulting
solution. In particular their records can form a residual
set of length zero in $R$.

\subsection{Local gluing across a time interval}\label{s:regular}

We turn to Theorem~\ref{t:patches}. During a long Kasner
epoch, a light front from a point travels much farther than
the observer at the point. We will modify data near that light
front on a second slice, leaving a central region of the second
slice untouched. Evolving back, we will prescribe arbitrary
nearby data on a small neighbourhood of the original point.
The geodesic from the untouched region can be required to
reach this point with prescribed position and frame.

There are related problems of joining gravitational fields
on one spacelike slice \cite{CD,CIP,MOT} and along null
hypersurfaces \cite{ACR,CR}. Our prescription concerns two
spacelike patches with timelike separated centres. Two
features enter the proof. Away from the light front we can
gain as many derivatives as needed on one fixed regular
interval. In the spatial Cauchy problem of
Proposition~\ref{p:leaf-data} the data can be concentrated
at a point while keeping a prescribed jet. The resulting
wave can have arbitrarily small effect on the motion of
the observer.

\subsubsection{The regular problem}
In Sections~\ref{s:regular}--\ref{s:gluing} use coordinates
$(s,z)$ on a regular strip $0\le s\le H_0$, slightly enlarged
at both ends. Let $\bar\g$ be a smooth vacuum metric with
spacelike slices, sufficiently close in fixed low norms to
a Lorentz metric depending only on $s$. The closeness required
for plane phases is specified in Section~\ref{s:optics}.
Work on fixed bounded boxes with room for the finite domains
of dependence of the evolutions below. We can use a larger
rectangular torus, with a smooth extension of the background
by cutoff to the time dependent metric outside a larger box.
In the application all these boxes will fit in the vacuum region.

Take a point $p=(0,0)$, a closed spatial cube $K$ about it
and four open concentric rectangular boxes on the second slice,
\[
                   B_0\Subset B_1\Subset B_2\Subset B_3,
                 \qquad D=\overline B_3\setminus B_0 .
\]
Suppose all null rays from $K$ to $s=H_0$ miss $\overline B_2$
and the entire causal influence of $K$ there is strictly
inside $B_3$. Use strict margins, stable under small changes.
Choose a timelike geodesic starting in $B_0$ at $H_0$ and
reaching $p$ backwards after a fixed proper length. Parallel
transport an orthonormal tetrad with its time vector the
observer velocity in the direction of increasing $s$.
Use smooth local coordinates for the ten numbers specifying
the endpoint and the tetrad there, taking components in the
slice frame of the metric. We refer to these as the observer
coordinates. Keep the initial geodesic and frame data at $H_0$
fixed. Finally assume that the finite prolonged adjoint matrix
of Proposition~\ref{p:kid} has full column rank for some order
near $D$ and near one closed cubical collar $A\subset K^\circ$
surrounding the origin on the first slice. The interior
of the region enclosed by $A$ can have local symmetries.

\begin{theorem}\label{t:gluing}
Under these hypotheses there is a fixed cube $O_*$ about
the origin with closure in $K^\circ$ such that every nearby
smooth vacuum Cauchy pair on $K$ can be realized on $O_*$
on the slice $s=0$ by changing data at $H_0$ only in $D$.
One can prescribe simultaneously any nearby observer
coordinates, in particular retaining the original ones.
The solution can be chosen by a smooth tame map with the
original choice at the reference data. Nearness of inputs
is required in only a fixed finite norm.
\end{theorem}

We use the estimates of Section~\ref{s:supported} and the
surjective form of the Nash--Moser theorem \cite{Hamilton},
as stated in \cite[Theorem~2]{HT}.
It gives a smooth tame local section
through the given point when the differential has a smooth
tame family of linear right inverses on a neighbourhood in
tame Fr\'echet spaces. All uses of this result will be on
a fixed regular strip. The costs and losses may depend on
the strip.

\subsubsection{The evolution and its regularity}
Use the relative wave gauge with fixed reference $\bar\g$,
\begin{equation}\label{e:reduced}
 W^\mu(\g)=\g^{ab}(\Gamma(\g)-\Gamma(\bar\g))^\mu_{ab},\qquad
                      \Ric(\g)-\tfrac12\lie_W\g=0 ,
\end{equation}
with spacetime indices. On the larger torus use $\Ric(\bar\g)$
on the right outside the vacuum region. Allow enough room that
changes propagated from our supports stay within the vacuum
box. On either slice prescribe a Cauchy pair and freely the
four time components of the metric. The lapse and shift give
the first time derivatives of the spatial components. Solve
$W=0$ algebraically for the four remaining time derivatives.
Indeed in coordinates adapted to the normal the coefficient
on those derivatives is invertible by the connection formula.
The normal Einstein equations, the constraints and
\eqref{e:reduced} give vanishing normal derivative of $W$.
Divergence of the trace reversal gives a homogeneous wave
equation for $W$ in vacuum. Thus the constrained evolution
solves the full equations there, also upon linearization.
This proof applies in the enlarged box since the perturbations
vanish near its sides.

Finite-time existence and stability in a neighbourhood of the
reference data follow from the ordinary quasilinear wave
problem \cite{Cauchy}. We recall the estimates used here.
The principal part is $\g^{ab}\partial_{ab}$ on each component.
The right hand side is smooth in the metric, its first derivatives
and fixed reference coefficients. Use the energy of the first
order system for $(\partial\g,\g)$ with spatial derivatives
commuted through order $j$. The coefficient commutator costs
the Lipschitz bound times the top norm plus the top coefficient
norm times a fixed low $C^1$ bound on the first order fields.
The product and composition estimates and integration over the
fixed interval therefore bound the solution by
$C_j(1+\|\mathrm{data}\|_{j+c})$, with a fixed loss allowing
for the data conversions and embedding. Time derivatives use
the equations. The first variation solves a linear wave system
with coefficients using up to two derivatives of $\g$. Each
further variation solves the same system with sources built
from products of lower variations with at most two derivatives.
The linear energy estimate and the product rule give tame
bounds with a fixed additional loss per differentiation.
To identify the derivatives, first subtract the equations
for two data, placing the differences of coefficients on the
right. The same estimates give continuity in each fixed order
using higher data orders. Subtracting the linearization and
estimating the quadratic remainder identifies first difference
quotients. Repeat on the variation equations. This gives
smooth tame dependence. The geodesic endpoint and frame
coordinates have the same property by the ordinary differential
equations on a fixed compact interval.

\subsection{Regularity inside the light front}\label{s:optics}

Here is the propagation estimate that permits us to deal
with a whole patch. It is enough to gain a fixed number of
derivatives, provided the estimate is tame in all higher
norms. Consider the system
\[
  P u=g^{\alpha\beta}\partial_{\alpha\beta}u+
                        B^\alpha\partial_\alpha u+C u
\]
with scalar principal part, on the strip of
Section~\ref{s:regular}. Write $b$ for all its coefficients,
$C^k$ for their norms including time derivatives and
\[
       D_j(f,h)=\|f\|_{H^j}+\|h\|_{H^{j-1}},\qquad j\ge1 .
\]
Use a lift in space if extending the coefficients to a
torus, with all relevant domains inside a single chart.

\begin{lemma}\label{l:light}
Assume $g$ sufficiently close in $C^2$ to a fixed metric
depending only on $s$, with spacelike slices. Suppose the
null rays from $K$ at zero miss a closed box $B$ at $H_0$
with a strict margin. For any fixed $a\ge1$ the solution
of $P u=0$ from data $(u,u_s)=(f,h)$ supported in $K$ satisfies
\begin{equation}\label{e:light}
 D_{j+a}(u,u_s)|_{H_0,B}\le C_j\big[
       D_j(f,h)+(1+\|b\|_{C^{j+c_a}})D_{j_0}(f,h)\big],
                \qquad j\ge j_0\ge 4 .
\end{equation}
The shift $c_a$ is independent of $j$. Localization can be
by a fixed cutoff near $B$. For each fixed $l$,
\begin{equation}\label{e:light-low}
      \|(u,u_s)(H_0)\|_{C^l(B)}
                  \le C_l(\|f\|_{L^2}+\|h\|_{L^2}) .
\end{equation}
The estimates can use a bounded number of coefficient norms
depending on $a,j_0$ in the first and $l$ in the second.
\end{lemma}

\begin{proof}
For $n$ on the unit sphere take the two plane phases
$\phi_\pm$ with initial value $z\cdot n$, solving
$g^{\alpha\beta}\phi_\alpha\phi_\beta=0$ with the two
different roots for $\phi_s$. They exist throughout the
strip. In fact take the time Hamiltonians given by the two
roots for $-\phi_s$ and start with spatial covector $n$
at initial foot $y$. In the time dependent model this covector
is constant and the spatial projections of the rays for
fixed $n$ are translations. By finite time continuous
dependence the covectors remain in a fixed annulus and the
projections are uniformly close to translations in $C^1$.
Thus they are diffeomorphisms on the lift. Obtain the phase
by taking the initial value at the inverse foot, since the
action integrand vanishes by homogeneity. For $\xi=\lambda n$,
$\lambda=|\xi|>0$,
\[
     \nabla_\xi(\lambda\phi_\pm(s,z,n))=y_\pm(s,z,n),
\]
the two initial feet. Indeed the differentiated eikonal
equation transports these gradients with initial value $z$.
In particular at $H_0$ for $z$ near $B$ the gradients
stay a fixed distance from $K$.

The $C^k$ bounds of the phases in $(s,z,n)$ on bounded
sets are $C_k(1+\|b\|_{C^{k+c}})$ with fixed $c$. To see
this, the top derivative of a flow solves a linear equation.
In every product the sum of derivative orders in excess
of one on the vector field and flow is at most $k-1$.
Interpolation between first and $k$th norms, induction
and integration give a bound linear in the highest norm
of the vector field. Apply this also to the implicit inverse
and use the equations for time derivatives.

At high frequency use the approximate solution with
multiplier on $(\widehat f(\xi),\lambda^{-1}\widehat h(\xi))$
given by
\[
       \sum_\pm e^{i\lambda\phi_\pm}
                    \sum_{r=0}^L\lambda^{-r}A_r^\pm(s,z,n).
\]
Insert a smooth frequency cutoff zero for $\lambda\le1$ and
one for $\lambda\ge2$. Leave the low frequencies in the initial
error. With $A_{-1}=0$ use transport
\[
    iT_\phi A_r=-P A_{r-1},\qquad
    T_\phi=2g^{\alpha\beta}\phi_\alpha\partial_\beta+
             g^{\alpha\beta}\phi_{\alpha\beta}+B^\alpha\phi_\alpha .
\]
On the initial slice take
\[
  \sum_\pm A_r^\pm=\one_{r=0}(I,0),\qquad
  \sum_\pm i\phi_{\pm,s} A_r^\pm
         =\one_{r=0}(0,I)-\sum_\pm\partial_s A_{r-1}^\pm .
\]
The roots are separated and the transports are along the
rays already constructed. The only high frequency errors
are the terms with $\lambda^{-L} P A_L$ in the equation
and $\lambda^{-L}\partial_s A_L$ in initial velocity. Linear
ordinary differential equations along the rays and the
product estimates give
\[
           \|A_r^\pm\|_{C^k}\le C_{k,L}(1+\|b\|_{C^{k+c_L}}).
\]
The shift is fixed since there are only $L+1$ steps.

Take $M=a+8$ and $L\ge M+2$. After $k\le j+a$ derivatives
of a term let $d$ be the number of powers of $\lambda$
obtained by differentiating the exponential. The coefficient
beside these powers is bounded by
\begin{equation}\label{e:phase-coeff}
               C_{k,L}(1+\|b\|_{C^{k-d+c_L'}}).
\end{equation}
In fact each of the $d$ phase factors uses one derivative
before paying for excess order. Interpolation uses the sum
of the excess orders in the high norm. A fixed number of
additional angular derivatives increases only the fixed shift.

For the errors keep the gain $\lambda^{-L}$. For the
approximation at $H_0$ near $B$, insert the integral over
$y\in K$ defining each initial transform. The phase
$\Psi=\lambda\phi_\pm-\xi\cdot y$ has $|\nabla_\xi\Psi|$
bounded below. Apply the transpose of
\[
        \frac{\nabla_\xi\Psi}{i|\nabla_\xi\Psi|^2}\cdot\nabla_\xi
\]
to the symbol $M$ times, first with a smooth truncation at
high frequency. This gives $\lambda^{-M}$ with at most
$M+1$ additional angular derivatives by homogeneity. Further
$y$ derivatives of these coefficients differentiate only
the linear $y$ in the gradient or rational expressions in
this gradient. They preserve \eqref{e:phase-coeff} with
constants depending on their number.

Put $l=\max(0,d-a)$. Integrate by parts $l$ times in $y$
in direction $n$ against $e^{-i\xi\cdot y}$ on the term
for $f$, and $\max(0,l-1)$ times for $h$ because of
$\lambda^{-1}$. For the errors just bound the same powers
of the transforms by $L^1$ norms of derivatives. The
remaining weight is integrable in three frequency dimensions.
The fixed supports allow us to bound the data factors by
$D_{\max(1,l)}$. For $l>0$ we have $k-d\le j-l$, and
otherwise $k-d\le j+a$. Consequently \eqref{e:phase-coeff}
times the data bound is bounded by the right side of
\eqref{e:light}. Indeed if $l>j_0$ interpolate the data
between $j_0$ and $j$, the coefficient between a fixed low
norm and $C^{j+c_a}$, taking $c_a$ large enough that the
two high exponents sum to at most one. This argument is
uniform in the truncation. For any fixed number of output
derivatives we can instead take $M,L$ larger than that
number plus eight and use no data derivatives at all.

Finally apply the linear wave energy estimate to the
remainder. At order $q$ it uses $D_q$ and the integrated
$H^{q-1}$ norm of the forcing, with a further term bounded
by $C_q(1+\|b\|_{C^{q+c}})$ times these quantities at a
fixed low order. This follows by commuting through order
$q-1$ with the first order system for $(\partial u,u)$
and using first the low energy controlling $C^1$ of this
system, as in Section~\ref{s:regular}. We can cut off the
errors in a larger box containing the domains of dependence.
The low frequency initial error has the same bounds by
compact support of the data. Taking $q=j+a$ proves
\eqref{e:light}, increasing $c_a$ for the coefficient term.
Fixed high energy and embedding prove \eqref{e:light-low}.
\end{proof}

We use this gain for the linearized reduced equations. Their
coefficients involve at most two derivatives of the metric.
For parameter derivatives ordinary smooth tame dependence of
the unrestricted solution operator in either direction will
suffice, by differentiating the equations and using the
energy estimate.

\subsection{Local variations of the data}\label{s:lift}
Use $z=(x,y)$ on the first slice. Choose a fixed closed
cube $K_1$ about zero strictly inside the region enclosed
by $A$. Write $\mathcal Y$ for the space of eight smooth
functions on $K_1$ and five on its central sheet as in
\eqref{e:leaf-data}, with the $C^j$ norms. Write
$D\mathfrak d_G$ for the differential at a vacuum pair
$G$ on $K$.

\begin{lemma}\label{l:lift}
For $G$ close to the reference data on $K$, there is a
smooth tame family of linear lifts $W_G$ of $f\in\mathcal Y$
to linearized vacuum pairs supported in $K^\circ$ with
\[
                     D\mathfrak d_G W_G f=f\quad\text{on }K_1 .
\]
At the reference data, every tangent Cauchy $m$-jet at
the centre with metric through first order and second form
in value zero has such representatives $w_r$, $r\downarrow0$,
with
\begin{equation}\label{e:small-jet}
 \|(w_r)_\gamma\|_{H^{j+1}}+
 \|(w_r)_{K^\flat}\|_{H^j}\le C r^{2-j},\qquad j=1,2 .
\end{equation}
\end{lemma}
\begin{proof}
Extend $f$ from the cube and sheet as in
Section~\ref{s:supported}. Solve the linearization of
\eqref{e:spatial-evolution} in both $x$ directions over
$K$, extending coefficients in $y$ to a larger torus.
One can extend the symmetrized matrices by cutoff, using
constant positive time matrix and zero spatial matrices
farther out. The solution on $K$ satisfies the linearized
constraints. Cut it off across $A$, keeping the interior.
The constraint source is supported in $A$. Subtract
$R_G$ on that collar applied to the source, using
\eqref{e:tameright}. This gives the desired support and
preserves the prescribed variation on $K_1$. The linear
energy estimate and \eqref{e:linear-tame} give smooth tame
dependence. In particular for a fixed $d$,
\begin{equation}\label{e:lift}
 \|W_G f\|_j\le C_j\big(\|f\|_{j+d}+
                       (1+\|G\|_{j+d})\|f\|_d\big)
\end{equation}
in ordinary $C^j$ norms. The shift pays for the two source
derivatives, the data conversions and Sobolev embedding.

For the jet assertion take the Taylor polynomials specified
by Proposition~\ref{p:leaf-data} and multiply by cutoffs equal
to one near zero, rescaled to support of radius $r$. Extend
these inputs by zero. The first five fields vanish to order
at least two, as does the initial $\zeta$ variation. All
the others vanish to order at least one. On each $x$ slice
the $L^2_y$ norms of derivatives of order $l$ of the first
group are $O(r^{3-l})$ and those of the second $O(r^{2-l})$
by the area of the support.

The initial variations of $(\zeta,\theta,\partial_A\zeta,H,k)$
therefore have $H^l_y$ norm $O(r^{2-l})$. The forcing of
their first order system uses at most two derivatives of
the first group and one of the second. Its derivatives of
order $l$ are $O(r^{1-l})$ in $L^2_y$ and vanish for $|x|>r$.
Integration in $x$ and the linear energy estimate give
$O(r^{2-l})$ for the solution in $H^l_y$ uniformly in $x$,
$l\le2$. The same bound holds for all mixed derivatives of
order $l$ in $L^2_y$ by the equations. The first equation
gives one further derivative of $\zeta$ with the same bound.
This proves \eqref{e:small-jet} before cutoff. The fixed
collar correction preserves it since \eqref{e:right} at
the reference data maps $H^{j-1}$ to
$H^{j+1}\oplus H^j$ also for $j=1,2$. The jet is unchanged.
\end{proof}

\subsection{Prescribing jets from a shell}\label{s:shelljets}

Linearize \eqref{e:reduced} at $\bar\g$, with the reference
fixed. The controls are Cauchy variations tangent to the
constraints at $H_0$, together with variations of the four
free time components, all supported in $D$. Read the Cauchy
jet at the fixed $p$ even when the endpoint of the geodesic
moves.

\begin{proposition}\label{p:shelljets}
At every finite order $m\ge2$ the map from the controls
to the variations of the Cauchy $m$-jet and the ten observer
coordinates is onto the entire tangent space.
\end{proposition}

\begin{proof}
First consider the variations $\lie_X\bar\g$.
They satisfy the linearized gauge if
$D W_{\bar\g}(\lie_X\bar\g)=0$. This is normally hyperbolic
in $X$ by the connection variation formula. Data for $X$
supported in the interior of $D$ at $H_0$ give permissible
controls there. Since the corresponding pullback is the
identity near the starting data, the endpoint varies by
$-X(p)$ and the frame by the inverse differential of the
flow, to first order.

We can obtain any finite spatial jet of $X$ at $p$. Extend
the desired jet by its polynomial times a smooth cutoff one
near $p$ and supported inside a radius $r$. Give it zero
initial time derivative and evolve to $H_0$. All fixed norms
in $\overline B_2$ tend to zero as $r\downarrow0$ by
\eqref{e:light-low}, since the initial $L^2$ norm tends to
zero. Cut both data to zero on a neighbourhood of $\overline B_1$
with transition inside $B_2$, keeping the rest. Their outer
support is strictly in $B_3$. Evolving back changes every fixed
jet by a quantity tending to zero by ordinary energy. The
linear image in a finite jet space is closed.

These spatial jets suffice to prescribe the observer
coordinates, the metric $\gamma$ through first order and
the second form in value. Take the value of $X$ to prescribe
the endpoint. In orthonormal spatial coordinates write
$X=Y+nN$ along the slice, with $N$ its unit normal. The
symmetric tangential derivative of $Y$ prescribes the
metric variation. The skew part gives all three spatial
rotations and $\partial_i n$ gives all three boosts.
Indeed pull the comparison back to the original observer
by pushing forward the slice basis. The pushed tangents
have normal components $\partial_i n$ up to terms fixed by
the value of $X$. Orthonormalization corrects the tangents
by a matrix determined by the symmetric variation, and
their unit normal is determined by the tangents. Thus time
derivatives of $X$ drop out. Now second spatial derivatives
of $Y$ give all first derivatives of $\gamma$ by the
invertible differentiated symmetric gradient, as in the
connection formula. The Hessian of $n$ prescribes the second
form by the normal variation formula. These last choices
leave the lower data fixed.

Having prescribed these lower orders and the observer
coordinates, subtract the resulting jet. Represent the
remaining tangent jet by $w_r$ of Lemma~\ref{l:lift}.
Supply zero free time components and determine time
derivatives by the linearized gauge. The wave data tend
to zero in $D_2$ and stay bounded in $D_3$. Evolve to
$H_0$. By \eqref{e:light-low} the data there tend to zero
on $\overline B_2$ in every fixed norm. Cut the Cauchy
pair and free time components to zero near $\overline B_1$,
keeping the data outside $B_2$. Subtract the differential
right inverse applied to the linearized constraint source
between the boxes. Restore time derivatives by the gauge.
These changes tend to zero in every fixed norm. The result
is an admissible control.

By linear energy in both orders, followed by interpolation,
the metric variations tend to zero uniformly in $H^{11/4}$
and their time derivatives in $H^{7/4}$ on the strip.
Thus the spacetime $C^1$ norm tends to zero, so the
variations of the endpoint and transported frame tend to
zero. On evolving back the changes at $H_0$ also give
vanishing errors at the prescribed jet order by ordinary
high energy. Closedness of the finite-dimensional image
now gives the desired jet with zero observer variation.
\end{proof}

\subsection{Linear control on an open set}\label{s:control}

Let $\g$ be a nearby vacuum background in the fixed gauge.
Allow small changes of the starting point and frame in
$B_0$ and of the travel length. The endpoint can now differ
from $p$. Denote the Cauchy pair at zero by $G$. For controls
on $D$ tangent at the current data write $\mathcal U_\g$
for their linearized Cauchy evolution to zero and
$\mathcal B_\g$ for the ten observer variations. Set
\[
                  \mathcal L_\g=D\mathfrak d_G\,\mathcal U_\g
                    \quad\text{on }K_1 .
\]

\begin{proposition}\label{p:control}
There is a fixed cube $O$ about zero with closure in
$K_1^\circ$ and a smooth tame family of linear operators
$\mathcal A_\g$ taking $f\in\mathcal Y$, $\beta\in\mathbb R^{10}$
to controls with
\begin{equation}\label{e:control}
    \mathcal L_\g\mathcal A_\g(f,\beta)=f\quad\text{on }O,\qquad
             \mathcal B_\g\mathcal A_\g(f,\beta)=\beta .
\end{equation}
The dependence includes all the parameters.
\end{proposition}
\begin{proof}
Evolve $W_G f$ of Lemma~\ref{l:lift} in linearized wave
gauge from zero with zero free time components. Make the same
cutoff and constraint correction at $H_0$ as in
Proposition~\ref{p:shelljets}. Call the resulting control
$C_\g f$. Its error $E_\g f=\mathcal L_\g C_\g f-f$ gains
any preassigned finite number $a$ of derivatives. In detail,
for a fixed sufficiently large $j_0$ and $j\ge j_0$,
\begin{equation}\label{e:control-gain}
   \|E_\g f\|_{j+a}\le C_{j,a}\big(\|f\|_j+
                  (1+\|\g\|_{C^{j+c_a}})\|f\|_{j_0}\big).
\end{equation}
Indeed without the cutoff the two evolutions cancel and
the readout gives $f$. All changes at $H_0$ are supported
in $\overline B_2$, where Lemma~\ref{l:light} applies.
Take a larger fixed gain to pay for the loss $d$ in
\eqref{e:lift}, the differential correction between the
boxes, the data conversions, the restriction to the sheet
and embedding. More explicitly, apply \eqref{e:light}
at input order $j-d'$ for a fixed $d'$ absorbing the
lift and initial wave conversion. Take $j_0$ above $d'$
by the required low order. Propagate the change back by
ordinary wave energy. In composing the estimates use the
low output bound first when multiplying by high derivatives
of later coefficients. Only finitely many gains will be
used, so the required low coefficient bounds hold on one
neighbourhood. We also have
$|\mathcal B_\g C_\g f|\le C\|f\|_{j_0}$ by energy and
the $C^1$ bound for the geodesic and frame equations.
All operators depend smoothly and tamely by the regular
estimates, without requiring any gain for their parameter
derivatives.

Fix $l=j_0$. At the original background the map
\[
       h\longmapsto(J^l_0\mathcal L_\g h,\mathcal B_\g h)
\]
is onto by Proposition~\ref{p:shelljets} with $m=l+1$
and the jet assertion of Proposition~\ref{p:leaf-data}.
The $l$-jet uses the appropriate variables for each of
the thirteen functions. Choose finitely many controls
giving a basis. For nearby backgrounds project their Cauchy
parts by \eqref{e:tameright} on $D$ and retain their free
time components. Their images still give a basis. This
yields a smooth tame finite-rank right inverse $T_\g$.
The fixed matrix inverse uses only low norms. The images of
its basis vectors under $\mathcal L_\g$ through order $k$
are bounded by $C_k(1+\|\g\|_{C^{k+c_l}})$ by the linear
estimates.

Modify the control to
\[
    A_\g(f,\beta)=C_\g f-
        T_\g\big(J^l_0 E_\g f,\mathcal B_\g C_\g f-\beta\big).
\]
Now $\mathcal B_\g A_\g=\beta$ and
$e=\mathcal L_\g A_\g-f$ has zero $l$-jet. It satisfies
\eqref{e:control-gain} for $a=1$ with $\|f\|_{j_0}$
replaced by $\|f\|_{j_0}+|\beta|$. Take a smooth cutoff
$\chi$ supported in the open unit cube and one on the
half cube. Multiply each component of $e$ by $\chi(\cdot/r)$,
restricting also the cutoff to the sheet for the last five
components. On $\mathcal Y\times\mathbb R^{10}$ set
\[
                S_\g(f,\beta)=\big(\chi(\cdot/r)e,0\big).
\]
Taylor's theorem and the product rule give
\begin{equation}\label{e:small-control}
       \|S_\g(f,\beta)\|_{j_0}
                  \le C r (\|f\|_{j_0}+|\beta|).
\end{equation}
Choose $r$ to make the operator norm less than $1/2$.

For this fixed $r$ the gain of one derivative makes
$(I+S_\g)^{-1}$ smooth tame. Indeed solve in the completion
at the low level and use $v=u-S_\g v$ inductively with
\eqref{e:control-gain} to obtain the higher estimates with
a fixed shift. For continuity and differentiation the
change in $v$ is
\[
  (I+S_{\g'})^{-1}
       \big[u'-u-(S_{\g'}-S_\g)v\big].
\]
The bounds in all orders and smooth tame dependence of
$S_\g$ give the successive derivatives and their estimates
by composition. Thus $\mathcal A_\g=A_\g(I+S_\g)^{-1}$
has \eqref{e:control} on the cube of radius $r/2$.
\end{proof}

\subsection{Exact gluing on a regular strip}\label{s:gluing}

\begin{proof}[Proof of Theorem~\ref{t:gluing}]
Let $G_*,b_*$ be the original Cauchy pairs at zero and
$H_0$. Use independent variables
\[
  a\in X(D),\qquad e\in C^\infty_D(\mathbb R^3,\mathbb R^4).
\]
At $H_0$ take $\mathcal P_D(b_*+a)$ with changes $e$ of
the four time components. Evolve in relative wave gauge
and write $G$ for the resulting Cauchy pair at zero,
$\mathcal E$ for the observer coordinates relative to the
original values. Use as target the unrestricted functions
of \eqref{e:leaf-data} on the closure of the cube $O$ in
Proposition~\ref{p:control} and on its central sheet. The
map on open sets
\begin{equation}\label{e:nonlinear-shell}
        (a,e)\longmapsto
   \big((\mathfrak d(G)-\mathfrak d(G_*))|_{\overline O},
                                              \mathcal E\big)
\end{equation}
is smooth tame. Its differential has a smooth tame right
inverse on a neighbourhood. Extend variations of the first
target to $K_1$ by the fixed extensions of
Section~\ref{s:supported} and apply $\mathcal A_\g$ with
the requested observer variation. Take the resulting control
as $(a',e')$. Its first component is tangent at the corrected
pair $\mathcal P_D(b_*+a)$, so differentiation of the
correction sends it to itself by \eqref{e:proj}.

The submersion theorem now gives a smooth tame local section
through zero. Take as
first target the difference of the functions extracted
from the prescribed and reference pairs. It is small in
the required finite norms by finite-order continuity.
Take the second target as specified. Both the prescribed
and the resulting pairs solve \eqref{e:spatial-evolution}
with the same free functions and sheet data on $O$.
Uniqueness on a smaller fixed double cone gives equality
on a cube $O_*$ about the origin as claimed.
\end{proof}

\subsection{Incoming data as parameters}\label{s:incoming}
We also allow a change of vacuum data on a closed cube
inside $B_0$ where the adjoint rank condition holds.
Use the unrestricted supported space there, projecting
first by the nonlinear correction on that cube. Add the
projected change to $b_*$ before the correction on $D$.
The two supports are disjoint. Keep the reference for the
wave gauge fixed. Include the starting point and frame in
$B_0$ and the travel length among the parameters and append
all parameters unchanged to the output of
\eqref{e:nonlinear-shell}. The differential right inverse
is triangular. Use the prescribed parameter changes, subtract
their contributions to the other outputs, then apply
Proposition~\ref{p:control} at the current parameters.
The smooth tame section therefore exists also for this
enlarged problem.

\section{Prescribing a sequence of observations}\label{sec:sequence}

The control theorem applies on a single regular interval.
To use it repeatedly we must preserve the singular ends,
allow for propagation of each new perturbation through
the earlier observations and keep the observers recognizable
in the final geometry.

\subsection{A sequence of regular strips}\label{s:strips}

We now choose a dense set of normals from
Theorem~\ref{t:existence} and make room for infinitely many
applications of Theorem~\ref{t:gluing} on each one. Use an
original solution with strict volume margins, also for
Theorem~\ref{t:sky}. Work in the density coordinates before
the constant rescaling of Section~\ref{s:compact}, with the same
rescaling for all the perturbed developments. Let $E_0$ be
the compact set of retained geodesic labels in the insertion
box. Use Euclidean balls in the terminal labels. Density one
here is equivalent to density one on the regular surface by
the smooth diffeomorphism near the compact set.

\subsubsection{An optical margin in a Kasner epoch}
Choose a small $0<\delta<10^{-4}$ and a label $\xend\in E_0$.
In each sufficiently late era at this label consider the cut of Section~\ref{s:slabs} just
before its last curvature hit. The incident parameter is
$1<u<2$ even for a one-hit era. Call the cut time $T$.
There is an interval of length at least $R^2/P$ on each
side, after enlargement of $P$, with root depths at least
$R/P$ and small errors relative to the free data. Put
\[
    \omega=(1+u+u^2)/R,\qquad t_c=T-H_0/\omega,\qquad
                        s=\omega(t-t_c),
\]
using $u,R$ at $\xend$ and a large $H_0$ fixed after choosing $\delta$. Centre the
strip at the point $p$ of the normal at $t_c$. Use the
fixed spatial flow coordinates $z$ and the rescaling
$\mu^2$, $\mu=\omega/N(p)$, of Section~\ref{s:limits},
with the modification in flow order specified below.
Replacing the trace at the centre by $\omega$ changes the
scale by $1+o(1)$. On every fixed box the metric on the
slightly enlarged strip is smoothly close to
\[
        -e^{-2s}\dd s^2+\sum_i e^{-2p_i s}(\dd z^i)^2 ,
                        \qquad -1/3\le p_i\le6/7 .
\]
All such boxes fit inside the tubes on both sides of the cut.
Their label displacements are $O(\eta)$ compared with the
inverse moderate margins. The normal has $z=o(1)$ on the
strip by its small physical speed. The finite ranks on both
slices follow by Proposition~\ref{p:kid} applied inside the
gap. Its proof uses just the estimates on a free piece with
these depths. Full column rank is preserved by the spatial
coordinate changes, constant scaling and invertible pointwise
changes of variables.

Here $p_1<0$ and $p_2,p_3>0$, possibly in either order.
Put
\[
              d=\int_0^{H_0}e^{-(1-p_1)s}\,\dd s,\qquad
                                1/2<d<1 .
\]
For a constant unit spatial covector $\nu$ a Kasner null ray
has displacement with absolute projection on $\nu$ equal to
$\int_0^{H_0}(\sum e^{-2(1-p_i)s}\nu_i^2)^{1/2}\,\dd s\ge d$.
The first component of any causal displacement has magnitude
at most $d$, and the total displacement has magnitude below
seven. Use a target cube $K$ at zero of half side $\delta/100$,
and open rectangular boxes at $H_0$ with half sides
\begin{equation}\label{e:rectangles}
 \begin{array}{c|ccc}
    B_0 & d-8\delta&\delta&\delta\\
    B_1 & d-6\delta&2\delta&2\delta\\
    B_2 & d-4\delta&3\delta&3\delta\\
    B_3 & d+\delta&10&10 .
 \end{array}
\end{equation}
The null rays from $K$ miss $\overline B_2$ strictly and
the causal influence is strictly inside $B_3$. The margins
persist for sufficiently late actual cuts. Allow a large
fixed half side $M>40$ for all the regular evolutions, enlarged
as necessary before taking the era late. Using nearly the
full available width in the first direction will keep a large
fraction of the observers near $\xend$.

There is a further margin after the strip. Throughout the
chart of half side $4M$, wherever the original nested solution
exists for $t\ge T$, we can bound causal speeds by
\begin{equation}\label{e:late-travel}
           |\dd z/\dd t|\le b(t),\qquad
                    \int_T^\infty b(t)\,\dd t<\delta/1000 .
\end{equation}
Use a positive smooth majorant with room. Indeed put
$\Omega_c=\Omega(t_c,\cdot)$ in the chart held fixed in
labels. As in \eqref{e:speed} the speeds are bounded by
twice the norm of $\mu\Omega_c N(t)\Omega(t)^{-1}$. This
starts with norm at most $2\omega$, and in the gap the
relative growth rate of each row norm is at most $-\omega/8$
for late eras. Thus the integral from $T$ to a time at least
$T+R^2/P$ costs at most $C e^{-H_0/8}$. For the remaining integral
apply \eqref{e:cone-integral} after this gap. The factor
$e^{-R/P}$ already gained dominates the cost $RP$. The
vertical segments back to the cut exist by nesting. First
choose $H_0$ large, then $M$, then take the era late.
In particular $|z(\xend)|_\infty<\delta/100$ by the small
physical speed on the strip and \eqref{e:late-travel}.

\subsubsection{The fraction removed from every ball}
Write $B^{\pm r}$ for adding or subtracting $r$ in each half
side of a box. Remove the closed spacetime region
\begin{equation}\label{e:holes}
      t\ge T,\qquad z\in\overline{B_3^{+2l(t)}}\setminus B_0^{-2l(t)},
                  \qquad l(t)=\int_T^t b(v)\,\dd v .
\end{equation}
A future causal path cannot enter this region from either
open side as $t$ decreases. For both terminal populations
discard the labels in the open set
\begin{equation}\label{e:label-holes}
                   \mathcal U=B_3^{+\delta/4}
                                   \setminus\overline{B_0^{-\delta/4}},
\end{equation}
read in the label chart. A trajectory with a retained limit
and obeying \eqref{e:late-travel} throughout the chart avoids
\eqref{e:holes}, even under a smooth auxiliary continuation
across the deleted region. From an intersection it would
stay in the chart subsequently and have a limit in $\mathcal U$.
The separation exceeds twice the total travel as required in
Section~\ref{s:ends}.

The boxes may be extremely anisotropic. At $t_c$ use the
flows in order $3,2,1$ with respective parameters $z^3,z^2,z^1$.
The bracket argument of Section~\ref{s:limits} applies for
either order since here all scaled brackets are small. In
particular for the map $Y$ from $z$ to labels,
\[
                 \mu\Omega(t_c,Y)\,\partial_zY=I+O(\eta).
\]
In the labels $(y,z_{\rm lab},x)$ the first flow has positive
$x$ speed, the second keeps $x$ fixed and increases $z_{\rm lab}$,
and the last changes only $y$ monotonically. Thus the parameters
are determined successively from the projections.

At the centre of this box put
\[
       a=(\mu e^{\ell_1}|\sigma^1|)^{-1},\qquad
                               \sigma^1=(1,q,f).
\]
This tends to zero by the scaled frame bounds. The log lengths
and coframe have moderate derivatives, the chart diameter is
$O(\eta)$, and $\ell_2-\ell_1,\ell_3-\ell_2$ are below $-R/P$.
On any fixed larger flow box,
chosen after $\delta$ and before the era, this gives
\[
            \partial_{\xx}z=(I+O(\eta))\mu\Omega(t_c,\xx).
\]
Thus the derivative has norm at most $2/a$, with the last
two rows bounded by $\eta/a$. The derivative of $z^1$ in
the fixed unit direction $\sigma^1/|\sigma^1|$ of the
centre is at least $1/(2a)$. All these bounds follow by
varying the unscaled coframe and log lengths by $O(\eta)$
on the chart.

The image of $|z|_\infty\le12$ has volume
at most $C a r^2$ in any ball of radius $r$. Write the
surface obtained before the last flow as $y=F(z_{\rm lab},x)$.
It extends with moderate derivatives on a convex inverse
moderate neighbourhood of the projection. Indeed use $x$
as parameter of the first flow with the unscaled triangular
dual $B_3$ whose $x$ component is one. From this curve use
$B_2$ with $z_{\rm lab}$ as parameter. The unscaled coefficients
and derivatives are moderate, so a sufficiently small inverse
moderate box suffices for these two ordinary differential
equations. At the centre $\dd(y-F)=\sigma^1$ since both
initial tangents annihilate $\sigma^1$. Throughout the box,
reduced if necessary while still containing the chart, the
derivative of $y-F$ in the fixed unit direction
$\sigma^1/|\sigma^1|$ of the centre is at least $|\sigma^1|/2$.
The last flow changes $y$ by at most $C/(\mu e^{\ell_1})$.
Thus every line in this direction meets the image in length
at most $C a$. Projecting the ball proves the volume bound.

Now take the larger flow box of half side at least $20/\delta$.
The derivative bound and first exit along straight segments
put the ball $B(\xend,3a/\delta)$ inside the chart. Throughout
it $|z^2|,|z^3|<\delta/4$ for sufficiently late choices.
Thus the removed labels there satisfy
$\big||z^1|-d\big|<9\delta$. They miss $B(\xend,c a)$ for a
fixed $c>0$ and occupy at most $C\delta a$ of each line in
the indicated direction inside the ball. Consequently
\begin{equation}\label{e:highfraction}
          |\mathcal U\cap B(q,r)|\le C\delta r^3
                 \quad\text{for all }r>0,\quad
                          |q-\xend|\le\delta a/1000 .
\end{equation}
Use the exclusion for $r<c a/2$, the line bound up to
$a/\delta$ and the previous volume bound for larger $r$.

Choose any small $\Delta>0$ before fixing the era. Require
the image of the box of half side $4M$ to lie in
$B(\xend,\Delta/10)$ and $a<\delta\Delta$. Then
\eqref{e:highfraction} also holds at $|q-\xend|\ge\Delta$
by the volume bound and the required radius to reach the
chart. For selecting \emph{future centres} exclude in addition
\begin{equation}\label{e:centres}
                      \delta a/1000<|q-\xend|<\Delta .
\end{equation}
This puts each future centre either inside
$|z|_\infty<\delta/40$ or outside the box of half side $4M$,
with strict margins. Only \eqref{e:label-holes} costs volume
in the actual geodesic population.

\subsubsection{Choosing the centres and levels}
\begin{lemma}\label{l:thin}
There are successive strips with increasing hit levels and
compact sets $P_*\subset E\subset E_0$ losing arbitrarily
little volume. A countable set of centres is dense in $P_*$
and each is used infinitely often. Every point of $P_*$
has density one in $E$, uniformly. The support of the volume
on $P_*$ is $P_*$ itself. A further preassigned density point
of $E_0$ can be used as a repeated centre, with the same
density assertion in $E$. One can choose the centres on
levels as in Corollary~\ref{c:level-patches}.
\end{lemma}

\begin{proof}
Take a compact subset of $E_0$ of arbitrarily small volume
loss on which density in $E_0$ tends uniformly to one. Use
Egorov's theorem on the supremum of the defects over rational
radii below $1/n$. We can first restrict to any fixed conull
set. Use the preassigned point separately if necessary,
reserving its density bounds.

\emph{Keeping area on the levels.}
Use coordinates $(r,v)=(u_1,y,z)$ in the original labels,
with inverse $\Psi$ to working labels. This is a smooth
change on a neighbourhood of the compact set since
$(u_1)_x>3/4$. Write $f_r(v)$ for the indicator of its
section, extended by zero. Use Lusin's theorem for the
measurable map $r\mapsto f_r$ into the separable space
$L^1(\dd v)$. At arbitrarily small further volume loss we
can restrict to a compact set $R$ on which the sections
vary continuously in $L^1$ and $\int f_r\ge c>0$.
Indeed small sections have arbitrarily small total volume
as $c\downarrow0$. Measurability follows by integrating
distances to a countable dense family. Take $R$ to be the
support of its restricted length measure. Fix any countable
dense $R_0\subset R$.

At step $j$ remove \eqref{e:centres} for the choice of
centres only. Choose $\Delta_j<e^{-j^2}$ and impose an
arbitrarily small bound on $\sum_j\Delta_j^2$. The loss
in each section is at most $C\Delta_j^2$ by bounded
coordinate derivatives. Each finite deletion preserves
$L^1$ continuity. Indeed its two boundary spheres meet
each level in area zero. The $v$ Hessian of
$|\Psi(r,v)-\xend_j|^2$ is positive definite near these
small spheres by the uniform lower bound on the singular
values of $\partial_v\Psi$. Thus the boundary level sets
are regular except at isolated critical points. Apply
dominated convergence on the section, using $L^1$
continuity for the change of the previous indicator.
The limiting sections still vary continuously by the
uniform summable losses and all have area at least $c/2$.

At every stage, including the limit, let $Q_r$ be the
support of the remaining section measure and $P$ the
support of the remaining volume. Then $Q_r\subset P$,
identifying the section with its image under $\Psi$.
In fact any open set meeting $Q_r$ has positive section
mass also at all sufficiently close records in $R$, by
continuity. It has positive volume since $R$ supports its
length measure. Conversely every open set of positive
remaining volume meets some $Q_r$, hence one for $r\in R_0$.
Thus $P$ is the closure of the union of these last supports.
Its sections have exactly the same area measures as before
taking the support, since the remaining set is compact.

\emph{Making the choices.}
In batch $n$ take a finite $1/n$-net of the current $P$
from the levels in $R_0$ just described and a finite
$1/n$-net in each of the first $n$ current $Q_r$ for
$r\in R_0$. Repeat all earlier centres and the extra point
in every batch. For each step of the batch choose $\Delta_j$
so small that all other distinct centres reserved so far,
including this batch, are farther away. Every centre remains
in its own support through the batch since a relative
neighbourhood survives. To ensure this in the limit, about
the selected support points so far take balls of radii $1/l$,
$l\le n$. Impose total future loss $C\sum\Delta_j^2$ less
than half the minimum of their positive current masses on
their respective levels. These finitely many requirements
are compatible with all earlier upper bounds.

Take $P_*$ to be the limiting volume support. The supports
are nested, so the nets give density in $P_*$ and in each
limiting $Q_r$ for $r\in R_0$. Set
$E=E_0\setminus\bigcup_j\mathcal U_j$ using only
\eqref{e:label-holes}. It is compact and contains $P_*$.
All losses can be made arbitrarily small in regular volume
by bounded Jacobians. At every point of $P_*$ the fraction
lost in any ball due to steps after $j$ is bounded by
$C\sum_{k>j}\delta_k$ by \eqref{e:highfraction} and
\eqref{e:centres}. Earlier deletions have positive distance
from this compact set at every finite stage. This gives
uniform density one in $E$, also at the extra point if used.

\emph{Separation of successive strips.}
The level $i_j$ of the designated exit at each step can
be taken arbitrarily late on its particular label. Require
all entries at this level to exceed all exits at the last
designated level by at least one. For each earlier chart
require the whole new box of half side $4M_j$ to be inside
$|z_i|_\infty<\delta_i/30$ or outside the box of half side
$3M_i$. This is possible for finitely many charts by
\eqref{e:centres} and shrinking label diameters. Under
propagation back to the earlier cut the changes stay within
$|z_i|_\infty<\delta_i/20$ or outside the box of half side
$2M_i$ by \eqref{e:late-travel}. It suffices to impose the
speed bound inside the larger chart since an entering path
cannot cross the spare width.

To retain the rescalings of Section~\ref{s:ends}, after
each step wait to a level where displacements on boxes of
integer radii up to the step number are smaller than all
earlier deletion margins. Each label has a later gap with
$3/2\le u\le3$ within a bounded number of hits uniform at
this stage. Use the digit bounds to finish the current and
next two eras. Choose the next intervention strictly beyond
all these gaps and boxes. For the full limit list on almost
every history require also that the displacements of these
boxes at and beyond cut $j$ be much less than $\Delta_j$,
including the adjacent time widths. We can take the cut
arbitrarily late after fixing $\Delta_j$. Almost every label
belongs to only finitely many $B(\xend_j,2\Delta_j)$ by
summability. Thus along almost every retained history every
fixed rescaled box still fits at all sufficiently late times.
\end{proof}

\subsection{Matching infinitely many observations}\label{s:matching}

The cost of Theorem~\ref{t:gluing} may increase without
bound along the selected strips. We use its tame dependence
on each individual strip to choose independent neighbourhoods
for all the prescriptions.

\begin{lemma}\label{l:back-maps}
Use complete spaces of smooth functions on fixed compact
charts with increasing $C^k$ or Sobolev gradings, their
closed supported subspaces and finite products including
finite-dimensional factors. Suppose for $j\ge1$ there are
smooth tame maps near zero
\[
     (x_{j-1},w_j)=F_j(x_j,y_j),\qquad
     \mathcal X_j\times\mathcal Y_j\longrightarrow
             \mathcal X_{j-1}\times\mathcal Z_j,\qquad F_j(0,0)=0 .
\]
Given a neighbourhood of zero for each output, there are
independent neighbourhoods $U_j$ of zero in $\mathcal Y_j$
each restricting just one finite norm, so that for every
$(y_j)\in\prod U_j$ there is a simultaneous solution meeting
the output conditions. It can be chosen continuously in the
product topology, smoothly in any finite number of the $y_j$
with the others fixed.
\end{lemma}

\begin{proof}
Reserve neighbourhoods on which
\begin{equation}\label{e:tame-block}
   \|F_j(x,y)\|_k\le C_{jk}
        (1+\|x\|_{k+r_j}+\|y\|_{k+r_j}),\qquad k\ge b_j .
\end{equation}
Choose scaled norms $p_j=c_j\|\cdot\|_{l_j}$ on $\mathcal X_j$
recursively starting with any sufficiently strong $p_0$.
After $p_{j-1}$ is fixed choose a convex neighbourhood for
\eqref{e:tame-block} with output in the desired open set and
$p_{j-1}(x_{j-1})<1/2$. For fixed $y$ require that the
difference of first outputs at $x,x'$ be bounded in $p_{j-1}$
by $p_j(x-x')/2$. Indeed joint continuity of the differential
at zero and zero direction gives a uniform bound on that
differential in the required output norm by one scaled input
norm in a smaller neighbourhood. Integrate on segments.
Increase $l_j,c_j$ and shrink $U_j$ so that
\[
        l_j\ge\max(b_j,l_{j-1})+r_j+j
\]
and the closed $p_j$ unit ball times $U_j$ lies in the
neighbourhood with room.

Start with $x_N=0$ and solve downwards. All $p_j$ are at most
$1/2$, and at each fixed $j$ the truncations are uniformly
Cauchy in $p_j$ by the factors $1/2$. For any higher order $k$
at $j$ use \eqref{e:tame-block} through a finite number of
subsequent levels, replacing a required order $l$ by
$\max(l,b_i)+r_i$ at the next input $i$. Eventually $l_i$
exceeds the required order, since a positive deficit decreases
by at least $i$ at every step until caught. This gives a
bound at order $k$ using only finitely many higher target
norms. Interpolation gives convergence at every order. The
high bounds are locally uniform in the product topology
at every fixed output order. Completeness and continuity
give the equations, the output conditions and continuous
dependence. For changes of finitely many targets the solution
above their indices is unchanged, giving smooth dependence
by finite composition.
\end{proof}

\subsubsection{The data passed from one strip to the next}
At step $j$ take the full tree of slabs from the exits at
level $i_{j-1}$ through those at $i_j$ of Lemma~\ref{l:thin}.
Use all nodes in the developed region of Theorem~\ref{t:local}.
Their number in this block is finite. Each exit has its own
time. One exit at level $i_j$ at time $T_j$ has the designated
shell for Theorem~\ref{t:gluing}. The first block starts on
$t_0$. On each selected normal use the original parallel
tetrad from Proposition~\ref{p:axes}, choosing its signs
and order once. Write $\tau_j$ for the
original remaining time at point $p_j$ on the normal of
label $\xend_j$. Take the levels late enough that these times
decrease strictly to zero.

Let $x_j$ consist of differences from the old solution at the
exits of level $i_j$, before adding the shell at this level.
\begin{enumerate}
\item On each exit take a smooth Cauchy pair difference. Use
fixed smooth masks supported at distance greater than
$3\beta_i h_i/4$ from the faces of the level $i=i_j$ cube.
On the designated exit use masks supported also in the union
\[
                |z_j|_\infty\le\delta_j/12\quad\text{or}\quad
                              |z_j|_\infty\ge M_j .
\]
Use unrestricted smooth functions before applying the masks.
The masks will be one on the actual changes from later levels.
\item For every distinct centre used through step $j$ keep
the position, tetrad and remaining time at its own exit of
level $i_j$. Use finite-dimensional coordinates relative to
the slice frame. At $t_0$ only the Cauchy data are needed.
\end{enumerate}
A centre first used at step $j$ has its incoming state supplied
by the following block.

To define $F_j$ project just the central part of the incoming
Cauchy change at the designated exit onto the constraints
using the correction on its small cube as in
Section~\ref{s:incoming}. Changes beyond $M_j$ do not enter
the regular problem by the chosen margins. Use the incoming
state of this centre and for travel length take $\tau_j$
minus the incoming remaining time. This is positive and close
to the old length. In applying Theorem~\ref{t:gluing} use the
fixed changes of units on the strip, multiplying the spatial
metric by $\mu^2$, second form by $\mu$ and proper lengths
by $\mu$. Take zero changes in the endpoint and relative
frame at $p_j$. Use as $y_j$ the unrestricted first target
of \eqref{e:nonlinear-shell}. For the actual prescription
extract \eqref{e:leaf-data} from the desired pair on $K_j$
and subtract the corresponding reference functions. This
operation is of first order and gives zero at the reference
data. We get the desired pair on the fixed smaller cube
$O_j$ and the specified point and frame there.

\subsubsection{Return to the original coordinates}
Evolve backwards in the density gauge from the exit cuts of
the block through its successive levels. At each node extend
the differences from the child entries by zero to the rest of
the old exit data and add them. Each child is at distance
greater than $7\beta_i h_i/8$ from the faces of its parent at
level $i$. Travel back through that parent is less than
$\beta_i h_i/100$. The changes starting at an exit within the
indicated support thus remain away from the faces and reach
the entry inside the common core where the old solutions
agree. The designated shell control is itself strictly inside
the next child core since its label diameter is much smaller
than the inverse moderate margin. These inequalities persist
for finite-norm smallness on the block.

For the regular density evolution solve first in relative
wave gauge. Obtain the density time by solving $\Box_\g t=0$
with the original constant starting value and normal derivative
$\alpha/V_\gamma$ in the direction of increasing $t$.
Transport the spatial labels from the starting slice along
the new level normals. The shift is zero and
$\partial_t(V_\gamma/N)=0$ by the wave equation, giving
the required lapse. The reference solution has this gauge
and the coordinate changes stay invertible by finite-norm
openness. Finite propagation holds also after this procedure
by the scalar wave equation and timelike transport. Wave
energy, ordinary differential equations, composition and
inversion on the fixed compact charts give smooth tame maps.
For inversion use a positive minimum singular value on a
slightly enlarged chart and differentiate the identities as
for the optical flow. The finite charts can be taken with
spare causal margins, extending the changes by zero away
from the support. In particular one may perform the density
coordinate change on the wave solution of the regular strip
itself. It identifies that solution on a neighbourhood of
the prescribed patch and geodesic with the one obtained
from the same Cauchy pair in density gauge, by uniqueness
and the spare margins. The slightly enlarged time interval
allows displacement of the slice $s=0$ in density coordinates.

For unrestricted inputs one needs only a smooth tame extension
of this evolution. The reduced equations with algebraic initial
gauge derivatives followed by the scalar wave and transport
give such a map off the constraints. At cuts continue ordinary
differential equations one strip at a time with matched slice
frames. On each block continue all incoming observers in this
way, transporting their frames and adding elapsed proper lengths.
These finite trajectories remain in the respective cores by
the old margins and finite smallness. For output $x_{j-1}$
keep the states of the centres used through step $j-1$ along
with the resulting pair differences on the earlier exits.
Keep all needed paths, finite solutions and coordinate changes
in $w_j$. Only the designated observer has target conditions
in this block.

For the actual finite truncations the masks act as identity.
Indeed start with zero changes at the final exits. By descending
induction all changes arriving at a level are confined to
the propagation of strictly later shells. At an earlier
designated exit this propagation stays in
$|z_j|_\infty<\delta_j/20$ or outside $|z_j|_\infty\le 2M_j$
by Lemma~\ref{l:thin}. Propagation through an intermediate
cut adds no support by extension by zero on the common core.
Take the masks one on these smaller sets within the allowed
face margins, using for instance distance at least
$4\beta_i h_i/5$ at an exit. All incoming data are vacuum,
by induction from zero and the common cores. Their central
part alone added to the reference is vacuum as well by the
support separation. Thus the preliminary projections also
act as identity and each control adds only the designated
shell support. The fixed speed bounds in all previous charts
can be retained with room by finite conditions throughout
each block. This proves the induction, including when many
of the ancestors are shared by different paths.

All maps are smooth tame near zero. Lemma~\ref{l:back-maps}
gives simultaneous matching with smooth convergence on each
fixed finite part. The actual support and constraint properties
pass to these limits. Any finite-order smallness on each block
may be imposed with orders and tolerances chosen
independently for all blocks.

\subsection{Keeping the singular histories}\label{s:tail}

Remove \eqref{e:holes} at and above every $T_j$. At the cut,
the upper and lower Cauchy pairs agree off the shell because
the incoming data there were used unaltered. All jets match
in density gauge on these open sets. Every compact time interval
meets just finitely many cuts. The resulting metric is smooth
and vacuum. By \eqref{e:late-travel} no future causal curve can
leave through the new faces as $t$ decreases. The old nested
faces keep their strict margins as well.

On each finite block impose the following finite
requirements in Lemma~\ref{l:back-maps}. Use errors from the
original solution below $\eta$ in the triangular variables
through the full orders used on each visited slab, including
the differentiated Weyl and intrinsic velocity estimates.
The block meets only finitely many levels, so even very large
costs in changes of variables are allowed. Retain the speed
bounds for all earlier charts and for the regular insertion
with room. Take the finite observer paths as close to the
original as required in the same physical and coordinate
bounds, including \eqref{e:terminal-bounds} with fixed
enlargements. Require the incoming remaining times on the
cuts within a factor two of their original values. Keep
strict margins in the regular chart inclusions for the
prescribed patches and observers. All these are conditions
in finite norms at the original solution.

The finite observers join with common position, velocity and
frame, and for each centre from its first prescription the assigned
remaining times differ by exactly the
elapsed proper length. The times at the cuts tend to zero.
Thus each designated geodesic has true remaining time $\tau_j$
at its prescribed point with the required parallel frame
components. Its limiting label is $\xend_j$.

\subsubsection{Extending the ordinary differential equations}
The new boundaries can be much closer to the retained labels
than the inverse moderate tube widths used in
Section~\ref{s:normals}. We explain how to keep the derivative
estimates there.

First fill the removed parts for the auxiliary equations
only. Inside each block the changes propagated backwards
are supported away from the lateral faces of the successive
ancestors and match across the intermediate cuts. Just above
each $T_j$ the later changes avoid the whole designated shell
with spare room by \eqref{e:late-travel}. Thus on that side we
have a smooth solution also on the old region with the
shell filled by the original solution. Continue the lower
data by regular evolution a short distance above $T_j$,
still in the gap on a common box about the shell. By the
strict speed bound the difference of the two continuations
is supported in \eqref{e:holes}. Multiply this difference
by a smooth time cutoff one near $T_j$ and zero before the
end of this short interval, adding it to the upper solution.
Use spatial metrics for the interpolation, keeping zero
shift and the density lapse. This gives the jets from below
at the cut and the actual metric off \eqref{e:holes}.
The operation is away from the original faces and all other
deletions. One can fix the intervals and enlarged boxes in
advance, including the regular continuations in the outputs
of the matching problem. There is no field equation required
inside the holes.

Keep the resulting fields close enough to the original ones
that the intrinsic velocity \eqref{e:weyl-flow} is defined
there too. For $\ell_N=\log N$, $a=N^2\gamma^{-1}$ and this
intrinsic velocity, add the new minus old values on the old
nested region to the global auxiliary fields of
Section~\ref{s:normals}. Extend the differences by zero
at the original faces. This is smooth since on each finite
stretch the changes are supported away from those faces.
At a change through a child entry the difference on the
cut is supported strictly inside that entry and vanishes
near the other entry faces. All common jets match.

Take the differences through $C^{j+c}$ on block $j$ smaller
than prescribed summable tolerances, $c$ a large fixed
integer. In particular preserve \eqref{e:terminal} with
$h=-\partial_t\ell_N$ in all required low orders and in orders increasing
to infinity, and preserve positivity of the auxiliary $a$
using its minimum eigenvalue on the finite support. Across
a short continuation use the triangle inequality on the
two contributions with the fixed cutoff derivatives. Thus
in every fixed order the bounds hold at sufficiently late
times and smooth bounds suffice on the initial finite
interval. The auxiliary fields coincide with the filled
metric fields on the original inverse moderate tubes. On
these tubes retain \eqref{e:late-travel} also in the filled
portions, using timelikeness of the intrinsic velocity there.

The terminal construction of Section~\ref{s:normals} now
applies. The displacements from retained terminal labels
are still much smaller than the original tube widths. Hence
the curves remain where the auxiliary coefficients coincide
with those of the filled metric. The argument after
\eqref{e:label-holes} excludes entry into any hole. Thus
they are true geodesics and intrinsic histories of the
vacuum metric. Uniqueness for a terminal label and moderate
$\pi/N$ identifies each selected normal with the corresponding
joined observer. Continue to the regular surface by the terminal
equations also when the first prescription occurs very late. Use the original value $\tau_*$ in the new time
function to define the common launching graph.

The maps from terminal labels to the regular region can
be kept as close as desired to the old maps in any fixed
orders. Indeed for these orders include one extra derivative
in the estimates from the start. On every finite interval
use compactness in that derivative, the common terminal
estimates and uniqueness at infinity to identify limits
as the finite solutions tend to the old ones. For the time
function use also the common integrable tail bounds on the
action and its derivatives. This proves the assertion by
imposing sufficient closeness on finitely many earlier
blocks. The same argument gives continuity in every fixed
order under product convergence of the targets. In this
case the increasing orders give uniform tail estimates
and the continuous finite maps give the required bounds
on earlier intervals.

\subsubsection{Recurrence on a level of the angle}
Each prescribed patch is in the true vacuum region. The
strict margins on its finite history and transversality
to the spacelike slice give crossings of that patch by all
sufficiently close retained neighbours of $\xend_j$. In fact
at each selected centre they have density one also in the
prescribed slice by Lemma~\ref{l:thin}. Local projection
between the spacelike slices by the geodesic flow of
\eqref{e:HJ} has invertible spatial derivative.

One can fix a small ball of labels about $\xend_j$ with this
crossing property for all allowed choices. The terminal maps
have uniform first derivative bounds down to each finite
level. The coordinate changes are controlled in the finite
block and transversality at the centre has a uniform lower
bound by the prescribed frame. Apply the implicit intersection
on an interior cube with spare margins, taking a separate
radius at each step. Write $V_n$ for the relative open union
in $P_*$ of these balls at steps $j\ge n$. Each is dense
by repetition. Their intersection gives a dense $G_\delta$
of infinitely many visits. It contains a Cantor set with
pairwise different records. Every nonempty relatively open
subset of $P_*$ has positive volume, so $u_1$ takes multiple
values there. Within such a set and $V_n$ choose two smaller
open sets with separated angle ranges and disjoint closures
inside the intersection. Iterate with diameters tending to
zero.

Now fix a rational ball $B$ in the $v$ plane of
Lemma~\ref{l:thin}. The records $r\in R$ where $Q_r$ meets
$B$ form a relatively open set by the continuity of the
section measures. The same holds on requiring the intersection
to meet $V_n$ as well. This smaller open set contains every
point of $R_0$ in the first one, by repetition on each
selected level. Their difference is a nowhere dense
$F_\sigma$ in $R$. Removing all these differences leaves
a dense $G_\delta$ containing $R_0$ on which every $V_n$
is dense in $Q_r$. Each $Q_r$ is perfect since its area
measure is nonatomic with full support. Intersecting the
open sets again gives a dense $G_\delta$ and a Cantor set
on this single record.

In the other direction any retained normal crossing the
$j$th patch has terminal label in $B(\xend_j,\Delta_j)$.
Indeed the crossing lies near the centre of the regular
chart at $s=0$, also after conversion to density coordinates.
The displacement to $T_j$ in this chart is less than nine
by the Kasner bound before \eqref{e:rectangles} and the
strict finite margins. The remaining travel satisfies
\eqref{e:late-travel}. Thus the label lies in the box of
half side $4M_j$, whose image is inside the asserted ball.
Since $\sum_j\Delta_j^s<\infty$ for every $s>0$, the set
of infinitely many visits has Hausdorff dimension zero.
The smooth maps to the launch surface and to the angle
preserve this upper bound. These arguments prove the
recurrence assertions of Corollary~\ref{c:level-patches}.

\subsubsection{The observations and the Cauchy torus}

The estimates in Section~\ref{s:weyl} give the unchanged
record at every retained label, with the same submersion
transported by the new map to the launching graph. The
clock and differentiated comparisons \eqref{e:ending} and
\eqref{e:Verr} use just the imposed estimates. For the latter,
each fixed finite segment has an open neighbourhood of
agreement with the true ordinary differential equations,
by the strict margins. The small initial errors needed for
calibration can be kept by closeness on the regular chart.
For the pointed limits
use the boxes retained by Lemma~\ref{l:thin}, with full
estimates in increasing orders. They give both the subsequences
needed for every end and the full list almost surely. All
estimates in Sections~\ref{s:ends} and \ref{s:strength} persist.
For the sky estimates take the same large fixed insertion
chart. Up to $t_a$ use finite-order closeness with the
original strict margins. In the rest of Section~\ref{s:phase}
use the same increasing orders in the triangular variables
also on the fillings. This preserves the uniform $C^1$ tail
estimates and smoothness at each fixed order. On retained
phases the flow still uses the true metric by the travel
bounds. In particular the momentum and clock estimates of
Lemma~\ref{l:pulse-clock} persist. This gives
Theorems~\ref{t:extremes} and \ref{t:stable} on the new
populations as well. For Section~\ref{s:horizon} the free
pieces of the comparison are unchanged. The estimates for
$F=N\Omega^{-1}$ and its brackets hold on the filled tubes,
and the strict margins keep all connections to the retained
ends in the true metric. Thus the volume, section and
common record laws hold with the new launch density.

Use the same compact extension in the original regular
chart and normalization at the new graph. The protection
\eqref{e:protected} with its causal margins works as before,
now also using the faces of \eqref{e:holes}. The desired
volume fractions persist by the strict margins on the
original populations, small total deletion and continuity
of the regular densities and Jacobians. The spatial laws
therefore follow with the new induced geometry. The extended
data have the required continuity and finite-norm closeness
by Section~\ref{s:compact} and the Appendix.

Absence of local conformal Killing fields persists. Indeed
one may impose the original finite tests for the zero
variation in Section~\ref{s:rigidity} along the changed
portions of the finite blocks. At a point with invertible
curvature the conformal factor of a formal infinitesimal
symmetry is constant by the Ricci argument. Higher derivatives
of the field are fixed by its first jet and curvature by
the differentiated Killing equation. Thus exclusion of
nonzero formal solutions by the finite jet estimates there
is open. Equivalently, normalize the sum of the norms of
the value, first derivative and constant factor to one and
take a convergent subsequence if a finite test fails to
persist. Use a finite cover on the compact portions of the
histories in each block.

\subsection{Identifying the prescribed events and frames}
\label{s:identification}

It remains to compare two of these compact spacetimes without
any marking. The constant mean curvature surfaces specified
by \eqref{e:CMC} are matched by a conformal identification
by Section~\ref{s:compact}, which also fixes the orientation
of time. On a positive-volume intersection of distinguished
intrinsic histories the full records agree. Theorem~\ref{t:recovery}
applies directly. It uses the pulse comparisons through
increasing orders, the small velocities with derivatives,
and open neighbourhoods of each finite history. All are
preserved by Section~\ref{s:tail}, even if every neighbourhood
meets infinitely many altered regions towards the singular
end. Thus the scale is one and both terminal labels and
analytic background inputs agree. For a self-map terminal
uniqueness and preservation of $H$ fix these histories
pointwise.
The positive-volume argument of Section~\ref{s:compact} gives
the identity.

\subsubsection{A match on the set of density points}
In the common torus coordinates any such isometry between
sufficiently small perturbations is arbitrarily close to
the identity in $C^1$ on the comparison surface. Otherwise
take pairs of perturbations tending to zero and isometries
violating this. The restrictions and their inverses have
uniformly bounded first derivatives by the Riemannian metric
bounds on the compact torus. The connection formula bounds
second derivatives. A subsequence converges in $C^1$ to
an isometry of the original surface preserving its second
form as well. It is smooth by the same connection formula,
and extends by Cauchy uniqueness to an isometry of the
original maximal development. That isometry is the identity.
This contradiction proves the required closeness, which can
therefore be imposed by restricting finitely many norms of
the regular data.

Use the same labels $E$ also for the intrinsic
curves. To justify this, at the regular scale a geodesic
from the central box ends within $C_0$ of that box by
\eqref{e:speed}. The intrinsic curve with that limiting
label returns within $2C_0$ of the central box, well inside
the protection with margin greater than $6C_0+10$. Both
curves exist at every good label regardless of the subsets
selected for the two volume requirements. The strict
inclusions persist for the new solutions by the speed
estimates and the exclusion of \eqref{e:holes}.

Let $P_1,P_2$ send terminal labels of the intrinsic curves
to their points on the comparison surfaces, using the
auxiliary extensions. They are local diffeomorphisms on
a fixed neighbourhood, arbitrarily close in $C^1$ to the
original map by Section~\ref{s:tail}. Thus for an isometry
$J$ the map
\[
                           \phi=P_2^{-1} J P_1
\]
is defined on a fixed neighbourhood of $P_*$ and the
extra centre if used. Indeed the original label map is
injective with invertible derivative there by uniqueness of
the extended flow and transversality. Use compactness to
take a common neighbourhood for the inverses. The map
$\phi$ can be made arbitrarily close to identity in $C^1$.
The comparison surfaces precede all first passages. Whenever
$a,\phi(a)$ both belong to $E$ the above comparison on
distinguished histories gives $\phi(a)=a$.

Take any $q\in P_*$ or the extra centre and suppose
$d=|\phi(q)-q|>0$. Take the ball of radius $4d$ about $q$,
small enough for its fraction of $E$ to exceed $0.99$ by
Lemma~\ref{l:thin} and uniform closeness. Require
$\|D\phi-I\|<1/4$ with Jacobian greater than $1/2$. The
half-radius ball maps into the larger one. The discarded
parts and their preimages remove at most $0.03$ of the larger
volume, less than the fraction $1/8$. There is a fixed point
of $\phi$ in the smaller ball, contradicting variation of the
displacement there by less than $d/2$ from its value at $q$.
Thus all these labels are fixed. Proposition~\ref{p:ends}
identifies their normals as well, since the end and bounded
tilt relative to $u_{\rm W}$ are preserved. The remaining
proper times agree.

\subsubsection{The parallel tetrad}
The limiting axes in Proposition~\ref{p:axes} provide
a way to compare all the frames at once. On the regular
comparison surface they can be kept uniformly close to
the original axes as \emph{unordered lines}, including
at centres first used arbitrarily late. Indeed that
proposition has a uniform tail bound here, by the
estimates imposed in Section~\ref{s:tail}. Stop at a
late finite time to make this tail small. On the finite
part use closeness of the terminal maps, the connection,
the Weyl projectors and the comparison surface. One may
compare the diagonal projections $D_\infty$ in local
orthonormal frames at the surface and use compactness
of the space of unordered orthogonal triples.

At every finite truncation the prescribed parallel
frames are exactly along these limiting axes. Beyond
the last cut both the histories and frames are the old
ones, by the zero terminal changes in
Lemma~\ref{l:back-maps}. In particular the same assertion
holds in the limit by convergence on finite parts and
the uniform tail bound. At each centre the sign and
order agree with the branch close to its old frame on
the comparison surface. To see this, multiply all the
unrestricted targets $y_j$ by a common number in $[0,1]$
inside the convex neighbourhoods of that lemma. The
matched frames depend continuously on this number,
and different signed permutations are uniformly separated.
The assertion holds at zero and hence throughout.

An isometry matching a normal therefore relates the two
parallel frames by a constant signed permutation. On the
comparison surface this permutation is arbitrarily close
to identity by the preceding bounds and the $C^1$ closeness
of the isometry, which preserves the time orientation.
It must be identity. The metrics thus agree in exponential
coordinates of the specified tetrads, proving
Theorem~\ref{t:patches}.

\subsection{Independent free functions approaching the singularity}
\label{s:prescription}

We prove Theorem~\ref{t:smooth}. Use the parallel tetrads in
Theorem~\ref{t:patches}. At each event start with a fixed
exponential box in the original solution, and form the slice
of Section~\ref{s:slicing} in it. Take nearby functions in
\eqref{e:corner} and \eqref{e:four-patch} on fixed boxes.
Solve the spatial constraints and develop the resulting
Cauchy pair into a smaller spacetime box, again in exponential
coordinates of its own tetrad. At the reference inputs this
returns the original metric there.

\subsubsection{Returning to the matching slices}
In the new normal coordinates use the \emph{same map} as
the original embedding of the $K_j$ slice, on a small cube
about the centre in $O_j$. By smooth dependence it is
spacelike, and its induced vacuum pair is close to the
original one in the required finite norms. At the centre
both metrics are Minkowski in the framed coordinates and
the embedding derivatives agree. Thus the relative tetrad
components in the slice frame are exactly the ones in
Theorem~\ref{t:patches}.

Extract the changes of \eqref{e:leaf-data} on this cube
and extend them by cutoff to the first target in
\eqref{e:nonlinear-shell}, retaining a smaller cube.
Use these targets in the construction of
Theorem~\ref{t:patches}. Uniqueness for the spatial system
gives the prescribed Cauchy pair on a still smaller cube.
Vacuum uniqueness then gives the new solution on a fixed
exponential box at the event.
The box fits in its local development with strict margins
uniformly for small changes, by the regular wave and
coordinate estimates.

\subsubsection{Size of the domains}
A conformal comparison identifies both tetrads and events
isometrically by Theorem~\ref{t:patches}. Thus the two
metrics agree throughout that fixed exponential box by
geodesic uniqueness. The localization argument of
Section~\ref{s:slicing} gives equality of the free functions
on fixed smaller boxes. The same reasoning with the smooth
local inverse gives recovery there by a smooth tame map
from the metric in the exponential box.

Choose the closed domains of independent prescription
\emph{inside these last boxes}. Extend the changes of the
functions from the closed domains to the original larger
domains by the smooth extensions in Section~\ref{s:supported}.
Restrict finite norms sufficiently at each event. These
operations give the independent open sets in the theorem,
with the inputs recovered all the way to their boundaries.
The choices of domains and tolerances may vary with $j$.
The recurring visits of Section~\ref{s:tail} hold also on
these smaller patches by using the latter for the fixed
interior cubes in that argument.
Product continuity and smooth dependence in finitely many
entries follow from Lemma~\ref{l:back-maps} and the regular
operations just used. For the terminal equations, varying
only finitely many entries keeps the entire solution beyond
their last block fixed. Hence these variations require only
ordinary smooth dependence over finite times.

Suppose such a variation were a Lie derivative plus an
infinitesimal conformal change on the development. Work on the
tubes of the affected observers including the comparison boxes. The factor is constant by the linearized
Ricci equation as in Section~\ref{s:weyl}. On a later unchanged
block the field and factor vanish by the absence of local
conformal Killing fields. Remove the Lie derivative by the
opposite infinitesimal flow. The metric variation now vanishes.
The geodesic and parallel equations from that block, with
unchanged remaining times, fix each observer and frame to first
order at each event. In the associated exponential charts
the metric variation vanishes on the comparison boxes.
Differentiating the smooth recovery gives zero variation
of every prescribed function. This proves Theorem~\ref{t:smooth}.

\begin{corollary}\label{c:formal}
At the events of Theorem~\ref{t:smooth} one may prescribe
independently arbitrary infinite formal vacuum jets in the
parallel exponential charts, requiring closeness in only
finitely many orders at each event. Even after fixing all
these jets one can vary the unmarked conformal geometry by
functions flat at the centres.
\end{corollary}

\begin{proof}
Apply the compatible Taylor recursions of Theorem~\ref{t:germs}
to obtain the ten formal series at each event. For an input
tolerance in $C^k$ take the change polynomial through degree
$k$ sufficiently small in that norm. For each higher homogeneous
term of degree $l$ multiply by a smooth cutoff equal to one
near zero on a ball so small that the $C^{l-1}$ norm is
below $2^{-l}$ times half the tolerance. This is possible by
homogeneity. The series converges smoothly with the specified
jet. Every remaining allowance permits nonzero changes flat
at zero. Use Theorem~\ref{t:smooth} to distinguish them.
\end{proof}

\section{Discussion}\label{s:discussion}

An observer with a gyroscope sees a simpler pattern than
the sequence of Kasner exponents might suggest. The
directions of greatest expansion and contraction change
repeatedly. Yet the three principal Weyl lines settle
to fixed axes. During a change of triangular frame the
rotation of the curvature projectors cancels the rotation
of the frame itself. The residual rotation over the
entire remaining history tends to zero even for the
exceptional records allowed in the construction.

The era counts have two roles. Their continued fraction
$U$ determines the scale of spatial agreement and is
itself a position variable in the gravitational symplectic
form. Prescribing finitely many entire records leaves the
form weakly nondegenerate. A sequence accumulating at a
single point of one level can already determine $Q_2$
everywhere. Even one bit per era suffices with grouped
observations. Suppose the fields differ but the central
records agree. The first Taylor term of the change along
the sampling curve sets the length of the shared prefix.
Beyond this length the two records have product frequencies
in the group average of Theorem~\ref{t:one-bit}.

With $Q_2$ fixed, its momentum lies in the kernel of the
restricted form. Its moments can still be varied while
keeping all the sampled labels and any finite list of
late readings fixed. The conformal geometry detects
each such change. If only the observers are to be kept,
the test in
Theorem~\ref{t:angle-sets} counts how many changes of
angle can be distinguished at each resolution.

Counting independent readings at finitely many events
can give little indication of the number of free fields. One metric
jet of order $1+q(m-1)$ suffices for $q$ nearby readings
of order $m$, even along a single worldline. This degree
is sharp for interpolation by linearized waves in flat
space. Each reading uses $m-1$ orders starting at curvature.
With the choice of surrounding data in Theorem~\ref{t:exact},
a function of $y$ alone can vary all these readings in
the parallel frame. The required modes can have very
high degree and the attainable neighbourhood can shrink
with every added reading. The two incoming pairs are
distinguished by following the geometry all the way to
the singularity.

Across disjoint regions we can prescribe infinitely many
jets with the entire angle field fixed, by distributing
the observations among the regions. Repeated prescription
of whole smooth germs on one worldline uses additional
changes of the surrounding data. The six functions on a
sheet in Theorem~\ref{t:smooth} account for the quadratic
term in \eqref{e:front-count}. Each prescribed patch is
visited by a set of observers of positive volume. Those
crossing infinitely many patches have Hausdorff dimension
zero and can contain a dense $G_\delta$ even on individual
levels of the angle.

Spatial averages depend on the clock. At an era ending,
take a ball of radius $n^2/L_n$. At almost every centre the
fraction sharing the first $n$ counts tends to zero. Along
a subsequence half the neighbours start arbitrarily long
eras at $n+1$, the other half at $n$. The two expansions
of a nearby rational angle place the observers on opposite
sides one era apart. Enlarging this ball by $(\log n)^3$
makes the future laws tight, but they still fail to converge.
At common proper time the analogous ball of radius
$(\log L)^2/L$ samples the limiting Weyl distribution at
almost every centre. Here the exceptional laws for smaller
balls arise near a closed horocycle.

The particle horizon selects its own neighbourhood of
singular ends. Its launch volume decays like $Le^{-2L}$
up to powers of $\log L$. The range of angles in it
fluctuates on an exponential scale. When the range is
large, less area on a single level fits inside the horizon.
The logarithms add to the same volume law. The number of
common eras divided by $L$ visits the whole interval
$[0,2/(3\hg)]$ in the limit. The local Weyl profile gives
the clock for the Brownian fluctuations in this count.
At the first possible disagreement, the range of angles
typically occupies only a small fraction of the interval
consistent with the common record. Its limiting fraction is
independent of both the profile and the Brownian motion.
The two spatial measurements use the same lattice orbit,
first at a time of order $\log L$ and then at one of order $L$.

On a light ray the change from a curvature clock to affine
length biases the Kasner exponents in \eqref{e:tilted}.
This bias cancels in the distribution of the three
logarithmic lengths. The largest tidal forces come from
transitions of negligible duration in the limiting law,
near a type II pulse with $u=\sqrt2$. The largest
normalized affine length occurs near $u=\sqrt3$.
The two clocks give different weights to the weak passages
of a long era and the large peak announcing it, allowing
both contributions to be separated on one ray. Clipping at
fixed amplitude separates them on a normal as well. At
powers $1/2$ for the excess and $3/4$ for the capped signal,
both measurements record the same Gaussian fluctuation,
independent of the largest peaks.

Two questions remain about the extent of the oscillatory
population. The first is to follow observers in the regions
discarded between successive transitions. Near a zero of
a curvature coefficient the displacement of the transition
can be large and its spatial derivative larger still.
One must also allow more than one active term in the
equations. The second is whether oscillations on a set of
positive volume persist for an open set of regular vacuum
Cauchy data. In our construction the data surrounding a
prescribed region can depend on the prescription. A
stability theorem would have to control those data under
evolution from the regular surface.

\appendix
\section{Extension to a rectangular torus}\label{s:extension}

We give the local extension argument of \cite{Prescribed} in
the form needed here, with a fixed amplitude so the resulting
choice is smooth in the prescribed vacuum pair.

\begin{proposition}\label{p:extension}
Let a closed rectangular box lie inside a slightly larger
open box in the interior of a fundamental rectangle of a
flat three-torus. Fix a nonflat Kasner pair
$(I,-\diag(p_i))$, with the exponents allowed to vary in a
compact set of such triples. For any prescribed finite order
and accuracy, smooth vacuum data sufficiently close to this
pair in finitely many higher norms on the larger box admit
a smooth vacuum extension on the torus agreeing on the closed
box and within the given accuracy globally. One can make the
choice smoothly for smooth families of such local data, including
Banach parameters.
\end{proposition}
\begin{proof}
Enclose the smaller box in a smooth closed domain $P$ in
the larger box with connected exterior $\Omega$. Use the
constraints
\[
 \mathcal C_0=\Scal_\gamma-
 \frac{\tr((\Pi\gamma)^2)-\tfrac12(\tr(\Pi\gamma))^2}{\det\gamma},
 \qquad
 \mathcal C_i=\partial_j(\Pi\gamma)^j{}_i-
                        \tfrac12\Pi^{jk}\partial_i\gamma_{jk}.
\]
At $\Pi_0=I-\diag(p_i)$ take diagonal metric variation $h$,
momentum variation $\pi$, and write
\[
        Z=\pi+\Pi_0 h-\tfrac12\tr(\Pi_0 h)I,\qquad
                      p:Z=\sum_i p_i Z_{ii}.
\]
For fixed diagonal $h$, $Z$ may be any symmetric matrix.
The linearization on these variations is
\begin{equation}\label{e:torus-L}
 L(h,\pi)=
 \left(\sum_i P_i h_{ii}+2p:Z,\ \partial_j Z_{ji}\right),
                      \qquad P_i=-\Delta+\partial_i^2+1-p_i .
\end{equation}
Indeed the numerator of the algebraic term vanishes at the
background. Its variation is
$-2p:Z-\tr(\Pi_0 h)$, and the scalar curvature variation is
$\partial_i\partial_j h_{ij}-\Delta\tr h$.

\subsection*{A supported solution operator}
For sources supported in $\overline\Omega$ use an operator $B$
gaining one derivative with
\[
              \Div Bf=f-\rho\int f,\qquad \int Bf=0
\]
for a smooth unit mass bump $\rho$ in $\Omega$. We explain
the second condition as it is needed for iteration. Cover
$\overline\Omega$ by finitely many patches meeting $\Omega$
in sets star-shaped with respect to balls. Near the smooth
boundary use the region above a graph of small slope in
a cylinder and a ball near the top. Partition smoothly and
transfer integrals along a spanning tree of overlaps. At a
leaf subtract a bump in the overlap of mass equal to its
integral, adding it to its parent. At the root subtract
$\rho\int f$. Apply \eqref{e:divergence} to each zero-integral
piece. For the mean correction choose smooth $X_i$ on the
torus agreeing with lifted coordinates near $P$. The three
cyclic fields
\[
                     (e_j-\nabla X_j)\times(e_k-\nabla X_k)
\]
are divergence free, supported inside $\Omega$, and have
averages $e_i$ by integration by parts. Subtract the output
mean using these fields. We obtain the stated operator with
the Sobolev bounds and smooth translation conjugation proved
for \eqref{e:divergence}. The extra corrections are finite
rank with smooth kernels, as seen for the mean by testing
the segment formula on constants. All formulas extend to
bounded operators on the full spaces with cutoffs.

For vector source $g$ symmetrize $B_i B_k g_j$ in $i,k$
to obtain $T_{ikj}$. Then
$Z_{ij}=\partial_k(T_{ikj}+T_{jki}-T_{ijk})$
has divergence $g-\rho\int g$ by the zero mean of $B_k g_j$.
It gains one derivative. For a mean-zero scalar $b$ one has
a supported decomposition
\begin{equation}\label{e:puresquare}
        b=\sum_i\partial_i^2 f_i,\qquad \int f_i=0,\qquad
                      \|f_i\|_{H^{m+2}}\le C_m\|b\|_{H^m}.
\end{equation}
Indeed iterate $b=\sum_i\partial_i B_i b$ four times on
successive outputs of $B$. Each fourth derivative has a
repeated index. Leave that pair outside and absorb the
other two derivatives into $f_i$.

Every such $b$ can also be realized as $p:W$ for a symmetric
divergence-free tensor $W$ of zero mean with no loss of
derivatives. Put
\[
    W^{ij}=(e_i\partial_j-e_j\partial_i)
                       (e_i\partial_j-e_j\partial_i)^t,\qquad
    D_{ij}=p:W^{ij}=p_i\partial_j^2+p_j\partial_i^2 .
\]
The three cyclic $D_{ij}$ span the pure squares since the
absolute determinant is $2|p_1p_2p_3|>0$. Apply the corresponding
combinations of $W^{ij}$ to the $f_i$ in \eqref{e:puresquare}.

For scalar source $f$ first subtract $2p:Z$. If the remaining
integral is $b_0$, use $h=b_0\rho I/2$ keeping $Z$ fixed to
remove that integral. Decompose the new mean-zero source by
\eqref{e:puresquare}. Add to $h$ the diagonal entries
$f_i-\frac12\sum_j f_j$. Since
$P_i-\frac12\sum_j P_j=\partial_i^2-p_i$, the remainder
$\sum_i p_i f_i$ has zero mean and belongs to $H^{m+2}$.
Remove it by the preceding divergence-free construction,
including the factor two in \eqref{e:torus-L}. Recover $\pi$.
This proves the existence of a supported operator
\begin{equation}\label{e:torus-R}
  R:H^m\oplus H^m\longrightarrow H^{m+2}\oplus H^{m+1},
      \qquad LR(f,g)=(f,g-\rho\textstyle\int g).
\end{equation}
Its dependence on the exponents and its translation conjugation
are smooth in operator norm, by the finite compositions above.

\subsection*{The three remaining integrals}
Choose three disjoint balls in $\Omega$ away from the cutoff
of the prescribed pair. We construct a symmetric $S$ and three
pairs $(h_i,\pi_i)$ in their union such that
\begin{equation}\label{e:obstruction}
     L(0,S)=L(h_i,\pi_i)=0,\qquad
     \tfrac12\int\langle S,\partial_r h_i\rangle
                           = c_i\delta_{ri},\qquad c_i>0 .
\end{equation}
Here the pairing is Frobenius. In ball $i$ take a nonzero
smooth compactly supported $\phi_i$ even in each coordinate
about its centre. For cyclic $i,j,k$ let the diagonal of
$h_i$ in this order be $(0,P_k\phi_i,-P_j\phi_i)$, setting
$Z=0$ to determine $\pi_i$. This solves \eqref{e:torus-L}
by commutation. Write
\[
             Q=D_{ik}W^{ij}-D_{ij}W^{ik},\qquad
                         F=Q_{jj}P_k-Q_{kk}P_j .
\]
Use $Q\partial_i F\phi_i$ as $S$ in this ball. It has zero
divergence, contraction with $p$ and mean. Integration by parts
gives
\[
     \int\langle S,\partial_r h_i\rangle
                  =\int(\partial_i F\phi_i)(\partial_r F\phi_i).
\]
The integral vanishes by parity for $r\ne i$ and is positive
for $r=i$. Indeed the coefficient of $\partial_i^6$ in $F$
is $-(p_j+p_k)\ne0$, and a nonzero constant coefficient
operator cannot annihilate a nonzero test function by Fourier
transformation. This proves \eqref{e:obstruction} uniformly
on the compact exponent set.

\subsection*{The nonlinear extension}
Use a fixed small amplitude $\delta_0>0$. Cut off the prescribed
variation from the background, leaving it unchanged near $P$,
to obtain $A$ of norm at most $\delta_0^2$ in the target
space of \eqref{e:torus-R} at a fixed order $m\ge3$ large
enough for the desired spatial accuracy. Write $\mathcal C$
on variations about the background. For $|z|\le1$ set
\[
       V=A+\delta_0\left((0,S)+\sum_i z_i(h_i,\pi_i)\right).
\]
Then $\mathcal C(V)=O(\delta_0^2)$ in the source norm also
after differentiation in $z$, and has support in
$\overline\Omega$ by the exact prescribed equations. Solve
\[
       U=-R\big(\mathcal C(V)+
           \mathcal C(V+U)-\mathcal C(V)-LU\big)
\]
with diagonal metric correction. The nonlinear difference
after the first term has Lipschitz constant bounded by
$C(\|V\|+\|U\|+\|U'\|)$ on the segment between corrections
$U,U'$ by Sobolev multiplication. Thus for small $\delta_0$
the map contracts on a ball of radius $C'\delta_0^2$.
Iteration from zero preserves support. Use the full-space
extension of $R$ and translation conjugation as in
\eqref{e:solve} to get smoothness through the support boundary
and smooth dependence on the parameters. The correction and
its first $z$ derivatives are $O(\delta_0^2)$.

By \eqref{e:torus-R} the constraints reduce to
$(0,\rho\,\mathbf m(z))$, the vector being the integrated
momentum constraint. But on the torus
\[
       m_r=-\tfrac12\int\langle\Pi-\Pi_0,\partial_r(\gamma-I)\rangle
                       =-\delta_0^2 c_r z_r+E_r(z)
\]
with $E_r=O(\delta_0^3)$ in $C^1$ in $z$. Indeed the leading
terms quadratic in $z$ vanish by disjointness and parity, and
the cross terms are \eqref{e:obstruction}. The map with entries
$E_r(z)/(\delta_0^2 c_r)$ contracts the unit ball into itself.
Its fixed point gives $\mathbf m=0$ smoothly in the parameters.
Taking $\delta_0$ small and then the local data close enough
proves the proposition.
\end{proof}

\end{document}